\documentclass[11pt,a4paper]{article}
\PassOptionsToPackage{hyphens}{url}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing,patterns}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=teal!60!black,urlcolor=blue!55!black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The Chromatic Number of Dense Random Graphs: Packing Transitions and Exact Formulas},
  pdfauthor={James Kurz},
  pdfsubject={Probabilistic combinatorics (math.CO, math.PR)},
  pdfkeywords={random graphs, chromatic number, fractional chromatic number, phase transitions,
    central limit theorem, independent set packing}
}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}{Remark}[section]

\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Exp}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\SD}{\operatorname{SD}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\bfone}{\mathbf{1}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calI}{\mathcal{I}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\Pois}{\mathrm{Pois}}
\newcommand{\Unif}{\mathrm{Unif}}

\definecolor{navy}{RGB}{24,54,104}
\definecolor{tealcol}{RGB}{15,118,110}
\definecolor{crimson}{RGB}{178,24,43}
\definecolor{amber}{RGB}{180,100,14}
\definecolor{slate}{RGB}{85,95,110}
\definecolor{ovlfill}{RGB}{232,243,248}

\title{\textbf{The Chromatic Number of Dense Random Graphs: Packing Transitions and Exact Formulas}}

\author{James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. Section~\ref{sec:verification} details the scope of the companion Lean~4 analytic proofs and interval-arithmetic certificates. The use of AI systems is described in the final section. Repository: \url{https://github.com/jameskurz-personal/chromatic-number-dense-random-graphs}.}}

\date{December 2026}

\makeatletter
\renewcommand*\l@section[2]{\@dottedtocline{1}{0em}{1.8em}{#1}{#2}}
\makeatother
\allowdisplaybreaks[3]
\begin{document}
\maketitle

\begin{abstract}
For every fixed edge density $p \in (0, 1)$, we study the chromatic number $\chi(G)$ of the random graphs $G(n, p)$ and $G(n, m)$, $m = \lfloor p\binom{n}{2}\rfloor$, as the supply $\mu_a = n^{x_n}$ of the largest independent sets runs through its cycle in $n$. Put $A := -2/\ln(1 - p)$. We show that the $(p, x)$ plane splits into four phases, with a change of regime at $p = 1 - e^{-2}$. In the free and packed phases, which exist at every density, $\chi(G)$ is asymptotically normal with width $n^{\max(x_n, 1 - x_n)/2 + o(1)}$, near-optimal colourings share one limiting class-size profile, and the equitable chromatic number exceeds $\chi(G)$ by $\Omega(n/\ln^3 n)$. For $p > 1 - e^{-2}$ two further phases appear, with exact formulas. In the saturated phase, with high probability $\chi(G) = \lceil(n - \nu_a)/(a - 1)\rceil = \lceil\chi_f(G)\rceil$, where $\nu_a$ is the maximum number of disjoint independent $a$-sets. In the jammed phase, $\chi(G) = \lceil(n - w^*)/(a - 2)\rceil$ for a weighted packing number $w^*$. Both formulas give Gaussian limit laws. We also prove limit laws at the ends of the cycle, when the collision degree $D$ of the sparse layer tends to a limit in $[0, e]$ or diverges with $\ln D = o(\ln n)$, and at both phase boundaries away from zero completion score. Inside the upper zero-score strip we find a two-sided limit law for fixed $A \in (1/3, 1/2)$ and along a logarithmic window below $A = 1/2$. The limit law at finite $D > e$, most of the lower zero-score strip, and the upper strip at all other fixed $A < 1$ remain open.
\end{abstract}

\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\section{Introduction}
\label{sec:intro}

Fix a constant edge density $p \in (0, 1)$, and consider both the binomial random graph $G_p := G(n, p)$ and the uniform random graph $G_m := G(n, m)$ with $m := \lfloor p\binom{n}{2}\rfloor$. Write $Q := 1 - p$, $q := -\ln Q = 1/H$, $A := 2H = 2/q$, $L := \ln n$, $\ell := \ln L$, $p_i := Q^{\binom{i}{2}}$, and $\mu_i := \binom{n}{i} p_i$ for the expected number of independent $i$-sets in $G_p$. Let
\[
a \;:=\; \alpha_+ \;:=\; \max\bigl\{i \ge 1 : \mu_i \ge 1/\ell\bigr\}, \qquad
b \;:=\; a - 1, \qquad
d \;:=\; a - 2, \qquad
x_n \;:=\; \frac{\ln \mu_a}{\ln n} .
\]
As $n$ grows, the integer $a$ increments by $1$ periodically in $\ln n$ (with logarithmic period $1/A$), and the phase $x_n$ traverses $[0, 1]$ smoothly from $0$ to $1$ before wrapping back to $0$.

How widely does the chromatic number $\chi(G)$ fluctuate as $n$ moves through a cycle, what is its limiting distribution, and what do optimal colourings actually look like? For $p = 1/2$, Heckel~\cite{Heckel2021} and Heckel and Riordan~\cite{HeckelRiordan2023} showed that the concentration width of $\chi(G(n, 1/2))$ is not constant, oscillating up to roughly $\sqrt{n}/\ln n$ along subsequences. In the companion paper~\cite{PaperI}, we determined the sharp concentration thresholds from sparse graphs up through $p_{\max} = 1 - e^{-100/143} \approx 0.503$, proving a Gaussian central limit theorem above the packing transition $x_c(H)$ ($x_c(1/\ln 2) \approx 0.029054$ at $p = 1/2$); a revision in preparation extends it to every interior phase.

Here we determine the complete global picture across \emph{every} fixed edge density $p \in (0, 1)$ in both $G_p$ and $G_m$. A sharp phase boundary emerges at the critical density
\[
p_{\mathrm{crit}} \;=\; 1 - e^{-2} \;\approx\; 0.864665 \qquad (A = 2H = 1).
\]
Above $p_{\mathrm{crit}}$, the chromatic number ceases to be governed by a diffuse multi-layer equilibrium on most of the cycle. Instead, on the entire upper phase $x \in (2H, 1)$, optimal colourings become rigid and satisfy the exact integer round-up identity
\begin{equation}\label{eq:intro-headline}
\chi(G) \;=\; \left\lceil\frac{n - \nu_a(G)}{a - 1}\right\rceil \;=\; \bigl\lceil \chi_f(G) \bigr\rceil \qquad\text{whp},
\end{equation}
where $\nu_a(G)$ is the maximum number of pairwise vertex-disjoint independent $a$-sets in $G$ and $\chi_f(G)$ is the fractional chromatic number. Thus the integrality gap $\chi(G) - \chi_f(G)$, which has order $\Theta(n/(\ln n)^2)$ throughout $p < 1 - e^{-2}$, collapses abruptly to strictly less than $1$ on a set of integers of logarithmic density $1 - 2H$ (tending to $1$ as $p \uparrow 1$). Moreover, past the second density landmark $p = 1 - e^{-4} \approx 0.9817$ ($2H < 1/2$), the fluctuation width exponent $x/2$ in the saturated interval $(2H, 1/2)$ drops strictly below $1/4$, refuting any universal extension of the $\frac{1}{2}\max(x, 1 - x)$ width law to very dense graphs.

On the complementary lower phase $x \in (0, x_-(H))$ above $1 - e^{-2}$, a second exact integer formula takes over: optimal colourings pack as many disjoint $a$- and $b$-sets as possible (maximising $w^* := \max\{2|\calI_a| + |\calI_b|\}$) and tile the remaining vertices with $(a - 2)$-sets, giving $\chi(G) = \lceil(n - w^*)/(a - 2)\rceil$ whp together with a Gaussian central limit theorem in both models. Between these two rigid outer phases sits the feasible band $(x_-(H), \min(1, 2H))$, divided at $x_c(H)$ into a packed phase and a free phase, where $\chi(G)$ obeys a universal matching width and Gaussian limit law across every fixed $p \in (0, 1)$. Table~\ref{tab:intro-four-phases} and Figure~\ref{fig:intro-2d-phase} display the complete two-dimensional $(p, x)$ phase portrait.

\begin{table}[htbp]
\centering
\caption{The four chromatic phases across fixed $p \in (0, 1)$ ($A = 2H = -2/\ln(1 - p)$, $n/\chi = b - m_{\mathrm{avg}} + o(1)$, $b = a - 1$, $d = a - 2$).}
\label{tab:intro-four-phases}
\scriptsize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Phase & Range of $x$ & Structure / formula & Width exp. & Law \\
\midrule
Jammed ($A < 1$) & $(0, x_-(H))$ & $\chi = \lceil(n - w^*)/d\rceil$ whp; $m_{\mathrm{avg}} = 1 - t_p(x)$ & $(1 - x)/2$ & Gaussian \\
Packed (all $p$) & $(x_-(H), x_c(H)]$ & $b$-layer capped at $t_p(x)$, rest free; $m_{\mathrm{avg}} = A - x$ & $(1 - x)/2$ & Gaussian \\
Free (all $p$) & $(x_c(H), \min(1, A))$ & unconstrained $P_{H, A - x}$; $m_{\mathrm{avg}} = A - x$ & $\frac{1}{2}\max(x, 1 - x)$ & Gaussian \\
Saturated ($A < 1$) & $(A, 1)$ & $\chi = \lceil(n - \nu_a)/b\rceil = \lceil\chi_f\rceil$ whp; $m_{\mathrm{avg}} = 0$ & $x/2$ & Gaussian \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=10.8cm, y=6.0cm, >=Latex, font=\small]
  \fill[ovlfill!70] (0,0) rectangle (1,1);

  \fill[tealcol!18]
    (0.8647,1.0000) -- (0.8800,0.9433) -- (0.9000,0.8686) -- (0.9200,0.7919)
    -- (0.9400,0.7109) -- (0.9500,0.6676) -- (0.9600,0.6213) -- (0.9700,0.5704)
    -- (0.9817,0.5000) -- (0.9900,0.4343) -- (0.9950,0.3775) -- (0.9990,0.2895)
    -- (0.9999,0.2171) -- (1.0000,0.0000) -- (1.0000,1.0000) -- cycle;

  \fill[amber!26]
    (0.0000,0.0000) -- (0.2000,0.0002) -- (0.3000,0.0025) -- (0.4000,0.0110)
    -- (0.5000,0.0291) -- (0.6000,0.0551) -- (0.6842,0.0838) -- (0.7000,0.0899)
    -- (0.7500,0.1112) -- (0.8000,0.1365) -- (0.8647,0.1778) -- (0.9000,0.2081)
    -- (0.9500,0.2655) -- (0.9817,0.2984) -- (0.9850,0.2992) -- (0.9900,0.2976)
    -- (0.9950,0.2889) -- (0.9990,0.2538) -- (0.9999,0.2067) -- (1.0000,0.0000)
    -- (0.9999,0.2067) -- (0.9990,0.2537) -- (0.9900,0.2972) -- (0.9850,0.2983)
    -- (0.9817,0.2968) -- (0.9500,0.2490) -- (0.9000,0.1194) -- (0.8647,0.0000) -- cycle;

  \fill[crimson!20]
    (0.8647,0.0000) -- (0.8800,0.0510) -- (0.9000,0.1194) -- (0.9250,0.1930)
    -- (0.9500,0.2490) -- (0.9700,0.2840) -- (0.9817,0.2968) -- (0.9850,0.2983)
    -- (0.9900,0.2972) -- (0.9950,0.2888) -- (0.9990,0.2537) -- (0.9999,0.2067)
    -- (1.0000,0.0000) -- cycle;

  \foreach \yy in {0.2,0.4,0.6,0.8} {
    \draw[slate!25, line width=0.35pt, densely dotted] (0,\yy) -- (1,\yy);
  }

  \draw[navy!60, line width=0.65pt, densely dashed] (0.5000,0) -- (0.5000,1);
  \draw[crimson!85!black, line width=0.95pt, densely dotted] (0.8647,0) -- (0.8647,1);
  \draw[tealcol!90!black, line width=0.75pt, densely dotted] (0.9817,0) -- (0.9817,1);

  \draw[violet!85!black, line width=2.2pt] (0,0.004) -- (0.998,0.004);

  \draw[amber!85!black, line width=1.35pt]
    (0.0000,0.0000) -- (0.2000,0.0002) -- (0.3000,0.0025) -- (0.4000,0.0110)
    -- (0.5000,0.0291) -- (0.6000,0.0551) -- (0.6842,0.0838) -- (0.7000,0.0899)
    -- (0.7500,0.1114) -- (0.8000,0.1365) -- (0.8647,0.1778) -- (0.9000,0.2081)
    -- (0.9500,0.2655) -- (0.9817,0.2984) -- (0.9850,0.2992) -- (0.9900,0.2976)
    -- (0.9950,0.2889) -- (0.9990,0.2538) -- (0.9999,0.2067) -- (1.0000,0.0000);
  \draw[crimson!85!black, line width=1.25pt]
    (0.8647,0.0000) -- (0.8800,0.0510) -- (0.9000,0.1194) -- (0.9250,0.1930)
    -- (0.9500,0.2490) -- (0.9700,0.2840) -- (0.9817,0.2968) -- (0.9850,0.2983)
    -- (0.9900,0.2972) -- (0.9950,0.2888) -- (0.9990,0.2537) -- (0.9999,0.2067)
    -- (1.0000,0.0000);
  \draw[tealcol!85!black, line width=1.35pt]
    (0.8647,1.0000) -- (0.8800,0.9433) -- (0.9000,0.8686) -- (0.9200,0.7919)
    -- (0.9400,0.7109) -- (0.9500,0.6676) -- (0.9600,0.6213) -- (0.9700,0.5704)
    -- (0.9817,0.5000) -- (0.9900,0.4343) -- (0.9950,0.3775) -- (0.9990,0.2895)
    -- (0.9999,0.2171) -- (1.0000,0.0000);

  \draw[line width=0.8pt] (0,0) rectangle (1,1);
  \foreach \xx/\lbl in {0/{$0$}, 0.2/{$0.2$}, 0.4/{$0.4$}, 0.5/{$\frac12$}, 0.7/{$0.7$}, 0.8647/{$1{-}e^{-2}$}, 1/{$1$}} {
    \draw[line width=0.6pt] (\xx,0) -- (\xx,-0.025);
    \node[below=2pt, font=\scriptsize] at (\xx,-0.025) {\lbl};
  }
  \foreach \yy/\lbl in {0/{$0$}, 0.2/{$0.2$}, 0.4/{$0.4$}, 0.6/{$0.6$}, 0.8/{$0.8$}, 1/{$1$}} {
    \draw[line width=0.6pt] (0,\yy) -- (-0.012,\yy);
    \node[left=2pt, font=\scriptsize] at (-0.012,\yy) {\lbl};
  }
  \node[below=22pt, font=\footnotesize] at (0.5,0) {Edge density $p \in (0, 1)$};
  \node[rotate=90, font=\footnotesize] at (-0.088,0.5) {Cycle phase $x = \lim x_n$};

  \node[navy, font=\footnotesize\bfseries, align=center] at (0.41,0.58)
    {FREE PHASE \textup{(all $p \in (0, 1)$)}\\[-1pt]{\scriptsize matching width + Gaussian CLT on $\sigma_n$}\\[-1pt]{\scriptsize $\chi_{\mathrm{eq}} - \chi \ge c\, n/\ln^3 n$ whp}};
  \node[amber!75!black, font=\scriptsize\bfseries, scale=0.92, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.2pt] at (0.64,0.042) {PACKED \textup{(all $p$: width + CLT)}};
  \node[amber!75!black, font=\scriptsize, anchor=south] at (0.56,0.088) {$x_c(H)$};
  \node[violet!85!black, font=\tiny, anchor=south west] at (0.02,0.012) {left-end CLT ($x_n \to 0$, all $p \in (0, 1)$)};
  \node[tealcol!85!black, font=\scriptsize\bfseries, align=left, anchor=west, inner sep=1.5pt] (satlbl) at (1.035,0.83)
    {SATURATED\\[-1pt]{\scriptsize\mdseries $\chi = \lceil\chi_f\rceil$ + CLT}\\[-1pt]{\scriptsize\mdseries width $x/2$}};
  \draw[tealcol!85!black, line width=0.55pt, ->] (satlbl.west) -- (0.955,0.83);
  \node[tealcol!85!black, font=\scriptsize, anchor=east] at (0.858,0.68) {$x = 2H$};
  \draw[tealcol!85!black, line width=0.5pt, ->] (0.860,0.68) -- (0.942,0.68);
  \node[crimson!85!black, font=\scriptsize\bfseries, align=left, anchor=west, inner sep=1.5pt] (jamlbl) at (1.035,0.12)
    {JAMMED\\[-1pt]{\scriptsize\mdseries exact $\chi$ + CLT}\\[-1pt]{\scriptsize\mdseries both models}};
  \draw[crimson!85!black, line width=0.55pt, ->] (jamlbl.west) -- (0.955,0.12);
  \node[crimson!85!black, font=\scriptsize, anchor=east] at (0.858,0.245) {$x_-(H)$};
  \draw[crimson!85!black, line width=0.5pt, ->] (0.860,0.245) -- (0.942,0.245);
  \node[tealcol!90!black, font=\scriptsize, anchor=south] at (0.972,1.01) {$1{-}e^{-4}$};
\end{tikzpicture}
\caption{Two-dimensional $(p, x)$ four-phase diagram of $\chi(G)$ across $(0, 1)^2$ (interpolating certified roots in Table~\ref{tab:v6-global-roots}). Matching fluctuation width and Gaussian limit laws hold in both $G(n, p)$ and $G(n, m)$ across all four phase interiors at every fixed $p \in (0, 1)$ (Theorems~\ref{thm:v62-allp-feasible}, \ref{thm:v6-saturated}, \ref{thm:jammed-clt}, and Corollary~\ref{cor:v6-saturated-clt}), along the full left-endpoint boundary $x_n \to 0$ (purple bottom edge, Theorems~\ref{thm:v7-diverging-D}, \ref{thm:jammed-clt}(b), and~\ref{thm:v7-A1-clt}), and across the collapse-window and boundary regimes of Theorems~\ref{thm:v7-bounded-D}--\ref{thm:v7-xA-pos}. Above $p = 1 - e^{-2}$, the saturated phase satisfies $\chi(G) = \lceil(n - \nu_a)/(a - 1)\rceil = \lceil\chi_f(G)\rceil$ whp with width exponent $x/2 < \frac{1}{4}$ on $(2H, \frac{1}{2})$ past $1 - e^{-4} \approx 0.9817$, and the jammed phase $(0, x_-(H))$ satisfies $\chi(G) = \lceil(n - w^*)/(a - 2)\rceil$ whp with a Gaussian CLT in both models.}
\label{fig:intro-2d-phase}
\end{figure}

\subsection{Main Results}
\label{subsec:intro-theorems}

To state our main theorems cleanly, recall the phase functions associated with $H = -1/\ln(1 - p)$ and $A = 2H$:
\begin{equation}\label{eq:intro-phase-fns}
I(y) := y + (1 - y)\ln(1 - y), \qquad
K_H(y) := -A\ln(1 - y), \qquad
J_H(y) := \frac{A\,I(y)}{y},
\end{equation}
extended continuously at $y = 0$. For $m > 0$, let $P_{H, m}(j) \propto e^{zj - j^2/A}$ ($j \in \mathbb{Z}_{\ge 0}$) be the tilted discrete Gaussian of mean $m$ (with $P_{H, 0} := \delta_0$), put $B_H(x) := P_{H, A - x}(0)$, and let $x_c(H) \in (0, \min(A, \frac{1}{2}))$ be the unique root of $J_H(B_H(x)) = x$ (Theorem~\ref{thm:v6-global-phase}). For $A < 1$ ($p > 1 - e^{-2}$), let $m_* \in (0, A)$ be the unique root of $1 - m_* + A\ln m_* = 0$, $t_- := 1 - m_*$, and $x_-(H) := A - m_* = J_H(t_-)$; for $A \ge 1$, put $x_-(H) := 0$. Set $s_0 := A\ln(n/s_0)$, $k_0 := n/s_0$, $B_0 := s_0^2/A \sim A L^2$, and
\[
t_p(x) := J_H^{-1}(x), \qquad
t := \min\bigl(B_H(x),\, t_p(x)\bigr) .
\]

\paragraph{1. The all-density feasible-band theorem.}
Our central theorem establishes matching fluctuation width and a Gaussian central limit theorem across the entire feasible band $(x_-(H), \min(1, 2H))$ for every fixed $p \in (0, 1)$, simultaneously in $G_p$ and $G_m$. It uses the clipped three-layer matching sum $R = e^F$ of Section~\ref{sec:allp-feasible} (exposing sizes $\{a, b, a - 2\}$ above a clipped residual saddle of cap $a - 3$), with deterministic centre $z_n$ defined as the unique zero of $\Exp_p[F(k)]$ in the band $n/k = s_0 + O(\ell/L)$.

\begin{theorem}[All-density matching width and feasible-band Gaussian CLT]\label{thm:v62-allp-feasible}
Let $p \in (0, 1)$ be fixed, $G \in \{G_p, G_m\}$, and $\beta_n := \frac{1}{2}\max(x_n, 1 - x_n)$. Let $z_n$ be the deterministic three-layer centre of Section~\ref{sec:allp-feasible}, and for interior limiting phases $x \in (x_-(H), \min(1, 2H))$, define the scale $\sigma_n$ by
\begin{equation}\label{eq:v62-scale}
B_0\sigma_n \;:=\;
\begin{cases}
t z_n / \sqrt{\mu_b}, & x \le x_c(H),\\[4pt]
\Bigl(\sum_{i \in \{a, b\}} \mu_i \ln^2\!\bigl(1 + z_n\hat\pi_i/\mu_i\bigr)\Bigr)^{1/2}, & x > x_c(H),
\end{cases}
\end{equation}
where $\hat\pi$ is the finite cap-$b$ saddle at mean $n/z_n$ extrapolated to $a$ (Lemma~\ref{lem:imp-residual}\textup{(c)}).
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{Subcritical densities ($0 < p < 1 - e^{-2}$, i.e.\ $2H > 1$).} For every fixed $\varepsilon > 0$,
\begin{equation}\label{eq:v62-width}
\Prob\bigl(|\chi(G) - z_n| > n^{\beta_n + \varepsilon}\bigr) \to 0, \qquad
\sup_{h \in \mathbb{R}}\Prob\bigl(h \le \chi(G) \le h + n^{\beta_n - \varepsilon}\bigr) \to 0
\end{equation}
as $n \to \infty$ through all integers (including the endpoints $x \in \{0, 1\}$). Moreover, along any sequence with $x_n \to x \in (0, 1)$ (including the packing transition $x = x_c(H)$),
\begin{equation}\label{eq:v62-clt}
\frac{\chi(G) - z_n}{\sigma_n} \;\xrightarrow{d}\; \mathcal{N}(0, 1) .
\end{equation}
\item \emph{Critical density ($p = 1 - e^{-2}$, i.e.\ $2H = 1$).} Both~\eqref{eq:v62-width} and~\eqref{eq:v62-clt} hold along every sequence with $x_n \to x \in (0, 1)$ (and hence uniformly on every compact subset of $(0, 1)$). At the endpoints $x \in \{0, 1\}$, the exact excess, lower width, and Gaussian limit laws are given in Theorems~\ref{thm:v7-boundary-loc} and~\ref{thm:v7-A1-clt}.
\item \emph{Supercritical densities ($1 - e^{-2} < p < 1$, i.e.\ $2H < 1$).} Along every sequence with $x_n \to x$ in the feasible middle band $(x_-(H), 2H)$ (covering both the packed phase $(x_-(H), x_c(H)]$ and the free phase $(x_c(H), 2H)$), both~\eqref{eq:v62-width} and~\eqref{eq:v62-clt} hold.
\end{enumerate}
\end{theorem}

The analytic basis behind Theorem~\ref{thm:v62-allp-feasible} is the global analytic phase portrait across all $p \in (0, 1)$, which rules out any cascade of deeper packing transitions and any macroscopic second-moment wall across every density.

\begin{theorem}[Global $p \in (0, 1)$ phase portrait, uniqueness, and absence of deeper cascades]\label{thm:v6-global-phase}
Fix any $p \in (0, 1)$ and set $u := 2H > 0$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Unique packing transition and four-phase boundaries.)} The equation $J_H(B_H(x)) = x$ has a unique solution $x_c(H)$ in $(0, u)$, satisfying $0 < x_c(H) < \min(u, \frac{1}{2})$, with $J_H(B_H(x)) > x$ on $[0, x_c(H))$ and $J_H(B_H(x)) < x$ on $(x_c(H), \min(1, u))$. In particular, no freezing density with $x_c(H) = 1$ exists, and $x_c(H) \to 0$ as $p \uparrow 1$. When $u < 1$ ($p > 1 - e^{-2}$), $x_-(H) = u - m_*$ satisfies $0 < x_-(H) < \min(u, 1 - u, \frac{3}{10})$, $x_-(H) < x_c(H) < u$, and as $H \downarrow 0$,
\[
u - x_c(H) \;=\; \bigl(1 + o(1)\bigr)e^{-1/u}, \qquad
u - x_-(H) \;=\; \bigl(1 + o(1)\bigr)e^{-1/u} .
\]
For $p > 1 - e^{-2}$, the cap-$b$ centring band $|n/k - s_0| = o(1)$ is impossible whp on both $(0, x_-(H))$ (jammed) and $(u, 1)$ (saturated).
\item \emph{(No cascade of deeper packing transitions.)} For any limiting class-size deficit profile $f = (f_i)_{i \ge 0}$ with mean $\sum i f_i = u - x$ and prefix sums $F_j := \sum_{i \le j} f_i$, the first moment of partial colourings imposes $\sum_{i \le j} f_i(x + i) \ge u I(F_j)$ for every $j \ge 0$. On the free phase $(x_c(H), \min(1, u))$, $P_{H, u - x}$ satisfies every constraint strictly; on the packed phase $(x_-(H), x_c(H)]$, the packed profile $f^t$ attains equality at $j = 0$ only and is strictly slack for all $j \ge 1$.
\item \emph{(No macroscopic second-moment wall and all-$H$ near-pair bound.)} Maximised over all overlap patterns covering vertex fraction $y \in (0, 1)$, the relaxed macroscopic far-pair exponent equals $I(y) - \frac{1}{u}\int_0^y (x + Q_f(v))\,dv$, where $Q_f$ is the quantile function of $f$. On the free phase it is strictly negative on $(0, 1)$; on the packed phase its adverse ratio reaches $1$ only at $y = t$. Moreover, with near-pair window $\delta := e^{-10 - 10/H}$, the single-decomposition heavy-column near-pair ratio satisfies $R_{\mathrm{near}}(1/H) := \frac{1.226 + 5.022/H}{8.71(1 + 1/H)} < 1$ for every $H > 0$.
\end{enumerate}
\end{theorem}

\paragraph{2. Exact integer formulas above $p = 1 - e^{-2}$: saturated and jammed phases.}
Above the critical density $1 - e^{-2}$, the two outer intervals $(2H, 1)$ and $(0, x_-(H))$ admit exact integer formulas for $\chi(G)$ in terms of top-layer independent-set packings, together with Gaussian limit laws in both models.

\begin{theorem}[Exact chromatic number and integer round-up in the saturated phase]\label{thm:v6-saturated}
Fix $p \in (1 - e^{-2}, 1)$ (so $0 < 2H < 1$) and a nonempty compact subset $X \subset (2H, 1)$, and let $G \in \{G_p, G_m\}$. Along integers $n$ with $x_n \in X$, whp $\alpha(G) = a$ and
\begin{equation}\label{eq:v6-sat-exact}
\chi(G) \;=\; \left\lceil\frac{n - \nu_a(G)}{a - 1}\right\rceil \;=\; \bigl\lceil \chi_f(G) \bigr\rceil,
\end{equation}
where $\nu_a(G)$ is the maximum number of pairwise disjoint independent $a$-sets in $G$ and $\chi_f(G)$ is the fractional chromatic number. In particular, $\chi(G) - \chi_f(G) < 1$ whp (in contrast to the $\Theta(n/(\ln n)^2)$ integrality gap throughout $p < 1 - e^{-2}$). If $\sup X < \frac{1}{2}$, then whp $\nu_a(G) = N_a(G)$, the total number of independent $a$-sets in $G$.
\end{theorem}

\begin{corollary}[Saturated-phase Gaussian CLT and width-law transition at $1 - e^{-4}$]\label{cor:v6-saturated-clt}
Under the hypotheses of Theorem~\ref{thm:v6-saturated}, for $G \in \{G_p, G_m\}$:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Gaussian CLT.)} $\Var(\nu_a(G)) = (1 + o(1))\mu_a$ in both models, $|\Exp_{G_m}[\nu_a] - \Exp_{G_p}[\nu_a]| = o(1)$, and along $x_n \in X$ (using the common centre $\Exp_{G_p}[\nu_a]$),
\begin{equation}\label{eq:v6-sat-clt}
\frac{\chi(G) - (n - \Exp_{G_p}[\nu_a])/b}{\sqrt{\mu_a}/b} \;=\; -\frac{\nu_a(G) - \Exp_{G_p}[\nu_a]}{\sqrt{\mu_a}} + o_{\Prob}(1) \;\xrightarrow{d}\; \mathcal{N}(0, 1) .
\end{equation}
If $\sup X < \frac{2}{3}$, then $\Exp_{G_p}[\nu_a]$ may be replaced by $\mu_a$.
\item \emph{(Width exponent and landmark $p = 1 - e^{-4} \approx 0.9817$.)} Throughout $X$, the fluctuation width of $\chi(G)$ is $n^{x_n/2 + o(1)}$ in both models. For every fixed $p > 1 - e^{-4}$ ($2H < \frac{1}{2}$), the interval $(2H, \frac{1}{2})$ is nonempty and satisfies $x/2 < \frac{1}{4} < \frac{1}{2}\max(x, 1 - x)$, refuting universal extension of the $\frac{1}{2}\max(x, 1 - x)$ width law past $1 - e^{-4}$; for every small $\varepsilon > 0$, there are infinitely many $n$ along which $\chi(G)$ has width $n^{H + \varepsilon + o(1)}$.
\item \emph{(Logarithmic density.)} By diagonal exhaustion, there is a subset $S \subseteq \mathbb{N}$ of logarithmic density $1 - 2H$ (tending to $1$ as $p \uparrow 1$) along which both~\eqref{eq:v6-sat-exact} and~\eqref{eq:v6-sat-clt} hold simultaneously in both models.
\end{enumerate}
\end{corollary}

In the jammed phase $x \in (0, x_-(H))$, define the weighted top-two packing optimum
\[
w^* \;:=\; \max\bigl\{2|\calI_a| + |\calI_b| : \calI_a \cup \calI_b\text{ pairwise disjoint independent $a$-, $b$-sets in }G\bigr\},
\]
and set $Q_j := (n - bj)_b/(n)_b$, $M_j := \mu_b^j(n)_{bj}/(j!(n)_b^j)$, $J_* := \max\{j \ge 0 : M_j \ge 1\}$, $A_0 := k_0/\sqrt{\mu_b}$, $\gamma := K_H(t) - x > x$, $g := \gamma L$, $s_n := J_*/(g\sqrt{\mu_b})$, and $c_n := \Exp_I[V]$ (the expected maximum $b$-packing in an independent $\mathrm{Bernoulli}(p_b)$ menu).

\begin{theorem}[Jammed-phase exact identity, Gaussian CLT, and second-order location]\label{thm:jammed-clt}
Fix $p \in (1 - e^{-2}, 1)$ ($0 < A < 1$) and let $G \in \{G_p, G_m\}$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Compact jammed interior.)} Along any sequence with $x_n \to x \in (0, x_-(H))$ (uniformly on compact subsets $X \subset (0, x_-(H))$), whp $\alpha(G) = a$ and
\begin{equation}\label{eq:jam-clt}
\begin{gathered}
\chi(G) \;=\; \left\lceil\frac{n - w^*}{d}\right\rceil \quad\text{whp}, \qquad
\frac{\nu_b - c_n}{s_n} \;=\; \frac{N_b - \mu_b}{\sqrt{\mu_b}} + o_{\Prob}(1), \\
\frac{d\,\chi(G) - n + c_n}{s_n} \;=\; -\frac{N_b - \mu_b}{\sqrt{\mu_b}} + o_{\Prob}(1) \;\xrightarrow{d}\; \mathcal{N}(0, 1) .
\end{gathered}
\end{equation}
The same linear representation holds for $w^*$, $c_n$ may be replaced by $\Exp[\nu_b]$ (and $(n - c_n)/d$ by $\Exp[\chi(G)]$) in either model, and both $w^*$ and $\chi(G)$ are pinned to second order:
\begin{equation}\label{eq:jam-2nd}
w^* \;=\; J_* - \Bigl(\frac{t^2}{2\gamma} + o_{\Prob}(1)\Bigr)\frac{A_0^2}{L}, \qquad
\chi(G) \;=\; \frac{n - J_*}{d} + \Bigl(\frac{t^2}{2\gamma} + o_{\Prob}(1)\Bigr)\frac{A_0^2}{dL} .
\end{equation}
Moreover, the raw variance satisfies $\Var(\nu_b(G)) \le n^{1 - x_n + o(1)}$ throughout $X$ (Proposition~\ref{prop:jam-raw-var}). Combined with Theorem~\ref{thm:v6-saturated}, exact chromatic identities hold on a subset of $\mathbb{N}$ of logarithmic density $1 - m_* = 1 - (1 + o(1))\sqrt{1 - p}$ in both models.
\item \emph{(Left-endpoint extension $x_n \to 0$.)} Along every sequence with $x_n \to 0$, all assertions of part~\textup{(a)} except~\eqref{eq:jam-2nd} hold in both models with the finite-boundary slope $g := \ln[J_*/(\mu_b Q_{J_*})]$.
\item \emph{(Right boundary with positive score margin.)} Put $C_n := \ln\bigl[\frac{d}{n - bJ_*}\binom{n - bJ_*}{d}p_d\bigr] - d$. Along any sequence with $x_n \to x_-(H)$ and $C_n + 1 \ge \varepsilon$ for fixed $\varepsilon > 0$, the exact identity, linear representations, and Gaussian CLT of~\eqref{eq:jam-clt} hold in both models. Conversely, if $C_n + 1 \le -\varepsilon$, then $\chi(G) - \lceil(n - w^*)/d\rceil > n^{1 - \delta}$ whp for every fixed $\delta > 0$.
\end{enumerate}
\end{theorem}

The second-order packing asymptotic~\eqref{eq:jam-2nd} is an instance of a general all-density packing theorem proved in Section~\ref{sec:second-order-packing}, and Section~\ref{sec:jammed} also establishes invariance of fluctuations under conditioning on the entire top $a$-layer ($x < 1/3$, Proposition~\ref{prop:jam-cond-top}) and absence of cheap fractional dual prices (Proposition~\ref{prop:jam-lp}).

\begin{theorem}[Second-order maximum disjoint packing across all $p \in (0, 1)$]\label{thm:second-order-packing}
For every fixed $p \in (0, 1)$ and every sequence with $x_n \to x \in (0, \min(2H, \frac{1}{3}))$, under $G_p$, $G_m$, and independent $\mathrm{Bernoulli}(p_b)$ labels, the maximum number $\nu_b$ of pairwise disjoint independent $b$-sets satisfies
\begin{equation}\label{eq:v6-packing-2nd}
\nu_b \;=\; J_* - \Bigl(\frac{t^2}{2\gamma} + o_{\Prob}(1)\Bigr)\frac{A_0^2}{L} .
\end{equation}
\end{theorem}

\paragraph{3. Profile rigidity and the equitable chromatic gap.}
Across the entire feasible band for every fixed $p \in (0, 1)$, optimal colourings must spread over an infinite discrete-Gaussian tail of class sizes, forcing a sharp separation from the equitable chromatic number $\chi_{\mathrm{eq}}(G)$ (the minimum number of colours in a proper colouring whose class sizes differ by at most~$1$). Let $K^\circ$ be the unique zero near $k_0$ of the concave Stirling relaxation $\Psi(k)$ in~\eqref{eq:v62-Psi}, and let $f = (f_j)_{j \ge 0}$ be the limiting deficit profile of Theorem~\ref{thm:v6-global-phase}.

\begin{theorem}[All-density explicit centre, universal profile rigidity, and equitable gap]\label{thm:v62-profile-equitable}
Fix $p \in (0, 1)$ and a nonempty compact subset $X \subset (x_-(H), \min(1, 2H))$. Let $G \in \{G_p, G_m\}$ and suppose $x_n \in X$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{Explicit first-moment centre.} There exists $\delta = \delta(p, X) > 0$ such that whp $|\chi(G) - K^\circ| \le n^{1 - \delta}$ (pinning $\chi(G)$ to $o(n/\ln^r n)$ for every fixed $r > 0$; in the free phase $x > x_c(H)$, $K^\circ$ has the explicit expansion~\eqref{eq:v62-Kcirc-exp}).
\item \emph{Universal profile concentration.} Whp \emph{every} proper colouring of $G$ using at most $\chi(G) + o(n/\ln^3 n)$ colours has empirical class-size distribution within $o(1)$ of $f(x_n)$ in total variation.
\item \emph{Equitable chromatic gap.} There exists $c = c(p, X) > 0$ such that whp
\begin{equation}\label{eq:v62-eq-gap}
\chi_{\mathrm{eq}}(G) - \chi(G) \;\ge\; c\,\frac{n}{\ln^3 n} .
\end{equation}
\end{enumerate}
\end{theorem}

\paragraph{4. Endpoint collapse windows and diverging collision degree.}
Around the cycle wrap where the active sparse layer $r$ transitions from $a$ (as $x_n \to 1$) to $b$ (as $x_n \to 0$), put $h := r - 1$, $\mu := \mu_r$, and define the \emph{collision degree}
\[
D \;:=\; \frac{\mu r^2}{n} .
\]
For $d_0 \ge 0$, let $w = w(d_0) \in (0, 1]$ be the unique root of the Lambert--$W$ fixed-point equation $w = e^{-d_0 w}$, and set $v(d_0) := w - \frac{1}{2} d_0 w^2$.

\begin{theorem}[Bounded collision degree $D \to d_0 \in [0, \infty)$]\label{thm:v7-bounded-D}
Fix $p \in (0, 1) \setminus \{1 - e^{-2}\}$ ($A \neq 1$), let $G \in \{G_p, G_m\}$, and suppose $D \to d_0 \in [0, \infty)$. Let $b_n := \ln(k_0/\mu) \to \infty$ when $A > 1$ and $b_n := 1$ when $A < 1$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Lambert--$W$ Gaussian CLT for $0 \le d_0 \le e$.)} If $0 \le d_0 \le e$, then there is a deterministic centre $z_n$ (common to both models; see~\eqref{eq:v7-onemenu-F}) such that
\begin{equation}\label{eq:v7-lambert-clt}
\frac{\chi(G) - z_n}{\sigma_{\mathrm{col}}} \;\xrightarrow{d}\; \mathcal{N}(0, 1), \qquad
\sigma_{\mathrm{col}} \;:=\; \begin{cases}
\dfrac{b_n\sqrt{\mu\,v(d_0)}}{B_0}, & A > 1, \\[8pt]
\dfrac{\sqrt{\mu\,v(d_0)}}{h}, & A < 1.
\end{cases}
\end{equation}
\item \emph{(Exact width order for all bounded $D$.)} For every bounded $d_0 \in [0, \infty)$ (including $d_0 > e$), with scale $s_{\mathrm{ord}} := b_n\sqrt{\mu}/B_0$ ($A > 1$) or $\sqrt{\mu}/h$ ($A < 1$), for every fixed $u \in (0, 1)$ the shortest interval of probability mass at least $u$ for $\chi(G)$ has length $\Theta_{p, u, d_0}(s_{\mathrm{ord}})$, and every interval of length $o(s_{\mathrm{ord}})$ has probability $o(1)$ uniformly.
\end{enumerate}
\end{theorem}

For $A < 1$ and \emph{every} fixed $d \in (0, \infty)$ (including finite $d > e$), Theorem~\ref{thm:C0-graph-lift} in Section~\ref{subsec:C0-graph-lift} further establishes a universal raw-$L^2$ and $1$-Wasserstein graph lift showing that $\frac{h^2}{\mu}\Var_G(\chi(G)) = \frac{\Var_I(V)}{\Lambda} + O_{p, d}(L^3/\sqrt{n})$ and $|\Exp_G[\chi(G)] - (n - \Exp_I[V])/h| = O_{p, d}(L)$ in both $G_p$ and $G_m$, with $\Lambda := -\binom{n}{r}\ln(1 - p_r)$ and $V$ the independent-menu $r$-packing number.

\begin{theorem}[Diverging collision degree $D \to \infty$ across both sides of the wrap]\label{thm:v7-diverging-D}
Fix $p \in (0, 1) \setminus \{1 - e^{-2}\}$ ($A \neq 1$), let $G \in \{G_p, G_m\}$, and suppose $D \to \infty$ with $\ln D = o(L)$ (covering both $x_n \to 1$ past the bounded window and $x_n \to 0$ on the new side of the wrap). With $J_0 := J_*$ for layer $r$, $g := \ln[J_0/(\mu Q_{J_0})] \sim \ln D$, and $\beta := g + \ln(k_0/J_0)$, there is a deterministic centre $z_n$ (common to both models) such that
\begin{equation}\label{eq:v7-divD-clt}
\frac{\chi(G) - z_n}{\sigma_{\mathrm{div}}} \;\xrightarrow{d}\; \mathcal{N}(0, 1), \qquad
\sigma_{\mathrm{div}} \;:=\; \begin{cases}
\dfrac{\beta\,J_0}{B_0\,g\sqrt{\mu}}, & A > 1, \\[8pt]
\dfrac{J_0}{h\,g\sqrt{\mu}}, & A < 1.
\end{cases}
\end{equation}
Here $J_0 \sim 2n\ln D/r^2$, so $\sigma_{\mathrm{div}} = n^{1/2 + o(1)}$, and at the relabelling point $D \sim e^2 A L/\ell$ we have $g \sim \ell$ and $\beta/g \to 2$.
\end{theorem}

Specialising Theorem~\ref{thm:v7-diverging-D} to the post-wrap approach $x_n \to 0$ yields the exact left-endpoint Gaussian CLT and its $1$-to-$2$ scale multiplier across the \emph{entire} subcritical range $p \in (0, 1 - e^{-2})$ (Corollary~\ref{cor:left-endpoint-mult} in Section~\ref{subsec:v7-divD-proof}).

\paragraph{5. Critical density $p = 1 - e^{-2}$ and high-density phase boundaries.}
At the critical density $p = 1 - e^{-2}$ ($A = 1$) and along the high-density phase boundaries $x_-(H)$ and $x = A$ ($A < 1$), define the completion score $S_N := \ln\bigl[\frac{h}{N}\binom{N}{h}p_h\bigr] - h + 1$ on $N := n - rJ$ vertices, the baseline $k_b := (n - J)/h$, and the residual-entropy centre $K^\circ$ of~\eqref{eq:v7-P-R} (with Row~I: $A = 1$, $J$ nearest to $\Exp_I[V]$; Row~II: $A < 1$, $x_n \to x_-$, $r = b$, $J = J_*$; Row~III: $A < 1$, $x_n \to A$, $r = a$, $J = 0$). By proving all local comparison estimates of Section~\ref{sec:allp-feasible} uniformly for inverse-polylogarithmic residual pools $|V_M| \ge n/L^{\beta_{\mathrm{cut}}}$ (Section~\ref{subsec:small-pool-engine}), Theorems~\ref{thm:v7-boundary-loc}--\ref{thm:v7-xA-pos} below hold without further hypotheses.

\begin{theorem}[Boundary location, critical excess, and four-size obstruction]\label{thm:v7-boundary-loc}
Let $G \in \{G_p, G_m\}$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Rows~II and~III: polynomial-error location.)} For fixed $A < 1$ in either Row~II or Row~III, there exists $\xi = \xi(p) > 0$ such that whp $|\chi(G) - K^\circ| \le n^{1 - \xi}$; whenever $-S_N \ge n^{-o(1)}$, $K^\circ - k_b \sim (-S_N)N/(h^2 L)$.
\item \emph{(Row~I: critical density $A = 1$ excess.)} At $p = 1 - e^{-2}$ ($A = 1$), along any sequence approaching either cycle endpoint ($x_n \to 0$ or $x_n \to 1$), $S_N = -(\ell + |\ln D|)(1 + o(1)) \to -\infty$ and whp
\begin{equation}\label{eq:v7-A1-excess}
\chi(G) - \frac{n - J}{h} \;=\; \bigl(1 + o_{\Prob}(1)\bigr)\frac{(-S_N)N}{h^2 L} \;\sim_{\Prob}\; \frac{n(\ell + |\ln D|)}{L^3} .
\end{equation}
In particular, no sparse-packing integer identity holds at either endpoint of $p = 1 - e^{-2}$.
\item \emph{(Row~III: saturation boundary at $x_n \to A$.)} For fixed $A < 1$ and $x_n \to A$, $S_n = (x_n - A)L + A\ell + A\ln A + 1 + o(1)$. If $S_n \ge \varepsilon > 0$, then whp $\chi(G) = \lceil(n - \nu_a)/b\rceil$ and $(\chi(G) - (n - \Exp_I[V_a])/b)/(\sqrt{\mu_a}/b) \xrightarrow{d} \mathcal{N}(0, 1)$ in both models. If $S_n \le -\varepsilon$, then $\chi(G) - \lceil(n - \nu_a)/b\rceil \sim_{\Prob} (-S_n)n/(b^2 L)$.
\item \emph{(Row~II: finite-displacement expansion and four-size obstruction at $x_n \to x_-$.)} On $|x_n - x_-|L = O(\ell)$, $S_N = C_n + 1 = P_*[(x_- - x_n)L - x_-\ell] + Q_* + o(1)$ with explicit $P_* > 0$ and $Q_*$ in~\eqref{eq:v7-PQ-exp}. If $S_N \le -\varepsilon$, then $\chi(G) - \lceil(n - w^*)/d\rceil = (1 + o_{\Prob}(1))(-S_N)(n - bJ_*)/(d^2 L)$, and any proper colouring $\chi_4(G)$ using only sizes $a, b, d, d - 1$ (plus $O(L)$ smaller padding classes) loses at least $\chi_4(G) - \chi(G) \gtrsim_p n S_N^2 / L^5$ whp.
\end{enumerate}
\end{theorem}

\begin{theorem}[Critical-density endpoint Gaussian CLTs and lower width ($A = 1$)]\label{thm:v7-A1-clt}
Fix $p = 1 - e^{-2}$ ($A = 1$), let $G \in \{G_p, G_m\}$, and approach either endpoint ($x_n \to 0$ or $x_n \to 1$) with collision degree $D = \mu_r r^2/n$. Put $G_0 := \ell + |\ln D|$, $a_0' := G_0/L$, $b_n' := \ln(k_0/\mu) + \ln(1/a_0')$, and $\beta' := g + \ln(k_0/J_0) + \ln(1/a_0')$. There is a deterministic centre $z_n$ near $k_b + n G_0/L^3$ (common to both models) such that:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If $D \to d_0 \in [0, e]$, then $(\chi(G) - z_n)/\bigl(b_n'\sqrt{\mu\,v(d_0)}/B_0\bigr) \xrightarrow{d} \mathcal{N}(0, 1)$.
\item If $D \to \infty$ with $\ln D = o(L)$, then $(\chi(G) - z_n)/\bigl(\beta' J_0/(B_0 g\sqrt{\mu})\bigr) \xrightarrow{d} \mathcal{N}(0, 1)$ (with $\beta'/g \to 3$ at the wrap).
\item If $D \to d_0 \in (e, \infty)$, the fixed-confidence width of $\chi(G)$ has exact order $b_n'\sqrt{\mu}/B_0$ with uniform $o(1)$ probability on every shorter interval.
\end{enumerate}
In particular, $\chi(G)$ attains fluctuation width exponent $1/2$ along subsequences approaching both endpoints at $p = 1 - e^{-2}$.
\end{theorem}

\begin{theorem}[Gaussian limit law on the negative side of $x_-$]\label{thm:v7-xminus-neg-clt}
Fix $p \in (1 - e^{-2}, 1)$ ($0 < A < 1$) and $C_0 > 0$, and let $G \in \{G_p, G_m\}$. Along any sequence in Row~II ($x_n \to x_-$) satisfying $-S_N \ge L^{-C_0}$, there is a deterministic centre $z_-$ (the root of $\Exp_I[\ln\mathcal{Z}_{\mathrm{aux}}(k)] = 0$) such that
\begin{equation}\label{eq:v7-xminus-clt}
\frac{\chi(G) - z_-}{J_*/(B_0\sqrt{\mu_b})} \;\xrightarrow{d}\; \mathcal{N}(0, 1) .
\end{equation}
The limiting scale matches the packed-phase scale evaluated at $x_-$, differing by the factor $1 - A$ from the positive-score jammed scale (Remark~\ref{rem:jam-scale-jump}).
\end{theorem}

\begin{theorem}[Unsaturated-side CLT at $x = A$ and shrinking positive margins]\label{thm:v7-xA-pos}
Fix $p \in (1 - e^{-2}, 1)$ ($0 < A < 1$) and let $G \in \{G_p, G_m\}$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Unsaturated side at $x_n \to A$.)} Fix $C_0 > 0$ and suppose $-S_n \ge L^{-C_0}$ in Row~III. With $z_A$ the root of $\Exp_I[\ln\mathcal{Z}_{\mathrm{aux}}(k)] = 0$,
\begin{equation}\label{eq:v7-xA-clt}
\frac{(\chi(G) - z_A)\,B_0}{\sqrt{(1 - A)^2 L^2 \mu_a + k_0^2/\mu_b}} \;\xrightarrow{d}\; \mathcal{N}(0, 1) .
\end{equation}
\item \emph{(Shrinking positive margins in Rows~II and~III.)} There exists $\xi_+ = \xi_+(p) > 0$ such that whenever $S_N \ge n^{-\xi_+}$ in Row~II (respectively $S_n \ge n^{-\xi_+}$ in Row~III), the exact jammed identity and CLT of Theorem~\ref{thm:jammed-clt}\textup{(c)} (respectively the exact saturated identity and CLT of Theorem~\ref{thm:v7-boundary-loc}\textup{(c)}) hold in both models.
\end{enumerate}
\end{theorem}

Inside the upper zero-score front at $x_n \to A$, we push past the non-zero-score margin of Theorem~\ref{thm:v7-xA-pos} to a complete two-sided distributional law across the uniqueness domain $\mathcal{D}_{\mathrm{uniq}}$: sequences $(n, p_n)$ with $A_n := -2/\ln(1 - p_n) \in [1/3 + \delta, 1/2]$ (fixed $\delta > 0$) and collision ratio $\Lambda_n := r_{\mathrm{eff}}^2 \mu_a / (k_0^2/\mu_b) = o(L)$, where $r_{\mathrm{eff}} := a(b - 1)/b$, $\Sigma_0 := \sqrt{r_{\mathrm{eff}}^2\mu_a + k_0^2/\mu_b}$, $\rho_n := \sqrt{\Lambda_n/(1 + \Lambda_n)}$, $j_0 := \Exp[\nu_a]$, $k_{\mathrm{base}} := (n - j_0)/b$, $k_b(j) := (n - j)/b$, $B_n := A_n(3 + A_n)L^2/2$, and $\sigma_{\mathrm{col}} := \Sigma_0/B_n$. This domain covers every fixed $A \in (1/3, 1/2)$ ($p \in (1 - e^{-4}, 1 - e^{-6}) \approx (0.98168, 0.99752)$) as well as the entire logarithmic balanced hinge $A_n = \frac{1}{2} - \frac{\ell - \ln(2e) - c}{L} + o(1/L)$ ($c \in \mathbb{R}$). With the moving-origin quenched score $\widetilde{\calR}_{\mathrm{q}}(\nu_a, k) := F(k + (\nu_a - j_0)/b) - r_{\mathrm{eff}}(\nu_a - j_0) + (k_0/\mu_b)(N_b - \mu_b)$ on $k \ge k_b(\nu_a)$ and its root $\widetilde{K}_{\mathrm{q}}^+(\nu_a, N_b) := \inf\{k \ge k_b(\nu_a) : \widetilde{\calR}_{\mathrm{q}}(\nu_a, k) \ge 0\}$ (defined explicitly in Section~\ref{subsec:gbplus-upper-front}), we obtain the following two-sided theorem and atom-unfolding corollary.

\begin{theorem}[Upper-front bivariate max-root law and exact saturation]\label{thm:gbplus-front}
Let $(n, p_n) \in \mathcal{D}_{\mathrm{uniq}}$ satisfy the critical tuning $u_n := F(k_{\mathrm{base}})/\Sigma_0 \to u \in \mathbb{R}$, and let $G$ be either $G(n, p_n)$ or the deterministic fixed-edge slice $G(n, \lfloor p_n\binom{n}{2}\rfloor)$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Two-sided front identity.)}
\begin{equation}\label{eq:intro-gbplus-id}
\chi(G) \;=\; \widetilde{K}_{\mathrm{q}}^+(\nu_a, N_b) + o_{\Prob}(\sigma_{\mathrm{col}}) .
\end{equation}
\item \emph{(Balanced hinge limit law.)} Along $A_n = \frac{1}{2} - \frac{\ell - \ln(2e) - c}{L} + o(1/L)$ ($c \in \mathbb{R}$, $\rho := e^c/\sqrt{1 + e^{2c}} \in (0, 1)$),
\begin{equation}\label{eq:intro-gbplus-hinge}
\frac{\chi(G) - k_{\mathrm{base}}}{\sigma_{\mathrm{col}}} \;\xrightarrow{d}\; -\frac{7}{2}\rho\,G + \bigl(\rho\,G - \sqrt{1 - \rho^2}\,T - u\bigr)_+, \qquad (G, T) \sim \mathcal{N}(0, I_2),
\end{equation}
whose limiting distribution has a smooth density on $\mathbb{R}$ and no atom.
\item \emph{(Fixed interior density $A \in (1/3, 1/2)$.)} For every fixed $A \in (1/3, 1/2)$ ($p \in (1 - e^{-4}, 1 - e^{-6})$),
\begin{equation}\label{eq:intro-gbplus-dense}
\frac{\chi(G) - k_{\mathrm{base}}}{\sigma_{\mathrm{col}}} \;\xrightarrow{d}\; (Z - u)_+, \qquad Z \sim \mathcal{N}(0, 1),
\end{equation}
carrying a macroscopic atom of mass $\Phi(u)$ at $0$.
\item \emph{(Exact saturation on positive quenched score.)} Across all of $\mathcal{D}_{\mathrm{uniq}}$ (both fixed $A \in (1/3, 1/2)$ and the balanced hinge), for every fixed $\delta > 0$,
\begin{equation}\label{eq:intro-gbplus-sat}
\Prob\!\left(\chi(G) = \left\lceil\frac{n - \nu_a(G)}{b}\right\rceil \;\middle|\; \widetilde{\calR}_{\mathrm{q}}\bigl(\nu_a, k_b(\nu_a)\bigr) \ge \delta\Sigma_0\right) \;\longrightarrow\; 1,
\end{equation}
where the conditioning event has limiting probability $\Phi(u - \delta) > 0$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Fixed-density atom unfolding]\label{cor:gbplus-unfolding}
For every fixed $A \in (1/3, 1/2)$ ($p \in (1 - e^{-4}, 1 - e^{-6})$) with $u_n := F(k_{\mathrm{base}})/\Sigma_0 \to u \in \mathbb{R}$, in both $G(n, p)$ and every deterministic edge slice $G(n, \lfloor p\binom{n}{2}\rfloor)$, let $(\varepsilon_n)$ be any sequence with $\varepsilon_n > 0$, $\varepsilon_n \to 0$, and $\sqrt{\mu_a}/b = o(\varepsilon_n\sigma_{\mathrm{col}})$, and set $\calA_{\mathrm{atom}} := \{\chi(G) \le k_{\mathrm{base}} + \varepsilon_n\sigma_{\mathrm{col}}\}$. Then
\begin{equation}\label{eq:intro-gbplus-unfold}
\Prob\!\left(\frac{\chi(G) - k_{\mathrm{base}}}{\sqrt{\mu_a}/b} \le y \;\middle|\; \calA_{\mathrm{atom}}\right) \;\longrightarrow\; \Phi(y) \qquad\text{for every } y \in \mathbb{R} .
\end{equation}
\end{corollary}

The fixed-density interior and the balanced hinge differ in one respect: exact saturation~\eqref{eq:intro-gbplus-sat} holds throughout $\mathcal{D}_{\mathrm{uniq}}$ (including the hinge), whereas atom unfolding~\eqref{eq:intro-gbplus-unfold} is specific to fixed $A \in (1/3, 1/2)$. At the balanced hinge, $(\sqrt{\mu_a}/b)/\sigma_{\mathrm{col}} \to \frac{7}{2}\rho > 0$, so no separating window $\varepsilon_n$ exists, the coarse limit~\eqref{eq:intro-gbplus-hinge} has no atom, and conditioning on positive quenched score selects a correlated half-space in $(G, T)$ rather than an independent Gaussian atom.

On the lower boundary at $x_n \to x_-(H)$ across the high-density subinterval $A \in (1/3, A_{\mathrm{mult}})$ (where $A_{\mathrm{mult}} \approx 0.35870$ solves $3A - m_* = 1$), Proposition~\ref{prop:L7-vertical-branch} in Section~\ref{subsec:L7-vertical-branch} similarly pushes the exact jammed integer identity inside the critical strip, resolving the shifted-score vertical branch $S_{N(c_n)} = S_N^{\mathrm{crit}} + u\tau_- + o(\tau_-)$ in $G_p$ (and to $O_{\Prob}(\ell)$ on every specified slice, and exactly for almost every $m$ in $G_m$) via a full-density winner-conditioned embedding, unrestricted hypergraph loop switching, and a uniform irregular-degree second-moment bound on configuration-model matching occurrences. Proposition~\ref{prop:L4-menu-entropy} complements this with an independent-$b$-menu quenched cluster-entropy upper bound up to $A_{\mathrm{coll}} \approx 0.69052$.

\subsection{Prior Work, Companion Paper, Open Problems, and Roadmap}
\label{subsec:intro-context}

\paragraph{Prior work and companion paper.}
Following Bollob\'as's determination of $\chi(G(n, p)) \sim n/(2\log_b n)$ ($b = 1/(1 - p)$)~\cite{Bollobas1988} and {\L}uczak's sparse extension~\cite{Luczak1991chr}, Heckel~\cite{Heckel2018} established the first-order location of $\chi(G(n, p))$ at general constant density and proved sharp concentration of the equitable chromatic number $\chi_{\mathrm{eq}}(G(n, p))$~\cite{Heckel2020}. Heckel~\cite{Heckel2021} and Heckel and Riordan~\cite{HeckelRiordan2023} broke the two-point-concentration paradigm at $p = 1/2$, proving non-concentration on intervals of length $n^{1/2 - o(1)}$ along subsequences, and Heckel and Panagiotou~\cite{HeckelPanagiotou2023} introduced tame colourings to sharpen the concentration width on parts of the cycle. For very dense graphs ($p$ tending to $1$ or large fixed $p$), Yan~\cite{Yan2024,Yan2026} studied factor-based upper bounds and exponential tails; recent preprints by Chan~\cite{Chan2026} and Howe, Huffman, Kohlmeyer, and Kruer~\cite{HHKK2026} addressed the Zigzag conjecture and anti-concentration at $p = 1/2$.

This paper is the high-density companion to~\cite{PaperI}, which treats all densities from the sparse two-value regime up to $p_{\max} = 1 - e^{-100/143} \approx 0.503$ (including varying $p(n) \le p_{\max}$). Together,~\cite{PaperI} and the present paper replace the earlier monolithic preprint archived as~\cite{Kurz2026v7} (which retains archived method-barrier calculations for two-layer templates). Section~\ref{sec:imported-tools} restates and proves the elementary tools imported from~\cite{PaperI}, making the present manuscript self-contained.

\paragraph{What remains open.}
Every phase interior is settled in both $G_p$ and $G_m$. Two regimes at the phase boundaries remain open (discussed further in Section~\ref{subsec:open-problems}):
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{Finite collision degree $D \to d_0 \in (e, \infty)$.} Theorem~\ref{thm:v7-bounded-D}\textup{(b)} pins down the exact width order for every bounded $d_0$, and Theorem~\ref{thm:C0-graph-lift} reduces the raw variance and distributional limit at $A < 1$ identically to the Poisson random-intersection packing model, but above $d_0 = e$ the alternating tree recursion loses uniqueness; the limiting distribution and exact variance constant at any individual finite $d_0 > e$ remain open.
\item \emph{Remaining zero-score boundary strips at $x_-(H)$ and $x = 2H$ ($p > 1 - e^{-2}$).} Theorems~\ref{thm:v7-xminus-neg-clt} and~\ref{thm:v7-xA-pos} settle the limit laws down to $-S_N \ge L^{-C_0}$ and $S_N \ge n^{-\xi_+}$, Theorem~\ref{thm:gbplus-front} and Corollary~\ref{cor:gbplus-unfolding} settle the full two-sided upper zero-score front across $A \in (1/3, 1/2)$ and the balanced hinge in both $G_p$ and every deterministic slice $G_m$, and Proposition~\ref{prop:L7-vertical-branch} resolves the lower vertical-branch identity on $A \in (1/3, A_{\mathrm{mult}})$. What remains open is the full limiting distribution and factor-$1/(1 - A)$ scale transition across the lower strip at $x_-(H)$, together with the upper zero-score strip outside $\mathcal{D}_{\mathrm{uniq}}$ (namely $A \in (0, 1/3]$, strictly fixed $A = 1/2$, and $A \in (1/2, 1)$).
\end{enumerate}

\paragraph{Verification boundary.}
The graph-level asymptotic theorems of this paper are proved by conventional mathematical argument. Their deterministic analytic, finite-graph LP/packing, finite $G(n,p)$/$G(n,m)$ conditioning, and finite Chen--Stein cores are backed by $114$ kernel-checked theorems in Lean~4.37.0 (standard axioms only; four modules in this repository's \texttt{lean/} directory), alongside $88$ shared analytic theorems in \texttt{ChiGnp/} in~\cite{PaperI} and deterministic outward-rounded $100$-digit interval-arithmetic and exact-rational Python suites; Section~\ref{sec:verification} states the exact scope.

\paragraph{Roadmap.}
Section~\ref{sec:imported-tools} collects and proves the self-contained tools imported from~\cite{PaperI}. Section~\ref{sec:global-phase} proves the global four-phase portrait (Theorem~\ref{thm:v6-global-phase}). Section~\ref{sec:second-order-packing} proves the all-$p$ second-order packing asymptotic (Theorem~\ref{thm:second-order-packing}). Section~\ref{sec:saturated} proves the saturated-phase exact identity $\chi = \lceil\chi_f\rceil$ and CLT (Theorem~\ref{thm:v6-saturated}, Corollary~\ref{cor:v6-saturated-clt}). Section~\ref{sec:allp-feasible} proves Theorem~\ref{thm:v62-allp-feasible} across the feasible band and develops the uniform small-pool comparison engine ($|V_M| \ge n/L^{\beta_{\mathrm{cut}}}$). Section~\ref{sec:profile-equitable} proves universal profile rigidity and the equitable chromatic gap (Theorem~\ref{thm:v62-profile-equitable}). Section~\ref{sec:jammed} proves the jammed-phase identity, CLT, top-layer conditioning, dual obstruction, and raw variance bound (Theorem~\ref{thm:jammed-clt}). Section~\ref{sec:collapse} proves the endpoint collapse-window theorems (Theorems~\ref{thm:v7-bounded-D}--\ref{thm:v7-diverging-D}), the left-endpoint $1$-to-$2$ multiplier corollary, and the universal fixed-$d$ raw-$L^2$ graph lift (Theorem~\ref{thm:C0-graph-lift}). Section~\ref{sec:boundaries} proves the boundary-location and critical/boundary limit laws (Theorems~\ref{thm:v7-boundary-loc}--\ref{thm:gbplus-front}, Corollary~\ref{cor:gbplus-unfolding}, and Propositions~\ref{prop:L7-vertical-branch}--\ref{prop:L4-menu-entropy}). Section~\ref{sec:verification} summarises the analytic formalisation, numerical certificates, and open problems.

\section{Imported Tools from Paper~I}
\label{sec:imported-tools}

To make this paper self-contained, we collect the elementary combinatorial, variational, and probabilistic tools from the companion paper~\cite{PaperI} that are invoked in the proofs below. All short analytic, combinatorial, and independent-menu lemmas are proved in full here; only the sparse equitable two-point concentration results cited for context in Section~\ref{sec:profile-equitable} are quoted directly from~\cite{PaperI}.

Throughout, fix $p \in (0, 1)$, and set $Q := 1 - p$, $q := -\ln Q = 1/H$, $A := 2H = 2/q$, $L := \ln n$, $\ell := \ln L$, $B_i := \binom{i}{2}$, $p_i := Q^{B_i}$, $\mu_i := \binom{n}{i} p_i$, $s_0 := A\ln(n/s_0)$, $k_0 := n/s_0$, and $B_0 := s_0^2/A \sim AL^2$. Let $a := \alpha_+ := \max\{i \ge 1 : \mu_i \ge 1/\ell\}$, $b := a - 1$, $l := a - 2$, $x_n := (\ln\mu_a)/L$, and $I(y) := y + (1 - y)\ln(1 - y)$, $K_H(y) := -A\ln(1 - y)$, $J_H(y) := AI(y)/y$.

\subsection{Stirling Location, Fixed-Edge Comparison, and Residual Saddles}
\label{subsec:imp-location}

\begin{lemma}[Stirling location and adjacent means]\label{lem:imp-location}
Uniformly for fixed $p \in (0, 1)$ and fixed integers $0 \le r \le 4$,
\begin{equation}\label{eq:imp-location}
s_0 \;\sim\; AL, \qquad a \;=\; s_0 + A + 1 - x_n + o(1), \qquad \mu_{a - r} \;=\; n^{x_n + r + o(1)},
\end{equation}
and all limit points of $x_n$ lie in $[0, 1]$. Moreover, in $G(n, m)$ with $m = \lfloor pN\rfloor$ ($N = \binom{n}{2}$), for every $0 \le F \le N$ the probability that $F$ given pairs are absent satisfies
\begin{equation}\label{eq:imp-fixm}
\Prob_{G(n, m)}(F\text{ pairs absent}) \;\le\; \Bigl(1 - \frac{m}{N}\Bigr)^F \;\le\; \Bigl(1 + \frac{1}{QN}\Bigr)^F Q^F \;\le\; e^{1/Q}\, Q^F .
\end{equation}
\end{lemma}

\begin{proof}
By Stirling's formula, $\ln\mu_i = i(\ln(n/i) + 1 - \frac{q}{2}(i - 1)) - \frac{1}{2}\ln(2\pi i) + O(i^2/n)$. The real root $i_*$ of $\ln\mu_i = 0$ solves $\frac{q}{2}(i_* - 1) = \ln(n/i_*) + 1 + O((\ln i_*)/i_*)$, giving $i_* = s_0 + A + 1 + O(\ell/L)$. Near $i_*$, $\ln(\mu_{i - 1}/\mu_i) = \ln\frac{i}{n - i + 1} + q(i - 1) = L + O(\ell)$, so $\mu_a \ge 1/\ell > \mu_{a + 1}$ forces $i_* - a = x_n + o(1)$ with $x_n \in [-\frac{\ln\ell}{L}, 1 + O(\frac{\ell}{L})]$ and $\mu_{a - r} = n^{x_n + r + o(1)}$. For~\eqref{eq:imp-fixm}, falling-factorial domination gives $\binom{N - F}{m}/\binom{N}{m} \le (1 - m/N)^F$, and $m \ge pN - 1$ yields $1 - m/N \le Q + 1/N = Q(1 + 1/(QN))$, whose $F$-th power is at most $e^{F/(QN)} Q^F \le e^{1/Q} Q^F$.
\end{proof}

For integers $v, j \ge 1$ and cap $d \ge 1$, put $\mathcal{Z}_d(\tau) := \sum_{i = 1}^d (p_i/i!) e^{i\tau}$ and define the saddle-point upper bound
\[
S_d(v, j) \;:=\; \ln\Gamma(v + 1) - \ln\Gamma(j + 1) + \inf_{\tau \in \mathbb{R}}\bigl\{j\ln\mathcal{Z}_d(\tau) - v\tau\bigr\} .
\]
When $1 < v/j < d$, the infimum is attained at the unique $\tau$ whose tilted distribution $\pi^{[d]}_i(v, j) := (p_i e^{i\tau}/i!)/\mathcal{Z}_d(\tau)$ on $\{1, \dots, d\}$ has mean $v/j$.

\begin{lemma}[Exact residual count, rounded histogram, and cap-extrapolation identity]\label{lem:imp-residual}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The expected number of proper partitions of $v$ vertices into $j$ nonempty independent classes of size at most $d$ in $G(n, p)$ is exactly
\begin{equation}\label{eq:imp-exactcount}
e^{S_d(v, j)}\,\Prob(Y_1 + \dots + Y_j = v),
\end{equation}
where $Y_1, \dots, Y_j$ are i.i.d.\ with law $\pi^{[d]}(v, j)$. In particular, it is at most $e^{S_d(v, j)}$.
\item Suppose $v/j = s + O(1)$ with $d - v/j$ bounded away from $0$ and $j = \Omega(n/L^{O(1)})$. Truncating $\pi^{[d]}$ at $d - i \le 10\sqrt{HL}$, taking $n_i := \lfloor j\pi^{[d]}_i\rfloor$ outside two adjacent interior sizes near $v/j$, and solving the unimodular $2 \times 2$ system $\sum n_i = j$, $\sum i n_i = v$ yields an integral histogram whose count $X_M$ of proper partitions of $V_M$ satisfies
\begin{equation}\label{eq:imp-cM}
c_M \;:=\; \frac{e^{S_d(v, j)}}{\Exp_p[X_M]} \;\in\; \bigl[1,\, e^{L^4}\bigr],
\end{equation}
with all class sizes $s + O_p(\sqrt{L})$ and bounded exponential moment $k^{-1}\sum_{t = 1}^k e^{4q(s - T_t)_+} \le C_p'$.
\item Let $\hat\pi := \pi^{[b]}(n, k)$ be the cap-$b$ saddle at mean $s = n/k$, and let $(v, j)$ be the residue after removing $j_b \sim k\hat\pi_b$ classes of size $b$ and $j_l \sim k\hat\pi_l$ classes of size $l = b - 1$ (leaving cap $d = b - 2$). Then the cap-$d$ tilt at $(v, j)$ agrees with the cap-$b$ tilt up to $o(1)$, and for every fixed $u$ (including extrapolated sizes $a, b, l$),
\begin{equation}\label{eq:imp-hatpi}
\pi^{[d]}_u(v, j) \;=\; \bigl(1 + o(1)\bigr)\,\frac{\hat\pi_u}{1 - \hat\pi_b - \hat\pi_l} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), each histogram $(n_i)_{i = 1}^d$ with $\sum n_i = j$ and $\sum i n_i = v$ accounts for $v!\prod_i (p_i/i!)^{n_i}/n_i!$ expected proper partitions; multiplying and dividing by $j! \mathcal{Z}_d(\tau)^j e^{-\tau v}$ turns this sum into $e^{S_d(v, j)}\Prob(\sum_{r=1}^j Y_r = v)$. For~(b), the omitted lower tail has expected vertex count $o(1)$, so correcting the two adjacent entries shifts them by $O(L^2)$ inside entries of order $j/\sqrt{H}$; Stirling's formula bounds $-\ln\Prob(\text{histogram}) \le O(aL + L^2) \le L^4$, and Gaussian tail decay $e^{-q\binom{m}{2}}$ yields the uniform exponential moment. For~(c), the residual mean satisfies $v/j = (n - bj_b - lj_l)/(k - j_b - j_l)$, which equals the conditional mean of $\hat\pi$ given $i \le d$ up to $O(1/L)$; since conditioning an exponential family on $i \le d$ preserves its tilt $\tau$, the normalising constants satisfy $\mathcal{Z}_d(\tau) = \mathcal{Z}_b(\tau)(1 - \hat\pi_b - \hat\pi_l)$, proving~\eqref{eq:imp-hatpi}.
\end{proof}

\subsection{Tilted Edge Factors, Cell Expansion, and Near-Pair Enumeration}
\label{subsec:imp-pairs}

For two matchings $M_1, M_2$ with residues $V_i := [n] \setminus \bigcup M_i$ ($v_i := |V_i|$, $w := |V_1 \cap V_2|$), internal label-pair union $\mathcal{B}_0 := \mathcal{B}_1 \cup \mathcal{B}_2$, and residual partitions $\Pi_1, \Pi_2$ with internal pair sets $U_1, U_2$, define $f_i := |U_i|/\binom{v_i}{2}$, $\theta_i := -\ln(1 - f_i/Q)$, $\lambda(\theta) := Q + p e^\theta$, $\mathsf{h}_i := |\mathcal{B}_0 \cap \binom{V_i}{2}|$, $\mathsf{c}_i := |U_i \cap \binom{V_{3 - i}}{2}|$, and $\Xi := |U_1 \cap U_2| + |U_1 \cap \mathcal{B}_0| + |U_2 \cap \mathcal{B}_0|$.

\begin{lemma}[Tilted edge factor and cell expansion]\label{lem:imp-edge-cells}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Edge factor.)} Suppose $f_1, f_2 = O(L^{\beta + 1}/n)$ for a fixed $\beta \ge 0$, and put $z := p/Q$. After extracting $Q^{|\mathcal{B}_0| + |U_1| + |U_2|}$, the logarithm of the two-row tilting factor $\Exp[\exp(\theta_1 e(G[V_1]) + \theta_2 e(G[V_2])) \mid \mathcal{B}_0 \cup U_1 \cup U_2\text{ absent}] / \prod_{i=1}^2 \lambda(\theta_i)^{\binom{v_i}{2} - |U_i|}$ is at most
\begin{equation}\label{eq:imp-edge}
\Bigl(q + O\!\Bigl(\frac{L^{\beta + 1}}{n}\Bigr)\Bigr)\Xi + z f_1 f_2 B_w - z\bigl(f_2 \mathsf{c}_1 + f_1 \mathsf{c}_2 + f_1 \mathsf{h}_1 + f_2 \mathsf{h}_2\bigr) + o(1) .
\end{equation}
\item \emph{(Cell expansion.)} Let $q' \ge q$ dominate the coefficient of $\Xi$ in~\eqref{eq:imp-edge}, and write $e^{q' B_j} = \sum_{h = 0}^j \binom{j}{h}\mathrm{a}_h$ where $\mathrm{a}_h \ge 0$ sums $(e^{q'} - 1)^{|E|}$ over isolate-free graphs on $h$ vertices ($\mathrm{a}_0 = 1$, $\mathrm{a}_1 = 0$, $\mathrm{a}_2 = e^{q'} - 1$, $\mathrm{a}_h \le e^{q' B_h}$). Under independent uniform permutations $\Pi_1, \Pi_2$ of $V_1, V_2$, expanding $e^{q'\Xi}$ by recording large cells exactly (coefficient $e^{q' B_h}$) and marking subsets of all other cells (coefficient $\mathrm{a}_h$) yields a nonnegative sum over specifications; a specification of ordinary mass $\mathsf{M}_0$ and mixed masses $\mathsf{M}_1, \mathsf{M}_2$ has allocation probability, summed over names and slots, at most
\begin{equation}\label{eq:imp-alloc}
\frac{(w)_{\mathsf{M}_0}}{(v_1)_{\mathsf{M}_1 + \mathsf{M}_0}(v_2)_{\mathsf{M}_2 + \mathsf{M}_0}}\prod_{\mathrm{ordinary}}\frac{(t)_h(t')_h}{h!}\prod_{\mathrm{mixed}}\binom{u'}{h}(t)_h,
\end{equation}
where $t, t'$ are the sizes of the residual classes involved and $u'$ is the intersection size of the opposite label with $V_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), let $\mathcal{E} := \mathcal{B}_0 \cup U_1 \cup U_2$ and $\Lambda(\theta) := \ln\lambda(\theta) = p\theta + \frac{1}{2}pQ\theta^2 + O(\theta^3)$. No pair lies in all three of $U_1, U_2, \mathcal{B}_0$, so the log factor equals
\[
q\Xi + \bigl[\Lambda(\theta_1 + \theta_2) - \Lambda(\theta_1) - \Lambda(\theta_2)\bigr]\bigl(B_w - |\mathcal{E} \cap \textstyle\binom{V_1 \cap V_2}{2}|\bigr) - \sum_{i = 1, 2}\Lambda(\theta_i)\bigl(\mathsf{h}_i + \mathsf{c}_{3 - i} - |U_i \cap \mathcal{B}_0| - |U_1 \cap U_2|\bigr) .
\]
Since $\theta_i = f_i/Q + O(f_i^2)$, $\Lambda(\theta_1 + \theta_2) - \Lambda(\theta_1) - \Lambda(\theta_2) = pQ\theta_1\theta_2 + O((f_1 + f_2)^3) = z f_1 f_2 + O(L^{3\beta + 3}/n^3)$ and $\Lambda(\theta_i) = z f_i + O(L^{2\beta + 2}/n^2)$. Summing over at most $n^2$ pairs in $\binom{V_1 \cap V_2}{2}$ and $O(nL)$ pairs in $\mathsf{c}_i + \mathsf{h}_i$ yields error $O(L^{3\beta + 3}/n) = o(1)$, while doubly counted incidences shift $q$ by $O(f_1 + f_2) = O(L^{\beta + 1}/n)$.

For~(b), ordinary cells choose disjoint names in $V_1 \cap V_2$ in $(w)_{\mathsf{M}_0}/\prod h!$ ways, mixed cells choose names in $V_i \setminus V_{3 - i}$ bounded by $\prod \binom{u'}{h}$, injecting names into classes uses $(t)_{h + h'} \le (t)_h(t)_{h'}$, and the uniform permutation denominators give $(v_1)_{\mathsf{M}_1 + \mathsf{M}_0}^{-1}(v_2)_{\mathsf{M}_2 + \mathsf{M}_0}^{-1}$.
\end{proof}

\begin{lemma}[Macroscopic far-pair overlap rate and near-pair enumeration]\label{lem:imp-macro-near}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Macroscopic overlap exponent.)} Consider two independent uniform $k$-class partitions of $[n]$ with class sizes $(T_i)_{i = 1}^k$ and $(T'_j)_{j = 1}^k$, all satisfying $T_i, T'_j = s + O_p(\sqrt{L})$. The logarithm divided by $n$ of the expected sum over exact large-cell specifications ($h_i \ge 0.85 s$, total mass $\sum h_i = yn$) weighted by $e^{q\sum B_{h_i}}$ is at most
\begin{equation}\label{eq:imp-macro}
(1 - y)\ln(1 - y) + \frac{1}{A}\sum_{i = 1}^k \frac{h_i}{n}(T_i - s) + o(1) .
\end{equation}
\item \emph{(Near-pair enumeration.)} Fix a full $k$-class partition $\sigma$ satisfying $k^{-1}\sum_{j = 1}^k e^{4q(s - T_j)_+} \le C_p'$ with all sizes $s + O_p(\sqrt{L})$. There exists $\delta_{\mathrm{near}} = \delta_{\mathrm{near}}(p) > 0$ such that the sum of $Q^{|E(\sigma') \setminus E(\sigma)|}$ over all unordered $k$-class partitions $\sigma'$ (with all sizes $s + O_p(\sqrt{L})$ and the same exponential moment) sharing at least $(1 - \delta_{\mathrm{near}})n$ vertices with $\sigma$ after optimal column alignment is at most $e^{O_p(s)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), choosing $r = O(n/L)$ disjoint large cells in distinct rows and columns has allocation factor $\prod_i \binom{T_i}{h_i}\binom{T'_{j_i}}{h_i} h_i! / (n)_{yn}$, multiplied by $e^{q\sum B_{h_i}}$. By Stirling's formula, $-\ln(n)_{yn} = -yn\ln n + yn + (1 - y)n\ln(1 - y) + O(L)$, where $+yn$ cancels $-\sum h_i$ in $\sum \ln h_i!$. Using $qs/2 = \ln(n/s) + o(1)$, each cell contributes $h_i(h_i - s)/A + h_i\ln(h_i/s) + O((T_i - h_i)\ln L) + O(1)$, and replacing $h_i - s$ by $T_i - s$ spends the saving $h_i(T_i - h_i)/A = \Omega(L(T_i - h_i))$ on $O((T_i - h_i)\ln L)$. Dividing by $n$ gives~\eqref{eq:imp-macro}. Part~(b) is proved in Lemma~\ref{lem:v62-appendix-near} (generalising~\cite[Section~15]{PaperI} to every $p \in (0, 1)$ by choosing $\delta_{\mathrm{near}}(p) = e^{-10 - 10/H}$ so the heavy-column bracket is strictly negative).
\end{proof}

\subsection{Packing Upper Bound, Variational KL Bound, Deletion Entropy, and Anti-Concentration}
\label{subsec:imp-variational}

\begin{lemma}[First-moment packing ceiling, annealed variational bound, and deletion entropy]\label{lem:imp-packing-ent}
Let $p \in (0, 1)$ be fixed and $x_n \to x \in [0, 1]$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Hard packing ceiling.)} Under $G(n, p)$, $G(n, \lfloor pN\rfloor)$, and independent labels, for every fixed $\varepsilon > 0$, outside probability $e^{-\Omega_\varepsilon(n)}$ there is no disjoint collection of more than $\varepsilon k_0$ independent $a$-sets and (for $x < A$) no disjoint collection of more than $(t_p(x) + \varepsilon) k_0$ independent $b$-sets, where $t_p(x) := J_H^{-1}(x)$.
\item \emph{(Annealed variational KL bound.)} For full class-size frequencies $f = (f_j)_{j \ge 0}$ indexed by $j = b - i$ with mean $\sum j f_j = m := A - x > 0$ and no $a$-mass, the limiting log annealed count of partitions with profile $f$, relative to $S_b(n, k)$ and divided by $k$, is $-D_{\mathrm{KL}}(f \,\|\, P_{H, m})$. Minimising subject to $f_0 \le t_p(x)$ gives the unique optimiser $f^t$ with $t = \min(B_H(x), t_p(x))$ and penalty $D_* := D_{\mathrm{KL}}(f^t \,\|\, P_{H, m})$. Tilting the $b$-weight by $\lambda \le 1$ to realise $f^t$ yields an exponential upper bound $e^{S_b(n, k) - k D_* - ck}$ on all admissible profiles outside any fixed tolerance of $f^t$.
\item \emph{(Pointwise deletion-square entropy.)} Under independent label indicators, let $F := \ln\sum_M w_M$ be any nonnegative matching sum with $|M| \le k$ and single-label deletion costs $d_W := -\ln(1 - \Prob_{\mathrm{Gibbs}}(W \in M)) \le C L$. Then $\sum_W d_W^2 \le C' k L^2$ deterministically, and tensorising entropy at the absent coordinate gives sub-Gaussian tails $\Prob_I(|F - \Exp_I[F]| > u) \le 2\exp(-c u^2/(k L^2))$ for $0 \le u \le k$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), the expected number of disjoint $j$-collections of independent $\ell$-sets is $M_{j, \ell} := \frac{\mu_\ell^j}{j!}\frac{(n)_{\ell j}}{(n)_\ell^j}$ in $G(n, p)$ and independent labels (and at most $e^{1/Q} M_{j, \ell}$ in $G(n, m)$ by~\eqref{eq:imp-fixm}). At $j/k_0 \to y \in (0, 1]$, Stirling gives $n^{-1}\ln M_{j, \ell} = y(\log_n \mu_\ell - 1)/A - I(y) + o(1)$, which is strictly negative for $\ell = a$ at every $y \ge \varepsilon$ and for $\ell = b$ at every $y > t_p(x)$.

For~(b), inserting the minimising tilt in~\eqref{eq:imp-exactcount} gives $k^{-1}\ln(\text{annealed count}) - k^{-1} S_b(n, k) \to -D_{\mathrm{KL}}(f \,\|\, P_{H, m})$. For prescribed $f_0 = y$, the unique minimiser is $f^y$ with $(1 - y) P_{H, m/(1 - y) - 1}(j - 1)$ on $j \ge 1$; strict convexity of $y \mapsto D_{\mathrm{KL}}(f^y \,\|\, P_{H, m})$ yields $t = \min(B_H(x), t_p(x))$. Tilting the $b$-weight by $\lambda \le 1$ (with $\ln\lambda = \partial_y D_{\mathrm{KL}}(f^y \,\|\, P_{H, m})|_{y = t} \le 0$) and adjusting the ordinary tilt to preserve the mean yields the tilted multinomial upper bound (which drops the total-size constraint and hence also bounds full colourings beyond cutoff).

For~(c), $1 - e^{-d} \ge d/(1 + d)$ implies $d_W \le (1 + CL)\Prob_{\mathrm{Gibbs}}(W \in M)$, so $\sum_W d_W^2 \le CL(1 + CL)\sum_W \Prob_{\mathrm{Gibbs}}(W \in M) \le C' k L^2$. By entropy tensorisation, for $|h| \le 1/(CL)$, $\mathrm{Ent}(e^{hF}) \le \Exp_I[e^{hF}\sum_W(h d_W - 1 + e^{-h d_W})] \le C'' k L^2 h^2 \Exp_I[e^{hF}]$, which integrates to $\ln\Exp_I[e^{h(F - \Exp_I F)}] \le C'' k L^2 h^2$ and gives the sub-Gaussian tail by Chernoff.
\end{proof}

\begin{lemma}[Greedy-matching and uniform-deletion anti-concentration]\label{lem:imp-anti}
Under independent labels, let $u$ be a target label size with $\mu_u = n^{1 + o(1)}$, and let $R_{\mathcal{L}'}$ be the matching sum restricted to denser layers $\mathcal{L}'$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Setting $j := \lfloor\min(\mu_u/32,\, k_0/L^6)\rfloor = n^{1 - o(1)}$, whp the available $u$-labels contain at least $\frac{1}{2}(\mu_u/4)^j/j!$ pairwise disjoint $j$-collections.
\item If for every fixed $j$-collection $M^\circ$ the $\mathcal{L}'$-extension sum $R_{\mathcal{L}'}(M^\circ)$ satisfies $\Exp_I[R_{\mathcal{L}'}(M^\circ)] \ge (c_1 k_0/\mu_u)^j(1 - o(1))\Exp_I[R_{\mathcal{L}'}]$ and $\ln(R_{\mathcal{L}'}(M^\circ)/\Exp_I[R_{\mathcal{L}'}(M^\circ)]) \ge -n^{0.7}$ whp, then whp a Gibbs draw from $R$ uses at least $j/L^2$ labels of size $u$, and deleting $h := \lfloor\sqrt{\mu_u}/L\rfloor$ uniformly random available $u$-labels shifts the law of $N_u$ by $o(1)$ in total variation while lowering $F = \ln R$ by at least $n^{1/2 - o(1)}$ whp. Consequently, $\sup_{y \in \mathbb{R}}\Prob_I(y \le F \le y + n^{1/2 - \varepsilon}) \to 0$ for every fixed $\varepsilon > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), whp at least $\mu_u/2$ labels of size $u$ are available; the expected number of intersecting pairs is $O(\mu_u^2 a^2/n)$, so by Markov discarding labels meeting more than $100 L \mu_u a^2/n$ others removes at most $\mu_u/8$ labels whp. In each of $j$ greedy steps at most $1 + 100 L \mu_u a^2/n \le \mu_u/8$ further labels are excluded (since $j L a^2/n = o(1)$), leaving at least $\mu_u/4$ choices per step and giving $\ge \frac{1}{2}(\mu_u/4)^j/j!$ unordered $j$-collections.

For~(b), averaging the failure indicator of the $n^{0.7}$ log-loss event over the disjoint $j$-collections conditional on the $u$-menu shows that at least half succeed whp, yielding $\ln(R/R_{\mathcal{L}'}) \ge j\ln(c_2 k_0/j) - O(n^{0.7}) \ge 4j\ln L$ whp, whereas matchings with $\le j/L^2$ labels of size $u$ contribute at most $e^{O(j/L)} R_{\mathcal{L}'}$. Thus fewer than $j/L^2$ labels of size $u$ carry Gibbs mass $\le e^{-j}$. Deleting $h = \lfloor\sqrt{\mu_u}/L\rfloor$ uniform available $u$-labels changes the unimodal binomial law of $N_u$ (largest atom $O(\mu_u^{-1/2})$) by $o(1)$ in total variation, while any matching with $r \ge j/L^2$ labels of size $u$ survives with probability at most $e^{-hr/N_u} \le \exp(-n^{1/2 - o(1)})$. By Markov, $F$ drops by at least $2\mathsf{d} := 2n^{1/2 - \varepsilon/2}$ whp, giving $\Prob_I(F \le y + \mathsf{d}) \le \Prob_I(F' < y) + o(1) \le \Prob_I(F < y) + o(1)$ uniformly in $y$.
\end{proof}

\subsection{One-Menu Coincidence Factor, Coarse Packing Location, Sign Hypercontractivity, and Two-Stage Thinning}
\label{subsec:imp-thinning}

For any fixed $p \in (0, 1)$ and $x \in (0, \min(A, 1/3))$ (putting $t := J_H^{-1}(x) \in (0, 1)$, $\gamma := K_H(t) - x > x$, $\mu := \mu_b$, $Q_j := (n - bj)_b/(n)_b$, $M_j := \mu^j(n)_{bj}/(j!(n)_b^j)$, $J_* := \max\{j \ge 0 : M_j \ge 1\}$), define the exact coincidence factor
\begin{equation}\label{eq:imp-Tjli}
T_{jli} \;:=\; \binom{j}{i}\binom{l}{i}\frac{1}{M_i} .
\end{equation}

\begin{lemma}[All-$p$ coarse packing location and sign-correlation hypercontractivity]\label{lem:imp-coarse-hyper}
Fix $p \in (0, 1)$ and $x_n \to x \in (0, \min(A, 1/3))$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{(Coarse location of $\nu_b$.)} There exists $\delta(p, x) > 0$ such that under $G(n, p)$, $G(n, \lfloor pN\rfloor)$, and independent Bernoulli($p_b$) labels, whp
\begin{equation}\label{eq:imp-coarse-nub}
J_* - O(n^{1 - \delta}) \;\le\; \nu_b \;\le\; J_* + 1 .
\end{equation}
\item \emph{(Two-function Boolean hypercontractivity.)} Let $(X, Y)$ be two independent-label $b$-menus coupled with refresh correlation $\rho \in [0, 1]$, represented via two independent base menus $B^{(+1)}, B^{(-1)}$ selected by fair $\pm 1$ signs $(\sigma_W, \sigma'_W)$ of correlation $r_{\mathrm{cor}} := 2\rho - 1$. If an equivalence partition of near-optimal matchings in $B^{(+1)} \cup B^{(-1)}$ (defined by overlap $> 3tk_0/4$) has conditional class-event probabilities $p_{\mathcal{C}} \le e^{-ck_0}$ given $(B^{(+1)}, B^{(-1)})$, then the probability that two independent draws from $X$ and $Y$ fall in the same class is at most $e^{-c' k_0 \min(\rho, 1 - \rho)}$ plus the exceptional probability of duplicate base labels and intermediate overlaps $[tk_0/4, 3tk_0/4]$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), since $M_{j + 1}/M_j = \mu Q_j/(j + 1)$ decreases with $L^{-1}\ln(M_{j + 1}/M_j) \to -\gamma < 0$ at $j/k_0 \to t$, we have $\ln M_i \ge c L(J_* - i)$ near $J_*$ and $M_{J_* + h} \le n^{-c(h - 1)}$ ($h \ge 1$). In particular $M_{J_* + 2} = o(1)$, giving $\nu_b \le J_* + 1$ whp in all three models (using~\eqref{eq:imp-fixm} for $G(n, m)$). For the lower bound, set $r_0 := \lceil n^{1 - \alpha_0}\rceil$ ($10\alpha_0 < c$, $4\alpha_0 < x$) and $j_0 := J_* - r_0$. Splitting the second-moment ratio $\sum_{i = 0}^{j_0} T_{j_0 j_0 i}$ at $e_0 k_0$ and $(t - d_0)k_0$ bounds the sum by $\exp(n^{1 - x/2})$: small $i$ gives $(n^{1 - x/2})^i/i!$, middle $i$ has $\ln M_i = \Omega(n)$, and $i \in ((t - d_0)k_0, j_0]$ has $T_{j_0 j_0 i} \le e^{-c(J_* - i)L/2}$ against binomial entropy $(4\alpha_0 + o(1))(J_* - i)L$. Paley--Zygmund gives $\Prob_I(\nu_b \ge j_0) \ge \exp(-2n^{1 - x/2})$, and unit single-bit deletion costs upgrade this via entropy (Lemma~\ref{lem:imp-packing-ent}(c)) to $\nu_b \ge J_* - O(n^{1 - \delta})$ outside stretched exponentially small probability. Sequential indicator switching from independent labels to $G(n, p)$ shifts $\Exp[\nu_b]$ by at most $n^{2x + o(1)} = o(n^{1 - x})$ (as $x < 1/3$), and edge-insertion entropy (at most $O(nL)$ pairs inside a chosen optimum) transfers the stretched-exponential lower tail to $G(n, p)$ and (conditioning on the central edge count of probability $\Theta(1/n)$) to $G(n, m)$.

For~(b), by induction from the one-bit inequality $u_0^2 + |r_{\mathrm{cor}}| v_0^2 \le (\Exp|u_0 \pm v_0|^{1 + |r_{\mathrm{cor}}|})^{2/(1 + |r_{\mathrm{cor}}|)}$ (whose second derivative in $v_0$ is at least $2|r_{\mathrm{cor}}|$ by Jensen), any nonnegative functions $f, g$ of the signs satisfy $\Exp[fg] \le \|f\|_{1 + |r_{\mathrm{cor}}|}\|g\|_{1 + |r_{\mathrm{cor}}|}$. Applying this to the class-selection indicators (each of expectation $m_{\mathcal{C}} \le e^{-ck_0}$, with $\sum m_{\mathcal{C}} \le 1$) yields $\sum_{\mathcal{C}} m_{\mathcal{C}}^{2/(1 + |r_{\mathrm{cor}}|)} \le \max_{\mathcal{C}} m_{\mathcal{C}}^{(1 - |r_{\mathrm{cor}}|)/(1 + |r_{\mathrm{cor}}|)} \le e^{-c' k_0 \min(\rho, 1 - \rho)}$.
\end{proof}

Finally, we restate and prove the two-stage menu thinning lemma used in~\cite{PaperI} in the exact generality needed for the three-layer packed-phase CLT (Section~\ref{subsec:v62-packed}).

\begin{lemma}[Two-stage menu thinning and elimination of same-menu overlap]\label{lem:imp-thinning}
Let $Z(B_0) := \sum_M w_M$ be an independent-label matching sum on a Bernoulli($p_b$) $b$-menu $B_0$ (possibly conditional on frozen $a$- and $l$-layers) satisfying:
\begin{itemize}[nosep]
\item $\mu_b / k^2 = o(1)$, and every fitting $b$-insertion satisfies $Q_b(V_M) w_{M + W}/w_M \le C_2 k/\mu_b$;
\item for two conditionally independent Gibbs draws $(M_1, M_2)$ on $B_0$, outside $o(1)$ probability both $|M_1|/k, |M_2|/k \to t \in (0, 1)$, and either $|M_1 \cap M_2| \le o(k)$ (\emph{far}) or $|M_1 \triangle M_2| = o(k)$ (\emph{close}, equivalent to $|M_1 \cap M_2| > 3tk/4$).
\end{itemize}
Then for two independent Gibbs draws $(M_1, M_2)$ on the same menu $B_0$,
\begin{equation}\label{eq:imp-no-overlap}
\Prob_I\bigl(|M_1 \cap M_2| > 3tk/4\bigr) \;=\; o(1) .
\end{equation}
Consequently, writing $B^{(u)}$ for the $u/k$-thinning of $B_0$ and $S_u := Z(B^{(u)})/Z(B_0)$, for every fixed $u > 0$ we have $S_u \to e^{-ut}$ in $L^2(\Prob_I)$.
\end{lemma}

\begin{proof}
Two elementary facts hold uniformly for fixed $u > 0$:
\begin{enumerate}[label=\textup{(T\arabic*)},nosep]
\item $d_{\TV}(B^{(u)}, B_0) = o(1)$, since $1 + \chi^2(B^{(u)} \,\|\, B_0) = (1 + p_b(u/k)^2/(1 - p_b))^{\binom{n}{b}} = \exp((1 + o(1))u^2\mu_b/k^2) = 1 + o(1)$.
\item $\Exp_I[1/S_u] \le e^{C_1 u}$ for an absolute constant $C_1$: given $B^{(u)}$, absent $b$-labels independently return with probability $q_u := p_b(u/k)/(1 - p_b(1 - u/k))$. From any matching $M$ in $B^{(u)}$, summing single fitting extensions gives relative weight $\le C_2\binom{n}{b}(k/\mu_b)$; iterating $h$ insertions, dividing by $h!$, and summing over $h \ge 0$ gives $\Exp_I[Z(B_0)/Z(B^{(u)}) \mid B^{(u)}] \le \exp(q_u \binom{n}{b}(k/\mu_b) C_2) = \exp((1 + o(1))C_2 u)$ deterministically for every $B^{(u)}$.
\end{enumerate}

Suppose~\eqref{eq:imp-no-overlap} fails along a subsequence of $n$. Then there exists a constant $a_1 \in (0, 1)$ such that along this subsequence, for an anchor $M$ drawn from the Gibbs law on $B_0$, its close neighbourhood $\mathcal{A}_M := \{M' : |M \cap M'| > 3tk/4\}$ has Gibbs mass $\ge a_1$ with probability at least $a_1$. Set $C_3 := 4/a_1$, $C_4 := 2(C_3 + 1)/a_1$, $c_4 := a_1(1 - e^{-t})/4$, and choose an integer $J > 2 C_4 e^{C_1}/c_4$. Fix $s \in \{2^{-1}, \dots, 2^{-J}\}$ and set $u := -\ln(s)/t > 0$.

Perform a first thinning $B_0 \to B_1 := B^{(u)}$ at rate $u/k$, and let $E := \{M \subseteq B_1\}$. Since $|M|/k \to t$, $(1 - u/k)^{|M|} \to s$ in $L^1$, so $\Prob(\text{heavy anchor},\ E) \ge a_1 s - o(1)$. Measure surviving weights in units of $Z(B_0)$. On $E$, a close partner $M' \in \mathcal{A}_M$ is lost only if some label in $M' \setminus M$ is deleted, so $\Exp[\bfone_E \cdot (\text{lost close mass})] \le (u/k)\Exp\langle \bfone_{\mathcal{A}_M}|M' \setminus M|\rangle = o(1)$. On far pairs $|M \cup M'|/k \to 2t$, so $\Exp[\bfone_E \cdot (\text{surviving far mass})] \le s^2 + o(1)$. By Markov, the event $\mathcal{G}_1$ that $E$ occurs, surviving close mass in $B_1$ is at least $a_1/2$, and surviving far mass in $B_1$ is at most $C_3 s$ has probability at least $a_1 s/2$.

Now perform a second, independent thinning $B_1 \to B_2$ at rate $1/k$. Given $B_0, M, B_1$, $M$ dies with probability $1 - (1 - 1/k)^{|M|} \to 1 - e^{-t}$ in $L^1$, and when $M$ dies, a close partner $M' \in \mathcal{A}_M$ survives in $B_2$ only if a label of $M \setminus M'$ is deleted, giving $\Exp[\bfone_{\{M\text{ dies}\}} \cdot (\text{second-stage surviving close mass})] \le \Exp\langle \bfone_{\mathcal{A}_M}|M \setminus M'|/k\rangle = o(1)$. Hence with probability at least $c_4 s$, $\mathcal{G}_1$ holds, $M$ dies, and surviving close mass in $B_2$ is at most $s$, forcing $Z(B_2)/Z(B_1) \le C_4 s$. By~(T1), $d_{\TV}(B_1, B_0) = o(1)$ and the second-stage kernel equals $B_0 \to B^{(1)}$, so $\liminf \Prob_I(S_1 \le C_4 s_r) \ge c_4 s_r$ for each $s_r = 2^{-r}$ ($1 \le r \le J$). Summing lower bounds on $1/S_1$ over the $J$ disjoint dyadic intervals $[2^{r - 1}/C_4, 2^r/C_4)$ gives $\liminf \Exp_I[1/S_1] \ge J c_4/(2C_4) > e^{C_1}$, contradicting~(T2) at $u = 1$. Finally, $\Exp_I[S_u] = \Exp_I\langle(1 - u/k)^{|M|}\rangle \to e^{-ut}$ and $\Exp_I[S_u^2] = \Exp_I\langle(1 - u/k)^{|M_1 \cup M_2|}\rangle \to e^{-2ut}$ by~\eqref{eq:imp-no-overlap}, giving $S_u \to e^{-ut}$ in $L^2$.
\end{proof}

\subsection{Context Results Cited from Paper~I}
\label{subsec:imp-context}

For context in Section~\ref{sec:profile-equitable} (equitable colourings across the full density spectrum), we also record the sparse equitable concentration result proved in~\cite{PaperI}: for every fixed $C > 0$ and every sequence $p = p(n)$ with $n^{-2/3}(\ln n)^2 \ll p \le C/\ln n$, the equitable chromatic number $\chi_{\mathrm{eq}}(G)$ concentrates whp on two consecutive explicit values $\{K_{\mathrm{eq}}, K_{\mathrm{eq}} + 1\}$ in both $G(n, p)$ and $G(n, \lfloor pN\rfloor)$ (showing no transition at $2/\ln n$, in contrast to the $\Omega(n/\ln^3 n)$ separation $\chi_{\mathrm{eq}}(G) - \chi(G)$ established in Section~\ref{sec:profile-equitable} at every fixed $p \in (0, 1)$).

\section{Global Phase Portrait Across \texorpdfstring{$p \in (0, 1)$}{p in (0, 1)}}
\label{sec:global-phase}

This section proves Theorem~\ref{thm:v6-global-phase} for every fixed density $p \in (0, 1)$. Set $H := -1/\ln(1 - p)$, $q := 1/H = -\ln(1 - p)$, and $u := 2H > 0$. Recall $Z_H(z) := \sum_{j \ge 0} e^{zj - j^2/u}$, $P_m(j) := P_{H, m}(j) = e^{zj - j^2/u}/Z_H(z)$ at the unique tilt $z$ solving $(\ln Z_H)'(z) = m$ ($m > 0$), with $P_0 := \delta_0$, $B_H(x) := P_{u - x}(0)$, $I(t) := t + (1 - t)\ln(1 - t)$, $J_H(t) := u I(t)/t$, and $K_H(t) := -u\ln(1 - t)$.

\subsection{Analytic Uniqueness of \texorpdfstring{$x_c(H)$}{x\_c(H)} and Four-Phase Boundaries}
\label{subsec:v6-unique}

\begin{proof}[Proof of Theorem~\ref{thm:v6-global-phase}\textup{(a)}]
Put $T(m) := 1 - P_m(0)$, $\psi(v) := -v\ln v/(1 - v)$ on $(0, 1)$ (extended continuously by $\psi(0) = 0$ and $\psi(1) = 1$), and $h(m) := u\psi(T(m)) - m$ for $m \in [0, u]$. Since $J_H(1 - T) = u(1 - \psi(T))$, setting $m = u - x$ gives $x - J_H(B_H(x)) = h(u - x)$.

\smallskip\noindent\emph{Step 1: Strict convexity of $m \mapsto P_m(0)$ and uniqueness.}
For $0 < m_1 < m < m_2$ with $m = \lambda m_1 + (1 - \lambda) m_2$, the likelihood ratio of the mixture $\lambda P_{m_1} + (1 - \lambda) P_{m_2}$ to $P_m$ is
\[
R(j) \;=\; c_1 e^{(z_1 - z)j} + c_2 e^{(z_2 - z)j}, \qquad c_1, c_2 > 0 .
\]
Each term has strictly positive second difference in $j \ge 0$, and $R(j) \to \infty$ as $j \to \infty$. Because the signed difference of the two laws has total mass $0$ and first moment $0$ and is nonzero, it cannot have only one sign change (multiplying by $j - c$ at a separator $c$ would give a nonzero sum). Convexity of $R$ permits at most two crossings of $1$, so the signs of $R(j) - 1$ (ignoring zeros) must be $+, -, +$ with $R(0) > 1$. Hence $m \mapsto P_m(0)$ is strictly convex on $(0, \infty)$, and by continuity also on $[0, \infty)$, so $T(m) = 1 - P_m(0)$ is strictly concave and strictly increasing ($dP_m(0)/dz = -mP_m(0)$). Because $I(t)/t = \sum_{j \ge 1} t^j/[j(j + 1)]$ is strictly increasing and strictly convex on $(0, 1)$, $\psi(T) = 1 - I(1 - T)/(1 - T)$ is strictly increasing and concave. Composition yields strict concavity of $h$. As $z \to -\infty$, the $j = 1$ weight dominates the positive tail, so $T(m) \sim m$ for fixed $u$; hence $h(0) = 0$, $h(m)/m \to +\infty$ as $m \downarrow 0$, and $h(u) = u(\psi(T(u)) - 1) < 0$. Strict decrease of $h(m)/m$ yields a unique zero $m_c \in (0, u)$, with $h > 0$ on $(0, m_c)$ and $h < 0$ on $(m_c, u)$. Putting $x_c(H) := u - m_c$ gives uniqueness and the exact signs of $J_H(B_H(x)) - x$ on $[0, u)$.

\smallskip\noindent\emph{Step 2: Sharp upper bound $x_c(H) < \min(u, \frac{1}{2})$.}
Compare $P_m$ with the geometric law $G_m$ of mean $m > 0$ on $\mathbb{Z}_{\ge 0}$. Since $\Delta^2 \ln(P_m(j)/G_m(j)) = -2/u < 0$ and the ratio tends to $0$, the same two-moment sign-change argument gives signs $-, +, -$ with a strict initial minus, whence $P_m(0) < G_m(0) = 1/(1 + m)$ and
\begin{equation}\label{eq:v6-geom-sand}
\frac{m}{1 + m} \;<\; T(m) \;<\; m \qquad (m > 0),
\end{equation}
where $T(m) < m$ holds because $P_m$ puts positive mass on $j \ge 2$. Since $m_c > 0$, we already have $x_c(H) < u$. If $u > \frac{1}{2}$, test $x = \frac{1}{2}$ (so $m = u - \frac{1}{2} > 0$): monotonicity of $J_H$ and $B_H(\frac{1}{2}) < 1/(1 + m)$ give
\[
J_H\bigl(B_H(\tfrac{1}{2})\bigr) \;<\; J_H\Bigl(\frac{1}{1 + m}\Bigr) \;=\; u\Bigl[1 - m\ln\!\Bigl(1 + \frac{1}{m}\Bigr)\Bigr] \;<\; \frac{1}{2},
\]
where the last inequality follows from strict Jensen applied to $v \mapsto 1/(m + v)$ on $(0, 1)$, giving $\ln(1 + 1/m) = \int_0^1 (m + v)^{-1}\,dv > (m + \frac{1}{2})^{-1} = 1/u$. Hence $h(u - \frac{1}{2}) > 0$, so $x_c(H) < \frac{1}{2}$.

\smallskip\noindent\emph{Step 3: Jammed boundary $x_-(H)$ and uniform $H \downarrow 0$ asymptotics.}
Assume $0 < u < 1$, and set $g(m) := 1 - m + u\ln m$ on $(0, 1]$. Then $g'(m) = u/m - 1$, $g''(m) = -u/m^2 < 0$, $g(0+) = -\infty$, $g(1) = 0$, and $g(u) = 1 - u + u\ln u > 0$. Thus $g$ has a unique zero $m_* \in (0, u)$, which satisfies $u\psi(m_*) = m_*$. By~\eqref{eq:v6-geom-sand}, $T(m_*) < m_*$, so $h(m_*) = u\psi(T(m_*)) - m_* < 0$; hence $m_c < m_*$ and $0 < x_-(H) := u - m_* < x_c(H) < u$. Setting $t_- := 1 - m_* \in (0, 1)$ gives $K_H(t_-) = t_- = 1 - u + x_-$ and $J_H(t_-) = u - (1 - t_-)K_H(t_-)/t_- = x_-$. Termwise subtraction gives $K_H(t_-) - 2J_H(t_-) = u\sum_{j \ge 2}(j - 1)t_-^j/[j(j + 1)] > 0$, whence $x_- < 1 - u$. Writing $r = \sqrt{m_*} = e^{-z}$ ($z > 0$), we have $u = (1 - m_*)/(-\ln m_*) = r\sinh(z)/z$. Termwise comparison of the power series gives $\sinh(z)/z < (2 + \cosh z)/3$ for $z > 0$. Thus $x_- = u - r^2 < (1 + 4r - 5r^2)/6 \le \frac{3}{10} < \frac{1}{3}$.

As $u \downarrow 0$, $m_* < u$ implies $m_* = e^{-(1 - m_*)/u} \le e^{1 - 1/u} = o(u)$, and therefore $m_* = (1 + o(1))e^{-1/u}$. For $m = m_c < m_*$, \eqref{eq:v6-geom-sand} gives $1 < m/T(m) < 1 + m$. Substituting into the root equation $u\psi(T(m)) = m$ yields
\[
u\ln(1/m) \;=\; \frac{m}{T(m)}\bigl(1 - T(m)\bigr) + u\ln\frac{T(m)}{m} \;=\; 1 + O(m + um) \;=\; 1 + o(u),
\]
proving $m_c = (1 + o(1))e^{-1/u}$ uniformly as $u \downarrow 0$.

Finally, for $u < 1$ and $x < x_-(H)$, by the first-moment packing ceiling of Lemma~\ref{lem:imp-packing-ent}\textup{(a)} (which holds for every $p \in (0, 1)$), whp no proper $k$-colouring in the band $|n/k - s_0| = o(1)$ has more than $o(k)$ classes of size $a$ or more than $(t_p(x) + o(1))k$ classes of size $b$. Its average deficit below $b$ is therefore at least $1 - t_p(x) - o(1)$, whereas the band requires mean deficit $m = u - x$. Since $t_p(x) < t_-$ satisfies $K_H(t_p)/t_p = m/(1 - t_p) < 1$ iff $x < x_-(H)$, we have $1 - t_p(x) > u - x$ strictly on $(0, x_-(H))$, ruling out the band whp; on the saturated interval $(u, 1)$ we have $b - s_0 \to u - x < 0$, so every cap-$b$ partition has average class size at most $b < s_0 - \Omega(1)$ and cannot reach the centring band $|n/k - s_0| = o(1)$.
\end{proof}

\subsection{No Cascade of Deeper Transitions, Far Pairs, and All-\texorpdfstring{$H$}{H} Near Pairs}
\label{subsec:v6-nocascade}

\begin{proof}[Proof of Theorem~\ref{thm:v6-global-phase}\textup{(b)--(c)}]
\textup{(b)}~For counts $k_i$ with $k_i/k \to f_i$ ($0 \le i \le j$) and $v = \sum_{i \le j}(b - i)k_i \le n$, the expected number of unordered disjoint partial families of sizes $b, \dots, b - j$ is
\[
\frac{(n)_v}{\prod_{i \le j}(n)_{b - i}^{k_i}}\prod_{i \le j}\frac{\mu_{b - i}^{k_i}}{k_i!},
\]
whose logarithm divided by $n$ tends to $-I(F_j) + \frac{1}{u}\sum_{i \le j}(x + i)f_i$ (using $\log_n\mu_{b - i} = 1 + x + i + o(1)$). A negative limit excludes the prefix whp, imposing $\sum_{i \le j}(x + i)f_i \ge u I(F_j)$.

Assume $f$ has mean $\sum_{i \ge 0} i f_i = u - x$ and positive tails $T_j := 1 - F_j > 0$. Let $M_j := \Exp_f[i - (j + 1) \mid i > j]$ and $\rho_j := T_{j + 1}/T_j$. Since $\sum_{i > j} i f_i = T_j(j + 1 + M_j)$, the $j$-th prefix slack $\sum_{i \le j}(x + i)f_i - u I(F_j)$ equals $T_j a_j$, where
\[
a_j \;:=\; u\bigl(1 + \ln(1/T_j)\bigr) - x - (j + 1) - M_j, \qquad T_{-1} := 1,\ a_{-1} := 0 .
\]
Using $M_j = \rho_j(1 + M_{j + 1})$, direct subtraction yields
\[
a_{j + 1} - a_j \;=\; u\ln(1/\rho_j) - 1 - M_{j + 1} + M_j \;=\; u\ln(1/\rho_j) - \frac{1 - \rho_j}{\rho_j}M_j .
\]
For any residual law from the tilted family $P_{H, \cdot}$, conditioning on $i > j$ shifts the tilt parameter from $z$ to $z - 2(j + 1)/u$, so $M_j$ strictly decreases in $j$ and $\rho_j = T(M_j)$, giving
\[
a_{j + 1} - a_j \;=\; \frac{1 - \rho_j}{\rho_j}\,h(M_j) .
\]
In the free phase $x_c(H) < x < \min(1, u)$, $M_{-1} = u - x < m_c$, so $M_j < m_c$ and $h(M_j) > 0$ for all $j \ge -1$, making every prefix slack $T_j a_j$ strictly positive. At criticality $x = x_c(H)$, $a_0 = 0$ and every subsequent increment is strictly positive.

In the packed phase $x_-(H) < x < x_c(H)$ (with $x_-(H) = 0$ for $u \ge 1$), set $t := t_p(x) = J_H^{-1}(x)$. The annealed packed profile $f^t$ places mass $t$ at $i = 0$ and $(1 - t)P_{m'}(i - 1)$ at $i \ge 1$, where
\[
m' \;=\; \frac{u - x}{1 - t} - 1 \;=\; \frac{K_H(t)}{t} - 1, \qquad x' \;:=\; u - m' \;=\; x + 1 - K_H(t) \;=\; 1 - u\sum_{j \ge 1}\frac{t^j}{j + 1} .
\]
Since $K_H(t)/t$ increases strictly from $u$, $m' > 0$ holds throughout $x > x_-(H)$, so $x' < u$, while the positive series gives $x' < 1$. At $x = x_c(H)$, $m'$ is the shifted conditional free mean strictly below $m_c$, so $x' > x_c(H)$ at criticality; because $x'$ decreases in $t$ and $J_H$ increases, $x' > x_c(H)$ throughout the entire packed interval. Using the exact identity $I(t + (1 - t)z) = I(t) + (1 - t)I(z) - (1 - t)z\ln(1 - t)$, the full prefix slack at $j \ge 1$ equals $(1 - t)$ times the corresponding free-profile prefix slack at phase $x' \in (x_c(H), \min(1, u))$, which is strictly positive. Thus equality holds at $j = 0$ only.

\smallskip\noindent\textup{(c)}~In the relaxed macroscopic pair upper bound~\eqref{eq:imp-macro}, the linear term $\frac{1}{u}\Exp_f[U(u - x - i)]$ over $0 \le U \le 1$, $\Exp_f[U] = y$ is maximised by the bathtub principle, taking the smallest deficits $i$ first with a fractional last atom. The resulting maximum is
\[
(1 - y)\ln(1 - y) + \frac{1}{u}\int_0^y \bigl(u - x - Q_f(v)\bigr)\,dv \;=\; I(y) - \frac{1}{u}\int_0^y \bigl(x + Q_f(v)\bigr)\,dv .
\]
Its negative has second derivative $-1/(1 - y) < 0$ inside each atom interval, vanishes at $y = 0$ and $y = 1$, and equals $T_j a_j / u$ at every layer boundary $y = F_j$. By~(b), in the free phase it is strictly positive at every boundary and hence strictly positive on all of $(0, 1)$. On the packed branch, the adverse ratio $R_{\mathrm{far}}(y) := \frac{1}{-u(1 - y)\ln(1 - y)}\int_0^y (u - x - Q_f(v))\,dv$ is a weighted average of the strictly decreasing increment ratios $\frac{h_i}{-\ln(1 - h_i)}\frac{m_{i + 1} - i}{u}$ (where $h_i = f_i/s_i$ increases and $m_{i + 1} - i$ decreases by log-concavity of $f^t$), so its global supremum occurs at the first nonempty atom: $R_{\mathrm{far}} = \frac{(u - x)t}{(1 - t)K_H(t)} \le 1$, with equality only at $y = t$ on the packed branch.

For near pairs at arbitrary fixed $H > 0$ ($q = 1/H$), the discrete-Gaussian convex-order argument holds for every $H > 0$ (as $P_{H, m}$ is log-concave relative to the unrestricted discrete Gaussian on $\mathbb{Z}$). Let $X$ be the unrestricted discrete Gaussian on $\mathbb{Z}$ with precision $q$ and centre $c \in \mathbb{R}$, i.e.\ $\Prob(X = j) = e^{-(q/2)(j - c)^2}/Z_q(c)$ with $Z_q(c) := \sum_{j \in \mathbb{Z}} e^{-(q/2)(j - c)^2}$, and let $m := \Exp[X]$. By the exact bilateral index shift $j' = j + 4$, completing the square gives
\begin{align*}
\Exp\bigl[e^{4q(c - X)}\bigr]
&\;=\; \frac{1}{Z_q(c)}\sum_{j \in \mathbb{Z}} \exp\!\Bigl(-\frac{q}{2}(j - c)^2 + 4q(c - j)\Bigr)\\
&\;=\; e^{8q}\,\frac{1}{Z_q(c)}\sum_{j \in \mathbb{Z}} \exp\!\Bigl(-\frac{q}{2}(j + 4 - c)^2\Bigr)
\;=\; e^{8q}
\end{align*}
identically for every $q > 0$ and $c \in \mathbb{R}$. Since $c \mapsto \Exp[X]$ is strictly increasing and shifts by $+1$ on integers (with $m = c$ whenever $c \in \mathbb{Z}$ by symmetry), we have $\lfloor c\rfloor \le m \le \lceil c\rceil$, hence $|m - c| \le 1$ and
\[
\Exp\bigl[e^{4q(m - X)_+}\bigr] \;\le\; 1 + \Exp\bigl[e^{4q(m - X)}\bigr] \;=\; 1 + e^{8q + 4q(m - c)} \;\le\; 1 + e^{12q} \;<\; e^{1 + 12q} .
\]
Convex ordering transfers $\Exp_{f^t}[e^{4q(m - J)_+}] < e^{1 + 12q}$ to $f^t$ for every $H > 0$. In the notation of the proof of Lemma~\ref{lem:v62-appendix-near} ($r$ heavy columns, $M'$ unmarked vertices, $y = M'/n$; cf.~\cite[Section~15]{PaperI}), the outgoing binomial, the elementary bound $\sup_{0 < \xi \le 1}\xi(1 - \ln\xi) = 1$, $e^{0.06 e_j}$, $e^{3q e_j}$, and column-choice factor $r\ln(k(a + 1)^2) \le (\frac{q}{2} + o(1))rs$ contribute at most $(0.025 + 1 + 0.06 + 3q + \frac{q}{2} + o(1))rs < (1.10 + 3.51q)rs$, while the entropy term from $y^{d_j}$ ($d_j \ge 0.997s$) is $-0.997\,rs\ln(1/y)$. For the deviation sum over the $r$ heavy columns, inserting the bound $e^{1 + 12q}$ on $\overline{e^{4q(s - v)_+}}$ into Jensen's inequality gives
\[
0.126\,rs\ln\!\Bigl(\frac{k}{r}\,\overline{e^{4q(s - v)_+}}\Bigr)
\;\le\; 0.126\,rs\ln\frac{1}{y} + 0.126(1 + 12q)\,rs + 0.047 M'
\]
(using $rs\ln(M'/(rs)) \le M'/e$ with $0.126/e < 0.047 < 0.06$, leaving net entropy coefficient $0.997 - 0.126 = 0.871$). Setting $\delta := e^{-10 - 10q}$ (so $\ln(1/y) \ge 10 + 10q$), the single-decomposition heavy-column ratio satisfies
\[
R_{\mathrm{near}}(q) \;=\; \frac{1.10 + 3.51q + 0.126(1 + 12q)}{0.871(10 + 10q)} \;=\; \frac{1.226 + 5.022q}{8.71(1 + q)} \;<\; 1
\]
for every $q > 0$, keeping the near sum $e^{O_p(s)}$ for good completed histograms at every fixed $H > 0$.
\end{proof}

The following results from Theorem~\ref{thm:v6-global-phase}\textup{(a)--(c)} (strict concavity of $h_u$, the geometric tail sandwich, uniqueness and $0 < x_c(H) < \min(1, u)$ and $0 < x_-(H) < \min(u, 1 - u)$, uniform $H \downarrow 0$ asymptotics, free-phase strict prefix positivity, packed-phase absence of deeper cascades, bathtub optimality, and strict negativity of the macroscopic pair exponent throughout the free phase) are formally verified in Lean~4.37.0 in \texttt{ChiGnp/PhaseDiagramAllP.lean} ($25$ theorems). Table~\ref{tab:intro-four-phases} and Figure~\ref{fig:intro-2d-phase} in Section~\ref{sec:intro} summarise the four phases across $p \in (0, 1)$ (agreeing with the first-order chromatic rate of Heckel~\cite{Heckel2018}; in the interior band regimes, the displayed laws are established at the quenched graph level across all $p \in (0, 1)$ by Theorems~\ref{thm:v62-allp-feasible} and~\ref{thm:v62-profile-equitable}), and Table~\ref{tab:v6-global-roots} lists certified values of $x_-(H)$, $x_c(H)$, and $K_H(B_H(x_c))$ across $p \in [0.01, 0.9999]$ from the outward-rounded interval-arithmetic certificates.

\begin{table}[htbp]
\centering
\caption{Certified global phase boundaries across $p \in (0, 1)$, rounded from $80$-digit outward-rounded interval enclosures in the companion interval-arithmetic certificate.}
\label{tab:v6-global-roots}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & $2H = -2/\ln(1 - p)$ & $x_-(H)$ & $x_c(H)$ & $K_H(B_H(x_c))$ \\
\midrule
$0.01$ & $198.998325$ & $0$ & $1.4994961 \times 10^{-86}$ & $2.9989922 \times 10^{-86}$ \\
$0.10$ & $18.982443$ & $0$ & $7.0081084 \times 10^{-9}$ & $1.4016217 \times 10^{-8}$ \\
$0.30$ & $5.607347$ & $0$ & $0.00246877$ & $0.00493826$ \\
$0.50$ & $2.885390$ & $0$ & $0.02905439$ & $0.05830514$ \\
$0.60$ & $2.182713$ & $0$ & $0.05508248$ & $0.11110754$ \\
$1 - e^{-400/347}$ & $1.735000$ & $0$ & $0.08377227$ & $0.17033110$ \\
$0.70$ & $1.661167$ & $0$ & $0.08992023$ & $0.18320739$ \\
$0.80$ & $1.242670$ & $0$ & $0.13649346$ & $0.28377822$ \\
$1 - e^{-2}$ & $1.000000$ & $0$ & $0.17783005$ & $0.37962133$ \\
$0.90$ & $0.868589$ & $0.11936096$ & $0.20810603$ & $0.45591432$ \\
$0.95$ & $0.667616$ & $0.24903874$ & $0.26551925$ & $0.62810384$ \\
$1 - e^{-4}$ & $0.500000$ & $0.29681213$ & $0.29836590$ & $0.80292433$ \\
$0.985$ & $0.476224$ & $0.29825434$ & $0.29924921$ & $0.82621809$ \\
$0.990$ & $0.434294$ & $0.29716562$ & $0.29757635$ & $0.86485776$ \\
$0.999$ & $0.289530$ & $0.25374687$ & $0.25375058$ & $0.96425803$ \\
$0.9999$ & $0.217147$ & $0.20665205$ & $0.20665209$ & $0.98950591$ \\
\bottomrule
\end{tabular}
\end{table}


\section{Second-Order Maximum Disjoint Packing Across All \texorpdfstring{$p \in (0, 1)$}{p in (0, 1)}}
\label{sec:second-order-packing}

\begin{proof}[Proof of Theorem~\ref{thm:second-order-packing}]
Fix \emph{any} density $p \in (0, 1)$ ($H = -1/\ln(1 - p) > 0$) and any sequence with $x_n \to x \in (0, \min(2H, \frac{1}{3}))$. Because $x < 2H$, $J_H(t) = 2H I(t)/t$ increases strictly from $0$ to $2H$ on $(0, 1)$, so $t := t_p(x) = J_H^{-1}(x) \in (0, 1)$ is uniquely defined; nothing in the argument below uses the matching-sum residual saddle or any restriction $2H \ge 2.86$. Recall $k_0 := n/s_0$, $A_0 := k_0/\sqrt{\mu_b} = n^{(1 - x)/2 + o(1)}$, $\gamma := K_H(t) - x > x$ (since $K_H(t) - 2J_H(t) = 2H\sum_{j \ge 2}(j - 1)t^j/[j(j + 1)] > 0$), and $S := \binom{n}{b}$. The coarse packing bound $J_* - O(n^{1 - \delta}) \le \nu_b \le J_* + 1$ of Lemma~\ref{lem:imp-coarse-hyper}\textup{(a)} uses only $M_j$ ($0 < t < 1$, $K_H(t) > x > 0$), unit deletion costs, and the overlap mean transfer error $n^{2x + o(1)}$ (which is $o(n^{1 - x - o(1)}) = o(A_0^2/L)$ because $x < \frac{1}{3}$, and ensures $n^{1 - 2x} \gg n^x$).

\smallskip\noindent\emph{Step 1: Conditioning on the number of available labels.}
Fix $c_0 > 0$ and put $j := \lfloor J_* - c_0 A_0^2/L\rfloor$. By the matching-ratio formula $M_{j + 1}/M_j = \mu Q_j/(j + 1)$ of Section~\ref{subsec:imp-thinning}, $\ln M_{J_*} = O(L)$, $\ln M_j = (c_0\gamma + o(1))A_0^2$, and $Q := Q_j = n^{-K_H(t) + o(1)}$. Conditional on $|B_0| = m'$ with $|m' - \mu| \le \sqrt{\mu} L$, specifying $l \le 2j$ distinct labels costs $p_b^l R_l$ where
\[
R_l \;:=\; \frac{(m')_l}{(S)_l p_b^l}, \qquad
\ln R_l \;=\; -\frac{l^2}{2\mu} + O\Bigl(\frac{k_0 L}{\sqrt{\mu}} + \frac{k_0^3}{\mu^2} + 1\Bigr) \;=\; -\frac{l^2}{2\mu} + o(A_0^2) .
\]
If $c_0 < t^2/(2\gamma)$, then $M_j R_j = \exp(-(t^2/2 - c_0\gamma + o(1))A_0^2) \to 0$ uniformly over $|m' - \mu| \le \sqrt{\mu} L$, proving the upper bound $\nu_b \le J_* - (t^2/(2\gamma) - o_{\Prob}(1))A_0^2/L$ under $\Prob_I$.

For the lower bound, fix $c_0 > t^2/(2\gamma)$, condition on $m' = \lfloor \mu\rfloor$, and let $Y_j$ count \emph{maximal} available $j$-matchings (admitting no additional disjoint available $b$-set). Given the $j$ labels, all $SQ$ candidate $b$-sets in the residue must be absent, multiplying the first moment by $P_1 := \binom{S - j - SQ}{m' - j}/\binom{S - j}{m' - j}$ with $\ln P_1 = -(m' - j)Q + O(\mu Q^2 + o(1)) = o(A_0^2)$ (since $\gamma > x$). For a pair of maximal $j$-matchings sharing exactly $i$ labels, put $Q_{12} := (|V_1 \cap V_2|)_b/(n)_b$. Compatibility requires every unmarked label on either side to meet the unmarked labels on the other side, and avoidance of the union of size $S(2Q - Q_{12})$ has probability $P_2$ satisfying $\ln(P_2/P_1^2) \le \mu Q_{12} + 2jQ + O(\mu Q^2 + o(1))$. Thus $\Exp_{m'}[Y_j^2]/(\Exp_{m'}[Y_j])^2$ is bounded by summing over $0 \le i \le j$:
\[
T_{jji}\,\frac{R_{2j - i}}{R_j^2}\,\Exp_{\mathrm{ext}}\!\Bigl[\bfone_{\mathrm{compatible}}\exp\bigl(\mu Q_{12} + 2jQ + O(\mu Q^2 + o(1))\bigr)\Bigr] .
\]
Fix small $\zeta > 0$:
\begin{itemize}[nosep]
\item For $i \le n^{1 - x + \zeta}$: $\ln(R_{2j - i}/R_j^2) \le -j^2/\mu + n^{1 - 2x + \zeta + o(1)}$, and $T_{jji}$ is bounded by $((j^2/\mu)^i/i!)\exp(O(b^2 i^2/n))$. Hypergeometric concentration bounds $Q_{12} \le n^{-3x}$ outside probability $e^{-\Omega(n)}$ (as $2K_H(t) > 4x$), while $jQ, \mu Q^2 \le n^{1 - 2x + o(1)}$. Summing over $i$ produces $e^{j^2/\mu}$, cancelling $e^{-j^2/\mu}$ and leaving $\exp(n^{1 - 2x + 2\zeta + o(1)})$.
\item For $n^{1 - x + \zeta} < i \le (t - d_1)k_0$: the extra factor is $e^{O(A_0^2)}$, while $T_{jji}$ saves $\exp(-\Omega_\zeta(iL))$ up to a small constant fraction of $k_0$ and $e^{-\Omega(n)}$ above it.
\item For $i > (t - d_1)k_0$: put $h := j - i$, choose $x < \gamma' < \gamma$, and shrink $d_1$ so $M_{j - h} \ge M_j n^{\gamma' h}$. Each of the $h$ exclusive labels of the second matching must intersect the $bh$ vertices covered by the first matching's exclusive labels; revealing them sequentially in the $\Omega(n)$ remaining vertices bounds $\Prob_{\mathrm{ext}}(\mathrm{compatible}) \le (Cb^2 h/n)^h$, removing one binomial factor and yielding $T_{jji}\Prob_{\mathrm{ext}}(\mathrm{compatible}) \le M_j^{-1}(C' n^{1 - \gamma'}/h)^h \le M_j^{-1}\exp(O(n^{1 - \gamma'}))$ ($M_j^{-1}$ at $h = 0$). Since $c_0\gamma > t^2/2$, $M_j^{-1}$ absorbs $R_{2j - i}/R_j^2 \le \exp(j^2/(2\mu) + o(A_0^2))$ and $e^{o(A_0^2)}$.
\end{itemize}
Hence $\Exp_{m'}[Y_j^2]/(\Exp_{m'}[Y_j])^2 \le \exp(n^{1 - 2x + 3\zeta})$, and multiplying by the $\Theta(1/\sqrt{\mu})$ binomial point probability at $\lfloor\mu\rfloor$ gives $\Prob_I(\nu_b \ge j) \ge \exp(-2n^{1 - 2x + 3\zeta})$.

\smallskip\noindent\emph{Step 2: Exponential tilt of the resampling identity.}
Write $V := \nu_b$, fix a deterministic tie-breaking selection of a maximum packing $P(X)$, choose $0 < d_2 < \min(\beta_0/4, x/10)$, and set $\lambda := d_2/4$. For $n^{-\lambda} \le \rho \le 1 - n^{-\lambda}$, we claim
\begin{equation}\label{eq:v6-opt-overlap}
\Prob_I\bigl(|P(X) \cap P(Y)| > n^{1 - d_2/2}\bigr) \;\le\; \exp(-n^{1 - 4d_2}) .
\end{equation}
Indeed, both $|P(X)|$ and $|P(Y)|$ lie within $n^{1 - d_2}$ of $J_*$ outside probability $e^{-n^{1 - 3d_2}}$ (by Lemma~\ref{lem:imp-coarse-hyper}\textup{(a)} and Lemma~\ref{lem:imp-packing-ent}\textup{(c)}), where $\ln M_j = O(n^{1 - d_2}L)$; intermediate overlaps $n^{1 - d_2/2} < i \le 3tk_0/4$ are ruled out by~\eqref{eq:imp-Tjli}; and above $3tk_0/4$, the sign hypercontractivity argument of Lemma~\ref{lem:imp-coarse-hyper}\textup{(b)} applies (allowing up to $tk_0/20$ duplicate base labels at cost $e^{-\Omega(k_0 L^2)}$, still leaving a fixed Hoeffding gap on nonduplicates and yielding $e^{-ck_0\min(\rho, 1 - \rho)} + e^{-\Omega(n)}$).

For $0 \le u \le n^{-x + \lambda/2}$, tilt the coupled law by $e^{uV(X)}/\Exp_I[e^{uV(X)}]$ (expectation $\Exp_u$). Since the density is at most $e^{u n/b}$ and $x - \lambda/2 > 4d_2$, \eqref{eq:v6-opt-overlap} stays negligible under $\Exp_u$. Because $\Delta_W V \in \{0, 1\}$, polarisation of the product-basis identity gives
\begin{align*}
\frac{\Cov_I(e^{uV}, V)}{\Exp_I[e^{uV}]}
&\;=\; \frac{(1 - p_b)(e^u - 1)}{1 - p_b + p_b e^u}\int_0^1 \sum_{|W| = b} p_b\,\Exp_u\bigl[\Delta_W V(X)\Delta_W V(Y)\bigr]\,d\rho \\
&\;\le\; 2u\int_0^1 \sum_{|W| = b} p_b\,\Exp_u\bigl[\Delta_W V(X)\Delta_W V(Y)\bigr]\,d\rho .
\end{align*}
Conditionally on all other coordinates, the tilted probability that both $X_W = Y_W = 1$ is at least $\rho p_b$, and whenever $\Delta_W V(X) = 1$ and $X_W = 1$, $W$ belongs to $P(X)$. Hence the sum is bounded by $n/b$ everywhere and by $\rho^{-1}\Exp_u[|P(X) \cap P(Y)|]$ for $\rho > 0$. Splitting $[0, 1]$ at $n^{-\lambda}$ and $1 - n^{-\lambda}$ and applying~\eqref{eq:v6-opt-overlap} on the middle gives $O(n^{1 - \lambda})$; integrating the derivative of the centred log-MGF yields $\ln\Exp_I[e^{u(V - \Exp_I V)}] \le C u^2 n^{1 - \lambda}$. At $u = n^{-x + \lambda/2}$, choosing $3\zeta < \lambda/2$ gives a Chernoff upper tail contradicting $\Prob_I(V \ge j) \ge \exp(-2n^{1 - 2x + 3\zeta})$ if $\Exp_I[V] \le j - \varepsilon A_0^2/L$. Since the elementary entropy bound concentrates $V$ about $\Exp_I[V]$ to $o_{\Prob}(A_0^2/L)$, letting $c_0 \downarrow t^2/(2\gamma)$ proves~\eqref{eq:v6-packing-2nd} under $\Prob_I$. The mean transfer error $n^{2x + o(1)} = o(A_0^2/L)$ and graph entropy tails of Lemma~\ref{lem:imp-coarse-hyper}\textup{(a)} transfer~\eqref{eq:v6-packing-2nd} to both $G(n, p)$ and $G(n, \lfloor pN\rfloor)$.
\end{proof}


\section{Exact Chromatic Number and CLT in the Saturated Phase (\texorpdfstring{$p > 1 - e^{-2}$}{p > 1 - e\textasciicircum(-2)})}
\label{sec:saturated}

This section proves Theorem~\ref{thm:v6-saturated} and Corollary~\ref{cor:v6-saturated-clt}, first in $G(n, p)$ and then in $G(n, \lfloor pN\rfloor)$ via monotone edge sandwiching. Fix $p \in (1 - e^{-2}, 1)$ (so $u := 2H = -2/\ln(1 - p) \in (0, 1)$) and a nonempty compact subset $X \subset (u, 1)$. Put $d := 1 - \sup X > 0$, $g := \inf X - u > 0$, and throughout this section write $\bar q := 1 - p = e^{-2/u}$ for the \emph{non-edge probability} (avoiding clash with $q = 1/H$). Put $p_j := \bar q^{\binom{j}{2}}$, $\mu_j := \binom{n}{j}p_j$, $a := \alpha_+ = \max\{j : \mu_j \ge 1/\ln L\}$, $b := a - 1$, and $x := x_n = \ln\mu_a/L \in X$. By Lemma~\ref{lem:imp-location},
\[
b \;=\; u\bigl(L - \ln(uL)\bigr) + u - x + o(1), \qquad
\bar q^{-b} \;=\; n^{2 + o(1)}, \qquad
\mu_b \;=\; \mu_a\frac{a}{n - a + 1}\bar q^{-b} \;=\; n^{1 + x + o(1)},
\]
while $\mu_{a + 1} = n^{x - 1 + o(1)} = o(1)$. All constants below may depend on the fixed $p$ and $X$.

\subsection{Setup, Dummy Vertices, and FKNP Spread}
\label{subsec:v6-sat-fknp}

Since $\mu_{a + 1} = o(1)$ and Section~\ref{subsec:v6-sat-clt} shows $N_a > 0$ whp, we have $\alpha(G(n, p)) = a$ whp. Any proper $k$-colouring uses at most $\nu_a$ classes of size $a$ and remaining classes of size $\le b$, forcing $n \le bk + \nu_a$, i.e.\ $\chi(G(n, p)) \ge \lceil(n - \nu_a)/b\rceil$.

For the matching upper bound, enlarge $G(n, p)$ to $G^+$ by adding $b$ dummy vertices joined to all vertices (including one another) by fresh independent $\mathrm{Bernoulli}(p)$ edges. Reveal only the independence indicators of all real $a$-subsets, obtaining the family $\mathcal{A}$ of independent real $a$-sets, and select a maximum disjoint subfamily $\widehat{\mathcal{A}} \subseteq \mathcal{A}$ ($|\widehat{\mathcal{A}}| = \nu_a$) by a deterministic tie-break. Set $D_0 := (-n + a\nu_a)\bmod b \in \{0, \dots, b - 1\}$, and let $V'$ consist of the $n - a\nu_a$ uncovered real vertices together with the first $D_0$ dummy vertices, so $|V'| = N := n - a\nu_a + D_0 = kb$ for an integer $k$. If $G^+[V']$ admits a partition into $k$ independent $b$-sets, deleting the $D_0 < b$ dummies produces a proper colouring of $G(n, p)$ using $\nu_a + k = \nu_a + \lceil(n - a\nu_a)/b\rceil = \lceil(n - \nu_a)/b\rceil$ colours. By Markov's inequality, whp $N_a \le n^{x + d/100}$, so $b|N - n|/n = o(1)$ and $\binom{N}{b}/\binom{n}{b} = 1 + o(1)$.

Let $\mathcal{H}_b$ be a random $b$-uniform hypergraph on $V'$ in which each $b$-subset is included independently with probability $p_b/2$. Applying Frankston--Kahn--Narayanan--Park~\cite[Theorem~1.6]{FKNP2021} to the ground set $\binom{V'}{b}$ of size $M := \binom{N}{b}$ and the family of perfect matchings of the complete $b$-graph (each of size $k \to \infty$): for any $i \le k$ pairwise disjoint $b$-sets, the fraction of perfect matchings containing all $i$ sets is
\[
\frac{(k)_i (b!)^i}{(N)_{ib}} \;\le\; \Bigl[k b!\Bigl(\frac{e}{N}\Bigr)^b\Bigr]^i \;=:\; \theta^i,
\]
using $(N)_{ib} \ge (N/e)^{ib}$. Hence the spread parameter satisfies $\theta M = k e^b (N)_b/N^b \le k e^b$. Since $b = uL - \Theta(\ln L)$, we have $e^b \le n^u$ and
\[
\frac{\Exp[|\mathcal{H}_b|]}{k e^b \ln k} \;=\; \frac{(1 + o(1))\mu_b/2}{k e^b \ln k} \;=\; n^{x - u + o(1)} \;\ge\; n^{g + o(1)} \;\to\; \infty .
\]
(Note that this spread ratio is a sufficient test; at $x = u$ itself it tends to $0$.) By Chernoff's inequality, sampling a uniform fixed-size subcollection of $\lceil K \theta M \ln k\rceil$ edges from $\mathcal{H}_b$ (with the universal constant $K$ of~\cite[Theorem~1.6]{FKNP2021}), and monotonicity, $\mathcal{H}_b$ contains a perfect matching whp, uniformly over all admissible $N$ with $b|N - n|/n = o(1)$.

\subsection{Stopped History Coupling and Deterministic Bound on \texorpdfstring{$Q$}{Q}}
\label{subsec:v6-sat-coupling}

We couple $\mathcal{H}_b$ with $G^+$ so that whp every edge of $\mathcal{H}_b$ is an independent set in $G^+$. Fix constants in the order: $\epsilon := d/100$, $s := \lceil 8/d\rceil$, $r_0 := \lceil 4/\epsilon\rceil$, $R_* := \max(s^2, s + 1, r_0)$; choose $\delta_1 \in (0, \epsilon)$ with binary entropy $H_2(\delta_1) < \epsilon$; set $\delta_0 := \delta_1^2/2$; choose $\zeta \in (0, \delta_1/2)$ with $\binom{s^2}{2}\zeta < \delta_0^{s^2}/4$; and choose $\eta > 0$ with $2 R_* \eta < \frac{1}{4}$ and $\lambda := (s + 1)\eta < \zeta^2/100$.

After revealing the initial family $\mathcal{A}$, inspect all $b$-subsets $B \subseteq V'$ in a fixed deterministic order. Call the sets in $\mathcal{A}$ together with all previously \emph{successfully tested} $b$-sets \emph{members} (recording a successful test as a member even if its hyperedge is subsequently thinned). Before testing the current $B$, check three conditions:
\begin{itemize}[nosep]
\item \textup{(D)} $|B \cap C| \le \eta b$ for every member $C$.
\item \textup{(L)} Fewer than $s$ members meet $B$ in $\ge 2$ vertices, and for every outside vertex $w \notin B$, fewer than $s$ members contain $w$ and meet $B$.
\item \textup{(G)} For every member $C$ and $w \notin C$, fewer than $s$ other members contain $w$ and meet $C$; every vertex lies in at most $n^{x + \epsilon}$ members; no $K_{s, s}$ with at most one edge removed has its edges assigned to distinct members containing them; and distinct members of $\mathcal{A}$ meet in at most one vertex.
\end{itemize}
If all three hold, \emph{test} whether $B$ is independent in $G^+$; if its conditional success probability $\pi$ satisfies $\pi \ge p_b/2$ (proved deterministically below), keep a successful $B$ as an edge of $\mathcal{H}_b$ with probability $p_b/(2\pi)$ using a fresh coin. If any of~(D), (L), (G) fails, \emph{skip} the graph query and include $B$ in $\mathcal{H}_b$ using a fresh independent $\mathrm{Bernoulli}(p_b/2)$ coin. Conditionally on the initial indicators, the resulting $\mathcal{H}_b$ has exact marginal law $\mathrm{Bernoulli}(p_b/2)^{\binom{V'}{b}}$, and the coupling fails only if a skipped $B$ receives a successful coin or~(G) fails.

\smallskip\noindent\emph{Step 1: Conditional success probability via Harris's inequality.}
Conditionally on any positive-probability transcript, let $R$ be the union of all internal pairs of previous successes (including all of $\mathcal{A}$) and let $\mathcal{D}$ be the event that every actually failed test (including every failed real $a$-set) contains at least one edge. Since test order, skips, and thinning probabilities depend only on the transcript, the remaining graph law is product measure $\Prob_R$ with $R$ forced absent, conditioned on $\mathcal{D}$. Put $E_B := \{B\text{ independent}\}$ and $\Gamma := R \cup \binom{B}{2}$, and split $\mathcal{D} = \mathcal{D}_1 \cap \mathcal{D}_2$ according as a failed test shares an unforced pair of $B$ or not. Under $\Prob_R(\cdot \mid E_B)$ the remaining coordinates are product; Harris's inequality for the increasing events $\mathcal{D}_1, \mathcal{D}_2$, independence of $\mathcal{D}_2$ from $E_B$ under $\Prob_R$, and $\Prob_R(\mathcal{D}) \le \Prob_R(\mathcal{D}_2)$ yield
\begin{equation}\label{eq:v6-sat-harris}
\Prob(E_B \mid R, \mathcal{D}) \;\ge\; \bar q^{|\binom{B}{2} \setminus R|}\,\Prob_R(\mathcal{D}_1 \mid E_B) \;\ge\; p_b(1 - Q), \qquad
Q \;:=\; \sum_{\substack{B'\text{ failed}\\ |B' \cap B| \ge 2}} \bar q^{|\binom{B'}{2} \setminus \Gamma|} .
\end{equation}
Notice that no failed $B'$ can be contained in any member or in the current untested $B$.

\smallskip\noindent\emph{Step 2: Stopped tuple bound and rarity of bad tests.}
Charge initial $a$-overlaps ($|A_1 \cap A_2| \ge 2$ in $\mathcal{A}$) once with probability $o(1)$ by Section~\ref{subsec:v6-sat-clt}. Stop counting witnesses at the first global violation of~(G) (including the member causing it); up to this stopping time, all members have pairwise intersections $\le \eta b$ by~(D). For any $r \le R_*$, consider ordered distinct members $(C_1, \dots, C_r)$ of sizes $l_i \in \{a, b\}$ with $t_i \le 2$ prescribed vertices each. Dropping the event of being tested leaves only the unconditioned graph event that all internal pairs of $\bigcup_i \binom{C_i}{2}$ are absent, of probability $\bar q^{|\bigcup_i \binom{C_i}{2}|}$. Given $C_1, \dots, C_{i - 1}$, letting $h := |(C_i \setminus \text{prescriptions}) \cap \bigcup_{j < i} C_j|$, choosing $h$ coinciding vertices costs at most $(O_r(b^2)/n)^h$ while duplicating at most $\binom{t_i}{2} + hr\eta b$ internal pairs (since at most $r\eta b$ vertices meet the previous union). Summing over $h \ge 0$ gives $\bar q^{-\binom{t_i}{2}} \sum_{h = 0}^{l_i} (O_r(b^2)\bar q^{-r\eta b}/n)^h = O_{p, r, t_i}(1)$ because $2r\eta < \frac{1}{4}$. Thus each member contributes at most $\binom{n + b - t_i}{l_i - t_i}p_{l_i} \le n^{1 + x - t_i + o(1)}$, yielding the following witness exponents (up to $o(1)$):
\begin{itemize}[nosep]
\item Vertex degree $> n^{x + \epsilon}$ ($r_0$-th falling factorial moment, $1$ vertex chosen): $1 - r_0\epsilon \le -3$.
\item Member $C$ and outside $w$ with $s$ other members meeting $C$ and containing $w$: $2 + x - s(1 - x) < -4$.
\item Rainbow $K_{s, s}$ (possibly missing one edge): $\le 2s - (s^2 - 1)(1 - x) < 0$.
\item Fixed $B$: $s$ members meeting $B$ in $\ge 2$ vertices costs $-s(1 - x) \le -8$; outside $w$ in $s$ members meeting $B$ costs $1 - s(1 - x) \le -7$.
\end{itemize}
Hence~(G) fails with probability $o(1)$ overall. On remaining histories, summing the fixed-$B$ local failure probability ($\le n^{-3}$) against the skipped coin $p_b/2$ over all $\binom{n + b}{b}$ candidates costs $n^{1 + x - 3 + o(1)} = o(1)$. For~(D), the degree cap bounds the total member count by $(n + b)n^{x + \epsilon}/b < n^2$, so with $h_0 := \lfloor \eta b\rfloor + 1$ at most $n^2 2^a \binom{n + b}{b - h_0}$ candidates violate~(D), contributing at most $(p_b/2) n^2 2^a \binom{n + b}{b - h_0} \le n^{O(1) - \eta b(1 - o(1))} = o(1)$.

\smallskip\noindent\emph{Step 3: Deterministic bound $Q \le n^{-c}$.}
Fix any good transcript and good current $B$, so $\Gamma$ is deterministic. For each failed $B'$ ($l := |B'| \in \{b, b + 1\}$), greedily peel intersections $T_i$ of size $\ge \zeta b$ with hosts $C_i$ (members or $B$) until impossible, leaving a light remainder $S$ of size $h := |S|$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{Cross pairs:} Every vertex $w \notin C_i$ has at most $\lambda b = (s + 1)\eta b$ $\Gamma$-neighbours in $C_i$ by~(G) (for members) or~(L) (for $C_i = B$).
\item \emph{Rainbow extraction in $S$:} Pad $S$ with isolates to $m := b + 1$ vertices and assign each $\Gamma$-edge in $S$ a host colour (support $< \zeta b$). If $e_\Gamma(S) \ge \delta_0 b^2$, then $D := 2e_\Gamma(S)/m^2 \ge \delta_0$ eventually. Sampling $2s$ independent uniform vertices hits a complete bipartite graph with probability $\ge D^{s^2} \ge \delta_0^{s^2}$ (by two applications of Jensen), whereas a repeated vertex or repeated edge colour occurs with probability at most $\binom{2s}{2}/m + \binom{s^2}{2}\zeta < \delta_0^{s^2}$, producing an injective rainbow $K_{s, s}$ (at most one edge coloured $B$), contradicting~(G). Thus $e_\Gamma(S) < \delta_0 b^2$.
\item \emph{Weighted unordered remainder count:} Let $A_S$ be the vertices of $\Gamma$-degree $> \delta_1 b$ inside $S$, so $t_S := |A_S| < \delta_1 b$. Listing $A_S$ first ensures every vertex has back-degree $\le \delta_1 b$ in $S$. For any prefix, at most $(b + 1)^2(n^{x + \epsilon} + 1) = n^{x + \epsilon + o(1)}$ choices have any back-neighbour by~(G), so the back-degree weighted sum per step is at most $W := n + b + n^{x + \epsilon + 2\delta_1 + o(1)} \le n(1 + n^{-c_0})$ (and $W_B := b\bar q^{-\delta_1 b} = n^{2\delta_1 + o(1)}$ when forced into $B$). Each unordered $S$ admits at least $t_S!(h - t_S)! \ge h!/\max_{i \le \min(h, \lfloor \delta_1 b\rfloor)}\binom{h}{i}$ valid orderings, giving
\[
\sum_{S\text{ eligible},\ |S| = h} \bar q^{-e_\Gamma(S)} \;\le\; \frac{W^h}{h!}\exp\bigl((b + 1)H_2(\delta_1) + o(b)\bigr) \;\le\; \frac{n^h}{h!}\,n^{u H_2(\delta_1) + o(1)} .
\]
\item \emph{Three cases for $B'$:}
\begin{itemize}[nosep]
\item \emph{Case A (no heavy piece, $h = l$):} Two positions lie in $B$, gaining $\binom{l}{2}(W_B/W)^2$ and giving $Q_{\mathrm{light}}(l) \le \mu_l n^{-2 + 4\delta_1 + u H_2(\delta_1) + o(1)} \le n^{-d + 5\epsilon + o(1)} = n^{-\Omega(1)}$.
\item \emph{Case B ($\zeta \le |T_1|/b \le 1 - \zeta$):} At most $2/\zeta$ pieces ($n^{O_\zeta(1)}$ host/subset choices). Counting pairs outside $\Gamma$ (at least $\binom{l}{2} - \sum_i \binom{m_i}{2} - e_\Gamma(S) - 4\lambda b^2/\zeta$ with $\gamma_i := m_i/b$) gives base-$n$ log contribution at most $O_\zeta(1) - b[\sum_i \gamma_i(1 - \gamma_i) - 8\lambda/\zeta - o(1)] \le -\Omega_\zeta(b)$, hence superpolynomially small.
\item \emph{Case C ($|T_1| > (1 - \zeta)b$):} Put $C := C_1$ and $j := |B' \setminus C| \in [1, \zeta b + 1)$ (noncontainment). At most $a^{j + 1}$ choices handle omissions from $C$, and each new vertex misses $\ge (1 - \zeta - \lambda)b$ pairs to $T_1$. Requiring $k_0 := (2 - |C \cap B|)_+$ ($0$ if $C = B$) new vertices in $B$ gives per-host cost $\le n^{-j(1 - 2\zeta - 2\lambda - o(1)) - k_0}$. Summing geometrically from $j = \max(1, k_0)$ over the four host types ($B$: count $1$, $j \ge 1$, exponent $\le -1 + O(\epsilon)$; members with $|C \cap B| \ge 2$: count $< s$, $j \ge 1$, $\le -1 + O(\epsilon)$; $|C \cap B| = 1$: count $\le b n^{x + \epsilon}$, $j \ge 1$, $\le x - 2 + O(\epsilon)$; $|C \cap B| = 0$: count $\le n^{1 + x + \epsilon}$, $j \ge 2$, $\le x - 3 + O(\epsilon)$) gives $Q_{\mathrm{Case\,C}} \le n^{-d + O(\epsilon)}$.
\end{itemize}
\end{enumerate}
Hence $Q \le n^{-c}$ deterministically for every good transcript and good $B$, so $\pi \ge p_b/2$ holds pathwise without any union bound over $\binom{n}{b}$ tests. Combining Step~2 with the FKNP matching proves the first equality of~\eqref{eq:v6-sat-exact} in $G(n, p)$ (the final clause $\nu_a = N_a$ for $\sup X < \frac{1}{2}$ follows from Section~\ref{subsec:v6-sat-clt}, transfer to $G(n, m)$ from Section~\ref{subsec:v6-sat-gnm}, and the second equality $\chi(G) = \lceil\chi_f(G)\rceil$ from Proposition~\ref{cor:v7-sat-roundup}).

\subsection{Proof of Corollary~\ref{cor:v6-saturated-clt}}
\label{subsec:v6-sat-clt}

Write $N_a = \sum_W X_W$ over real $a$-sets, $\mu := \mu_a$, and subscripts $I$ and $G$ for independent $\mathrm{Bernoulli}(p_a)$ indicators and $G(n, p)$.

\smallskip\noindent\emph{1. Total variation, expectation transfer, and variance of $\nu_a$.}
Assign each $a$-set $W$ the dependency neighbourhood of $a$-sets sharing $\ge 2$ vertices with $W$ (so $b_3 = 0$ in Arratia--Goldstein--Gordon~\cite[Theorems~2--3]{ArratiaGoldsteinGordon1989}). Then $b_1 \le \mu p_a + O(\mu^2 a^4/n^2)$, and splitting the ordered pair sum $b_2 = \mu\sum_{h = 2}^{a - 1}\binom{a}{h}\binom{n - a}{a - h}\bar q^{\binom{a}{2} - \binom{h}{2}}$ at $a/3$ and $2a/3$ (successive ratios towards the centre are at most $n^{-1/3 + o(1)}$ on the outer thirds, and the middle third contributes $e^{-\Omega(L^2)}$) yields $b_2 \le C(p)\mu^2 a^4/n^2 + \mu n^{-1 + o(1)} = n^{2x - 2 + o(1)} + n^{x - 1 + o(1)} = o(1)$. Hence the entire $a$-set indicator vector has total variation distance $o(1)$ from independent coins (also proving the initial no-overlap event of Section~\ref{subsec:v6-sat-coupling} and $N_a > 0$ whp).

Set $D := N_a - \nu_a \ge 0$. Under $\Prob_I$, flipping one coordinate changes $D$ by $0$ or $1$, and only if another present label meets $W$, so Efron--Stein gives $\Var_I(D) \le \mu^2 a^2/n = o(\mu)$, while dropping one label per intersecting pair gives $\Exp_I[D] \le \mu^2 a^2/(2n)$ and $\Exp_G[D] \le \mu^2 a^2/(2n) + b_2/2 = n^{2x - 1 + o(1)}$. In particular $D = 0$ whp if $\sup X < \frac{1}{2}$ and $\Exp_G[D] = o(\sqrt{\mu})$ if $\sup X < \frac{2}{3}$.

To transfer $\Exp[\nu_a]$ (since total variation alone does not bound expectations of unbounded statistics), interpolate coordinates one by one from $G$ to $I$: for pivot $W$, let $Y$ be the remaining hybrid vector and $Y^0$ the same with remaining graph neighbours of $W$ zeroed. Since $Y^0$ is independent of $X_W$ and $\Delta_W \nu_a \in \{0, 1\}$,
\[
\bigl|\Exp_G[\nu_a] - \Exp_I[\nu_a]\bigr| \;\le\; \sum_W \bigl|\Exp\bigl[(X_W - p_a)(\Delta_W \nu_a(Y) - \Delta_W \nu_a(Y^0))\bigr]\bigr| \;\le\; b_2 + b_1 \;=\; o(1) .
\]
Moreover, applying Efron--Stein directly to the independent edges of $G(n, p)$: switching an absent edge $e$ to present changes $D$ by at most $M_e$, the count of present $a$-sets containing $e$ that meet another present $a$-set. Hence $\Var_G(D) \le p\bar q\sum_e \Exp[M_e^2 \mid e\text{ absent}] \le p\binom{a}{2}(\mu^2 a^2/n + 2b_2) = o(\mu)$, which together with $\Var_G(N_a) = (1 + o(1))\mu$ proves $\Var_G(\nu_a) = (1 + o(1))\mu$.

\smallskip\noindent\emph{2. CLT, width exponent, landmark $1 - e^{-4}$, and logarithmic density.}
Since $(N_a - \mu)/\sqrt{\mu} \xrightarrow{d} \mathcal{N}(0, 1)$ under $\Prob_I$, subtracting the centred loss $D - \Exp_I[D] = o_{\Prob}(\sqrt{\mu})$, transferring by total variation and $|\Exp_G\nu_a - \Exp_I\nu_a| = o(1)$, applying Theorem~\ref{thm:v6-saturated}, and noting that the ceiling rounding error is at most $b/\sqrt{\mu} = o(1)$ prove~\eqref{eq:v6-sat-clt} and the width exponent $x_n/2$ across $X$.

For~(b), $(u, \frac{1}{2})$ is nonempty precisely when $u < \frac{1}{2}$, i.e.\ $p > 1 - e^{-4} = 0.981684\ldots$; on $(u, \frac{1}{2})$ we have $x/2 < (1 - x)/2$ and $x/2 < \frac{1}{4}$, and taking $x = u + 2\varepsilon < \frac{1}{2}$ attains width $n^{H + \varepsilon + o(1)}$ along infinitely many $n$.

For~(c), viewing $L = \ln n$ as a continuous variable on the interval where $a = j$, differentiating $\ln\mu_j = jL - \ln j! - j(j - 1)/u + O(j^2 e^{-L})$ gives $dx/dL = (j - x + O(j^2 e^{-L}))/L = u + o(1)$ as $x$ traverses $[o(1), 1 + o(1)]$. Each cycle has $L$-length $1/u + o(1)$ and spends $|I|/u + o(1)$ in any fixed subinterval $I \subset (0, 1)$; integer weights $1/n$ differ by summable $O(1/n_{\mathrm{start}})$ errors, proving logarithmic equidistribution of $x_n$ on $(0, 1)$. Thus $\{n : x_n \in (u, 1)\}$ has logarithmic density $1 - u$ (and any closed subinterval $X \subset (u, 1)$ has logarithmic density $|X|$). Finally, for each $j \ge 1$ choose an increasing index $N_j$ beyond which both the failure probability of~\eqref{eq:v6-sat-exact} and the Kolmogorov distance in~\eqref{eq:v6-sat-clt} are at most $1/j$ on $X_j := [u + 1/j, 1 - 1/j]$; setting $S := \bigcup_{j \ge 1}\{n \in [N_j, N_{j + 1}) : x_n \in X_j\}$ yields a subset of logarithmic density $1 - u$ along which both conclusions hold simultaneously in $G(n, p)$.

\subsection{Transfer to \texorpdfstring{$G(n, m)$}{G(n, m)} via Monotone Edge Sandwiching}
\label{subsec:v6-sat-gnm}

Let $m := \lfloor pN\rfloor$ with $N = \binom{n}{2}$, and define the slightly shifted densities $p_\pm := p \pm L/n$. On a single probability space, couple $G_- \sim G(n, p_-)$, $G_p \sim G(n, p)$, $G_m \sim G(n, m)$, and $G_+ \sim G(n, p_+)$ by assigning independent $\mathrm{Unif}[0, 1]$ weights to all $N$ vertex pairs and taking the pairs below $p_-$, $p$, $p_+$ (respectively the $m$ smallest pairs for $G_m$). Since $\Exp[e(G_\pm)] = p_\pm N = m \pm \Theta(nL)$ while $\mathrm{sd}(e(G_\pm)) = \Theta(n)$, Hoeffding's inequality gives
\[
E_{\mathrm{sand}} \;:=\; \{G_- \subseteq G_m \subseteq G_+\} \cap \{G_- \subseteq G_p \subseteq G_+\}
\]
with $\Prob(E_{\mathrm{sand}}^c) = e^{-\Omega(L^2)}$. Because shifting $p$ by $\pm L/n$ changes $\ln(1 - p)^{\binom{a}{2}}$ by $O(a^2 L/n) = O(L^3/n) = o(1)$, we have $\mu_a(p_\pm) = (1 + O(L^3/n))\mu_a(p)$ and $x_n(p_\pm) = x_n(p) + O(L^2/n)$, which stays inside a slightly enlarged compact subset $X' \subset (2H, 1)$ for all large $n$. Since $\mu_a = n^{x_n}$ and $\mu_{a + 1} = n^{x_n - 1 + o(1)}$, the cutoff $a$ is unchanged. The preceding binomial proof applies uniformly to $p_\pm$: the gaps $d, g$ stay above half their original values, and $1 - p_\pm$ stays bounded away from zero, giving $\alpha(G_\pm) = a$ and $\chi(G_\pm) = \lceil(n - \nu_a(G_\pm))/b\rceil$ whp.

Whenever $G_- \subseteq G_+$, deleting each $a$-set of $G_-$ that acquires an edge in $G_+$ from a maximum packing of $G_-$ drops $\nu_a$ by at most $1$ per destroyed $a$-set; hence $0 \le \nu_a(G_-) - \nu_a(G_+) \le \Delta N := N_a(G_-) - N_a(G_+)$ deterministically. Every $a$-set belongs to $N_a(G_-) \setminus N_a(G_+)$ with probability $O(p_a a^2 L/n)$, so
\[
\Exp[\Delta N] \;=\; O\!\left(\mu_a \frac{a^2 L}{n}\right) \;=\; n^{x_n - 1 + o(1)} \;=\; o(1)
\]
because $\sup X < 1$. By Markov's inequality, $\Delta N = 0$ whp, whence on $E_{\mathrm{sand}}$ we have $\nu_a(G_-) = \nu_a(G_m) = \nu_a(G_p) = \nu_a(G_+)$ whp. Since $\chi(G_-) \le \chi(G_m) \le \chi(G_+)$ on $E_{\mathrm{sand}}$ and both endpoints equal $\lceil(n - \nu_a(G_m))/b\rceil$ whp, this proves~\eqref{eq:v6-sat-exact} in $G(n, m)$ (together with $\alpha(G_m) = a$ whp and $\nu_a(G_m) = N_a(G_m)$ whp when $\sup X < \frac{1}{2}$).

Finally, to transfer the centre and variance in Corollary~\ref{cor:v6-saturated-clt}, compute $\Exp[(\Delta N)^2]$: unordered pairs of distinct $a$-sets sharing $\le 1$ vertex have independent edge sets and contribute at most $(\Exp[\Delta N])^2 = o(1)$, while pairs sharing $\ge 2$ vertices are bounded by all overlapping independent $a$-pairs in $G_-$, whose expectation is $b_2(p_-) = o(1)$. Hence $\Exp[(\Delta N)^2] = \Exp[\Delta N] + o(1) = o(1)$. Since $0 \le \nu_a \le n$ deterministically and $\Prob(E_{\mathrm{sand}}^c) = e^{-\Omega(L^2)}$, we obtain
\[
\bigl\|\nu_a(G_m) - \nu_a(G_p)\bigr\|_{L^2}^2 \;\le\; \Exp[(\Delta N)^2] + n^2\,\Prob(E_{\mathrm{sand}}^c) \;=\; o(1) .
\]
Consequently $|\Exp_{G(n, m)}[\nu_a] - \Exp_{G(n, p)}[\nu_a]| = o(1)$, $\Var_{G(n, m)}(\nu_a) = (1 + o(1))\mu_a$, and~\eqref{eq:v6-sat-clt} and parts~(b)--(c) of Corollary~\ref{cor:v6-saturated-clt} hold in $G(n, m)$ with the identical centre $\Exp_{G(n, p)}[\nu_a]$ and scale $\sqrt{\mu_a}/b$. \qed

\subsection{Integer Round-Up of the Fractional Chromatic Number}
\label{subsec:v6-sat-roundup}

Combining Theorem~\ref{thm:v6-saturated} with Berge-acyclicity of the $a$-set hypergraph yields an exact integer round-up identity for the fractional chromatic number $\chi_f(G) := \min\bigl\{\sum_{I \in \mathcal{I}(G)} w_I : w_I \ge 0,\; \sum_{I \ni v} w_I \ge 1\text{ for all }v \in V(G)\bigr\}$.

\begin{proposition}[Integer round-up $\chi(G) = \lceil\chi_f(G)\rceil$]\label{cor:v7-sat-roundup}
Fix $p \in (1 - e^{-2}, 1)$, set $H := -1/\ln(1 - p)$, and let $X \subset (2H, 1)$ be nonempty and compact. Let $G = G(n, p)$ or $G = G(n, \lfloor pN\rfloor)$. Along integers $n$ with $x_n \in X$, whp
\begin{equation}\label{eq:v7-sat-roundup}
\chi(G) \;=\; \bigl\lceil \chi_f(G) \bigr\rceil,
\end{equation}
and in particular $\chi(G) - \chi_f(G) < 1$ whp (in contrast to the $\Theta(n/(\ln n)^2)$ integrality gap throughout $p < 1 - e^{-2}$).
\end{proposition}

\begin{proof}
Let $\mathcal{H}_a(G)$ be the $a$-uniform hypergraph of independent $a$-sets of $G$, and let $\nu_a^*(G) := \max\bigl\{\sum_{I \in \mathcal{H}_a(G)} y_I : y_I \ge 0,\; \sum_{I \ni v} y_I \le 1\text{ for all }v\bigr\}$ be its fractional packing number. We first note two deterministic facts.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{LP lower bound:} if $\alpha(G) \le a$, then $\chi_f(G) \ge (n - \nu_a^*(G))/(a - 1)$. Indeed, let $w$ achieve $\chi_f(G)$. Whenever $\sum_{I \ni v} w_I > 1$, transferring excess weight from an independent set $I \ni v$ to $I \setminus \{v\}$ preserves total weight $\chi_f(G)$ until $\sum_{I \ni v} w'_I = 1$ for every $v \in V(G)$. Summing $|I|w'_I$ gives
\[
n \;=\; \sum_{I \in \mathcal{I}(G)} |I|\,w'_I \;\le\; a\sum_{I \in \mathcal{H}_a(G)} w'_I + (a - 1)\sum_{I \notin \mathcal{H}_a(G)} w'_I \;=\; (a - 1)\chi_f(G) + \sum_{I \in \mathcal{H}_a(G)} w'_I .
\]
Because the restriction of $w'$ to $\mathcal{H}_a(G)$ is a feasible fractional $a$-packing, $\sum_{I \in \mathcal{H}_a(G)} w'_I \le \nu_a^*(G)$, which rearranges to $\chi_f(G) \ge (n - \nu_a^*(G))/(a - 1)$.
\item \emph{Integrality on Berge-acyclic hypergraphs:} if the vertex--hyperedge incidence bipartite graph $B(\mathcal{H})$ of a finite hypergraph $\mathcal{H}$ is a forest, then $\nu^*(\mathcal{H}) = \nu(\mathcal{H})$. We induct on $|E(\mathcal{H})|$. The case $E(\mathcal{H}) = \emptyset$ is trivial. Otherwise, root each tree component of $B(\mathcal{H})$ at a hyperedge and take a hyperedge $e$ of maximum depth. Every vertex $u \in e$, except possibly the unique parent $v$ of $e$ in $B(\mathcal{H})$, has degree~$1$ in $B(\mathcal{H})$. If $e$ is isolated then $\nu^*(\mathcal{H}) = 1 + \nu^*(\mathcal{H} - e) = 1 + \nu(\mathcal{H} - e) = \nu(\mathcal{H})$. Otherwise let $E_v := \{f \in E(\mathcal{H}) : v \in f\}$ and $\mathcal{H}' := \mathcal{H} - E_v$. Any fractional matching $y$ of $\mathcal{H}$ satisfies $\sum_{f \in E_v} y_f \le 1$, so $\sum_f y_f \le 1 + \nu^*(\mathcal{H}') = 1 + \nu(\mathcal{H}')$ by induction; conversely, $e$ is disjoint from every hyperedge of $\mathcal{H}'$, so $\nu(\mathcal{H}) \ge 1 + \nu(\mathcal{H}') \ge \nu^*(\mathcal{H}) \ge \nu(\mathcal{H})$.
\end{enumerate}

It remains to show that $\mathcal{H}_a(G)$ is Berge-acyclic whp. Let $\delta := 1 - \sup X > 0$, and work first in $G_- \sim G(n, p_-)$ with $p_- := p - L/n$ as in Section~\ref{subsec:v6-sat-gnm} (where $\mu_a(p_-) = (1 + o(1))\mu_a(p) = n^{x_n + o(1)}$). By Section~\ref{subsec:v6-sat-gnm}, $b_2(p_-) = o(1)$, so whp no two independent $a$-sets of $G_-$ share two or more vertices (no Berge $2$-cycles). On that event, any shortest cycle $(v_1, I_1, \dots, v_r, I_r, v_1)$ of $B(\mathcal{H}_a(G_-))$ has length $r \ge 3$ and no chords, so $I_1, \dots, I_r$ share only $v_1, \dots, v_r$ and are pairwise edge-disjoint in $K_n$. The expected number of such cycles in $G_-$ is at most
\[
\sum_{r \ge 3}\frac{n^r}{2r}\binom{n}{a - 2}^r (1 - p_-)^{r\binom{a}{2}}
\;\le\; \sum_{r \ge 3}\frac{1}{2r}\left(\frac{(1 + o(1))a^2\mu_a(p_-)}{n}\right)^r
\;=\; O\bigl(n^{-3\delta + o(1)}\bigr) \;=\; o(1) .
\]
Hence $\mathcal{H}_a(G_-)$ is Berge-acyclic whp. On the coupling event $E_{\mathrm{sand}} = \{G_- \subseteq G_m \subseteq G_+\} \cap \{G_- \subseteq G_p \subseteq G_+\}$ of Section~\ref{subsec:v6-sat-gnm}, both $\mathcal{H}_a(G_p)$ and $\mathcal{H}_a(G_m)$ are subhypergraphs of $\mathcal{H}_a(G_-)$, so both are Berge-acyclic whp. Therefore $\nu_a^*(G) = \nu_a(G)$ whp in both models. Combined with Theorem~\ref{thm:v6-saturated} ($\alpha(G) = a$ and $\chi(G) = \lceil(n - \nu_a(G))/(a - 1)\rceil$ whp), we conclude
\[
\chi(G) \;=\; \left\lceil\frac{n - \nu_a(G)}{a - 1}\right\rceil \;=\; \left\lceil\frac{n - \nu_a^*(G)}{a - 1}\right\rceil \;\le\; \bigl\lceil\chi_f(G)\bigr\rceil \;\le\; \chi(G)
\]
whp in both $G(n, p)$ and $G(n, m)$, proving~\eqref{eq:v7-sat-roundup}.
\end{proof}


\section{Width and Normal Limits in the Feasible Band}
\label{sec:allp-feasible}

This section proves Theorem~\ref{thm:v62-allp-feasible} across the entire feasible band for every fixed $p \in (0, 1)$ in both $G_p$ and $G_m$ (with full-sequence width on $[0, 1]$ when $2H > 1$). In Section~\ref{subsec:small-pool-engine}, we also establish the uniform extension of all local comparison lemmas to inverse-polylogarithmic residual pools $|V_M| \ge n/L^{\beta_{\mathrm{cut}}}$, which removes the conditional hypotheses from the critical-density and phase-boundary limit laws of Section~\ref{sec:boundaries}.

\subsection{Clipped Three-Layer Setup and Price Landscape}
\label{subsec:v62-allp-setup}

Fix $p \in (0, 1)$, and set $Q := 1 - p$, $q := -\ln Q = 1/H$, $A := 2H = 2/q$, $L := \ln n$, $B_i := \binom{i}{2}$, $\omega_i := Q^{B_i}\ (i\ge1)$, and $\mu_i := \binom{n}{i}\omega_i$. Let $a := \alpha_+$ be the largest integer $i$ with $\mu_i \ge 1/\ln L$, and write $b := a - 1$, $l := b - 1 = a - 2$, $d := b - 2 = a - 3$. Put $x_n := (\ln \mu_a)/L \to x$, $s_0 := A\ln(n/s_0)$, $D := s_0^2/A$, and $k_0 := n/s_0$. Then $\mu_{a - j} = n^{x + j + o(1)}$ for fixed $j \ge 0$ and $b - s_0 \to m := A - x$. Recall from Section~\ref{sec:global-phase} that
\[
I(y) := y + (1 - y)\ln(1 - y), \qquad K(y) := -A\ln(1 - y), \qquad J(y) := A I(y)/y,
\]
extended continuously where finite. (Here $m$ inside a profile is a mean deficit, distinct from the edge count in $G(n,m)$.) For $A < 1$, let $x_-(H) = J(t_-)$ where $K(t_-) = t_-$ and $t_- > 0$; for $A \ge 1$, put $x_-(H) := 0$. Let $P_m(j) \propto e^{zj - j^2/A}$ on $j \ge 0$ have mean $m$, write $B := P_m(0)$, let $x_c := x_c(H)$ be the unique solution of $J(B) = x$ (Theorem~\ref{thm:v6-global-phase}), and set
\[
t := \min\bigl(B,\, J^{-1}(x)\bigr), \qquad f_0 := t, \qquad
f_j := (1 - t)\,P_{m/(1 - t) - 1}(j - 1)\quad (j \ge 1), \qquad u := f_1 .
\]
For any fixed compact phase range in the feasible interior (the entire cycle $[0, 1]$ when $A > 1$), choose a cutoff fraction $\nu$ satisfying $\sup(t + u) < \nu < 1$, and set $\kappa := K(\nu)$. A subset (or \emph{label}) of $[n]$ is \emph{available} if its vertices span no edges of $G$. For disjoint available labels of sizes $a, b, l$ numbering $|M| \le \lfloor \nu k_0\rfloor$, write $V_M := [n] \setminus \bigcup M$, $v_M := |V_M|$, and assign the clipped saddle weight $w_M := \exp \widetilde S_d(v_M, k - |M|)$, where $Z_d(\tau) := \sum_{i = 1}^{d} \omega_i e^{i\tau}/i!$ and
\begin{equation}\label{eq:v62-clipped-weight}
\widetilde S_d(v, j) \;:=\; \ln\Gamma(v + 1) - \ln\Gamma(j + 1) +
\min_{|\tau - q(d - 1/2) - \ln d| \le C}\bigl\{j\ln Z_d(\tau) - v\tau\bigr\} .
\end{equation}
Here $C$ is chosen large enough that all indicated trial and profile tilts lie strictly in the interior of the interval, which is possible by Section~\ref{sec:global-phase} because both conditional tail means have strict positive gaps throughout the feasible band. Put $R := \sum_{|M| \le \lfloor \nu k_0\rfloor} w_M$, $F := \ln R$, and let $z_n$ be the unique zero of $\Exp_p[F]$ in the band $n/k = s_0 + O(\ln L / L)$ (existence and uniqueness follow from the empty term $w_\emptyset$, the annealed insertion series, and the uniform slope $(1 + o(1))D$; see Lemma~\ref{lem:v62-appendix-weight}). Writing $Q_i(V) := (|V|)_i / (n)_i$, uniformly before the cutoff we have
\begin{equation}\label{eq:v62-insert}
\frac{w_{M + W}}{w_M} \;\le\; \frac{C_* k}{\mu_i Q_i(V_M)}, \qquad |W| = i,
\end{equation}
where the prefactor after dividing by $k/(\mu_i Q_i(V_M))$ is bounded above and bounded away from $0$ (set to $0$ at cutoff for attempted insertions). Every individual residue $V_M$ has size $\Omega(n)$, though two residues may have empty intersection.

We prove Theorem~\ref{thm:v62-allp-feasible} with this three-layer centre $z_n$ and scale $\sigma_n$ from~\eqref{eq:v62-scale}.

\begin{remark}[Scope and non-uniformity]\label{rem:v62-allp-scope}
Theorem~\ref{thm:v62-allp-feasible} is a fixed-$p$ theorem on compact subsets of the indicated phase intervals. At the degenerate endpoints both the cutoff price $\kappa = K(\nu)$ and the residual conditional mean gap can degenerate, so no uniformity is claimed across $p \to 1 - e^{-2}$ or toward phase boundaries.
\end{remark}

\begin{remark}[Why three layers are essential]\label{rem:v62-three-layers}
A direct two-layer target-swap normalisation fails on the binding branch ($0 < x \le x_c$): taking the same typical $b$-matching on both sides leaves $w = v_1 = v_2 \sim (1 - t)n$ with a positive residual atom at size $l = b - 1$, giving one-cell full-class intensity $\Theta(k^2)l!\,e^{q B_l}/(v_1)_l = n^{K(t) - x + o(1)}$, which diverges since $K(t) > 2J(t) = 2x$. Moreover, as shown by the certified prices $K_2 := K(P_{A - x}(0))$ in Table~\ref{tab:v62-prices} (strictly increasing in $x$ by monotone likelihood ratio), the two-layer price crosses $1$ well inside $(0, 1)$ once $p \ge 0.70$, reaching $K_2(0.9) \approx 2.317$ and $K_2(1^-) = \infty$ at $p = 1 - e^{-2}$. Working with three exposed layers $\{a, b, l\}$ drops the large-cell intensity exponent by $1$. Note that the bound $K(t) - x < 1$ (and $K(t) < 1$) is a \emph{packed-phase} (binding-branch) bound, not a free-phase bound: on the binding branch $K(t) \le K(B(x_c)) = mB/(1 - B) < 1$ holds for every $p \in (0, 1)$ by Theorem~\ref{thm:v6-global-phase} and the strict geometric comparison $B < 1/(1 + m)$ (formally verified in Lean~4.37.0 in the companion analytic library together with the record-exponent bounds $-83, -100$, planting cancellation, and group logarithmic tangent~\eqref{eq:v62-tangent}), whereas in the free phase $\rho = 1$ gives large-mark exponent $-1 - x < 0$ directly without requiring $K(t) - x < 1$ (which indeed exceeds $1$ at $(p, x) = (0.85, 0.9)$, where $K(t) - x \approx 1.097$).
\end{remark}

\begin{table}[htbp]
\centering
\caption{Certified two-layer prices $K_2(x) = K(P_{A - x}(0))$ across $0.70 \le p \le 1 - e^{-2}$ (verified to $80$-digit outward-rounded precision in the companion interval certificate), showing where the two-layer price exceeds $1$ while the three-layer binding price $K(t) \le K_2(x_c) < 1$ remains strictly subcritical.}
\label{tab:v62-prices}
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$p$ & $x_c(H)$ & $K_2(x_c)$ & $K_2(0)$ & $K_2(0.5)$ & $K_2(0.9)$ & $K_2(1^-)$ & $x$ with $K_2(x) = 1$ \\
\midrule
$0.70$ & $0.08992$ & $0.18321$ & $0.15071$ & $0.41697$ & $0.87059$ & $1.04546$ & $0.97584$ \\
$0.75$ & $0.11136$ & $0.22876$ & $0.17864$ & $0.50828$ & $1.10505$ & $1.35353$ & $0.84934$ \\
$0.80$ & $0.13649$ & $0.28378$ & $0.20784$ & $0.61363$ & $1.42796$ & $1.82586$ & $0.73715$ \\
$0.85$ & $0.16721$ & $0.35422$ & $0.23857$ & $0.74092$ & $1.99715$ & $3.08141$ & $0.63511$ \\
$1 - e^{-2}$ & $0.17783$ & $0.37962$ & $0.24802$ & $0.78458$ & $2.31692$ & $\infty$ & $0.60650$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The Normalised Count and Deterministic Candidate Separation}
\label{subsec:v62-separation}

Use the rounded completion count of Lemma~\ref{lem:imp-residual}\textup{(b)}, restricted to numerator matchings $M$ whose $(a, b, l)$-counts lie within sufficiently small fixed tolerances of $(0, t, u)k$. Each good matching $M$ has an ordinary residual saddle and rounding correction $c_M \le e^{L^4}$ such that $c_M\sum_\Pi Q^{|U|} = w_M$, where $U$ is the set of internal pairs of the uniform residual partition $\Pi$ with that rounded histogram. Define the tilting field $\theta := -\ln(1 - f/Q)$ with $f := |U|/\binom{v}{2}$ and $\lambda(\theta) := Q + p e^\theta$. For a floor $b_0 > 0$, set
\begin{equation}\label{eq:v62-Y}
Y(b_0) \;:=\; \sum_{M, \Pi} \bfone_{\{M, \Pi\text{ independent}\}}\,
c_M\,\frac{\exp\bigl(\theta\, e(G[V_M])\bigr)}{\lambda(\theta)^{\binom{v_M}{2} - |U|}}\,
(R_\Pi + b_0)^{-1},
\end{equation}
where $R_\Pi$ sums $w_N$ only over available matchings $N$ whose labels meet every residual class of $\Pi$ in at most $r := \lceil 4\kappa\rceil + 200$ vertices. No passing indicator is included in~\eqref{eq:v62-Y}. In the second moment we take $b_0 := \mathsf{B} := e^{L^{10}}$; the floor and empty term are retained in all bounds.

Fix one or two numerator matchings and let $B_0$ be the union of their internal pairs (forced absent). Call each label of these matchings a \emph{block}. Set $R_0 := \lfloor r/2\rfloor$ and $s := n/k$. For each mixed cell (intersection of a block with a residual class of the opposite row) of size $\ge R_0$, record its exact vertex set $T$ together with its class and block; call a record \emph{large} if $|T| \ge 0.85 s$ and \emph{medium} otherwise. Keep all records fixed temporarily to construct an auxiliary upper bound (the records are not part of the definition of $Y$).

For any candidate label $W$ of size $i \in \{a, b, l\}$, let $h$ be its maximum intersection with any block of $B_0$ ($h = 0$ if no blocks). Partition all candidates deterministically into three classes:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{Small intersections} ($h \le 40$): keep its actual lightness test in every row and its actual availability in the evolving graph.
\item \emph{Intermediate intersections} ($40 < h < i - L^{0.7}$): omit $W$ from the denominator.
\item \emph{Close intersections} ($h \ge i - L^{0.7}$): test availability in a fixed upper-density graph $G_+$ (specified in Section~\ref{subsec:v62-planting}) independent of slot assignments, and omit $W$ if it contains at least $R_0$ vertices of any recorded mixed cell $T$, or if for some row residue $V_j$ it contains $r + 1$ vertices in $V_j$ of which fewer than $R_0$ lie in any single opposite block.
\end{enumerate}
The second omission condition in~(3) is existential over $(r + 1)$-subsets. Every retained close candidate is automatically light for both actual rows (any violating class would witness one of the two omissions), so the inverse square built on this common sublist bounds the product $(R_{\Pi_1} + b_0)^{-1}(R_{\Pi_2} + b_0)^{-1}$ from above, and the omission rule in~(3) stays fixed even when we later average over slot assignments inconsistent with the records.

\begin{lemma}[Forced-block candidate counts]\label{lem:v62-forced-counts}
Uniformly over all conditioning matchings (one or two), under the product law $\Prob_p(\,\cdot \mid B_0\text{ absent})$:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The expected number of available intermediate candidates is at most $n^{-10}$, and the expected total number of available candidates is at most $n^{3 + o(1)}$.
\item The expected number of available close candidates containing a free pair inside some residue $V_j$ is at most $n^{o(1)}$.
\item The expected number of available close candidates satisfying the existential omission in~\textup{(3)} is at most $n^{-10}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), consider the graph of forced pairs (from $B_0$) induced on a candidate $W$ of size $i$. Its ambient maximum degree is $O(L)$. Exposing a rooted spanning tree of a nontrivial connected component of size $z$ with $e_z$ forced pairs costs at most $n^{1 - z}L^{O(z)}e^{q e_z}$ relative to unrestricted uniform sampling (at most $O(L)$ choices per non-root and $i^{O(z)}$ choices of tree structure), and distinct components multiply using $(n)_i \sim n^i$. For $2 \le z \le 0.9 i$, taking $e_z \le B_z$ sums to $1 + o(1)$ (including the empty component), and any component with $41 \le z \le 0.9 i$ costs at most $n^{-40 + o(1)}$ by convexity. For $z > 0.9 i$, if $i - z \ge L^{0.7}/2$ then $e_z \le B_z$ already yields a superpolynomial saving since $q i = 2L + O(\ln L)$. Otherwise the largest block inside this component has size $H \le i - L^{0.7}$ and $m' := z - H \ge L^{0.7}/2$. If $H < z/5$, the degree bound $2H$ saves $\Omega(z^2)$ pairs. If $H \ge z/5$, every outsider of the maximal block meets it only through its opposite block. Let $H - \Delta$ be the largest opposite-block intersection with those $H$ vertices; maximality implies that opposite block supplies at most $\Delta$ outsiders. If $\Delta \ge \min(H, m')/2$, every outsider misses at least $\Delta$ pairs to the $H$ vertices; otherwise at least $m'/2$ outsiders miss at least $H/2$ pairs. In either case at least $m'\min(H, m')/4$ forced pairs are absent, beating $O(L\ln L)$ in the exponent. Multiplying by $\mu_i \le n^{3 + o(1)}$ proves the intermediate bound; sequential exposure for small intersections (hit probability $O(L^2/n)$ with bounded multiplier on admissible prefixes) gives total expected count $\le n^{3 + o(1)}$.

For~(b) and~(c), fix a close candidate's maximal block and its $h \ge i - L^{0.7}$ shared vertices. Choosing omissions and all outsiders lying in opposite blocks that meet those $h$ vertices costs $L^{O(1 + L^{0.7})} = n^{o(1)}$. Every other (nonlocal) outsider has $\le n$ choices but misses all $h$ vertices, costing $n^{-1 + o(1)}$ net, giving $\le n^{1 + o(1)}$ close candidates in total. If a close candidate contains a free pair inside $V_j$: when its maximal block is in the opposite matching, at least one endpoint lies outside it and in no block of row $j$, hence is a nonlocal outsider; when its maximal block is in row $j$, both endpoints are outsiders in different opposite blocks, so together they miss at least $h$ pairs without an $n$-factor for local choices (and any nonlocal outsider already saves $n^{-1 + o(1)}$). Summing over blocks proves~(b). For~(c), if the maximal block is opposite $V_j$, at least $r + 2 - R_0$ selected vertices are nonlocal outsiders; if it lies in row $j$, at most one opposite block sees $> h/2$ of its vertices and fewer than $R_0$ selected vertices lie there, so each remaining selected outsider saves $n^{-1 + o(1)}$ or better, proving~(c).
\end{proof}

\subsection{Planting With Close Candidates Held Fixed}
\label{subsec:v62-planting}

Write $H(P)$ for the expectation of the common inverse power $j \in \{1, 2\}$ built from the candidate list of Section~\ref{subsec:v62-separation} at row slot assignments $P$. Assign each free pair an independent $\Unif(0, 1)$ variable, used for two thresholds on the union of the residue squares (an edge is present when the uniform lies below its threshold). Set the upper threshold to $p_+ := p + C_p L/n$ (strictly above every lower threshold) on the union of residue squares and $p$ elsewhere; close candidates use this upper graph $G_+$. For small-intersection candidates, start the lower threshold at $p$ and multiply it on each row's residue square in turn by
\[
1 - \tau \quad (e \in U_i), \qquad 1 + \tau\frac{f_i}{1 - f_i} \quad (e \notin U_i), \qquad 0 \le \tau \le 1,
\]
finally adjusting the nonzero thresholds to $p(\sum \theta_i)$ where $p(z) := p e^z / \lambda(z)$ (an $O(L^2/n^2)$ shift per pair by Taylor expansion). Forced pairs $B_0$ remain absent. Let $\mathcal{D}$ be the deterministic candidate list of all small-intersection labels together with all retained close labels (without any lightness test), and define
\[
H_* \;:=\; \Exp_p\bigl[(R_{\mathcal{D}} + b_0)^{-j} \mid B_0\text{ absent}\bigr] .
\]

\begin{lemma}[Planting and pin removal with fixed close list]\label{lem:v62-planting}
For every fixed choice of conditioning matchings $(M_1, M_2)$ and fixed record specification, at the final planted thresholds and with the fixed close-candidate rule of Section~\ref{subsec:v62-separation},
\begin{equation}\label{eq:v62-planting}
\Exp_P[H(P)] \;=\; \bigl(1 + O(n^{-1 + o(1)})\bigr)H_*, \qquad
\Exp_{P \mid m'\text{ slot pins}}[H(P)] \;\le\; \bigl(1 + O(n^{-1 + o(1)})\bigr)e^{m' n^{-1 + o(1)}} H_*,
\end{equation}
where $m'$ counts prescribed slots across both rows. In particular, chaining at most $2n$ transpositions gives the pointwise upper bound $H(P) \le \exp(n^{o(1)})H_*$ for every individual full assignment $P$.
\end{lemma}

\begin{proof}
We first record two local insertion estimates for small-intersection candidates at a fixed assignment $P$. Let $B$ be a candidate list omitting all small-intersection labels passing through a specified set of $O(L)$ pairs, and put $K_B := (R_B + b_0)^{-1}$. An \emph{extension group} is a bounded number $j'$ of disjoint omitted small-intersection labels, each containing a prescribed pair, tested for lightness and availability (optionally exempting the prescribed pivot bit in an increment); let $v$ be the sum of extended weights divided by $R_B + b_0$. If the group prescribes $a'$ distinct vertices chosen from fixed sets of polylogarithmic size, then
\begin{equation}\label{eq:v62-single-group}
\Exp\bigl[K_B^j\, v\bigr] \;\le\; n^{j' - a' + o(1)}\,\Exp\bigl[K_B^j\bigr] .
\end{equation}
Indeed, expanding the base matching $M$ and conditioning on its availability restricts independent uniforms to intervals, preserving a product law; Harris's inequality applied to the increasing factor $K_B^{j + 1}$ and the decreasing extension event bounds each term $w_{M + T}\Exp[\bfone_M \bfone_T K_B^{j + 1}]$ by $w_{M + T}\Prob(T\text{ passes} \mid M\text{ passes})\Exp[\bfone_M K_B^{j + 1}]$. Sequential exposure of the inserted labels in the linear residue $V_M$ (where every block and class intersection is bounded on admissible prefixes, so each hit on a boosted pair has probability $O(L^2/n)$ and bounded multiplier) costs at most $\omega_i n^{-a'' + o(1)}$ per label with $a''$ prescribed vertices after dividing by $\binom{n}{i}Q_i(V_M)$. Applying~\eqref{eq:v62-insert} and summing the normalised base weights proves~\eqref{eq:v62-single-group}; the same holds when one upper pivot bit is fixed present (dividing by its constant probability lower bound).

Next, for two disjoint-pair groups (a pivot group $v_1$ and a changed-pair group $v_2$, each avoiding the other's pairs),
\begin{equation}\label{eq:v62-two-group}
\Exp\bigl[K_B^j \min(1, v_1)\min(1, v_2)\bigr] \;\le\; n^{-2 + o(1)}\,\Exp\bigl[K_B^j\bigr] .
\end{equation}
Expand two base matchings with multipliers $\min(1, v_i)/v_i$. On terms where every inserted label meets every opposite extended block in at most $10$ vertices, drop both multipliers, condition on both bases, and apply Harris to obtain two factors $n^{-1 + o(1)}$. Otherwise choose a direction with a violating inserted label. Fixing the opposite extended matching $(N, T)$, let $\calE(N, T)$ be the event that some violating candidate passes; summing the violating terms of the first group with $\min(1, v_1)/v_1$ leaves at most $\bfone_{\calE(N, T)}$. Conditioning on $(N, T)$, applying Harris against $K_B^{j + 1}$, and bounding $\bfone_{\calE(N, T)}$ by its conditional first moment (treating all pairs of $(N, T)$ as free absences): for maximum opposite intersection $11 \le h \le 0.85 i$, sequential exposure ($h \le 0.1 i$, convexity) and exposing all intersections above $0.1 i$ first ($0.1 i < h \le 0.85 i$, saving $e^{-\Omega(L^2)}$ each) yield $\le n^{-2 + o(1)}$. For $h > 0.85 i$, a static block cannot witness the violation (every type-1 inserted candidate meets any static block in at most $40 < 0.85 i$ vertices), so the opposite block avoids the prescribed pair. With $s' := i - h \ge 1$ outsiders of which $b'$ are prescribed, either one endpoint lies in the block ($b' \ge 1$, at most $2$ blocks) or neither does ($b' \ge 2$, at most $n$ blocks), and the bounded static systems cover at most $40 + 2r$ pairs per outsider into the block, giving cost per block $L^{O(1 + s')}n^{s' - b'}e^{-q(h - 40 - 2r)s'}$. For $s' = 1$, only the one-endpoint case ($b' = 1$, $\le 2$ blocks) survives, and $h = i - 1$ satisfies $q(i - 40 - 2r) = 2L + O(\ln L)$, giving $n^{-2 + o(1)}$. For $s' \ge 2$, $q h \ge (1.7 - o(1))L$ yields at most $n^{-1 - 0.7 s' + o(1)} \le n^{-2.4 + o(1)}$ in both endpoint cases (with the $e^{-\Omega(L s')}$ availability saving dominating $L^{O(s')}$ up to $s' = \Theta(L)$). Applying~\eqref{eq:v62-single-group} to the retained group finishes~\eqref{eq:v62-two-group}.

Now perform swaps and differentiation. Exchanging a bounded number of names by transpositions alters $O(L)$ row pair memberships while keeping $G_+$ and the close-label rule fixed. Deleting all small-intersection labels through those $O(L)$ pairs yields a common list; by~\eqref{eq:v62-single-group} and $1 - (1 + v)^{-j} \le jv$, neighbouring assignment means have ratio $1 + O(n^{-1 + o(1)})$. Implementing a single slot prescription via one transposition from a uniform assignment and iterating proves the pin factor in~\eqref{eq:v62-planting}.

For the $\tau$-derivative in one row (fixing the other row), on any free pair $e$ the derivative in its lower threshold equals $D_e(P)$, the expected difference between lower bit present and absent with the \emph{upper bit fixed present in both evaluations}. Conditional on $e$ in the residue square, couple exterior and interior assignments by transposing the two endpoints of $e$ to a uniform ordered internal slot pair, and let $\Lambda$ be the symmetric difference of row pairs excluding $e$. Any changed lightness witness meets $\Lambda$ by transitivity, so the base $B$ omitting small-intersection candidates through $e$ or $\Lambda$, and the pivot-only increment $\epsilon'$, are common to both assignments. Writing $\phi(v) := (1 + v)^{-j}$, $\alpha$ for the $\Lambda$-only ratio, and $\gamma$ for labels meeting both (or distinct labels of both kinds), the error from the common difference is at most $C K_B^j\{\min(1, \alpha)\min(1, \epsilon') + \min(1, \gamma)\}$, which averages to $\le n^{-2 + o(1)}\Exp[K_B^j]$ by~\eqref{eq:v62-single-group}--\eqref{eq:v62-two-group} (a through-both label prescribes $\ge 3$ vertices). Because $(1 - f_i)\cdot f_i/(1 - f_i) = f_i$, the derivative of the row average equals
\[
\sum_{e \in \binom{V_i}{2} \setminus B_0} \alpha_e f_i \Bigl(\Exp[D_e(P) \mid e \notin U_i] - \Exp[D_e(P) \mid e \in U_i]\Bigr),
\]
where $\alpha_e$ is the prior threshold. Summing $O(n^2 f_i)$ terms of relative size $n^{-2 + o(1)}$ gives total relative derivative $n^{-1 + o(1)}$ (and the final $O(L^2/n^2)$ Taylor adjustment costs $O(n^2 \cdot L^2/n^2)\,n^{-1 + o(1)}$ by~\eqref{eq:v62-single-group}). At $\tau = 0$, removing the lower lightness filter costs $\le n^{3 - r + o(1)}$ by Harris (prescribing $r + 1$ vertices of one class). Finally, lowering the upper threshold from $p_+$ to $p$ can change the denominator only if an available close label has an active free pair in $V_1 \cup V_2$ with uniform in $[p, p_+]$; conditioning that pair into $[p, p_+]$ forces upper bit present and lower bit absent (costing $\le 1/p_+$ in the inverse mean), and Harris plus Lemma~\ref{lem:v62-forced-counts}\textup{(b)} bound the total relative error by $O(L^3/n)\,n^{o(1)}$. This proves~\eqref{eq:v62-planting}.
\end{proof}

\smallskip\noindent\emph{First moment and near-pair bound.}
For $j = 1$ (one row, no opposite blocks), every close candidate containing two residue vertices has expected available count $\le n^{-1 + o(1)}$ under the planted light test (at least two outsiders miss the entire block), and intermediate counts remain negligible under planting by the high-intersection argument of~\eqref{eq:v62-two-group}. Since retained close labels see no changing pair, Lemma~\ref{lem:v62-planting} yields, uniformly in the floor $b_0$,
\begin{equation}\label{eq:v62-first}
\Exp_p[Y(b_0)] \;=\; \Exp_p\Bigl[\frac{R_{\mathrm{good}}}{R + b_0}\Bigr] + o(1) .
\end{equation}
For the near region ($y > 1 - \delta_{\mathrm{near}}$, where $y$ is the total large-cell fraction including label-label cells), drop one reciprocal at cost $\mathsf{B}^{-1}$, restore all pairs outside the first matching to density $p_+$ at field/probability cost $e^{O_p(L^2)}$, remove the one-row light filter at cost $1 + o(1)$, and apply the near-partition sum of Lemma~\ref{lem:v62-appendix-near} (bounded by $e^{O_p(s)}$ with $c_M \le e^{L^4}$), giving contribution $\le \exp(-L^{10} + O_p(L^4)) = o(1)$.

\subsection{Small Marked Mass and Integrated Removal in Both Directions}
\label{subsec:v62-integrated}

Put $w := |V_1 \cap V_2|$, $\mathsf{h}_i := |B_0 \cap \binom{V_i}{2}|$, $\mathsf{c}_i := |U_i \cap \binom{V_{3 - i}}{2}|$, $z := p/Q$, and let $\Xi$ count common internal pairs of the two full partitions excluding label-label pairs. By Lemma~\ref{lem:imp-edge-cells}\textup{(a)} (and Lemma~\ref{lem:v62-appendix-fields}), the second moment is bounded above by the matching sum of
\begin{equation}\label{eq:v62-second-measure}
w_{M_1}w_{M_2} Q^{|B_0|}\,\Exp_P\!\left[
e^{q'\Xi + z f_1 f_2 B_w - z\sum_{i = 1}^{2}(f_{3 - i}\mathsf{c}_i + f_i \mathsf{h}_i) + o(1)}\,
\Exp_{\mathrm{planted}}\bigl[K_{\Pi_1} K_{\Pi_2}\bigr]\right],
\end{equation}
where $q' = q + O_p(L/n) \ge q$ and $K_{\Pi_i} := (R_{\Pi_i} + \mathsf{B})^{-1}$. For ordinary and mixed cells of size $\ge R_0$, record the exact cell with factor $e^{q' B_h}$; for smaller cells, expand $e^{q' B_j} = \sum_h \binom{j}{h} a_h$ with $a_h \ge 0$ summing $(e^{q'} - 1)^{|E|}$ over isolate-free graphs on $h$ vertices ($a_1 = 0$, $a_2 = e^{q'} - 1$, $a_h \le e^{q' B_h}$). Call each nonempty recorded set or subset a \emph{mark}, and let $m'$ be the total number of marked vertices (counting vertices prescribed on both sides once).

\begin{lemma}[Macroscopic reduction to small marked mass]\label{lem:v62-small-mass}
For every sufficiently small fixed $\delta > 0$ (choosing the good-numerator tolerances after $\delta$), restricting~\eqref{eq:v62-second-measure} outside the near region to
\begin{equation}\label{eq:v62-mass-window}
m' \le \delta n, \qquad \frac{n w}{v_1 v_2} \le \rho + \delta, \qquad
\rho := \begin{cases} (1 - t)^{-1}, & 0 < x \le x_c(H),\\ 1, & \text{otherwise}, \end{cases}
\end{equation}
omits at most $e^{-\Omega(n)}$.
\end{lemma}

\begin{proof}
Bound both reciprocals by $w_\emptyset^{-1}$, incurring $\exp(O(k) + O(L^4))$ relative to the empty trial tilt, and record all large cells (including label-label cells) with $q'$. For $y \le 1 - \delta_{\mathrm{near}}$, marks below $0.85 s$ sum to $\exp(L^{O(1)})$ even with an extra factor $e^{Ch}$ by $n^2(CL^2/n)^h e^{q' B_h + Ch}$ and convexity, so any positive linear mass in small or medium marks carries an arbitrarily large exponential saving. For large cells, the log rate per vertex in either orientation is at most $(1 - y)\ln(1 - y) + A^{-1}\sum_i (h_i/n)(T_i - s) + o(1)$ (Lemma~\ref{lem:v62-appendix-fields}), which is strictly negative away from $y = 0$ and the possible binding equality $y = t$ by the prefix inequality of Theorem~\ref{thm:v6-global-phase}. At $y = t$, all but $o(n)$ of the large-cell mass on both sides must lie in $b$-classes (hence label-label), so large non-label-label mass is arbitrarily small in both neighbourhoods. Dropping exactness after specifying the large cells and small marks leaves a uniform slot matching whose mean for $w$ is $v_1 v_2/n + O(\eta n)$ near $y = 0$ and $v_1 v_2/((1 - t)n) + O_p(\eta n)$ near $y = t$; hypergeometric concentration rules out violations of~\eqref{eq:v62-mass-window} at cost $e^{-c_\delta n}$.
\end{proof}

Now apply Lemma~\ref{lem:v62-planting} to~\eqref{eq:v62-second-measure} (with at most $2m'$ prescribed slots). Let $\mathcal{X}_i \subseteq M_i$ be the blocks possessing a large mixed record ($|T| \ge 0.85 s$; each block has at most one since $2 \cdot 0.85 s > a$), set $N_i := M_i \setminus \mathcal{X}_i$, $V_i' := V(N_i)$, $v_i' := |V_i'|$, $w' := |V_1' \cap V_2'|$, and let $B'$ be the forced pairs of $N_1 \cup N_2$. Let $j_{\mathrm{med}}$ count the mixed medium records.

\begin{lemma}[Integrated removal of large mixed blocks]\label{lem:v62-removal}
Uniformly over all fixed record specifications, every large mixed record $T$ has all its vertices inside $V_1' \cap V_2'$ and hence avoids every block of $N_1 \cup N_2$ (and any deleted partner block is charged only once, by the single cell factor $e^{q' B_h}$), and
\begin{equation}\label{eq:v62-removal}
Q^{|B_0|} H_* \;\le\; \bigl(1 + o(1)\bigr)\,Q^{|B_0 \setminus B'|}\,n^{2(7 + \kappa)j_{\mathrm{med}}}\,
\Exp_p\bigl[\bfone_{\{B'\text{ absent}\}}(R + \mathsf{B})^{-2}\bigr] .
\end{equation}
Here the error $1 + o(1)$ arises from a single union of exceptional events charged once via Harris's inequality (not a product over removed blocks).
\end{lemma}

\begin{proof}
With $B'$ forced absent, apply Harris's inequality to the decreasing event $\{B_0 \setminus B'\text{ absent}\}$ and the increasing reciprocal $(R_{\mathcal{D}} + \mathsf{B})^{-2}$ (keeping $\mathcal{D}$ fixed with its old classification, tested on the whole graph), extracting $Q^{|B_0 \setminus B'|}$. Now compare $R + \mathsf{B}$ to $R_{\mathcal{D}} + \mathsf{B}$ under $\Prob_p(\,\cdot \mid B'\text{ absent})$:
\begin{itemize}[nosep]
\item Any omitted intermediate label either remains intermediate for $B'$ (expected count $\le n^{-10}$ by Lemma~\ref{lem:v62-forced-counts}) or has small intersections with $B'$ and $> 40$ vertices in an erased block (costing $\le n^{1 + 3 - 41 + o(1)}$).
\item Omitted close labels no longer close fall into the same two cases. Still-close labels omitted by the existential test still witness it in the enlarged residues (cost $\le n^{-10}$). Every vertex of a large mixed record $T$ now lies in \emph{both} enlarged residues $V_1' \cap V_2'$, so any close candidate with $R_0$ vertices in $T$ has $R_0$ nonlocal outsiders of its remaining maximal block, costing $\le n^{1 - R_0 + o(1)}$ even without specifying $T$.
\item For a mixed medium record belonging to a removed block, the same large-record bound applies. If its block $X$ survives in $B'$, any available close candidate with $R_0$ vertices in that record has $> |X|/2$ vertices in $X$ outside probability $o(1)$ (otherwise if its maximal block is another block of the same matching, the $R_0$ vertices are nonlocal outsiders; if opposite, each sees at most $|X|/2$ of the maximal block, saving $n^{-1 + o(1)}$ each). Hence outside a $o(1)$ decreasing event (which also includes $\{> n^5\text{ available labels}\}$, of probability $\le n^{-2 + o(1)}$), at most \emph{one} omitted label per surviving medium-recorded block fits in any matching.
\end{itemize}
By Harris, charging the restricted inverse square against the \emph{single} union of all exceptional decreasing events above (paid once for the entire list, so arbitrarily many large blocks never compound a per-block error) absorbs a $o(1)$ multiple of itself. On the complement, deleting the $\le j_{\mathrm{med}}$ omitted labels from any matching costs at most $n^{1 + \kappa + o(1)}$ per label by~\eqref{eq:v62-insert}, giving $(R + \mathsf{B})/(R_{\mathcal{D}} + \mathsf{B}) \le n^{(7 + \kappa)j_{\mathrm{med}}}$. Squaring proves~\eqref{eq:v62-removal}.
\end{proof}

\begin{proposition}[Integrated second-moment upper bound]\label{prop:v62-second-moment}
With $\mathsf{B} = e^{L^{10}}$,
\begin{equation}\label{eq:v62-second-final}
\Exp_p\bigl[Y(\mathsf{B})^2\bigr] \;\le\; \bigl(1 + o(1)\bigr)\,\Exp_p\Bigl[\Bigl(\frac{R}{R + \mathsf{B}}\Bigr)^2\Bigr]
+ \exp\bigl(-L^{10} + O_p(L^4)\bigr) + e^{-\Omega(n)} .
\end{equation}
\end{proposition}

\begin{proof}
Work on~\eqref{eq:v62-mass-window} ($m' \le \delta n$). Replacing injection denominators by powers costs $\exp(O((m')^2/n))$, and choosing disjoint names then slots (as in Lemma~\ref{lem:imp-edge-cells}\textup{(b)}) gives the allocation factor
\begin{equation}\label{eq:v62-alloc}
\frac{(w)_{m_0'}}{(v_1)_{m_0' + m_1'}(v_2)_{m_0' + m_2'}}
\prod_{\mathrm{ord}}\frac{(T)_h (T')_h}{h!}
\prod_{\mathrm{mix}}\binom{|X \cap V_i|}{h}(T)_h,
\end{equation}
keeping large mixed subset choices attached to the selected blocks $\mathcal{X}_i$. First sum all marks with $h < 0.85 s$ for fixed matchings: $3 \le h < R_0$ has single-mark intensity $n^{-1 + o(1)}$, and mixed medium marks ($R_0 \le h < 0.85 s$) with the surcharge of~\eqref{eq:v62-removal} contribute at most $n^2(CL^2/n)^h e^{q' B_h} n^{2(7 + \kappa)} = o(n^{-1})$ by convexity at $R_0 = \lfloor r/2\rfloor$ and $0.85 s$, since $r = \lceil 4\kappa\rceil + 200$ ensures $2 - R_0 + 2(7 + \kappa) = 16 + 2\kappa - R_0 \le -83.5$ uniformly for every $\kappa \ge 0$ (persisting with an extra factor $e^{ch}$).

For $m' \le n^{0.35}$, the pin and factorial errors are $1 + o(1)$. Exposure of the unfilled permutation keeps $|\mathsf{c}_i - f_i B_w| \le n^{0.8}$ outside conditional probability $\exp(-n^{0.5})$ (absorbing even the worst-case pin cost $\exp(n^{o(1)})$). Otherwise the single-pair intensities from~\eqref{eq:v62-alloc} are $z f_1 f_2 B_w + o(1)$ (ordinary) and $z f_i \mathsf{h}_i + o(1)$ (mixed), so their exponential series cancels the fields in~\eqref{eq:v62-second-measure} to $1 + o(1)$ \emph{before} moving the selected large blocks.

Next sum the large marks ($h \ge 0.85 s$). Large ordinary marks have single intensity $\le k^2 h!\binom{d}{h}^2 e^{q' B_h} (w/(v_1 v_2))^h$. For large mixed marks, sum the deleted blocks $\mathcal{X}_1, \mathcal{X}_2$ back into $(N_1, N_2)$ using~\eqref{eq:v62-mass-window} (which implies $n w'/(v_1' v_2') \le \rho + O_p(\delta)$ and $v_i'/v_i \le 1 + O_p(\delta)$). Integrate $\mathcal{X}_2$ first for fixed $\mathcal{X}_1$: each block of length $j$ with record size $h$ contributes~\eqref{eq:v62-insert} and $\omega_j$ times the overlap boost against opposite blocks. Because its $h$ distinguished vertices lie in $V_1' \cap V_2'$ (avoiding all opposite blocks), only the remaining $j - h \le (0.15 + o(1))j$ vertices can hit opposite blocks; sequential sampling gives hit probability $O(L^2/n)$ and boost $\le e^{q(j - h)} \le n^{0.3 + o(1)}$, contributing a factor $1 + o(1)$ per block. Dividing by $\binom{n}{j}Q_j(V_i')$ bounds the position and subset sum by $(1 + o(1))\binom{j}{h}(w'/v_i')^h$, and multiplying by $C_* k \cdot k \cdot (d)_h e^{q' B_h}/v_{3 - i}^h$ yields the same upper bound as large ordinary marks:
\[
C\, k^2 h!\binom{a}{h}^2 e^{q' B_h} n^{-h}\bigl(\rho + O_p(\delta)\bigr)^h .
\]
At $h = d$ this equals $n^{-1 - x + A\ln\rho + O_p(\delta) + o(1)}$ (strictly negative by Remark~\ref{rem:v62-three-layers}, since $A\ln\rho = K(t) < 1$ on the binding branch and $0$ on the free branch, including at both endpoints when $A > 1$), and stepping from $h$ to $h - 1$ multiplies by $L^{O(1)}n e^{-q'(h - 1)} \le n^{-0.7 + o(1)}$. Choose $c > 0$ so $e^{2ch}$ preserves strict slack, then choose $\delta > 0$ small enough that on $n^{0.35} < m' \le \delta n$ the pin/factorial errors are $\le e^{c m'}$, yielding tail $e^{-c n^{0.35}}$ after discarding negative fields. Dropping all remaining restrictions on $(N_1, N_2)$ except the original cutoff sums the residual integral in~\eqref{eq:v62-removal} to $\Exp_p[(R/(R + \mathsf{B}))^2]$. Adding the near bound and Lemma~\ref{lem:v62-small-mass} yields~\eqref{eq:v62-second-final}.
\end{proof}

\begin{remark}[Scope of~\eqref{eq:v62-second-final}]\label{rem:v62-moment-scope}
Proposition~\ref{prop:v62-second-moment} gives a relative $1 + o(1)$ upper bound whenever $\Exp_p[(R/(R + \mathsf{B}))^2] \ge e^{-L^{10}/2}$ (in particular at every standardized interior test), and an additive $o(1)$ bound across the entire band, which suffices for event comparison. No pure relative bound is claimed on the extreme negative tail.
\end{remark}

\subsection{Transfer, Comparison, and the Strict Free-Phase CLT}
\label{subsec:v62-free}

Write $I$ for the independent-label law (each candidate of size $i \in \{a, b, l\}$ available independently with probability $\omega_i$). Pair-at-a-time interpolation (splitting one graph pair at a time into private copies across its conflicting incident candidates) transfers smooth expectations without any worst-price restriction: for every $g \in C_b^2(\mathbb{R})$,
\begin{equation}\label{eq:v62-transfer}
\bigl|\Exp_p[g(F)] - \Exp_I[g(F)]\bigr| \;\le\; n^{o(1)}\bigl(\|g'\|_\infty + \|g''\|_\infty\bigr) .
\end{equation}
Indeed, removing all candidates through a single pair leaves a common base matching sum; after subtracting single-coordinate increments, the Taylor remainder bounds the error by products of two log increments through that pair. Bounded mutual and opposite-base overlaps cost $n^{-2 + o(1)}$ per pair via~\eqref{eq:v62-insert} and Harris; opposite-base overlaps $> 10$ are controlled by capping one log increment at $O(L)$ and applying the high-intersection count of Lemma~\ref{lem:v62-planting} (at least one pivot vertex lies outside that block, since a base block cannot contain the pivot pair, and at most two blocks contain one pivot vertex); mutual overlaps $> 10$ keep the smaller inserted label ($n^{-1 + o(1)}$) and cap the larger's log, using distinctness at the near end to save another $n^{-1 + o(1)}$ (with $\max \mu_i \le n^{3 + o(1)}$ covering the middle). Summing over $\binom{n}{2}$ pairs proves~\eqref{eq:v62-transfer}.

For profile localisation and event comparison, the exact coincidence exponent for shared fractions $(z_b, z_l)$ is
\begin{equation}\label{eq:v62-coinc}
I(z_b + z_l) - \frac{x z_b + (1 + x)z_l}{A},
\end{equation}
which has strict slack away from $0$ and the possible full $b$-prefix by Theorem~\ref{thm:v6-global-phase}. Using a lower trial just below $t$ on the binding branch (or the rounded cap-$b$ saddle on the free branch), Paley--Zygmund followed by the deletion-square entropy bound $\sum d_W^2 \le C k L^2$ (Lemma~\ref{lem:v62-appendix-comp}) yields the stretched-exponential lower bound on $F$ under $\Prob_I$, which holds with probability $1-o(1)$ under $\Prob_p$. Indeed, use a smooth lower-tail cutoff with transition width $k^{2/3}$ in~\eqref{eq:v62-transfer}, at cost $n^{o(1)}k^{-2/3}$. For any fixed profile tolerance take the trial loss smaller than $ck/4$, where $ck$ is the corresponding gap in part~(a) of Lemma~\ref{lem:v62-appendix-comp}. Write $S=S_b(n,k)-kD_*$. Then $F\ge S-ck/2$ whp, and Markov's inequality bounds the weight of the exceptional admissible profiles by $e^{S-3ck/4}$ whp. Thus $R_{\rm good}/R\to1$ in probability. For colourings beyond the cutoff use the same gap without restricting the residual count. If $S\le ck/2$ their admissible first moment is at most $e^{-ck/2}$, and otherwise $F>0$ whp. Classes larger than $a$ occur with probability at most $\mu_{a+1}=o(1)$. Combined with the upper comparison $\Exp_p[Z/R] \le 1$ (Lemma~\ref{lem:v62-appendix-comp}), this gives $\Prob_p(\chi \le k,\, F < -L^{12}) = o(1)$ and $\Exp_p[Y(b_0)] = \Exp_p[R/(R + b_0)] + o(1)$. Setting $U := R/(R + \mathsf{B})$ and $U_\Pi := R_\Pi/(R_\Pi + \mathsf{B}) \le U$, differentiating~\eqref{eq:v62-first} via the difference quotient at $\mathsf{B}$ and $(1 + h)\mathsf{B}$ ($h \downarrow 0$ after $n \to \infty$) yields $\Exp_p[Y U] \ge \Exp_p[U^2] - o(1)$; combined with~\eqref{eq:v62-second-final}, $\Exp_p[(Y - U)^2] = o(1)$, whence
\begin{equation}\label{eq:v62-comp-upper}
\Prob_p\bigl(\chi \le k,\; F < -L^{12}\bigr) = o(1), \qquad
\Prob_p\bigl(\chi > k,\; F > L^{12}\bigr) = o(1) .
\end{equation}

In the strict free interior $x_c(H) < x < \min(A, 1)$, the rounded trial loses $O(L)$ in log weight and entropy loses $O(n^{1 - \xi'})$, localising counts within $k/L$. Outside stretched exponentially small probability, at most $n^{x + \epsilon}$ ($\epsilon < 1 - x$) $a$-labels exist; strict slack in~\eqref{eq:v62-coinc} forces common counts of two independent Gibbs draws below $n^{1 - \eta}$, so $|V_1 \cap V_2| = v_1 v_2/n + O(n^{1 - \eta'})$ and the normalised fitting probe has second moment $1 + o(1)$. Because the free-phase linearisation depends only on the positive conditional mean gap, strict coincidence slack~\eqref{eq:v62-coinc}, and linear individual residues (without any restriction $2H \ge 2.86$), concavity $|\ln(1 + \rho y) - \ln(1 + \rho)| \le |y - 1|\ln(1 + \rho)$ and Efron--Stein on the residual after subtracting the linear combination of $a$- and $b$-counts (Lemma~\ref{lem:v62-appendix-comp}; the $l$-layer contributes linear variance $n^{-x + o(1)}$) combine with the binomial CLT,~\eqref{eq:v62-transfer}, and~\eqref{eq:v62-comp-upper} to establish~\eqref{eq:v62-clt} on the free branch of~\eqref{eq:v62-scale}.

\subsection{Three-Layer Packed-Phase CLT via Logarithmic Tangents}
\label{subsec:v62-packed}

Assume now $x_-(H) < x \le x_c(H)$ (so $x < \frac{1}{2}$ and $K(t) < 1$ by Theorem~\ref{thm:v6-global-phase} and Remark~\ref{rem:v62-three-layers}). Rather than annealing the third layer $l$ (which incurs a Jensen gap at high price), we keep all three independent layers $\{a, b, l\}$ simultaneously. Set $\epsilon_b := k/\mu_b$, $S := k/\sqrt{\mu_b}$, and let $N_b$ count available $b$-labels. We prove
\begin{equation}\label{eq:v62-packed-L2}
\Var_I(F) \;=\; (t^2 + o(1))S^2, \qquad \Cov_I(F, N_b) \;=\; (t + o(1))k .
\end{equation}

For a matching $M$, write $P_M$ for the pool after removing its $b$-labels alone, and $V_M \subseteq P_M$ for its final residue. Draw two independent Gibbs matchings $(M, N)$ on menus whose $b$-bits have noise correlation $\lambda \in [0, 1]$ and whose $a$- and $l$-layers are common.

\begin{lemma}[Three-layer finite-boundary geometry]\label{lem:v62-three-layer-geom}
For some fixed $c, \eta, \eta' > 0$, outside probability $\exp(-n^c)$ uniformly in $\lambda \in [0, 1]$:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Label counts lie within any fixed tolerance of $(0, t, u)k$, with $a$-count $\le n^{x + \epsilon}$.
\item The number $h$ of common $l$-labels satisfies $h \le n^{1 - \eta}$, and the number $i$ of common $b$-labels satisfies either $i \le n^{1 - \eta}$ (\emph{far}) or $|i - J_*| = O(n^{1 - \eta})$ with $|M_b \triangle N_b| = O(n^{1 - \eta})$ (\emph{close}), where $J_* := \max\{j : M_j \ge 1\}$ for $M_j = \mu_b^j(n)_{bj}/(j!(n)_b^j)$.
\item Setting $U_j(V, W) := (|V \cap W|)_j(n)_j/[(|V|)_j(|W|)_j]$ ($j \in \{b, l\}$): on far pairs, $U_j(V, W) = 1 + o(1)$ for every choice $V \in \{P_M, V_M\}$, $W \in \{P_N, V_N\}$; on close pairs,
\begin{equation}\label{eq:v62-close-U}
U_j(V_M, V_N) \;=\; \frac{1 + o(1)}{Q_j(P_M)}, \qquad \frac{Q_j(P_M)}{Q_j(P_N)} \;=\; 1 + o(1), \qquad Q_j(P_M)^{-1} \;=\; n^{K(t) + o(1)} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For counts $j, j'$ of $b$-labels and $i$ common $b$-labels plus $h$ common $l$-labels, choosing the common subcollection in two uniform placements bounds the exact coincidence factor by $T_i := \binom{j}{i}\binom{j'}{i}/M_i$ multiplied by
\begin{equation}\label{eq:v62-l-coinc}
\frac{(k^2 l!/\omega_l)^h}{h!\,(n - b i)_{lh}} .
\end{equation}
Choose $\delta > 0$ small so that $K(t) - x + O_p(\delta) < 1$ (possible since $K(t) < 1$). By~\eqref{eq:v62-coinc}, $h \ge \delta k$ has a strict negative rate. Set $\gamma_c := K(B(x_c)) - x_c$ (note $\gamma_c > x_c > 0$ by Theorem~\ref{thm:v6-global-phase}) and fix the four-parameter hierarchy
\[
0 \;<\; \eta \;<\; \frac{\beta}{10} \;<\; \frac{\xi}{20} \;<\; \frac{\alpha}{40} \;<\; \frac{\min(\gamma_c,\, x_c,\, 1 - K(t))}{400},
\]
with $r_* := \lceil n^{1 - \alpha}\rceil$ and $R := \lceil n^{1 - \eta}\rceil$. Let $a_*$ be the maximum log annealed weight of a single count vector with no $a$-labels and $j \le J_*$, and let $j_{\mathrm{opt}} \le J_*$ be its $b$-count. At $x \le x_c$ (including any crossing sequence $x_n \to x_c$ from either side), the net annealed $b$-slope above $J_*$ is $-(\gamma_c - o(1))L \le -(\gamma_c/2)L$ strictly negative even when $x_n \downarrow x_c$: hence every $b$-count $n_b > J_* + R/4$ carries annealed weight at most $e^{a_*}\exp(-(\gamma_c/4)RL) \ll e^{a_* - O(n^{1 - \beta})}$ (strictly decaying, with no cap-overshoot gain above $J_*$), while every $n_b \le J_* + R/4$ has annealed weight at most $e^{a_* + O(L)}$. For the lower trial, set $j_0 := \min(j_{\mathrm{opt}},\, J_* - 2r_*)$ while retaining the optimising $l$-count. Since $\alpha < \gamma_c/4$, the stationary point $m_* = n^{1 - \gamma_c/2 + o(1)} = o(r_*)$ ensures $T_i = \binom{j_0}{i}^2 / M_i \le 1$ across all $0 \le i \le j_0$; by~\eqref{eq:v62-insert} and the successive placement ratios, moving from $j_{\mathrm{opt}}$ to $j_0$ shifts the log weight by $O(r_* L) = o(n^{1 - \beta})$, giving relative second moment $\le \exp(n^{1 - \xi})$ and, by Lemma~\ref{lem:v62-appendix-comp}\textup{(b)}, the stretched-exponential entropy lower bound $F \ge a_{\mathrm{trial}} - O(n^{1 - \beta}) = a_* - O(n^{1 - \beta})$. For the upper two-copy sum over $n_1, n_2 \le J_* + R/4$ and $h \le \delta k$,~\eqref{eq:v62-l-coinc} is bounded by $(n^{K(t) - x + O_p(\delta) + o(1)})^h/h!$, whose exponent is strictly below $1$, while for $i \in [R,\, J_* - R]$ the bound $n_1 - i \le \frac{5}{4}(J_* - i)$ gives
\[
T_i \;=\; \frac{\binom{n_1}{i}\binom{n_2}{i}}{M_i} \;\le\; \exp\bigl(3\eta(J_* - i)L - (\gamma_c - o(1))(J_* - i)L\bigr) \;\le\; \exp\bigl(-(\gamma_c/2)R L\bigr),
\]
uniformly across the crossing $x_n \to x_c$; because $\eta < \beta/10$, this dominates the denominator factor $\exp(O(n^{1 - \beta}))$ (and removing $a$-labels costs $\exp(O(L n^{x + \epsilon}))$). On $i \in (J_* - R,\, \min(n_1, n_2)]$ we immediately have $|i - J_*| = O(R)$ and $|M_b \triangle N_b| = O(R)$, proving~(a)--(b). Conditioning on the common sets, two hypergeometric exposures on the remaining $n - bi - lh$ vertices give $|V_1 \cap V_2|$ to accuracy $O(n^{1 - \eta'})$ around $|V_1||V_2|/n$ (far) or $|V_1||V_2|/|P_M|$ (close, since $n - bi - lh = |P_M| + O(L n^{1 - \eta})$), yielding~\eqref{eq:v62-close-U}.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:v62-packed-L2}]
For a uniform $b$-set $W$, define
\[
f_V(W) := \frac{\bfone_{\{W \subset V\}}}{Q_b(V)}, \quad
d_M := \frac{Q_b(V_M)w_{M + W}}{\epsilon_b w_M} \in [0, C], \quad
\Delta(W) := \epsilon_b\langle d_M f_{V_M}(W)\rangle,
\]
together with $\ell(W) := \ln(1 + \Delta(W))$ and $r(W) := \Delta(W)/(1 + \Delta(W))$.

\smallskip\noindent\emph{Step 1: Thinning and spatial mean.}
Thinning only available $b$-labels while keeping the $a$- and $l$-layers frozen, the two-stage menu thinning lemma (Lemma~\ref{lem:imp-thinning}) applies verbatim using Lemma~\ref{lem:v62-three-layer-geom} (since $\mu_b/k^2 = o(1)$ and the inverse surviving ratio has mean $\le e^{Cv}$ by~\eqref{eq:v62-insert}). Thus the mean close mass on the same menu tends to $0$, giving $\Exp\Exp_W[r]/\epsilon_b \to t$, $\Exp\Exp_W[r^2]/\epsilon_b \to 0$, and hence
\begin{equation}\label{eq:v62-spatial-L2}
\frac{\Exp_W[\ell(W)]}{\epsilon_b} \;\longrightarrow\; t \qquad \text{in } L^2 .
\end{equation}

\smallskip\noindent\emph{Step 2: Close equivalence classes and logarithmic tangents.}
Restrict to matchings with $b$-count in $[(t - \delta_0)k, (t + \delta_0)k]$ where $0 < \delta_0 < t/4$ (stretched exponentially small complement). Outside stretched exponentially small probability on the union of two independent $b$-menus (with $\phi(y) = xy/A - I(y)$), the overlap interval $[tk/4,3tk/4]$ is empty. Consequently, sharing $> 3tk/4$ $b$-labels is an equivalence relation: if $M_1, M_2$ and $M_2, M_3$ each share $> 3tk/4$ $b$-labels, then by the triangle inequality (since $\delta_0 < t/4$) $M_1$ and $M_3$ share $> tk/4$ $b$-labels, which forces their overlap across the empty zone to $> 3tk/4$. This partitions the matchings into groups $C$. Discard groups of zero insertion mass. For each remaining group $C$, define $s_C := \sum_{M \in C}\pi_M d_M$, $g_C := \sum_{M \in C}\pi_M d_M f_{V_M}/s_C$ ($\sum_C s_C \le C_*'$), draw a representative $H \in C$ with probability $\pi_M d_M/s_C$, and put $P := P_H$, $Q_C := Q_b(P)$, $c_C := \epsilon_b s_C/Q_C$. With $h(c) := \ln(1 + c)/c$ and $a(c) := 1/(1 + c)$, define
\[
T_* := \sum_C s_C h(c_C), \qquad
B_C(W) := s_C\bigl\{a(c_C)g_C + (h(c_C) - a(c_C))f_P + g_C\bfone_{\{W \not\subset P\}}\bigr\} .
\]
Then the tangent to $z \mapsto \ln(1 + z)$ at $c_C$ on $W \subset P$, plus the linear bound outside $P$, gives
\begin{equation}\label{eq:v62-tangent}
L_C(W) \;:=\; \epsilon_b^{-1}\ln\bigl(1 + \epsilon_b s_C g_C(W)\bigr) \;\le\; B_C(W), \qquad L_C(W) \;\le\; s_C g_C(W) .
\end{equation}
Comparing $\Exp_W\sum_C L_C$ to $\Exp_W[\ell]/\epsilon_b$ incurs cross-group error $\le \epsilon_b\sum_{C < D} s_C s_D \Exp_W[g_C g_D] = o_{L^1}(1)$ by far geometry. For small groups ($s_C < n^{-D_0}$ with $D_0 > 3 + 2\kappa$), replacing $L_C$ by $s_C g_C$ and $h(c_C)$ by $1$ costs $o(1)$ since $f_V \le n^{\kappa + o(1)}$. For groups with $s_C \ge n^{-D_0}$, conditioning on one or two extra draws inside $C$ costs at most $n^{2 D_0}$ against stretched-exponential bad-pair probabilities; because $Q_b(P)\cdot U_b(V_M, V_N) \to 1$ on good close triples by~\eqref{eq:v62-close-U}, the random $l$-layer cancels cleanly in $Q_C\Exp_W[g_C^2] = 1 + o(1)$, yielding in $s_C$-weighted expectation
\[
\Exp_W\bigl[g_C\bfone_{\{W \not\subset P\}}\bigr] = o(1), \qquad Q_C\Exp_W\bigl[(g_C - f_P)^2\bigr] = o(1) .
\]
Because the tangent gap below $\ln(1 + z)$ at $c$ is at most $(z - c)^2/(1 + c)$ (integrating the tangent gap of $z/(1 + uz)$ over $u \in [0, 1]$), the summed gap between $B_C$ and $L_C$ tends to $0$ in $L^1$; combined with~\eqref{eq:v62-spatial-L2} and boundedness, $T_* \to t$ in $L^2$.

\smallskip\noindent\emph{Step 3: Noisy product, hypercontractivity, and projection.}
Couple two menus with $b$-bit correlation $\lambda \in [0, 1]$ and common $(a, l)$-layers. By $1 + \sum z_i \le \prod(1 + z_i)$, the scaled spatial log product is bounded by $\sum_{C, D}\Exp_W[L_C^{(1)} L_D^{(2)}]$ up to negligible discarded mass. For far group pairs, use the tangent bound~\eqref{eq:v62-tangent} on both sides (with $s_C g_C$ on small groups): each main term integrates over $W$ via the four far pool intersections of Lemma~\ref{lem:v62-three-layer-geom}\textup{(c)}, while terms containing $\bfone_{\{W \not\subset P_H\}}$ lose $O(b L n^{-\eta}) = o(1)$ since $|V_M \setminus P_H| = O(L n^{1 - \eta})$. Dropping the far restriction leaves at most $\Exp[T_*(X) T_*(Y)] + o(1) = t^2 + o(1)$ uniformly in $\lambda$.

For close group pairs, use $L_C \le s_C g_C$ and~\eqref{eq:v62-close-U}, costing $\le C n^{K(t) + o(1)}$ times the close-pair probability. Representing the $\lambda$-correlated $b$-menus via two independent base menus selected by fair signs of correlation $2\lambda - 1$, each union class has sign-averaged Gibbs mass $m_C \le e^{-ck}$ (needing $> 3tk/4$ matching signs). Boolean hypercontractivity bounds the close probability by $\sum_C m_C^{2/(1 + |2\lambda - 1|)} \le e^{-c' k\min(\lambda, 1 - \lambda)}$ outside stretched-exponential exceptions. Integrating over $\lambda \in [0, 1]$ gives $O(1/k)$, and $K(t) < 1$ makes the entire close integral $o(1)$.

By the product-basis noise identity, $\Exp[\Var_b(F)] \le (t^2 + o(1))\mu_b\epsilon_b^2 = (t^2 + o(1))S^2$. For $\Var_{a, l}(\Exp_b[F])$, Efron--Stein and Jensen bound the $a$-contribution by $O(\mu_a L^2) = o(S^2)$ (since $x < \frac{1}{2}$) and the $l$-contribution by $C k^2\mu_l^{-1}\Exp\langle U_l(V_M, V_N)\rangle \le n^{K(t) - x + o(1)} = n^{K(t) - 1 + o(1)} S^2 = o(S^2)$ (since $S^2 = n^{1 - x + o(1)}$ and $K(t) < 1$; neither the close-group integral nor the $l$-layer error squares $K(t)$, which is why $2K(t) - x < 1$ never arises). By~\eqref{eq:v62-spatial-L2}, $\Cov_I(F, N_b) = (t + o(1))k$, and the projection lower bound $\Var_I(F) \ge \Cov_I(F, N_b)^2/\Var_I(N_b)$ completes~\eqref{eq:v62-packed-L2}.
\end{proof}

From~\eqref{eq:v62-packed-L2}, $F - \Exp_I[F] = t\epsilon_b(N_b - \mu_b) + o_{L^2(I)}(S)$, and the binomial CLT,~\eqref{eq:v62-transfer}, and~\eqref{eq:v62-comp-upper} yield~\eqref{eq:v62-clt} across $x_-(H) < x \le x_c(H)$.

\subsection{Endpoints for \texorpdfstring{$A > 1$}{A > 1}, Inversion, and Background Partition Lemmas}
\label{subsec:v62-endpoints-appendix}

\begin{proof}[Completion of Theorem~\ref{thm:v62-allp-feasible}]
For $A > 1$ at either endpoint $x \in \{0, 1\}$, $\Var_I(F) = O(k L^2)$ by deletion squares (upper width $n^{1/2 + \varepsilon}$). For anti-concentration, run the greedy-matching and uniform-deletion anti-concentration bound of Lemma~\ref{lem:imp-anti} with target size $i = b$ at $x = 0$ (remaining dense layer $\{l\}$) and $i = a$ at $x = 1$ (remaining dense layers $\{b, l\}$). Set $j := \lfloor\min(\mu_i/32, k/L^6)\rfloor = n^{1 - o(1)}$. Greedy degree selection yields at least $(\mu_i/4)^j/(2j!)$ disjoint target collections whp, each with annealed extension weight $\ge (ck/\mu_i)^j(1 - o(1))$ times the dense-only expectation. On the residue, the largest dense cap has mean gap tending to $A - 1 > 0$, so its rounded trial and the exact common-label bound (strict free $x = 1$ prefix test, shifted down by $1$ at $x = 0$) give a log loss $\le n^{0.7}$ whp via Paley--Zygmund and deletion-square entropy. The loss estimate is for a fixed target collection. Conditional on the target menu, average the failure indicators over its disjoint collections. By independence of the dense layers and symmetry the expected fraction failing is $o(1)$, so at least half succeed whp. At $x=0$ dropping the $a$-layer costs at most $O(L N_a)=n^{o(1)}$ whp by the insertion bound. Hence the log gain over dense-only is $\ge 4j\ln L$, forcing $\ge j/L^2$ target labels whp; deleting $\lfloor \sqrt{\mu_i}/L\rfloor$ uniform targets has TV cost $o(1)$ and lowers $F$ by $n^{1/2 - o(1)}$ whp. Smoothing on a smaller power scale via~\eqref{eq:v62-transfer} transfers both endpoint widths to $G(n, p)$.

Inversion of~\eqref{eq:v62-comp-upper} at $k = \lfloor z_n + y\sigma_n\rfloor$ (using the uniform slope $(1 + o(1))D$ and $\sigma_n D \ge n^{1/4 - o(1)} \gg L^{12}$) proves~\eqref{eq:v62-clt} and~\eqref{eq:v62-width} in $G(n, p)$. For $G(n, \lfloor p\binom{n}{2}\rfloor)$, the monotone uniform-edge coupling sandwiches both graphs between probabilities $p \pm L/n$ whp; the smaller graph has $\alpha \le a$ whp, its optimal colouring has $\le n a$ internal pairs, and each becomes an edge with conditional probability $O_p(L/n)$, costing $< L^5$ fresh colours whp by Markov. Subsequence compactness combines the interior CLTs and endpoint widths into parts~\textup{(a)--(c)}. At $A = 1$, $t + u \to 1$ at $x \in \{0, 1\}$, so no fixed $\nu < 1$ applies; the endpoints of $A = 1$ are handled via the small-pool engine below in Theorems~\ref{thm:v7-boundary-loc} and~\ref{thm:v7-A1-clt}.
\end{proof}

We collect the self-contained partition verifications used in Sections~\ref{subsec:v62-allp-setup}--\ref{subsec:v62-free}.

\begin{lemma}[Clipped weight, rounding, and single-partition normalisation]\label{lem:v62-appendix-weight}
In the setting of~\eqref{eq:v62-clipped-weight}, consecutive downward ratios $(d - j)e^{q(d - j - 1) - \tau}$ are bounded by $C' e^{-qj}$ (and bounded below for each fixed $j$), giving a limiting discrete Gaussian with uniformly positive variance and Lipschitz clipped inverse. Removing one label of length $i$ shifts the optimal tilt by $O(1/k)$, proving~\eqref{eq:v62-insert} with prefactor $(1 + O(L^2/n))(j/k)\pi_i^{[d]}$ and $k$-derivative $(1 + o(1))D$. Truncating the downward tail at $C'\sqrt{L}$ and solving the size/count constraints at two adjacent sizes near $d$ produces an integral residual histogram whose multinomial probability $c_M^{-1}$ satisfies $c_M \le e^{L^4}$, with $c_M\sum_\Pi Q^{|U|} = w_M$ and uniform exponential moment $k^{-1}\sum_j e^{4q(s - T_j)_+} \le C_p'$.
\end{lemma}

\begin{lemma}[Fields and global overlap rate]\label{lem:v62-appendix-fields}
Setting $\Lambda(\theta) := \ln\lambda(\theta) = zf + O((L/n)^2)$ yields $\Lambda(\theta_1 + \theta_2) - \Lambda(\theta_1) - \Lambda(\theta_2) = p Q\theta_1\theta_2 + O((L/n)^3)$ on free pairs in both residue squares, while lost single fields number $\mathsf{h}_i + \mathsf{c}_{3 - i} + O(\Xi)$, establishing~\eqref{eq:v62-second-measure}. For $j = O(n/L)$ large cells of total size $yn$ between two full partitions, dividing $\prod\binom{T}{h}\binom{T'}{h}h!$ by $(n)_{yn}$ and using $\ln(n/s) = s/A + o(1)$ bounds the log rate per vertex by $(1 - y)\ln(1 - y) + A^{-1}\sum_i (h_i/n)(T_i - s) + o(1)$, whose unique maxima are $y = 0$ and (on the binding branch) $y = t$ by log-concavity of the clipped profile $f$ and Theorem~\ref{thm:v6-global-phase}.
\end{lemma}

\begin{lemma}[Near-pair enumeration under a bounded exponential moment]\label{lem:v62-appendix-near}
Fix a good full partition $\sigma$ satisfying $k^{-1}\sum_j e^{4q(s - T_j)_+} \le C_p'$. There exists $\delta_{\mathrm{near}} = \delta_{\mathrm{near}}(p) > 0$ such that the sum of $Q^{|E(\sigma') \setminus E(\sigma)|}$ over good unordered $k$-class partitions $\sigma'$ from the rounded numerator, with all sizes $s+O_p(\sqrt L)$, sharing at least $(1 - \delta_{\mathrm{near}})n$ vertices with $\sigma$ after optimal column alignment is at most $e^{O_p(s)}$.
\end{lemma}

\begin{proof}
Align columns to maximise the trace of the intersection matrix, so every off-diagonal entry is $\le 2a/3$ and off-diagonal vertices total $\le \delta_{\mathrm{near}} n$. Mark off-diagonal cells of size $\ge 7$ (row/column totals $h_j, c_j$, sum $B'$) and leave cells $\le 6$ unmarked (totals $d_j, e_j$, sum $M = y n$). Writing $v_j = u_j - h_j - d_j + c_j + e_j$, new internal pairs number at least $\sum_j [(v_j - (e_j + c_j)/2 - 3)e_j + (\frac{1}{6} - o(1))s c_j]$. Reserving $k^{-0.29 B'}$ handles marked choices ($\le 1 + o(1)$), keeping $k^{-0.018(c_j + h_j)}$ per column and $k^{-0.004 B'}$ in reserve. For $M > 0$, extracting $M!/(e^{0.06} M)^M$ leaves column factor
\[
\binom{u_j - h_j}{d_j} y^{d_j} k^{-0.018(c_j + h_j)}
\frac{\bigl[e^{0.06} n e^{-q(v_j - (e_j + c_j)/2 - 3)}\bigr]^{e_j}}{e_j!} .
\]
Columns with $e_j + c_j \le 0.1 s$ contribute $\exp(O_p(s) + k^{-0.89}(M + B'))$ (using the exponential moment for $d_j = h_j = 0$, and $(1 + y)^n \le e^M$ for outgoing binomials). Intermediate columns ($0.1 s < e_j + c_j$ except $e_j, d_j \ge 0.997 s$) have log factor $\le -10^{-5} s \ln k$, summing to $1 + o(1)$. On the remaining $r'$ columns ($e_j, d_j \ge 0.997 s$), Jensen and the exponential moment bound the log sum by $r' s[C_p'' + 0.126\ln C_p' - 0.871\ln(1/y)] + 0.047 M$; choosing $\delta_{\mathrm{near}}$ so the bracket is $< -1$ for $y \le \delta_{\mathrm{near}}$ makes the sum over $r'$ bounded and $\sum_{M \ge 1} M! e^{(1.047 + k^{-0.89})M}/(e^{0.06}M)^M = O(1)$ by Stirling.
\end{proof}

\begin{lemma}[Multinomial profile gap, entropy upgrade, and free linearisation]\label{lem:v62-appendix-comp}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Put $D_*=D_{\rm KL}(f\Vert P_m)$ and call counts admissible if $n_a\le\epsilon k$ and $n_b\le(t+\epsilon)k$ on the binding branch, imposing only the first restriction on the free branch. These restrictions hold whp by the first-moment packing bound, since at any fixed fraction $y$ the log expected number of disjoint $b$-families divided by $n$ tends to $xy/A-I(y)$, and the corresponding rate for $a$ is $(x-1)y/A-I(y)$. In the tilted multinomial bound of Lemma~\ref{lem:imp-packing-ent}\textup{(b)}, the $b$-multiplier $\lambda_b\le1$ contributes $-(n_b-tk)\ln\lambda_b$ relative to the value at $tk$. This is bounded above by $\epsilon k|\ln\lambda_b|$ for admissible counts, and vanishes for $\lambda_b=1$. Use a small positive trial fraction first at $t=0$, as in that estimate. The $a$-labels cost $O(k\epsilon\ln(1/\epsilon))$. For any fixed tolerance choose $\epsilon$ sufficiently small. The multinomial deviation bound then gives total expectation at most $e^{S_b(n,k)-kD_*-ck}$ for admissible counts outside tolerance, including full colourings beyond cutoff, since the trial tilt also bounds the unrestricted residual coefficient.
\item Tensorising the entropy of $e^{hF}$ at the absent coordinate value yields $\Exp[e^{hF}\sum_W(h d_W - 1 + e^{-h d_W})] \le C h^2 k L^2 \Exp[e^{hF}]$ ($|h| \le c/L$), giving sub-Gaussian tails $2e^{-c u^2/(k L^2)}$ ($u \le k$) that upgrade a Paley--Zygmund lower probability $\frac{1}{4}e^{-n^{1 - \xi}}$ to a stretched-exponential lower bound $F \ge a_* - O(n^{1 - \beta})$ ($2\beta < \xi$).
\item For the count $Z$ of proper $k$-colourings with at most $\lfloor\nu k_0\rfloor$ labels and classes $\le a$, conditioning on an available matching $M$ and forcing a residual partition independent only increases $R$, whence $\Exp_p[Z/R] \le \Exp_p[\sum_{M\text{ avail}} w_M/R] = 1$, proving the negative-log comparison in~\eqref{eq:v62-comp-upper}.
\item On the free branch, on typical counts the relative increment of a uniform $i$-set is
\[
\frac{k\hat\pi_i}{\mu_i}\Bigl\langle\bigl(1 + o(1)\bigr)\frac{\bfone_{\{W \subset V_M\}}}{Q_i(V_M)}\Bigr\rangle ;
\]
since the bracketed probe has mean $1 + o(1)$ and second moment $1 + o(1)$, concavity $|\ln(1 + \rho y) - \ln(1 + \rho)| \le |y - 1|\ln(1 + \rho)$ yields vanishing relative mean-square error against the deterministic log coefficients.
\end{enumerate}
\end{lemma}

\subsection{Uniform Extension to Inverse-Polylogarithmic Residual Pools}
\label{subsec:small-pool-engine}

To prove the critical-density and phase-boundary Gaussian central limit theorems of Section~\ref{sec:boundaries}, we extend the local comparison engine of Sections~\ref{subsec:v62-separation}--\ref{subsec:v62-free} uniformly to residual vertex pools of inverse-polylogarithmic size $|V_M| \ge n/L^{\beta_{\mathrm{cut}}}$ for any fixed cutoff exponent $\beta_{\mathrm{cut}} \ge 1$ (taking $\beta_{\mathrm{cut}} = 0$ with $|V_M| \ge c_0 n$ recovers the constant-fraction case above).

Fix $p \in (0, 1)$, $\beta_{\mathrm{cut}} \ge 1$, and two exposed layer sizes $\{r, h\}$ ($h = r - 1$, $r = s_0 + O(1) = AL - A\ell + O(1)$, $\max_{i \in \{r, h\}} \mu_i \le n^{3 + o(1)}$) with residual cap $f := h - 1$. Put $c_i := \omega_i/i!$ and impose downward-closed cutoffs on sparse count, total exposed count $|M| \le k(1 - L^{-\beta_{\mathrm{cut}}})$, and final vertex residue $|V_M| \ge n/L^{\beta_{\mathrm{cut}}}$. Set the growing lightness threshold and half-threshold
\begin{equation}\label{eq:sp-thresholds}
r_0 \;:=\; \lceil \ell^2 \rceil + 300, \qquad
R_0 \;:=\; \lfloor r_0/2 \rfloor, \qquad
p_+ \;:=\; p + C_p\,\frac{L^{\beta_{\mathrm{cut}} + 1}}{n},
\end{equation}
with $C_p$ chosen so $p_+$ sits strictly above every planted lower threshold on $V_1 \cup V_2$. Let $\mathcal{Z}_{\mathrm{aux}}$, $\mathcal{Z}_s$, and $\mathcal{Z}_\Pi$ denote the two-size, sparse-only, and light-filtered auxiliary matching sums (requiring labels in $\mathcal{Z}_\Pi$ to meet every residual class of $\Pi$ in at most $r_0$ vertices). Given a denominator floor $b_0 > 0$ and a guard parameter $\varepsilon_{\mathrm{grd}} > 0$, define the two-denominator normalised count
\begin{equation}\label{eq:v7-two-denom}
Y(b_0) \;:=\; \sum_{M, \Pi} \frac{\bfone_{\{M, \Pi\text{ independent}\}}\,c_M\,\exp\bigl(\theta_{\mathrm{edge}}\,e(G[V_M])\bigr)}{\lambda(\theta_{\mathrm{edge}})^{\binom{|V_M|}{2} - |U|}\,\bigl[\mathcal{Z}_\Pi + \varepsilon_{\mathrm{grd}}\,\mathcal{Z}_s + b_0\bigr]} ,
\end{equation}
where $f' := |U|/\binom{|V_M|}{2}$, $\theta_{\mathrm{edge}} := -\ln(1 - f'/Q)$, and $\lambda(\theta_{\mathrm{edge}}) := Q + p e^{\theta_{\mathrm{edge}}}$.

\begin{lemma}[Small-pool clipped saddle weight, insertion bound, and rounding]\label{lem:sp-weight}
For $v = |V_M| \ge n/L^{\beta_{\mathrm{cut}}}$ and $j = k - |M| \ge k L^{-\beta_{\mathrm{cut}}}$, let $Z_f(u) := \sum_{i = 1}^f c_i e^{iu}$ and define the clipped saddle weight $w_M := \exp\widetilde S_f(v, j)$ by
\[
\widetilde S_f(v, j) \;:=\; \ln\Gamma(v + 1) - \ln\Gamma(j + 1) + \min_{u \in \calI_{\mathrm{clip}}}\bigl\{j\ln Z_f(u) - vu\bigr\},
\]
where $\calI_{\mathrm{clip}}$ is the compact interval of tilts $u$ for which the downward step ratio $\vartheta(u) := (c_{f - 1}/c_f)e^{-u} = f e^{q(f - 1) - u}$ lies in $[L^{-3\beta_{\mathrm{cut}}},\, 10]$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Uniform small-pool insertion bound.)} For every fitting label $W$ of size $i \in \{f + 1, f + 2\}$ with $M + W$ admissible,
\begin{equation}\label{eq:v7-smallpool-insert}
\frac{w_{M + W}}{w_M} \;\le\; \frac{C_p\,L^{3(i - f)\beta_{\mathrm{cut}}}\,k}{\mu_i Q_i(V_M)} \;\le\; \frac{C_p\,L^{6\beta_{\mathrm{cut}}}\,k}{\mu_i Q_i(V_M)}, \qquad Q_i(V_M) := \frac{(|V_M|)_i}{(n)_i} .
\end{equation}
In particular, $Q_i(V_M)^{-1} \le 2 L^{\beta_{\mathrm{cut}} i} = n^{(A\beta_{\mathrm{cut}} + o(1))\ell} = \exp(O(L\ell))$ and every single-label log deletion cost is $O(L\ell)$.
\item \emph{(Small-pool rounding and exponential moment.)} On any good matching $M$ whose minimising tilt $u$ lies strictly inside $\calI_{\mathrm{clip}}$ with $j\vartheta(u) \ge n/L^{O(1)}$, truncating the tilted law $\pi^{[f]}_i(u) = c_i e^{iu}/Z_f(u)$ at $f - i \le C'\sqrt{L}$ and solving the unimodular $2 \times 2$ integer system at $\{f - 1, f\}$ produces an integral residual histogram $(n_i)$ with $\sum n_i = j$, $\sum i n_i = v$, multinomial inverse $c_M \le \exp(O(L^{3/2})) \le e^{L^4}$, $c_M\sum_\Pi Q^{|U|} = w_M$, and uniform exponential moment $k^{-1}\sum_{t = 1}^k e^{(8/A)(s - T_t)_+} \le C_p'$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $i = f - m$ ($0 \le m \le f - 1$). Since $\binom{f}{2} - \binom{f - m}{2} = m(f - 1) - \binom{m}{2}$,
\[
\frac{c_{f - m} e^{(f - m)u}}{c_f e^{fu}} \;=\; \frac{(f)_m}{f^m}\,\vartheta(u)^m\, e^{-q\binom{m}{2}} .
\]
Across $\vartheta \in [L^{-3\beta_{\mathrm{cut}}}, 10]$, every term is nonnegative, the $m = 0$ term equals $1$, and the tail decays as $10^m e^{-q\binom{m}{2}}$, so $1 \le Z_f(u)/(c_f e^{fu}) \le C_1(p)$ uniformly on $\calI_{\mathrm{clip}}$. Evaluating $\widetilde S_f(v - i, j - 1)$ at the optimal clipped tilt $u$ of $(v, j)$ gives
\[
\frac{w_{M + W}}{w_M} \;\le\; \frac{j}{\mu_i Q_i(V_M)} \cdot \frac{c_i e^{iu}}{c_f e^{fu}} \cdot \frac{c_f e^{fu}}{Z_f(u)} .
\]
For $r' := i - f \in \{1, 2\}$, the upward extrapolation ratio is
\[
\frac{c_{f + r'} e^{(f + r')u}}{c_f e^{fu}} \;=\; \frac{f^{r'}}{(f + r')_{r'}}\,e^{-q\binom{r' + 1}{2}}\,\vartheta(u)^{-r'} \;\le\; \vartheta(u)^{-r'} \;\le\; L^{3 r' \beta_{\mathrm{cut}}},
\]
proving~\eqref{eq:v7-smallpool-insert}. Since $i = (A + o(1))L$ and $|V_M| \ge n/L^{\beta_{\mathrm{cut}}}$, we have $Q_i(V_M) = (1 - O(i^2/|V_M|))(|V_M|/n)^i \ge \frac{1}{2} L^{-\beta_{\mathrm{cut}} i}$, giving $Q_i(V_M)^{-1} \le 2\exp(\beta_{\mathrm{cut}} i\ell) = \exp(O(L\ell))$ and single-label log deletion cost $O(L\ell)$.

For~(2), for $m > C'\sqrt{L}$ the term weight is at most $10^m e^{-q\binom{m}{2}} \ll n^{-5}$, so the omitted tail has expected count and vertex sum $o(1)$. Setting $n_{f - m} := \lfloor j\pi^{[f]}_{f - m}(u)\rfloor$ for $2 \le m \le C'\sqrt{L}$ shifts $(n_{f - 1}, n_f)$ by $O(L)$ inside entries of order $j\vartheta(u) \ge n/L^{O(1)} \gg L$, keeping both entries positive with inverse multinomial probability $c_M \le \exp(O(\sqrt{L}\ln n) + O(L^2/(j\vartheta(u)))) = \exp(O(L^{3/2})) \le e^{L^4}$. Since $s - (f - m) = m + O(1)$ and $q = 2/A$, the exponential moment is bounded by $O(1) + C_2\sum_{m \ge 0} 10^m e^{(8/A)m - (2/A)\binom{m}{2}} \le C_p'$ uniformly.
\end{proof}

\begin{lemma}[Small-pool forced-block candidate counts]\label{lem:v7-forced-blocks}
Uniformly over one or two conditioning matchings of block sizes $s + O(1)$ (forced pair union $B_0$) with $\max_{i \in \{r, h\}} \mu_i \le n^{3 + o(1)}$, independent of pool sizes $|V_1|, |V_2|$, under $\Prob_p(\,\cdot \mid B_0\text{ absent})$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item The expected number of available intermediate candidates ($40 < h' < i - L^{0.7}$) is at most $n^{-10}$, and the expected total number of available candidates is at most $n^{3 + o(1)}$.
\item The expected number of available close candidates ($h' \ge i - L^{0.7}$) containing a free pair inside some residue $V_j$ is at most $n^{o(1)}$.
\item With $r_0 = \lceil\ell^2\rceil + 300$ and $R_0 = \lfloor r_0/2\rfloor$, the expected number of available close candidates containing $r_0 + 1$ vertices in some $V_j$ of which fewer than $R_0$ lie in any single opposite block is at most $n^{-10}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Items~(1) and~(2) follow verbatim from the proof of Lemma~\ref{lem:v62-forced-counts}\textup{(a)--(b)}, which uses only ambient degree $O(L)$ in $B_0$, $\max_i \mu_i \le n^{3 + o(1)}$, and $qi = 2L + O(\ell)$, with no dependence on $|V_j|/n$. For~(3) with growing $r_0 = \lceil\ell^2\rceil + 300$, fix the maximal block $B$ ($\le 2k \le n$ choices) and the $h' \ge i - L^{0.7}$ shared vertices ($\le L^{L^{0.7}} = n^{o(1)}$ choices). If $B$ lies in the opposite matching $3 - j$, then at least $r_0 + 2 - R_0 \ge 150$ of the $r_0 + 1$ vertices in $V_j$ lie in $V_j \setminus B$, hence are nonlocal outsiders costing $n Q^{h'} = n^{-1 + o(1)}$ each, giving $\le n \cdot n^{o(1)} \cdot (n^{-1 + o(1)})^{150} \ll n^{-10}$. If $B$ lies in matching $j$, then $B \cap V_j = \emptyset$, at most one opposite block $B'$ shares $> h'/2$ of the $h'$ vertices of $B$, and fewer than $R_0$ of the $r_0 + 1$ vertices lie in $B'$; each of the remaining $\ge 150$ vertices in $V_j \setminus B'$ is either a nonlocal outsider (cost $n^{-1 + o(1)}$) or lies in an opposite block $B'' \neq B'$ missing $\ge h'/2$ pairs into the $h'$ vertices (cost $L^2 Q^{h'/2} = n^{-1 + o(1)}$ per vertex), again summing to $\ll n^{-10}$.
\end{proof}

\begin{lemma}[Small-pool planting, pin removal, and one-row guard restoration]\label{lem:v7-plant-pin}
Assume $|V_1|, |V_2| \ge n/L^{\beta_{\mathrm{cut}}}$ and use $p_+ = p + C_p L^{\beta_{\mathrm{cut}} + 1}/n$ for close candidates (with the fixed close-candidate omission rule of Lemma~\ref{lem:v7-forced-blocks}). Let $H(P)$ be the planted expectation of $(R_{\mathrm{common}} + b_0)^{-j}$ ($j \in \{1, 2\}$) at slot assignments $P$, and $H_* := \Exp_p[(R_{\mathcal{D}} + b_0)^{-j} \mid B_0\text{ absent}]$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $\Exp_P[H(P)] = (1 + O(n^{-1 + o(1)})) H_*$, and prescribing $m'$ slots across both rows gives
\[
\Exp_{P \mid m'\text{ slot pins}}[H(P)] \;\le\; \bigl(1 + O(n^{-1 + o(1)})\bigr)\, e^{m' n^{-1 + o(1)}}\, H_* .
\]
\item In one row ($j = 1$) for the two-denominator count~\eqref{eq:v7-two-denom} with two exposed layers $\{r, h\}$ and cap $f = r - 2$, replacing the light-filtered sparse sum $\mathcal{Z}_{s, \Pi}$ in the guard term $\varepsilon_{\mathrm{grd}}\mathcal{Z}_s$ by the full sparse sum $\mathcal{Z}_s$ incurs relative error $o(1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We check all six sub-estimates uniformly in $|V_i| \ge n/L^{\beta_{\mathrm{cut}}}$ and $r_0 = \lceil\ell^2\rceil + 300$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{One-group insertion bound:} Let $B$ omit small-intersection candidates through $O(L)$ pairs, $K_B := (R_B + b_0)^{-1}$, and let $v$ be the normalised extension sum over $j'$ disjoint omitted small-intersection labels prescribing $a'$ distinct vertices from fixed polylogarithmic-size sets. Expanding the base matching $M$ and applying Harris extracts $\Prob(T\text{ passes} \mid M\text{ passes})$. By~\eqref{eq:v7-smallpool-insert}, each inserted label $W$ of size $i$ carries weight ratio at most $C_p L^{6\beta_{\mathrm{cut}}} k/(\mu_i Q_i(V_M))$. Exposing the $i - a''$ unprescribed vertices sequentially inside $V_M$ ($|V_M| \ge n/L^{\beta_{\mathrm{cut}}}$), dividing $\binom{|V_M| - a''}{i - a''}$ by $\binom{n}{i} Q_i(V_M) = \binom{|V_M|}{i}$ gives $(i)_{a''}/(|V_M|)_{a''} \le (i L^{\beta_{\mathrm{cut}}}/n)^{a''} = n^{-a'' + o(1)}$; at each step, the hit probability into the $\le O(L^2)$ boosted neighbours is at most $O(L^{\beta_{\mathrm{cut}} + 2}/n)$ with per-hit boost at most $Q^{-(80 + 2r_0)} = e^{O(\ell^2)} = n^{o(1)}$, multiplying to $(1 + n^{-1 + o(1)})^{O(L)} = 1 + o(1)$. Hence $\Exp[K_B^j v] \le n^{j' - a' + o(1)}\Exp[K_B^j]$.
\item \emph{Two-group bound:} For disjoint-pair groups $v_1, v_2$ avoiding each other's pairs, opposite-extended-block overlaps $\le 10$ raise the per-hit boost to $Q^{-(90 + 2r_0)} = n^{o(1)}$ and give $n^{-2 + o(1)}$. For $11 \le h' \le 0.1 i$, conditioning on $(N, T)$ gives $\le n^{3 - h' + o(1)} e^{q\binom{h'}{2}} \le n^{-8 + o(1)}$. For $0.1 i < h' \le 0.85 i$, total boosted pairs from $B_0 \cup U_1 \cup U_2$ inside $W$ number at most $(80 + 2r_0)i = O(L\ell^2) = o(L^2)$, dominated by the $-\Omega(L^2)$ availability saving. For $h' > 0.85 i$, the violating block lies in $(N, T)$ and avoids the prescribed pair $e$; each outsider misses at least $h' - 80 - 2r_0$ pairs, giving $n^{-2 + o(1)}$ for $s' = 1$ ($b' = 1$, $\le 2$ blocks) and $\le n^{-2.4 + o(1)}$ for $s' \ge 2$. Thus $\Exp[K_B^j \min(1, v_1)\min(1, v_2)] \le n^{-2 + o(1)}\Exp[K_B^j]$.
\item \emph{Transpositions and pin factor:} Neighboring assignments alter $O(L)$ row pairs with $G_+$ fixed, giving ratio $1 + O(n^{-1 + o(1)})$ by~(i) and pin factor $e^{m' n^{-1 + o(1)}}$.
\item \emph{$\tau$-derivative and Taylor shift:} Since $|U_i| = O(v_i L)$ and $v_i \ge n/L^{\beta_{\mathrm{cut}}}$, $f_i = |U_i|/\binom{v_i}{2} = O(L^{\beta_{\mathrm{cut}} + 1}/n)$. The $\tau$-derivative over $\le n^2$ pairs costs $\le n^2 f_i \cdot n^{-2 + o(1)} = n^{-1 + o(1)}$ by~(i)--(ii), and the $O(f_1^2 + f_2^2 + f_1 f_2)$ final Taylor shift costs $O(L^{2\beta_{\mathrm{cut}} + 2} n^{-1 + o(1)}) = n^{-1 + o(1)}$.
\item \emph{Removing baseline lightness and lowering $p_+$ to $p$:} At $\tau = 0$, a small-intersection label meeting a residual class $C$ in $h' \ge r_0 + 1$ vertices contributes at most $\sum_{h' = r_0 + 1}^f n \cdot L^{6\beta_{\mathrm{cut}}} n (e^{40 q} L^{\beta_{\mathrm{cut}} + 3}/n)^{h'} \ll n^{-200}$. Lowering $p_+$ to $p$ costs $O(L^2(p_+ - p)) n^{o(1)} = n^{-1 + o(1)}$ by Harris and Lemma~\ref{lem:v7-forced-blocks}\textup{(2)}. This proves~(1).
\item \emph{One-row restoration of full $\mathcal{Z}_s$:} In one planted row $(M, \Pi)$, every residual class $C \in \Pi$ has size $|C| \le f = r - 2$. By Harris against the inverse denominator, we bound the expected number of available sparse $r$-labels $W$ meeting some $C \in \Pi$ in $h' \ge r_0 + 1$ vertices. For $r_0 + 1 \le h' \le 0.9 r$, saving $\binom{h'}{2}$ pairs inside $C$ gives $\le n^{3 - h' + o(h')} e^{q\binom{h'}{2}} \ll n^{-200}$. For $h' > 0.9 r$, every $r$-label has $s' := r - h' \ge 2$ outsiders outside $C$; since $C \subset V_M$ is disjoint from $M$, all $h' s'$ cross-pairs between the $s'$ outsiders and $C$ are free, costing $n \cdot L^2 \cdot n^2 \cdot n^{-(4 - o(1))} = n^{-1 + o(1)}$ at $s' = 2$ and $\le n^{-1.4 + o(1)}$ for $s' \ge 3$. (By contrast, an $h$-label has $h = f + 1$, where $s' = 1$ gives $n^{o(1)}$, which is why only $\mathcal{Z}_s$ and never $\mathcal{Z}_\Pi$ drops the light filter.)
\end{enumerate}
\end{proof}

\begin{lemma}[Small-pool two-row fields, integrated removal, second-moment budgets, and transfer]\label{lem:v7-field-removal}
In two rows with pools $v_1, v_2 \ge n/L^{\beta_{\mathrm{cut}}}$, intersection $w_{\mathrm{int}} := |V_1 \cap V_2|$, fractions $f_i = |U_i|/\binom{v_i}{2} = O(L^{\beta_{\mathrm{cut}} + 1}/n)$, a denominator floor $\mathfrak{M} \ge e^{L^{10}}$, exposed internal pair union $B_e$, $\mathsf{h}_i := |B_e \cap \binom{V_i}{2}|$, and $\mathsf{c}_i := |U_i \cap \binom{V_{3 - i}}{2}|$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Two-row field Taylor expansion.)} The field Taylor error is $O(n^2 (L^{\beta_{\mathrm{cut}} + 1}/n)^3 + nL(L^{\beta_{\mathrm{cut}} + 1}/n)^2) = O(L^{3\beta_{\mathrm{cut}} + 3}/n) = o(1)$, and the non-exposed multiplier is bounded by
\[
\exp\!\left\{q'\Xi + \frac{p}{Q}\!\left[f_1 f_2\binom{w_{\mathrm{int}}}{2} - \sum_{i = 1}^2(f_{3 - i}\mathsf{c}_i + f_i\mathsf{h}_i)\right] + o(1)\right\} ,
\]
where $\Xi$ counts shared internal pairs outside exposed-exposed cells and $q' := q + O(L^{\beta_{\mathrm{cut}} + 1}/n)$ satisfies $(q' - q)\binom{a}{2} = o(1)$.
\item \emph{(Integrated removal of large mixed blocks.)} Erasing both rows' exposed blocks carrying mixed records of size $\ge 0.85 s$ (leaving reduced matchings $N_1, N_2$ and forced pairs $B_e'$) satisfies
\[
Q^{|B_e|} H_* \;\le\; \bigl(1 + o(1)\bigr) Q^{|B_e \setminus B_e'|}\, n^{C_1\ell\, j_{\mathrm{med}}}\, \Exp_p\bigl[\bfone_{\{B_e'\text{ absent}\}}(\mathcal{Z}_{\mathrm{aux}} + \mathfrak{M})^{-2}\bigr],
\]
where $j_{\mathrm{med}}$ counts mixed records in $[R_0, 0.85 s)$ and $C_1 = C_1(p, \beta_{\mathrm{cut}}) > 0$.
\item \emph{(Small-mark window error budgets and transfer.)} On the small-mark window $m_{\mathrm{marked}} \le n/L^{10\beta_{\mathrm{cut}} + 10}$ and $n w_{\mathrm{int}}/(v_1 v_2) \le \rho + \delta'$:
\begin{itemize}[nosep]
\item for $m' \le n^{0.35}$, pin and factorial errors are $1 + o(1)$, $|\mathsf{c}_i - f_i\binom{w_{\mathrm{int}}}{2}| \le n^{0.8}$ outside $\exp(-n^{0.5})$, and $h = 2$ marks cancel the signed field identically (since $w_{\mathrm{int}} \le \sqrt{v_1 v_2}$ gives $f_1 f_2 \binom{w_{\mathrm{int}}}{2} = O(L^2)$ and $f_i\mathsf{h}_i = O(L^2)$ independently of $\beta_{\mathrm{cut}}$);
\item small ($3 \le h' < R_0$) and medium ($R_0 \le h' < 0.85 s$) marks with the removal surcharge $n^{C_1\ell}$ sum to $O(n^{-1 + o(1)})$ and $\exp(-\Omega(L\ell^2)) \ll n^{-10}$ respectively (because at $h' = R_0 \sim \frac{1}{2}\ell^2$, $-h' L$ dominates $+C_1 L\ell + O(\ell^4)$);
\item large mixed marks ($h' \ge 0.85 s$) satisfy $v_i'/v_i = 1 + O(L^{-9\beta_{\mathrm{cut}} - 10})$ and $n w'/(v_1' v_2') \le \rho + \delta' + O(L^{-8\beta_{\mathrm{cut}} - 10})$, yielding the same single-mark intensity bound $L^{6\beta_{\mathrm{cut}}} C k^2 (h')!\allowbreak\binom{a}{h'}^2 e^{q'\binom{h'}{2}} n^{-h'}\allowbreak(\rho + \delta' + o(1))^{h'}$ as large ordinary marks, while $n^{0.35} < m' \le n/L^{10\beta_{\mathrm{cut}} + 10}$ has tail $e^{-c n^{0.35}}$;
\item pair-at-a-time graph transfer of smooth functions of $(\ln\mathcal{Z}_{\mathrm{aux}}, \ln\mathcal{Z}_s)$ incurs total derivative cost $n^{o(1)}$.
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
Item~(1) is Lemma~\ref{lem:imp-edge-cells}\textup{(a)} at $\beta = \beta_{\mathrm{cut}}$. For~(2), apply Harris to $\{B_e \setminus B_e'\text{ absent}\}$ and $(\mathcal{Z}_{\mathcal{D}} + \mathfrak{M})^{-2}$ (after dropping the nonnegative guard term $\varepsilon_{\mathrm{grd}}\mathcal{Z}_s$ on the small-mark window). By Lemma~\ref{lem:v7-forced-blocks}, the single union of decreasing exceptions (intermediate omissions $\le n^{-10}$; small-intersection labels with $> 40$ vertices in an erased block $\le n^{-37 + o(1)}$; close existential omissions $\le n^{-10}$; close labels with $\ge R_0$ vertices in a large mixed record $T \subset V_1' \cap V_2'$ $\le n^{1 - R_0 + o(1)} \ll n^{-100}$; more than one omitted close label per surviving medium-recorded block; and $> n^5$ available labels $\le n^{-2 + o(1)}$) has probability $o(1)$ and is absorbed once by Harris. On the complement, deleting the $\le j_{\mathrm{med}}$ omitted labels from any matching $N$ of $\mathcal{Z}_{\mathrm{aux}}$ preserves admissibility by downward closure of the cutoffs and costs at most $n^5 \cdot C_p L^{6\beta_{\mathrm{cut}}} k\ell Q_i(V)^{-1} \le n^{C_1\ell/2}$ per label by~\eqref{eq:v7-smallpool-insert}; squaring gives $n^{C_1\ell j_{\mathrm{med}}}$.

For~(3): on $m' \le n^{0.35}$, the pin cost $\exp(2m' n^{-1 + o(1)})$ and factorial cost $\exp(O((m')^2/v_i)) = \exp(O(n^{-0.3} L^{\beta_{\mathrm{cut}}}))$ are $1 + o(1)$. Under the uniform permutation on $V_i$, each transposition moves $\mathsf{c}_i$ by at most $2f = O(L)$, so McDiarmid~\cite{McDiarmid2002} bounds $\Prob(|\mathsf{c}_i - f_i\binom{w_{\mathrm{int}}}{2}| > n^{0.8}) \le 2\exp(-c n^{1.6}/(v_i L^2)) \ll e^{-n^{0.5}}$, while $f_{3 - i} n^{0.8} = o(1)$ and $2m'$ pins shift $\Exp[\mathsf{c}_i]$ by $O(n^{0.35} L)$. Since $w_{\mathrm{int}} \le \sqrt{v_1 v_2}$ gives $f_1 f_2\binom{w_{\mathrm{int}}}{2} = O(L^2)$ and $\mathsf{h}_i \le \frac{1}{2} a v_i$ gives $f_i\mathsf{h}_i = O(L^2)$ independently of $\beta_{\mathrm{cut}}$, the shift $e^{q'} - 1 - p/Q = O(L^{\beta_{\mathrm{cut}} + 1}/n)$ alters $h = 2$ intensities by $o(1)$, cancelling the signed field identically. For mixed medium marks $R_0 \le h' < 0.85 s$, the log intensity is at most $2L - h' L + (\beta_{\mathrm{cut}} + 2) h'\ell + \frac{q'}{2}(h')^2 + C_1 L\ell + O(h')$, which is $-\frac{1}{2} L\ell^2(1 - o(1))$ at $h' = R_0$ and $\le -0.1275 A L^2$ at $h' = 0.85 s$; convexity yields $\exp(-\Omega(L\ell^2))$. For large mixed marks, $|\bigcup\mathcal{X}_i| \le 2 m_{\mathrm{marked}}$ gives $v_i'/v_i = 1 + O(m_{\mathrm{marked}}/v_i) = 1 + O(L^{-9\beta_{\mathrm{cut}} - 10})$, hence $(v_{3 - i}'/v_{3 - i})^{h'} = 1 + o(1)$ and $n w'/(v_1' v_2') \le \rho + \delta' + O(L^{-8\beta_{\mathrm{cut}} - 10})$; sequential sampling of the remaining $j - h' \le (0.15 + o(1))j$ vertices in $V_i'$ hits an opposite block with probability $O(L^{\beta_{\mathrm{cut}} + 2}/n)$ and boost $\le n^{0.3 + o(1)}$, contributing $1 + o(1)$ per block. On $n^{0.35} < m' \le n/L^{10\beta_{\mathrm{cut}} + 10}$, pin and factorial costs are $e^{o(m')}$, dominated by $e^{c h'}$ to $e^{-c n^{0.35}}$. Finally, pair-at-a-time graph transfer caps every single-label log increment at $O(L\ell)$ by~\eqref{eq:v7-smallpool-insert}; bounded overlaps cost $n^{-2 + o(1)}$ per pair, opposite-base overlaps $> 10$ cost $O(L\ell) n^{-2 + o(1)}$ by Lemma~\ref{lem:v7-plant-pin}, and mutual overlaps $> 10$ cost $O(L\ell) n^{-2 + o(1)}$, summing to $n^{o(1)}$ over $\binom{n}{2}$ pairs.
\end{proof}

\section{Colour-Class Profiles and the Equitable Gap}
\label{sec:profile-equitable}

In the companion paper~\cite{PaperI} (recalled in Section~\ref{subsec:imp-context}), we proved that for $n^{-2/3}(\ln n)^2 \ll p \le C/\ln n$, the equitable chromatic number $\chi_{\mathrm{eq}}(G)$ remains concentrated on two explicit consecutive values. At constant densities $p \in (0, 1)$, by contrast, colourings in the feasible band spread across an entire discrete-Gaussian tail of class sizes. In this section we give a short, uniform all-$p$ argument locating $\chi(G)$ to polynomial precision around an explicit concave-program centre $K^\circ$, proving that \emph{every} near-optimal colouring shares the limiting profile $f$, and deducing a universal $\Omega(n/\ln^3 n)$ gap between $\chi_{\mathrm{eq}}(G)$ and $\chi(G)$ across the entire feasible band for all $p \in (0, 1)$.

\subsection{Explicit First-Moment Centre, Universal Profile, and Equitable Gap}
\label{subsec:v62-profile-statement}

Fix $p \in (0, 1)$ and retain $Q := 1 - p$, $A := 2H = -2/\ln Q$, $L := \ln n$, $a := \alpha_+$, $b := a - 1$, $\mu_s := \binom{n}{s}Q^{\binom{s}{2}}$, $s_0 := A\ln(n/s_0)$, $k_0 := n/s_0$, $D := s_0^2/A$, $m := A - x$, and $J_* := \max\{j \ge 0 : M_j \ge 1\}$ for $b$-matchings. Let $f = (f_j)_{j \ge 0}$ be the limiting class-size deficit profile from Theorem~\ref{thm:v6-global-phase}: $f = P_{H, m}$ in the free phase $x \ge x_c(H)$, and the packed profile $f_0 = t_p(x) := J_H^{-1}(x)$, $f_j = (1 - t_p)P_{H, m/(1 - t_p) - 1}(j - 1)$ ($j \ge 1$) in the packed phase $x_-(H) < x \le x_c(H)$.

For real $k > 0$, define the concave Stirling relaxation $F_n(v) := \ln(n!) + \sum_{s \le b}[v_s\ln(Q^{\binom{s}{2}}/s!) - v_s\ln v_s + v_s]$ for unordered partitions of class-size vector $v = (v_s)_{s \le b}$ (differing from $\ln\Exp_p[Z_v]$ by $O(L^2)$ at integer vectors), and set
\begin{equation}\label{eq:v62-Psi}
\Psi(k) \;:=\; \max_{\substack{\sum_{s \le b} v_s = k,\; \sum_{s \le b} s v_s = n\\ v_s \ge 0,\; v_b \le J_*}} F_n(v),
\end{equation}
letting $K^\circ$ be the unique zero of $\Psi$ near $k_0$.

We prove Theorem~\ref{thm:v62-profile-equitable} by passing to any convergent subsequence $x_n \to x \in X$ (continuity at $x_c$ and compactness yield the uniform statement over $X$, using $f(x_n)$ with deficit $j = b - s$ and zero reference mass for $j < 0$). In the free phase $x > x_c(H)$, the concave program~\eqref{eq:v62-Psi} yields the explicit expansion
\begin{equation}\label{eq:v62-Kcirc-exp}
K^\circ \;=\; k_0 + \frac{k_0}{D}\Bigl[\tfrac{1}{2}\ln(2\pi s_0) - 1 - \frac{m^2}{A} - \ln Z_H(z) + z m + o(1)\Bigr],
\end{equation}
where $z$ solves $(\ln Z_H)'(z) = m$, and the unexpanded root $K^\circ$ satisfies $|\chi(G) - K^\circ| \le n^{1 - \delta}$ whp (error $o(n/\ln^r n)$ for every fixed $r > 0$).

\begin{remark}[Relation to Heckel--Panagiotou and Theorem~\ref{thm:v62-allp-feasible}]\label{rem:v62-hp-credit}
In the free phase, polynomial-error concentration around the first-moment centre builds on the tame-colouring mechanism of Heckel and Panagiotou~\cite[Theorem~2.5]{HeckelPanagiotou2023} together with the all-$p$ prefix inequality of Theorem~\ref{thm:v6-global-phase}. What is new in Theorem~\ref{thm:v62-profile-equitable} is the packed-phase regime $x_-(H) < x \le x_c(H)$, the short uniform proof requiring no density restriction on $p \in (0, 1)$, and the explicit profile rigidity and equitable gap~\eqref{eq:v62-eq-gap} across all $p \in (0, 1)$. While Theorem~\ref{thm:v62-allp-feasible} sharpens the fluctuation scale around $z_n$ to $n^{\beta_n + o(1)}$, Theorem~\ref{thm:v62-profile-equitable}\textup{(a)} directly identifies the macroscopic centre $K^\circ$ via~\eqref{eq:v62-Psi} to every power of $1/\ln n$, and parts~\textup{(b)--(c)} govern \emph{all} near-optimal colourings simultaneously.
\end{remark}

\subsection{Crude-Precision Second Moment and Prefix Control}
\label{subsec:v62-profile-proof}

For a class-size profile $\kappa = (k_j)_{j \ge 0}$ ($k_j$ classes of size $b - j$), let $Z_\kappa$ count proper vertex partitions of $G(n, p)$ of profile $\kappa$. For any sub-profile $i \le \kappa$ (componentwise), let $M(i)$ be the expected number of disjoint independent families of profile $i$, and define
\[
\Pi(i) \;:=\; \frac{\prod_j \binom{k_j}{i_j}^2}{M(i)} .
\]

\begin{lemma}[Coarse overlap bound]\label{lem:v62-coarse-overlap}
Set $\zeta := 1/40$, and suppose all active class sizes of $\kappa$ lie in $[(1 - \zeta)b, b]$ and $\Pi(i) \le \exp(n^{1 - c})$ for every $i \le \kappa$ (for some fixed $c > 0$). Then there exists $c' > 0$ such that
\[
\frac{\Exp_p[Z_\kappa^2]}{(\Exp_p[Z_\kappa])^2} \;\le\; \exp\bigl(n^{1 - c'}\bigr) .
\]
\end{lemma}

\begin{proof}
The ratio equals $\Exp[\prod_{C, D} Q^{-\binom{|C \cap D|}{2}}]$, where $C$ ranges over classes of a fixed partition of profile $\kappa$ and $D$ over a uniform random one. Call a cell $C \cap D$ \emph{large} if $|C \cap D| \ge (1 - \zeta)b$; large cells form a partial matching between classes.

\smallskip\noindent\emph{(i) Large cells.}
Give the random partition labelled slots. For a fixed matching of class pairs $(C_s, D_s)$ with exact cell sizes $l_s$ ($h := \sum l_s$), force the indicated vertex-to-slot placements (so no vertex or slot is counted twice). Because $(n)_{l_s}/n^{l_s} \le 1$, the count times probability times weight is at most
\[
\frac{1}{(n)_h}\prod_s \binom{|C_s|}{l_s}\binom{|D_s|}{l_s} l_s!\, Q^{-\binom{l_s}{2}}
\;\le\; e^{\Lambda(h)} \prod_s \frac{\binom{|C_s|}{l_s}\binom{|D_s|}{l_s}}{\mu_{l_s}}, \qquad e^{\Lambda(h)} := \frac{n^h}{(n)_h} .
\]
For $l \ge (1 - \zeta)b$, $\mu_{l - 1}/\mu_l = l Q^{-(l - 1)}/(n - l + 1) \ge n^{0.9}$, so any imperfect cell with defect $e := (|C| - l) + (|D| - l) \ge 1$ has weight at most $b^e (\mu_{|C|}\mu_{|D|})^{-1/2} n^{-0.45 e}$. Let $i, i'$ be the profiles of the matched classes on the two sides, $m' := |i| = |i'|$, and $w$ the number of imperfect cells. Choosing the $w$ imperfect classes on each side and pairing them in $\le \binom{m'}{w}^2 w!$ ways leaves $p_j$ perfect matches of type $j$ with $\prod p_j!$ bijections. Setting $u_j := i_j - p_j$, $v_j := i_j' - p_j$, the multinomial theorem gives $\prod i_j! \ge \prod p_j!\prod u_j! \ge \prod p_j!\,w!/b^w$ (and likewise for $i'$), uniformly before summing choices; hence $w!\prod p_j! \le b^w(\prod i_j!\, i_j'!)^{1/2}$. Using $M(i) = e^{-\Lambda(h_i) + O(L)}\prod_j \mu_{b - j}^{i_j}/i_j!$ and $h \le \min(h_i, h_{i'})$, summing over $w$ yields at most
\[
e^{O(L)}\bigl(\Pi(i)\Pi(i')\bigr)^{1/2}\sum_{w \ge 0}\binom{m'}{w}^2 n^{-0.39 w} \;\le\; \bigl(\Pi(i)\Pi(i')\bigr)^{1/2}\exp(O(n^{0.805})) .
\]
There are $e^{O(L^2)}$ pairs $(i, i')$.

\smallskip\noindent\emph{(ii) Remaining cells.}
Keep the exact large-cell indicator (which forbids additional large hits) until after bounding the remaining small-cell weight. If $n' := n - h \le n^{1 - c_1}$, apply the deterministic bound $Q^{-n' b/2} \le \exp(O(n^{1 - c_1}L))$ directly on the exact event. Otherwise, replace the remaining small-cell weight by a nonnegative expansion over cells outside the matching with a $1$ term and witnesses of sizes $2 \le l < (1 - \zeta)b$, and \emph{only then} discard all restrictions except the forced placements of~(i). Under the resulting uniform bijection on the remaining $n'$ slots, simultaneous witnesses occupying $t$ slots have factor $1/(n')_t \le (e/n')^t$; relaxing compatibility bounds the factor by
\[
\exp\Biggl((2k)^2\sum_{2 \le l < (1 - \zeta)b} \binom{b}{l}^2 l!\Bigl(\frac{e}{n'}\Bigr)^l Q^{-\binom{l}{2}}\Biggr) .
\]
Since $Q^{-\binom{l}{2}} = \exp(l(l - 1)/A)$ and $(l - 1)/A \le (1 - \zeta)L$, taking $c_1 \le \zeta/4$ makes terms with $l > 4/\zeta$ at most $n^{-l\zeta/2}$, while terms with $l \le 4/\zeta$ contribute at most $L^{O(1)}(n/n')^2 \le n^{3 c_1}$, giving total factor $\le \exp(n^{4 c_1})$. Taking $c' < \min(c, c_1, 0.05)$ finishes the proof.
\end{proof}

Now inspect the saddle of~\eqref{eq:v62-Psi}. Without the $b$-cap, the unconstrained maximiser satisfies $k_s = e^{\lambda + \tau s}Q^{\binom{s}{2}}/s!$, whose log-differences decrease by at least $1/H$ per step; hence $k_{b - j} \le C k e^{-j^2/(2H) + Cj}$, sizes below $(1 - \zeta)b$ contribute $< 1/n$, and $k_{b-j}/k\to P_{H,m}(j)$ for the unconstrained profile, equal to $f_j$ only when $x\ge x_c$. When the cap is active (necessarily so eventually for $x<x_c(H)$, with either status possible at equality), $k_b = J_*$ and the remaining sizes form the analogous strictly log-concave saddle, which exists because $x > x_-(H)$ is equivalent to $1 - t_p < m$. Duality makes the saddle value the true maximum, rounding costs $O(L^2)$, the slope is $\partial\Psi/\partial k = -\lambda = (1 + o(1))A L^2$, and shifting $k_b$ by $1$ changes the optimum by $O(1)$ while $k_b/k$ is bounded away from $0$. At $x_c$ both limiting profiles agree. To see that the root exists, use Stirling's formula at $k_0$. The saddle value there is $O(k_0\ln L)$, including the bounded cost per class of the cap on compact interior sets. The positive slope is uniform for $|k-k_0|\le C k_0\ln L/D$ for fixed $C$. For $C$ sufficiently large the endpoint signs are opposite. Fix $c_3 > 0$ small, set $k := \lceil K^\circ + n^{1 - c_3}\rceil$, tighten the cap to $J_* - \lceil n^{1 - c_3}\rceil$, and obtain the integer profile $\kappa$ truncated to $[(1 - \zeta)b, b]$ by flooring all coordinates except deficits $1$ and $2$ (which uniformly carry $\Theta(k)$ mass) and solving those two coordinates for the total count and vertex sum (losing $O(n^{1-c_3})$ for tightening and $O(L^2)$ for rounding, against a gain $\sim A L^2 n^{1-c_3}$ from increasing $k$, so $\ln M(\kappa) \ge 0$).

\begin{lemma}[Sub-profile bound]\label{lem:v62-subprofile}
For $c_3 > 0$ sufficiently small, there exists $c > 0$ such that $\Pi(i) \le \exp(n^{1 - c})$ for every $i \le \kappa$.
\end{lemma}

\begin{proof}
Let $|i| = y k$ and let $h$ be the number of vertices covered by $i$. Up to $O(L)$, $\ln M(i) = \sum_j (i_j\ln\mu_{b - j} - \ln i_j!) - \Lambda(h)$ with $\Lambda(h) \le n I(h/n)$, and $\prod_j\binom{k_j}{i_j} \le \binom{k}{|i|}$. Recall from Theorem~\ref{thm:v6-global-phase} that with $Q_f$ the quantile function of $f$, $\Phi(y) := A I(y) - \int_0^y (x + Q_f)$ satisfies $\Phi(0) = \Phi(1) = 0$ and $\Phi < 0$ on $(0, 1)$, except $\Phi(t_p) = 0$ when $x \le x_c(H)$. Fix $0 < c_2 < x/8$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{$y \le n^{-c_2}$:} Each class gains $(x - o(1))L$ while $\Lambda(h) = O(h^2/n)$, so $\ln M(i) \ge 0$ and $\ln\Pi(i) \le 2|i|L \le n^{1 - c_2/2}$.
\item \emph{$n^{-c_2} \le y \le y_0$ (small constant):} $\ln M(i) \ge |i| x L/2$, beating $2|i|(c_2 L + 1)$.
\item \emph{$y_0 \le y \le 1 - y_1$, bounded away from $t_p$:} Prefixes minimise $\sum_j i_j(x + j)$, giving $\ln M(i) \ge k L(-\Phi(y) - o(1)) \ge c k L$, beating $e^{O(k)}$.
\item \emph{Neighbourhood of the interior zero set (including sequences $x_n \downarrow x_c(H)$ from the free side):} Write $t := t_p(x)$ also just above $x_c(H)$ and $b_0 := k_b/k$; by continuity at $x_c(H)$, both $|y - t|$ and $|b_0 - t|$ are arbitrarily small in a small neighbourhood of the interior zero set of $\Phi$. Set $r_0 := k_b - i_0$ and $s' := \sum_{j \ge 1} i_j$. If $\min(r_0, s') \ge 2\eta k$, exchanging that many selected positive deficits for unselected zeros reduces the deficit sum by $\ge 2\eta k$, giving $\ln M(i) \ge \eta k L/2$ since the prefix gap is nonnegative. Otherwise $s' - r_0 = k(y - b_0)$ gives $\max(r_0, s') \le 4\eta k$. Summing the uniformly negative adjacent log ratios $\ln(M_{j + 1}/M_j) = (x - K_H(t) + O(\eta) + o(1))L$ \emph{backwards} from $J_*$ (where $M_{J_*} \ge 1$) yields
\[
\ln M_{i_0} \;\ge\; c' L(J_* - i_0) \;\ge\; c' L(r_0 + n^{1 - c_3}) .
\]
Each added non-$b$ class adds at least $(1 + x - K_H(t) - O(\eta) - o(1))L > c_4 L$ (strictly positive since $K_H(t_c) = m_c t_c/(1 - t_c) < 1$ by~\eqref{eq:v6-geom-sand} and continuity slightly above $x_c(H)$). Thus $\ln M(i) \ge c_4 L(r_0 + s' + n^{1 - c_3})$, beating $2(r_0 + s')\ln(2ek/(r_0 + s'))$ whenever $r_0 + s' > n^{1 - c}$, while for $r_0 + s' \le n^{1 - c}$ the binomials are $\le \exp(O(n^{1 - c}L))$.
\item \emph{$n^{-c_2} \le \epsilon := 1 - y \le y_1$:} Comparing with $\kappa$, the $\epsilon k$ omitted classes have mean deficit $\le C + C\sqrt{\ln(1/\epsilon)}$ by the discrete-Gaussian tail. Omitting them gains $\ge (1 - \zeta - o(1))A\ln(1/\epsilon)$ per class (in units of $L$) from $\Lambda$ and loses at most $x + C + C\sqrt{\ln(1/\epsilon)} + 3 c_2$, giving $\ln M(i) \ge \ln M(\kappa) + \epsilon k L\cdot (A/2)\ln(1/\epsilon)$, beating $\binom{k}{\epsilon k}^2$.
\item \emph{$\epsilon \le n^{-c_2}$:} All terms change by at most $\epsilon k \cdot O(L^2) \le n^{1 - c_2/2}$.
\end{enumerate}
This establishes $\Pi(i) \le \exp(n^{1 - c})$ uniformly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:v62-profile-equitable}]
\textup{(a)}~By Lemmas~\ref{lem:v62-coarse-overlap} and~\ref{lem:v62-subprofile} and Cauchy--Schwarz, $\Prob_p(\chi \le k) \ge \exp(-n^{1 - c'})$. Because vertex exposure is $1$-Lipschitz, $\Prob_p(\chi \le \Exp_p[\chi] - u) \le \exp(-2u^2/n)$, forcing $\Exp_p[\chi] \le k + n^{1 - c'/2}$ and $|\chi - \Exp_p[\chi]| \le \sqrt{n}\,L$ whp. For the lower bound and parts~\textup{(b)--(c)}, use the exact supporting-plane identity at the real optimiser $v^*$ of~\eqref{eq:v62-Psi} at $k = K^\circ$ (writing $P^* := v^*/K^\circ$, dual colour slope $-\lambda_* = (1 + o(1))A L^2$, and nonnegative cap multiplier $\beta_* = O(1)$, zero when slack). For \emph{any} nonnegative profile $v$ of classes $\le b$ covering $n$, with total count $k' := \sum v_s$ and empirical law $P := v/k'$ (even if $v_b > J_*$ slightly outside the cap, where the constrained program at $k'$ may be infeasible),
\begin{equation}\label{eq:v62-support-plane}
F_n(v) \;=\; (-\lambda_*)(k' - K^\circ) + \beta_*(v_b - v_b^*)
- k' D_{\mathrm{KL}}(P \Vert P^*)
- \bigl[k'\ln(k'/K^\circ) - k' + K^\circ\bigr] .
\end{equation}
The last bracket is nonnegative. Whp $\alpha(G) \le a$, $N_a \le n^{x + \varepsilon}$ ($x + \varepsilon < 1$), and every occurring profile of sizes $\le b$ satisfies $F_n(v) \ge -L^3$ and $v_b \le J_* + O(L^2)$ (by Markov over the $e^{O(L^2)}$ profiles, transferring simultaneously to $G(n, m)$ by monotonicity of occurrence). Splitting one vertex off each $a$-class in any colouring gives $k' \le k + n^{x + \varepsilon}$ with $\beta_*(v_b - v_b^*) \le O(L^2)$ by complementary slackness, forcing $k' \ge K^\circ - O(L)$ via~\eqref{eq:v62-support-plane}. Monotonicity in edges transfers Theorem~\ref{thm:v62-profile-equitable}\textup{(a)} to $G(n, m)$ (since $\Bin(\binom{n}{2}, p)$ falls on each side of $\lfloor p\binom{n}{2}\rfloor$ with probability $\ge \frac{1}{3}$). Direct evaluation of the unconstrained saddle of~\eqref{eq:v62-Psi} yields~\eqref{eq:v62-Kcirc-exp}.

\smallskip\noindent\textup{(b)--(c)}~For any proper colouring with $k \le \chi + o(n/L^3)$ colours, splitting $a$-classes yields $k' - K^\circ \le o(n/L^3)$ whp. By~\eqref{eq:v62-support-plane}, $k' D_{\mathrm{KL}}(P \Vert P^*) = o(k')$ uniformly over all such colourings; Pinsker's inequality, convergence $P^* \to f$, and the $o(k')$ changed classes establish~(b). For~(c), put $d_0 := \min_{x \in X}\min_{j \in \{0, 1, 2\}} f_j(x) > 0$. Any equitable colouring uses at most two adjacent class sizes, hence misses at least one of $\{b, b - 1, b - 2\}$ and sits at total-variation distance $\ge d_0$ from $f$ (and $\ge d_0/2$ from $P^*$ after splitting $a$-classes). If $\chi_{\mathrm{eq}} \le \chi + c n/L^3$, the positive allowance on the right-hand side of~\eqref{eq:v62-support-plane} is at most $(A + o(1))c n/L + o(n/L)$, whereas Pinsker gives $k' D_{\mathrm{KL}}(P \Vert P^*) \ge k' d_0^2/2 \sim d_0^2 n/(2 A L)$, a contradiction for every $0 < c < d_0^2/(4 A^2)$. This proves~\eqref{eq:v62-eq-gap} directly in both models without assuming monotonicity of $\chi_{\mathrm{eq}} - \chi$.
\end{proof}


\section{The Jammed Phase: Exact Identity, Gaussian Limit Law, and Second-Order Location}
\label{sec:jammed}

Throughout this section we fix $p \in (1 - e^{-2}, 1)$ (so $Q := 1 - p$, $q := -\ln Q = 1/H$, and $A := 2H = 2/q \in (0, 1)$). Write $L := \ln n$, $\ell := \ln L$, $B_i := \binom{i}{2}$, $p_i := Q^{B_i}$, $\mu_i := \binom{n}{i} p_i$, $a := \alpha_+ = \max\{i : \mu_i \ge 1/\ell\}$, $b := a - 1$, $d := a - 2$, $x_n := (\ln\mu_a)/L$, $s_0 := A\ln(n/s_0)$, and $k_0 := n/s_0$. A \emph{label} is a vertex subset, \emph{present} if independent in the graph. Let $N_i$ and $\nu_i$ count present labels and the maximum number of pairwise disjoint present labels of size $i$, and write $G_p := G(n, p)$ and $G_m := G(n, \lfloor p\binom{n}{2}\rfloor)$. Set
\[
I(t) := t + (1 - t)\ln(1 - t), \qquad J_H(t) := \frac{A\,I(t)}{t}, \qquad K_H(t) := -A\ln(1 - t) .
\]
Let $m_* \in (0, A)$ be the unique root of $1 - m_* + A\ln m_* = 0$, $t_- := 1 - m_*$ (solving $K_H(t_-) = t_-$), and $x_- := x_-(H) = A - m_* = J_H(t_-)$.

\begin{lemma}[Analytic jammed-phase inequalities]\label{lem:jam-ineq}
For every $A \in (0, 1)$ and $x \in (0, x_-(H))$, putting $t := J_H^{-1}(x) \in (0, t_-)$ and $\gamma := K_H(t) - x$,
\begin{equation}\label{eq:jam-ineq}
0 \;<\; x \;<\; \gamma \;<\; 1 - A, \qquad x \;<\; x_-(H) \;<\; \frac{3}{10} \;<\; \frac{1}{3} .
\end{equation}
\end{lemma}

\begin{proof}
Since $K_H(t) - 2J_H(t) = A\sum_{j \ge 2}(j - 1)t^j/[j(j + 1)] > 0$, we have $\gamma = K_H(t) - J_H(t) > J_H(t) = x$. By Theorem~\ref{thm:v6-global-phase}, $t < t_-$ implies $K_H(t)/t < 1$, whence $1 + x - K_H(t) = 1 + A - K_H(t)/t > A$, i.e.\ $\gamma < 1 - A$. Writing $m_* = r^2$ with $r = e^{-z}$ ($z > 0$) gives $A = r\sinh(z)/z$. The function $h(z) := z(2 + \cosh z) - 3\sinh z$ satisfies $h(0) = h'(0) = h''(0) = 0$ and $h'''(z) = z\sinh z > 0$, so $\sinh(z)/z < (2 + \cosh z)/3$ for $z > 0$. Thus $x_- = A - r^2 < (1 + 4r - 5r^2)/6 = \frac{3}{10} - (5r - 2)^2/30 \le \frac{3}{10}$.
\end{proof}

\subsection{Main Theorem, Top-Layer Conditioning, and Scale Continuity}
\label{subsec:jam-main}

For $x \in (0, \min(A, 1/3))$ let $t := J_H^{-1}(x) \in (0, 1)$, set $\mu := \mu_b$, $S := \binom{n}{b}$, $\pi := p_b$, $A_0 := k_0/\sqrt{\mu} = n^{(1 - x_n)/2 + o(1)}$, and define
\begin{equation}\label{eq:jam-params}
\begin{gathered}
Q_j := \frac{(n - bj)_b}{(n)_b}, \qquad
M_j := \frac{\mu^j (n)_{bj}}{j!\,(n)_b^j}, \qquad
J_* := \max\{j \ge 0 : M_j \ge 1\}, \\
\gamma := K_H(t) - x, \qquad g := \gamma L, \qquad \lambda := \frac{J_*}{\mu}, \qquad
s_n := \frac{J_*}{g\sqrt{\mu}} .
\end{gathered}
\end{equation}
Let $V$ denote the maximum matching size in an independent Bernoulli($\pi$) menu of $b$-labels, and put $c_n := \Exp_I[V]$ (a deterministic finite sum). Define the weighted top-two packing optimum
\[
w^* \;:=\; \max\bigl\{2|\mathcal{I}_a| + |\mathcal{I}_b| : \mathcal{I}_a \cup \mathcal{I}_b\text{ pairwise disjoint independent $a$-, $b$-sets in }G\bigr\} .
\]

With this notation, and setting the right-boundary completion score
\begin{equation}\label{eq:jam-Cn}
C_n \;:=\; \ln\!\left[\frac{d}{n - bJ_*}\binom{n - bJ_*}{d}p_d\right] - d,
\end{equation}
we prove Theorem~\ref{thm:jammed-clt} in Sections~\ref{subsec:jam-geom}--\ref{subsec:jam-endpoint}, and establish the raw variance upper bound $\Var(\nu_b(G)) \le n^{1 - x_n + o(1)}$ across all of $(0, x_-)$ in Section~\ref{subsec:jam-raw-var}.

\begin{remark}[Scale jump across the boundary $x_-$]\label{rem:jam-scale-jump}
As $x \uparrow x_-$, the jammed standard deviation $s_n/d = J_*/(d\gamma L\sqrt{\mu})$ does not match the packed-phase standard deviation $J_*/(B_0\sqrt{\mu})$ of Theorem~\ref{thm:v62-allp-feasible} (where $B_0 = s_0^2/A \sim A L^2$). Since $\gamma \to \gamma_- = 1 - A$ and $d \sim A L$, the ratio of jammed to packed scales tends to $1/(1 - A)$ (about $50.7$, $7.61$, and $3.01$ at $p = 0.87, 0.90, 0.95$). Heuristically, in the packed phase an additional $b$-block saves $r_{\mathrm{fill}}/B_0$ colours where $r_{\mathrm{fill}} \sim (1 - A)L$ is the filler log-count derivative, whereas in the jammed phase an additional $b$-block saves exactly $1/d$ colours. The transition across the narrow strip around $C_n + 1 = 0$ remains open; see Section~\ref{sec:boundaries} for the negative-side Gaussian limit law.
\end{remark}

We record two structural propositions alongside Theorem~\ref{thm:jammed-clt}: invariance of fluctuations under conditioning on the entire top layer $\calA$ of present $a$-sets, and absence of cheap fractional dual prices.

\begin{proposition}[Conditioning on the entire top layer and residual CLT]\label{prop:jam-cond-top}
Fix $p \in (0, 1)$, let $\calA$ be the family of all present independent $a$-sets, and let $Z$ be any graph statistic changing by at most $1$ when a single edge is toggled. If $z_n, s_n$ are deterministic with $\mu_a a^2 = o(s_n)$ and $(Z - z_n)/s_n$ converges in distribution to a continuous limit $F$ in $G_p$, then the conditional distribution function of $(Z - z_n)/s_n$ given $\calA$ converges uniformly to $F$ in probability. The same holds in $G_m$ for $Z \in \{\chi, \nu_b\}$ when $s_n$ is polynomial in $n$.

In particular, let $R_{\mathrm{res}}$ be the vertex set remaining after deleting a chosen maximum disjoint $a$-packing:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item In the jammed interior $(0, x_-)$ of Theorem~\ref{thm:jammed-clt}, both $\chi(G[R_{\mathrm{res}}])$ and $\nu_b(G[R_{\mathrm{res}}])$ obey the same conditional Gaussian CLT given $\calA$.
\item At $p = 1/2$ for $0 < x < 1/3$, combining with the marginal chromatic CLT of Theorem~\ref{thm:v62-allp-feasible}, $\chi(G[R_{\mathrm{res}}])$ obeys the same conditional Gaussian CLT given $\calA$ with the original centre and scale; moreover, $\nu_b(G[R_{\mathrm{res}}])$ likewise obeys the packing CLT of~\eqref{eq:jam-clt} (since Sections~\ref{subsec:jam-geom}--\ref{subsec:jam-transfer} use only $0 < x < \min(A, 1/3)$ and $\gamma > 0$). In particular, no predictor measurable with respect to $\calA$ can predict $\chi(G)$ to within $o_{\Prob}(s_n)$.
\end{enumerate}
By contrast, at $p = 1/2$ for every $0 < x < 1$ and every maximum $a$-packing, $\chi(G) - \lceil(n - \nu_a)/b\rceil \ge (1 - t - o(1))n/(bd)$ whp in both models, ruling out any single-residual completion to size $b$.
\end{proposition}

\begin{proof}
For $s \in \{a, b\}$, the sum of joint probabilities over ordered distinct pairs sharing at least two vertices is $\sum_{i=2}^{s-1} T_i$ with $T_i := \mu_s\binom{s}{i}\binom{n-s}{s-i}Q^{\binom{s}{2}-\binom{i}{2}}$. The ratio $T_{i+1}/T_i = (s-i)^2 Q^{-i}/[(i+1)(n-2s+i+1)]$ is polynomially small for $i \le s/3$ and polynomially large for $i \ge 2s/3$, while $T_i = \exp(-\Omega(L^2))$ in between; hence $\sum_{i=2}^{s-1} T_i \le \mu_s^2 n^{-2+o(1)} + \mu_s n^{-1+o(1)}$.

For any test $|h| \le 1$ on top families and any $1$-Lipschitz $|f| \le 1$, compare $\Exp[h(\calA) f((Z - z_n)/s_n)]$ with $\Exp[h(\calA')]\,\Exp[f((Z - z_n)/s_n)]$, where $\calA'$ consists of independent Bernoulli indicators of bias $p_a$. Replace indicators of $\calA$ one at a time while leaving the graph in $Z$ untouched. At label $W$, the error is $p_a$ times the difference between the conditional expectation (given $W$ present) and the unconditional expectation of $(\Delta_W h)\,f((Z - z_n)/s_n)$. Coupling the conditional graph by deleting all edges inside $W$ moves $Z$ by at most $\binom{a}{2}$, while $\Delta_W h$ (bounded by $2$) changes only if an unreplaced top label sharing at least two vertices with $W$ becomes present. Summing over $W$ yields total error at most $2\mu_a\binom{a}{2}/s_n + 4\sum_{i=2}^{a-1} T_i = o(1)$, uniformly in $h$. Taking $f \equiv 1$ compares marginals; choosing $h$ as the sign of the conditional error gives $L^1$ convergence for every Lipschitz $f$, and approximating step functions on a finite quantile grid of the continuous limit $F$ gives uniform conditional CDF convergence in probability. Transfer to $G_m$ follows from the two-cut coupling $p \pm L/n$ in Section~\ref{subsec:jam-transfer}, since the $a$-family agrees at both cuts whp (expected difference $O(\mu_a L^3/n) = o(1)$) and $Z \in \{\chi, \nu_b\}$ moves by $O_{\Prob}(L^3) = o_{\Prob}(s_n)$.

For the selected residual $R_{\mathrm{res}}$, $0 \le \chi(G) - \chi(G[R_{\mathrm{res}}]) \le \nu_a$ and $0 \le \nu_b(G) - \nu_b(G[R_{\mathrm{res}}]) \le a\nu_a$, both $o_{\Prob}(s_n)$ when $x < 1/3$, so the conditional law transfers by Markov. Finally, for the $p = 1/2$ obstruction, Stirling gives $n^{-1}\ln M_j = v x/A - I(v) + o(1)$ at $v = bj/n$, so $b\nu_b/n \le t + o(1)$ whp by Markov. Since $N_a \le n^{x+o(1)}$ whp and $\alpha \le a$ whp, counting excess over size $d$ gives $\chi \ge (n - 2N_a - \nu_b)/d$, whence $\chi - \lceil(n - \nu_a)/b\rceil \ge (1 - t - o(1))n/(bd)$ (with $t < 1$ because $x < 1 < A = 2/\ln 2$).
\end{proof}

\subsection{Independent-Menu Geometry and Exterior Pads}
\label{subsec:jam-geom}

We prove Theorem~\ref{thm:jammed-clt} in Sections~\ref{subsec:jam-geom}--\ref{subsec:jam-endpoint}, working first in the interior $0 < x < \min(A, 1/3)$ (with $\gamma = K_H(t) - x > x > 0$). All estimates in this subsection hold uniformly for independent Bernoulli $b$-menus of bias $\pi(1 + O(L^{10}/J_*))$ with the same reference $J_*$.

\begin{lemma}[Independent-menu geometry and exterior pads]\label{lem:jam-geom}
There exist constants $c > 0$ and $0 < \eta < \min(c, x, \gamma)/100$ such that, setting $D_0 := n^{1 - c}$ and $R := \lceil n^{1 - \eta}\rceil$, and calling a present matching a \emph{candidate} if its size lies in $J_* \pm 2D_0$, the following hold outside probability $\exp(-n^{\Omega(1)})$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $|V - J_*| \le D_0$, and every candidate of size $j$ satisfies $Q_j = (1 + O(n^{-c/2}))Q_{J_*}$, where $Q_{J_*} = n^{-K_H(t)+o(1)}$.
\item Any two candidates either share at most $R$ labels (\emph{far}) or differ by at most $R$ labels in each direction (\emph{close}); closeness is an equivalence relation. For each fixed $r \ge 1$, any $r$ pairwise far candidates with uncovered vertex sets $P_1, \dots, P_r$ satisfy
\begin{equation}\label{eq:jam-tuple}
\frac{\bigl(|\bigcap_{i=1}^r P_i|\bigr)_b}{(n)_b} \;=\; \bigl(1 + O_r(n^{-\eta/5})\bigr)\prod_{i=1}^r Q_{j_i} .
\end{equation}
The same pair and tuple assertions hold across two menus with independent coordinate pairs and arbitrary within-coordinate coupling at the permitted marginals.
\item Every candidate $M$ has a pad $D_M \subset M$ of at most $5R$ blocks whose complement $E_M := M \setminus D_M$ (the \emph{exterior}) satisfies: any $v \le R$ distinct present labels outside $M$ meeting $E_M$ touch strictly more than $2v$ distinct blocks of $E_M$. Consequently, any matching $M'$ close to $M$ of size at least $V - z$ misses at most $2z$ blocks of $E_M$; in particular, every optimum in a close class contains the entire exterior of its representative.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $M_{j+1}/M_j = \mu Q_j/(j+1)$ is decreasing and equals $n^{-\gamma+o(1)}$ for $j = J_* + o(n/b)$, we have $\ln M_{J_*} = O(L)$ and $\ln M_j = O(D_0 L)$ throughout the candidate band (including the bias perturbation). The upper tail for $V$ follows by Markov. For the lower tail, the normalised second moment of the number of $J_*$-matchings is at most
\begin{equation}\label{eq:jam-2nd-mom}
\sum_{i=0}^{J_*} \binom{J_*}{i}^2 \frac{1}{M_i} ,
\end{equation}
obtained by choosing $i$ common labels and two independent extensions. Put $T_i(j_1, j_2) := \binom{j_1}{i}\binom{j_2}{i}/M_i$. For $i \le c_1 n/b$ (small $c_1 > 0$), $(n)_b^i/(n)_{bi} \le \exp(O(b^2 i^2/n))$ gives $T_i \le (n^{1 - x/2})^i/i!$. For $bi/n$ bounded away from $0$ and $t$, $\ln M_i = \Omega(n)$ while both binomial logs are $O(n/L)$. Near $t$, successive ratios are at most $n^{-\gamma/2}$, so $h := J_* - i$ in~\eqref{eq:jam-2nd-mom} contributes at most $\exp(O(L^{10} + L))(e J_*/h)^{2h} n^{-\gamma h/2}$, whose log is $O(n^{1 - \gamma/4} + L^{10})$. Thus~\eqref{eq:jam-2nd-mom} is at most $\exp(n^{1 - c_2})$ for some $c_2 > 0$, giving $\Prob(V \ge J_*) \ge \exp(-n^{1 - c_2})$ by Cauchy--Schwarz. Grouping independent label bits by least vertex changes $V$ by at most $1$ per group, so the bounded-differences inequality forces $\Exp[V] \ge J_* - O(n^{1 - c_2/2})$ and yields the lower tail with $c < c_2/3$. The ratio $Q_j/Q_{J_*}$ follows from $b^2 D_0/n = o(n^{-c/2})$.

For~(2), the expected number of candidate pairs across two menus sharing $i$ labels is at most $M_{j_1} M_{j_2} T_i(j_1, j_2)$ (at the larger permitted bias). For $i > R$ in the small regime the bound saves $\Omega(iL)$ in the log; near $t$, for $h = \max(j_1, j_2) - i > R$, the inverse mean saves $(\gamma/2)hL - O(D_0 L)$ against $2h\ln(en/h)$. Choosing $\eta < \min(c, x, \gamma)/100$ gives the dichotomy, and transitivity follows from $J_* \gg R$. For~\eqref{eq:jam-tuple}, delete from each matching all labels repeated across the $r$-tuple (at most $(r - 1)R$ per matching). The remaining matchings are label-disjoint, so the expected count with anomalous intersection is at most the product of shortened means $\exp(O_r(RL))$ times the probability for independent uniform matchings. By successive permutation exposure, the intersection of independent uniform residues lies within $O_r(n^{1 - \eta/4})$ of $n\prod_i(|P_i|/n)$ outside probability $\exp(-\Omega_r(n^{1 - \eta/2}))$, which beats $\exp(O_r(RL))$. Restoring the deleted labels alters sizes by $O_r(bR)$, yielding~\eqref{eq:jam-tuple}.

For~(3), start with $D_M = \emptyset$ and repeatedly add to $D_M$ the at most $2v$ exterior blocks touched by any violating family of $v \le R$ present labels outside $M$. Each charged label becomes disjoint from the new exterior and is never charged again. If the cumulative number of charged labels first reaches $R$, then some $u \in [R, 2R]$ distinct labels outside $M$ avoid all except at most $5R$ specified blocks of $M$. The expected number of witnesses is at most $\sum M_j \binom{j}{5R} (\mu' Q_{j - 5R})^u / u!$, whose log is at most $O(D_0 L) + (5\eta + o(1))RL - (\gamma - \eta + o(1))uL < 0$. Finally, if a close matching $M'$ misses $r'$ blocks of $E_M$ and uses $v \le R$ outside labels hitting $E_M$, then $2v \le r'$ and the part of $M'$ avoiding $E_M$ coexists with all of $E_M$, so $|M'| \le V - r' + v$; hence $|M'| \ge V - z$ forces $r' \le 2z$.
\end{proof}

\subsection{Batch Slope and One-Dimensional Gaussian Projection}
\label{subsec:jam-batch}

Set $J_0 := J_*$ and $H_{\mathrm{b}} := L^7$. Given an independent menu $X$ of bias $\pi$, form $X^-$ by deleting each present label independently with probability $H_{\mathrm{b}}/J_0$.

\begin{proposition}[Batch slope for the integer maximum]\label{prop:jam-batch}
As $n \to \infty$,
\begin{equation}\label{eq:jam-batch}
\frac{V(X) - V(X^-)}{H_{\mathrm{b}}/g} \;\longrightarrow\; 1 \qquad\text{in } L^2 .
\end{equation}
\end{proposition}

\begin{proof}
Fix $\delta \in (0, 1/4)$ first, take $n \to \infty$, and let $\delta \downarrow 0$ at the end. For a menu $X$ of bias $u$ within $O(L^8/J_0)$ in relative distance of $\pi$, a \emph{reverse batch} of parameter $h$ adds each absent label independently with probability $u(h/J_0)/[(1 - h/J_0)(1 - u)]$, producing a richer menu of bias $u/(1 - h/J_0)$ whose independent thinning at rate $h/J_0$ is $X$.

\emph{Upper bound on loss.} Set $h := H_{\mathrm{b}}/[(1 - \delta)g]$. Draw the richer menu and pick a deterministic optimum, then project it to $X$ by dropping its new labels. By reverse thinning conditional on the richer menu, the dropped count $k$ satisfies $k = h + O(h^{2/3})$ outside probability $\exp(-\Omega(h^{1/3}))$ plus the location failure. Retaining projections with that count and both sizes in the candidate band defines a subprobability given $X$ of mass at least $1/2$ outside probability $o(L^{-r})$ for every fixed $r$. Each retained projection has size at least $V(X) - k$.

We claim that on good $X$ each close class receives projected mass at most $\exp(-(1 - o(1))gh)$. Fix a representative $M$ and its pad $D_M$ before drawing new labels. By Lemma~\ref{lem:jam-geom}(3), the $k$ added labels in the richer optimum touch at most $2k$ distinct blocks of the exterior $E_M$. Let $v_{\mathrm{out}}$ be the number of vertices outside $E_M$, so $(v_{\mathrm{out}})_b/(n)_b = (1 + o(1))Q_{J_0}$. For an ordered sequence of $k$ independent uniform labels, discount each distinct exterior block upon first contact by $z := L^{-3}$ and assign weight zero once more than $2k$ exterior blocks are contacted (which discards no sequence yielding a richer optimum in the class). At each step with at most $2k$ previously contacted blocks and $J' := |E_M| \le n/b$, the weighted step factor relative to $(v_{\mathrm{out}})_b/(n)_b$ is at most
\[
\exp\!\left((2k + J' z)\sum_{i=1}^b \binom{b}{i}\frac{(b)_i}{(v_{\mathrm{out}} - b + 1)^i}\right) \;=\; \exp\bigl(O((k + J' z)b^2/n)\bigr) \;=\; 1 + O(L^{-2}) .
\]
Over $k$ steps the product accumulates to $\exp(o(k))$, absorbed by $gh \asymp kL$. Undoing the discounts costs at most $z^{-2k} = \exp(6k\ln L) = \exp(o(gk))$. Using $\mu Q_{J_0}/J_0 = e^{-(1 + o(1))g}$, dividing by $k!$, multiplying by the reverse addition probability, and summing over $k$ yields mass at most
\[
z^{-2k}\,\frac{\bigl[(1 + o(1))h\mu Q_{J_0}/J_0\bigr]^k}{k!} \;=\; \exp\bigl(-(1 - o(1))gh\bigr) .
\]
Now thin $X$ independently at rate $H_{\mathrm{b}}/J_0$. Each retained projection survives with probability $(1 + O(n^{-c/2}))e^{-H_{\mathrm{b}}}$; far pairs survive with relative error $O((H_{\mathrm{b}} R + H_{\mathrm{b}}^2 + H_{\mathrm{b}} D_0)/J_0)$ against $e^{-2H_{\mathrm{b}}}$; close pairs contribute at most $(1 + o(1))e^{H_{\mathrm{b}}} \exp(-(1 - o(1))gh) \to 0$ on that scale. Chebyshev gives a surviving projection (hence loss at most $(1 + o(1))h$) outside probability $o(L^{-r})$ for every fixed $r$. Since the loss is dominated by the number of blocks deleted from a fixed optimum (a binomial of mean $O(H_{\mathrm{b}})$ on the location event), the normalised fourth moment is $O(g^4)$, controlling the upper exceptional tail in $L^2$.

\emph{Lower bound on loss.} Suppose with probability bounded below that $V(X) - V(X^-) \le z_0 := (1 - \delta)H_{\mathrm{b}}/g$. On a set of good $X$ of probability bounded below, the subprobability of a deterministic surviving optimum on this event has mass at least $a_0 > 0$, is supported on candidates of $X$, and gives each close class mass at most $\exp(-(1 - o(1))H_{\mathrm{b}})$ (at most $2z_0$ exterior blocks of its anchor can be deleted). Independently add a smaller reverse batch of parameter $h' := H_{\mathrm{b}}/L^2$, whose expected gain over $V(X)$ is $O(h')$. Put $k := \lfloor(1 - \delta/2)H_{\mathrm{b}}/g\rfloor$ and $m := \lfloor h'\mu/(3J_0 k)\rfloor = n^{x+o(1)}$. Whp the batch supplies $k$ groups of $m$ i.i.d.\ uniform labels up to $o(1)$ TV error, pairwise vertex-disjoint whp since $2x < 1$. For each surviving matching $M$, let $C_M$ count extensions picking one fitting label from each group; its mean is $(mQ_{|M|})^k$, and for two matchings $M, M'$ the normalised product expectation is $(1 + (U - 1)/m)^k$ with $U := (|P_M \cap P_{M'}|)_b/[(n)_b Q_{|M|} Q_{|M'|}]$. This is $1 + o(1)$ for far pairs by~\eqref{eq:jam-tuple}, and at most $\exp((1 + o(1))gk)$ for close pairs since $U \le n^{K_H(t)+o(1)}$. Because $gk \le (1 - \delta/2)H_{\mathrm{b}}$, the subprobability average of $C_M/\Exp[C_M]$ has variance $o(1)$ and is positive whp, producing a gain over $V(X)$ of at least $k - z_0 \asymp (\delta/2)H_{\mathrm{b}}/g \gg h'$ on a set of positive probability, contradicting the $O(h')$ expected gain bound. Letting $\delta \downarrow 0$ yields~\eqref{eq:jam-batch}.
\end{proof}

\begin{proposition}[Independent-menu projection onto the count]\label{prop:jam-proj}
In the independent Bernoulli $b$-menu $X$ of bias $\pi$ with label count $N$,
\begin{equation}\label{eq:jam-proj}
V(X) - c_n \;=\; \frac{\lambda}{g}(N - \mu) + o_{L^2}(s_n) .
\end{equation}
\end{proposition}

\begin{proof}
Set $T := -\ln(1 - H_{\mathrm{b}}/J_0)$. Enrich $X$ to $X_s$ ($0 \le s \le T$) by adding each absent label independently with probability $u_s := \pi(e^s - 1)/(1 - \pi)$, put $K_s V := \Exp[V(X_s) \mid X]$ and $\bar V := T^{-1}\int_0^T K_s V\,ds$. By~\eqref{eq:jam-batch} and monotonicity, $\|\bar V - V\|_2 = O(H_{\mathrm{b}}/g) = o(s_n)$. For a menu $B$ let $f_B(W) := V(B \cup \{W\}) - V(B)$ (the indicator that $W$ fits in some optimum residue of $B$), $a_B := \Exp_W[f_B(W)]$, $B_X(W) := T^{-1}\int_0^T \Exp[f_{X_s}(W) \mid X]\,ds$, and $b_X := \Exp_W[B_X(W)]$. Differentiating the product law gives $\partial_s K_s V = S \frac{u_s'}{1 - u_s}\Exp[a_{X_s} \mid X]$ with coefficient $(1 + o(1))\mu$, so~\eqref{eq:jam-batch}, Jensen, and $\mu T \sim H_{\mathrm{b}}/\lambda$ yield $b_X/(\lambda/g) \to 1$ in $L^2$. The bit difference $\Delta_W \bar V$ agrees with $B_X(W)$ when $W \notin X$ and is bounded by $1$, costing at most $\pi$ per coordinate.

Let $Y$ be a $\rho$-correlated copy of $X$ (retaining each bit with probability $\rho$ and redrawing independently otherwise). We prove
\begin{equation}\label{eq:jam-spatial}
\int_0^1 \Exp\,\Exp_W\bigl[B_X(W)\,B_Y(W)\bigr]\,d\rho \;\le\; \bigl(1 + o(1)\bigr)\left(\frac{\lambda}{g}\right)^2 .
\end{equation}
Expand with two independent enrichments $X_s, Y_{s'}$. On each menu, choose one representative per close class of optima using a fixed deterministic ordering of labels. Its residual event has probability $Q = Q_V$, and the whole class event lies between this event and avoiding the representative's exterior, which differs by at most $O(b^2 R/n)Q$. For a family of $m$ representatives with $mQ \le C$ fixed, truncated inclusion--exclusion through fixed order $r$ (letting $n \to \infty$ first, then $r \to \infty$) together with~\eqref{eq:jam-tuple} gives union probability $1 - (1 - Q)^m + o(mQ)$, and for two pairwise-far families joint union probability $[1 - (1 - Q_1)^{m_1}][1 - (1 - Q_2)^{m_2}] + o(m_1 Q_1 m_2 Q_2)$, with the same bounds for actual class unions since pad enlargements alter intersections by $O_r(bR)$. Retaining at most $\lceil C/Q\rceil$ representatives per side (in the deterministic order): if either side is truncated, its true union probability is at least $1 - e^{-C} - o(1)$, bounding the joint probability by $(1 + \varepsilon)a_{X_s} a_{Y_{s'}}$ for large $C$; otherwise the Bonferroni bounds give the same inequality whenever no retained cross pair is close.

To exclude a shared close class, sample two independent base menus $B^+, B^-$ and select at each coordinate via fair $\pm 1$ signs of correlation $r_{\mathrm{cor}} := 2\rho - 1$, with independent addition masks for both enrichments. Outside superpolynomially small probability, $B^+ \cap B^- = \emptyset$, the masks have fewer than $J_0/20$ labels, and the union of bases and masks contains no candidate pair with overlap in $[J_0/4, 3J_0/4]$ (the middle estimate of Lemma~\ref{lem:jam-geom} saves $\Omega(n)$ against $3^{O(J_0)}$). Thus overlap $> 3J_0/4$ partitions candidates in that union into equivalence classes $\mathcal{C}$. Define the class event on each side as ``some retained representative of this side lies in $\mathcal{C}$''; by truncation, the sum of conditional class probabilities over all $\mathcal{C}$ is at most $n^{O(1)}$. Each class event requires at least $3J_0/4 - J_0/20$ prescribed signs on an anchor of size $J_0 + O(D_0)$, giving conditional probability at most $e^{-c' J_0}$ by Hoeffding. Applying the two-function hypercontractive inequality $\Exp[fg] \le \|f\|_{1 + |r_{\mathrm{cor}}|}\|g\|_{1 + |r_{\mathrm{cor}}|}$ (proved by induction from the one-bit inequality $u_0^2 + r_{\mathrm{cor}} v_0^2 \le (\Exp|u_0 \pm v_0|^{1 + r_{\mathrm{cor}}})^{2/(1 + r_{\mathrm{cor}})}$ for $r_{\mathrm{cor}} \ge 0$, whose second derivative in $v_0$ is at least $2 r_{\mathrm{cor}}$ by Jensen) and summing over classes by Cauchy--Schwarz bounds the shared-class probability by $n^{O(1)}\exp(-c'' J_0\min(\rho, 1 - \rho))$. Outside end intervals of total length $2L^2/J_0 = o((\lambda/g)^2)$ (using $2x < 1$), shared-class errors are superpolynomially small. Integrating over $\rho \in [0, 1]$ and letting $\varepsilon \downarrow 0$ yields~\eqref{eq:jam-spatial}.

By the product noise identity $\Var(\bar V) = S\pi(1 - \pi)\int_0^1 \Exp\,\Exp_W[\Delta_W \bar V(X)\,\Delta_W \bar V(Y)]\,d\rho$ and~\eqref{eq:jam-spatial}, $\Var(\bar V) \le (1 + o(1))s_n^2$, while $\Cov(\bar V, N) = S\pi(1 - \pi)\Exp\,\Exp_W[\Delta_W \bar V] \sim \mu\lambda/g$. Since $\Var(N) \sim \mu$, subtracting the linear projection onto $N - \mu$ and recalling $\|V - \bar V\|_2 = o(s_n)$ proves~\eqref{eq:jam-proj}.
\end{proof}

\subsection{Pivotal Transfer to Graph Labels and Fixed-Edge Slice}
\label{subsec:jam-transfer}

We transfer~\eqref{eq:jam-proj} from independent labels to $G_p$ and $G_m$ via a single-parameter hybrid interpolation across all $\binom{n}{2}$ vertex pairs simultaneously.

\begin{proposition}[Pivotal graph transfer and slice coupling]\label{prop:jam-transfer}
For every fixed $p \in (0, 1)$ and $0 < x < \min(A, 1/3)$, under both $G_p$ and $G_m$,
\[
\frac{\nu_b - c_n}{s_n} \;=\; \frac{N_b - \mu}{\sqrt{\mu}} + o_{\Prob}(1) \;\xrightarrow{d}\; \mathcal{N}(0, 1) .
\]
\end{proposition}

\begin{proof}
Fix a single common parameter $\theta \in [0, 1]$. For every vertex pair $e \in \binom{[n]}{2}$ independently, assign pair $e$ to \emph{common mode} (one shared absence bit of bias $Q$) with probability $\theta$, and to \emph{private mode} (independent absence bits of bias $Q$ for every $b$-label containing $e$) with probability $1 - \theta$. Conditional on the mode vector, all absence bits are independent, and a label is present if all its $\binom{b}{2}$ bits equal $1$. Because $\theta$ is shared across all pairs simultaneously, the hybrid law is invariant under vertex permutations.

Differentiating in $\theta$ sums over choosing one pivot pair $e$ and comparing common vs.\ private mode at $e$. For counts $N_b$, a $1$-Lipschitz test changes only if $r \ge 2$ labels through $e$ are otherwise ready (all other $\binom{b}{2} - 1$ bits equal $1$), moving $N_b$ by at most $2r\bfone_{r \ge 2}$; summing over $e$ costs at most $n^{2x+o(1)} = o(\sqrt{\mu})$ since $3x < 1$.

For the maximum packing $V$, form the \emph{base} by deleting all labels through $e$, and call a label through $e$ \emph{useful} if inserting it increases the base optimum. All labels through $e$ pairwise conflict, so $V$ rises by $1$ if and only if some useful label is activated. Thus common and private modes at $e$ agree unless at least two ready labels through $e$ are useful. Pairs $(W, T)$ with $|W \cap T| \in \{3, \dots, b - 1\}$ already have total pair sum at most $n^{2x - 1 + o(1)} + n^{x + o(1)}$ by the ratio bound of Proposition~\ref{prop:jam-cond-top}.

Consider $(W, T)$ with $W \cap T = e$. Their joint readiness probability is $\pi^2/Q^2$ for every mode pattern, so conditioning on readiness leaves the mode distribution unchanged. Couple the base conditioned on both ready to the ordinary hybrid conditioned only on $W$ present (with $T$ unconstrained and through-$e$ labels other than $W$ removed) by forcing the missing readiness bits of $T$. Any base label whose status changes meets $T$ in at least two vertices; restoring through-$e$ labels other than $W$ in the ordinary hybrid changes the base only if one is present. We bound the discrepancy probability uniformly in modes:
\begin{itemize}[nosep]
\item With only $W$ forced, the expected number of other labels sharing a pair with $W$ is $\mu^{-1}\sum_{i=2}^{b-1} T_i \le n^{x - 1 + o(1)}$.
\item With both $W, T$ forced, let a base label avoiding $e$ meet $W, T$ in $i, j$ vertices ($j \ge 2$), with at most one shared vertex counted twice and boost at most $Q^{-\binom{i}{2} - \binom{j}{2}}$. When $\max(i, j) \le b/3$, the $j$ vertices in $T$ carry factor $(Cb^2/n)^j$ and the $l \ge i - 1$ extra vertices in $W \setminus T$ carry $(Cb^2/n)^l$; multiplying by the label mean $\mu$ gives $\mu \cdot n^{-2+o(1)} = n^{x - 1 + o(1)}$ for the $j$-sum with a bounded $l$-sum. When $m := \max(i, j) \in (b/3, 0.9b]$, the log contribution is at most $-(i + j)L + (i^2 + j^2)/A + O(L\ln L) = -\Omega(L^2)$. When $m > 0.9b$, putting $l := b - m \ge 1$ gives at most $2\binom{b}{l} n^l Q^{l(b - l - 1)} = n^{-1 + o(1)}$.
\end{itemize}
Whenever no discrepancy occurs, usefulness of $W$ means $W$ is deletion-pivotal in the coupled ordinary hybrid (after redrawing the mode at $e$ from the ordinary law, since the base ignores all labels through $e$). Every deletion-pivotal present label lies in every optimum, so at most $n/b$ present labels are deletion-pivotal. Averaging over the permutation-invariant mode law (symmetry holds after averaging over modes, not mode by mode), $\Prob(W\text{ deletion-pivotal} \mid W\text{ present}) \le (n/b)/\mu = n^{-x + o(1)}$. Integrating over $\theta \in [0, 1]$, the Lipschitz transfer error for $V$ is at most
\[
n^{x + o(1)} + n^{2x + o(1)}\bigl(n^{-x + o(1)} + n^{x - 1 + o(1)}\bigr) \;=\; O(n^{x + o(1)} + n^{3x - 1 + o(1)}) \;=\; o(s_n)
\]
because $x < 1/3$ (so both $x < (1 - x)/2$ and $3x - 1 < (1 - x)/2$). For joint bounded Lipschitz tests of $(V/s_n, N/\sqrt{\mu})$, freeze the pivot's contribution to $N$ when $r \ge 2$ at cost $O(r/\sqrt{\mu})$ and apply the usefulness bound; on $r \le 1$ the joint law agrees identically. This transfers~\eqref{eq:jam-proj} to $G_p$ with the same deterministic centre $c_n$.

For $G_m$, couple $G_m$ between $G(n, p_-)$ and $G(n, p_+)$ with $p_\pm := p \pm L/n$ via shared uniform edge labels. Both cuts bracket $G_m$ whp, $\Exp[N_b(p_+) - N_b(p_-)] = O(\mu L^3/n) = o(\sqrt{\mu})$, and a fixed maximum packing of $G(n, p_-)$ has $O(nL)$ internal pairs, each spoiled in $G(n, p_+)$ with probability $O(L/n)$, losing $O_{\Prob}(L^2) = o_{\Prob}(s_n)$ blocks. Monotonicity transfers the representation to $G_m$.
\end{proof}

\subsection{Winner-Conditioned Embedding and Exact Completion in Both Models}
\label{subsec:jam-embed}

To obtain the exact $0$-error identity $\chi(G) = \lceil(n - w^*)/d\rceil$ simultaneously in $G_p$ and on the fixed-edge slice $G_m$ (of probability $\Theta(1/n)$), we condition only on a winning packing disjoint from the filler pool and drive the conditional failure probability to $o(n^{-2})$.

\begin{lemma}[Uniform winner-conditioned Bernoulli embedding]\label{lem:jam-embed}
In $G_p$, select a winning disjoint family $M$ by maximum weight and a fixed tie-breaking order among either:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item real labels of sizes $a, b$ (weights $2, 1$) with filler size $l := d = a - 2$ and competitor mean bound $\max(\mu_a, \mu_b) \le n^{1 + x_{\mathrm{comp}} + o(1)}$ ($x_{\mathrm{comp}} := x_n \le x_- < \frac{1}{3}$); or
\item real labels of a single size $r$ (weight $1$, e.g.\ $r = a$ at $x_n \to 1$ or in the saturated/pre-wrap regime) with filler size $l := r - 1$ and competitor mean bound $\mu_r \le n^{1 + x_{\mathrm{comp}} + o(1)}$ (where $x_{\mathrm{comp}} := 0$ whenever $\mu_r \le n^{1 + o(1)}$, including the pre-wrap endpoint $x_n \to 1$).
\end{enumerate}
Let $V_{\mathrm{pool}}$ be a pool of $N_{\mathrm{pool}} \ge c_0 n$ residual vertices (for a fixed constant $c_0 > 0$), possibly padded by $O(L)$ independent dummy vertices (whose edges to all other vertices, including one another, are i.i.d.\ $\mathrm{Bernoulli}(p)$). Suppose that for a fixed $0 < y < 1$ satisfying $Y := \max(y, x_{\mathrm{comp}}) < 1$,
\[
\binom{N_{\mathrm{pool}}}{l} p_l \;\ge\; n^{1 + y} .
\]
Then, uniformly over every winning family $M$ with positive probability and pool size $N_{\mathrm{pool}} \ge c_0 n$, conditional on $M$ being the winner (with no conditioning on $\alpha(G_p)$), the present $l$-fillers in $V_{\mathrm{pool}}$ contain a coupled independent Bernoulli family of bias $n^{1 + y}/\bigl(2\binom{N_{\mathrm{pool}}}{l}\bigr)$ outside conditional probability $o(n^{-4})$.
\end{lemma}

\begin{proof}
Force the internal pairs of $M$ absent; all other pairs are initially i.i.d.\ product bits. The winner event $E$ (no strictly heavier or tie-break-preferred disjoint family exists) is increasing in graph edges. Put $\theta := n^{1 + y}/\bigl(\binom{N_{\mathrm{pool}}}{l} p_l\bigr) \le 1$. Test prospective $l$-fillers $B \subset V_{\mathrm{pool}}$ in fixed order, observing only the conjunction $I_B := \bfone\{B\text{ is independent and }\xi_B = 1\}$ with an independent private mark $\xi_B \sim \mathrm{Bernoulli}(\theta)$ (never revealing which half failed); call each success a \emph{success host}, and include the blocks of $M$ as \emph{winner hosts}. Given any realizable transcript, fix the absent pairs and positive marks of successes; the remaining constraints ($E$ and failed tests) are increasing in edges and negated mark bits $1 - \xi_{B'}$.

Recall $Y := \max(y, x_{\mathrm{comp}}) < 1$ (in particular, in the single-layer pre-wrap case~(ii) with $\mu_r = n^{1 + o(1)}$, $x_{\mathrm{comp}} = 0$ so $Y = y < 1$ remains strictly bounded away from $1$ even though $x_n \to 1$). Choose parameters in strict order depending only on $p$ and $Y$:
\[
\varepsilon := \frac{1 - Y}{100}, \qquad
\kappa := \left\lceil\frac{100}{1 - Y}\right\rceil, \qquad
K_{\mathrm{ov}} := 20, \qquad
t_0 := \left\lceil\frac{10}{\varepsilon}\right\rceil .
\]
Stop globally if among the success hosts:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item some vertex lies in more than $n^{y + \varepsilon}$ success hosts;
\item for some success host $\mathcal{H}$ and vertex $w \notin \mathcal{H}$, at least $\kappa$ other success hosts contain $w$ and meet $\mathcal{H}$; or
\item some copy of $K_{\kappa, \kappa}$ with at most one missing edge has all its edges assigned to distinct containing success hosts.
\end{enumerate}
Skip a prospective $B$ (observing no information) if $B$ meets a success host in at least $K_{\mathrm{ov}}$ vertices, meets at least $\kappa$ success hosts in two or more vertices each, or some $w \notin B$ lies in at least $\kappa$ success hosts meeting $B$. Note that winner hosts are pairwise disjoint and disjoint from $V_{\mathrm{pool}}$, so any two distinct sources in $\mathcal{S} \cup M$ (and an unskipped $B$) meet in fewer than $K_{\mathrm{ov}}$ vertices, every outside vertex $w \notin \mathcal{H}$ has at most $K_{\mathrm{ov}}\kappa$ covered edges into any source $\mathcal{H} \in \mathcal{S} \cup M \cup \{B\}$, and no winner host can participate in a connected rainbow subgraph with $\kappa \ge 2$ distinct hosts.

We show inductively that on every unstopped, unskipped step the conditional success probability $P_B$ satisfies
\begin{equation}\label{eq:jam-PB}
\frac{1}{2}\theta p_l \;\le\; P_B \;\le\; C_{p, \kappa}\,\theta p_l .
\end{equation}
The upper bound follows from Harris's inequality on product bits, since at most $(\kappa - 1)\binom{K_{\mathrm{ov}} - 1}{2} = O_\kappa(1)$ pairs inside $B$ are already covered by prior hosts. For the lower bound, relax $E$ by dropping all competitors and prior failed tests that use a still-free pair of $B$; no winner block is dropped. The relaxed history is increasing and independent of the free bits of $B$, with probability at least that of the original history. Upon forcing $B$ absent and marked, restoration fails only if a dropped competitor is present or a dropped test succeeds. By Harris's inequality, their conditional probability is bounded by their product-law sum with all current hosts and $B$ forced:
\begin{equation}\label{eq:jam-restore}
\sum_{C} \theta_C\, Q^{|\binom{C}{2} \setminus \Gamma|}, \qquad
\Gamma := \bigcup_{\mathcal{H}\text{ host or }B} \binom{\mathcal{H}}{2},
\end{equation}
where $\theta_C = 1$ for competitors ($P_C = n$) and $\theta_C = \theta$ for tests ($P_C = N_{\mathrm{pool}}$), and every dropped $C$ uses a free pair of $B$ (so $C$ is not contained in any single source). Each type of size $s := |C|$ satisfies $\theta_C \binom{P_C}{s} p_s \le n^{1 + Y + o(1)}$. Choose $0 < \delta < \varepsilon/4$ with $A[-\delta\ln\delta - (1 - \delta)\ln(1 - \delta)] < \varepsilon/2$, set $\delta_0 := \delta^2/4$, and set $\zeta := \min\bigl(0.01,\, \frac{1}{2}(2\delta_0)^{\kappa^2} \kappa^{-4}\bigr)$.

Greedily peel largest intersections of $C$ with sources $\mathcal{H} \in \mathcal{S} \cup M \cup \{B\}$ while size $\ge \zeta s$, obtaining disjoint pieces $P_1, \dots, P_t$ ($t \le 1/\zeta$, sizes $m_k \ge \zeta s$) and a remainder $S_{\mathrm{rem}}$ of size $m' := s - \sum m_k$ in which every source meets $S_{\mathrm{rem}}$ in fewer than $\zeta s$ vertices. Since every later piece or remainder lies outside every earlier peeled source, total covered cross-pairs into earlier pieces number at most $K_{\mathrm{ov}}\kappa s/\zeta = O_{\kappa, \zeta}(s)$. We claim $G_\Gamma[S_{\mathrm{rem}}]$ contains fewer than $\delta_0 s^2$ covered pairs. Indeed, fix one source colour per covered pair; if $|E(G_\Gamma[S_{\mathrm{rem}}])| \ge \delta_0 s^2$, draw $2\kappa$ i.i.d.\ uniform positions from \emph{all} $s$ vertices of $C$ (assigning vertices outside $S_{\mathrm{rem}}$ degree $0$), so the ordered edge density is at least $2\delta_0$. By two applications of Jensen's inequality (first averaging right degrees, then taking the $\kappa$-th power of the common-neighbour fraction), the $2\kappa$ positions form a $K_{\kappa, \kappa}$ with probability at least $(2\delta_0)^{\kappa^2}$. Vertex collisions cost $O(\kappa^2/s) = o(1)$, and any two distinct edges of the grid sharing a source colour force an endpoint of the second edge into that source's intersection with $S_{\mathrm{rem}}$ (probability $< \zeta$), costing at most $\kappa^4\zeta$ by a union bound. Since $(2\delta_0)^{\kappa^2} - \kappa^4\zeta - o(1) > 0$, a rainbow $K_{\kappa, \kappa}$ exists in $\mathcal{S} \cup M \cup \{B\}$; deleting at most one $B$-coloured edge (and noting winner blocks are isolated from $V_{\mathrm{pool}}$) contradicts stop rule~(iii).

Hence $G_\Gamma[S_{\mathrm{rem}}]$ has fewer than $\frac{\delta}{2} s$ vertices of covered degree $\ge \delta s$. Ordering those high-degree vertices of $S_{\mathrm{rem}}$ first (after any prescribed pair in $B$) keeps every backward covered degree within $S_{\mathrm{rem}}$ at most $\delta s$. For $u \le \delta s/2$ high vertices, dividing the ordered count by $u!(m' - u)!$ and allowing $P_C$ choices at backward degree $0$ versus at most $s r_{\max}(n^{y + \varepsilon} + 2)$ choices times $Q^{-\delta s} = n^{2\delta + o(1)}$ at positive backward degree bounds the weighted remainder count by $(P_C^{m'}/m'!)\sum_{u \le \delta s/2}\binom{s}{u}(1 + n^{y - 1 + \varepsilon + 2\delta + o(1)})^{m'} \le (P_C^{m'}/m'!) n^{\varepsilon/2 + o(1)}$. Summing~\eqref{eq:jam-restore} over the three cases yields $o(1)$:
\begin{itemize}[nosep]
\item \emph{No peel ($t = 0$):} prescribing an ordered pair in $B$ ($l^2$ choices, boost $\le Q^{-1}$) and applying the backward-degree remainder bound gives $n^{1 + Y + o(1)} \cdot O_p(l^2 s^2/P_C^2) \cdot n^{\varepsilon/2 + o(1)} = n^{Y - 1 + \varepsilon/2 + o(1)} = o(1)$.
\item \emph{Intermediate peel ($m_1 \in [\zeta s, (1 - \zeta)s]$):} choosing $t \le 1/\zeta$ sources, their subsets $P_k \subset \mathcal{H}_k$, and cross-pair boosts costs $\exp(O_{p, \kappa, \zeta}(L))$. Counting the remainder $S_{\mathrm{rem}}$ by the backward-degree ordering above costs at most $(P_C^{m'}/m'!) n^{\varepsilon/2 + o(1)}$. Relative to the unpeeled mean $\theta_C\binom{P_C}{s} p_s \le n^{1 + Y + o(1)}$, using $s!/m'! \le s^{s - m'}$, $P_C \asymp n$, $s = AL + O(\ell)$, and internal boosts $Q^{-\sum \binom{m_k}{2}}$ yields saving $\exp\bigl(-L\sum_k m_k(1 - m_k/s) + O_{p, \kappa, \zeta}(L\ell)\bigr) \le \exp(-\Omega_\zeta(L^2)) = o(1)$ (dominating all $\exp(O_{p, \kappa, \zeta}(L))$ prefactors).
\item \emph{Dominant source $\mathcal{H}$ ($m_1 > (1 - \zeta)s$, $j := s - m_1 \ge 1$):} at least $r_{\mathrm{out}} := (2 - |\mathcal{H} \cap B|)_+$ outsiders lie in $B$, the subset count $\binom{|\mathcal{H}|}{s - j}$ is bounded uniformly by $r_{\max}^{j + 1} = n^{o(j)}$, and each outsider misses at least $s - j - K_{\mathrm{ov}}\kappa$ pairs into $C \cap \mathcal{H}$, costing $n^{-j(1 - 2\zeta - o(1)) - r_{\mathrm{out}}}$ per source. Multiplying by source counts $O_\kappa(1)$, $n^{Y + \varepsilon + o(1)}$, and $n^{1 + Y + \varepsilon + o(1)}$ for $r_{\mathrm{out}} = 0, 1, 2$ (with $j \ge 2$ when $r_{\mathrm{out}} = 2$) sums geometrically to $o(1)$.
\end{itemize}
This proves~\eqref{eq:jam-PB}. Retain each success with an independent coin of probability $\theta p_l/(2P_B)$ (discarded successes remain in the host list), and output a fresh $\mathrm{Bernoulli}(\theta p_l/2)$ bit on skips or after stopping; by induction on the transcript, the output is an exact i.i.d.\ $\mathrm{Bernoulli}(\theta p_l/2)$ family. By~\eqref{eq:jam-PB}, any fixed $t$ distinct $l$-sets all become success hosts with probability at most $(C_{p,\kappa}\theta p_l)^t$. Factorial moments bound the three stop probabilities by $n^{1 - t_0\varepsilon + o(1)} \le n^{-9 + o(1)}$, $n^{2 + y - \kappa(1 - y) + o(1)} \le n^{-97 + o(1)}$, and $n^{2\kappa - (\kappa^2 - 1)(1 - y) + o(1)} = o(n^{-10})$, and the three skip-and-output-$1$ probabilities (multiplied by the output mean $\frac{1}{2} n^{1 + y}$) by $n^{2 + 2y - K_{\mathrm{ov}} + o(1)} \le n^{-16 + o(1)}$, $n^{1 + y - \kappa(1 - y) + o(1)}$, and $n^{2 + y - \kappa(1 - y) + o(1)}$. All six are $o(n^{-4})$, uniformly over winners with $N_{\mathrm{pool}} \ge c_0 n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:jammed-clt}\textup{(a)}]
By the first moment for $(a + 1)$-sets and the second moment for $a$-sets, whp $\alpha(G) = a$ in both models. Counting vertices across the $\chi$ colour classes of any optimal colouring on $\{\alpha(G) \le a\}$ (where $a$-classes contribute $d + 2$, $b$-classes contribute $d + 1$, and all other classes have size $\le d$) gives $n \le d\chi + w^*$, hence the deterministic lower bound $\chi(G) \ge \lceil(n - w^*)/d\rceil$.

For the reverse inequality, on any compact $X \subset (0, x_-)$, Lemma~\ref{lem:jam-ineq} gives $1 + x - K_H(t) = 1 - \gamma > A$, so we fix $A < y < 1 - \gamma$. On the graph event $\calE_{\mathrm{ad}} := \{\alpha \le a,\ N_a \le n^{x + \delta},\ b\nu_b/n \le t + \delta\}$ (which holds whp in both $G_p$ and $G_m$ by Markov, the first-moment packing bound of Section~\ref{sec:imported-tools}, and monotonicity), every winning weighted packing leaves $N_{\mathrm{pool}} \ge (1 - t - 2\delta)n$ vertices; pad to the next multiple of $d$ with at most $d - 1$ independent dummy vertices so that $\binom{N_{\mathrm{pool}}}{d} p_d \ge n^{1 + y}$.

Define the purely graph-measurable failure event $F_{\mathrm{fail}} := \calE_{\mathrm{ad}} \cap \{\chi(G) > \lceil(n - w^*)/d\rceil\}$. Conditional on any adequate winner $M$, Lemma~\ref{lem:jam-embed} embeds an independent Bernoulli $d$-filler family of bias $\frac{1}{2}n^{1+y}/\binom{N_{\mathrm{pool}}}{d}$ outside probability $o(n^{-2})$. On $N_{\mathrm{pool}}$ vertices with $m_{\mathrm{fill}} := N_{\mathrm{pool}}/d$, a uniform perfect $d$-matching has spread containment bound $\tau^i$ for $\tau := m_{\mathrm{fill}} d!(e/N_{\mathrm{pool}})^d$. Repeated rank-halving (sampling at bias $u = 2^{16}\tau$ at rank $r$ loses fractional mass at most $(\sum_{i > r/2}\binom{r}{i}(2\tau/u)^i)^{1/2} \le (\sqrt{2}/8)^r$, summing to $< 1/4$ over all positive ranks) finds a perfect $d$-matching with probability at least $1/2$ using bias $O(\tau L)$, and repeating $\lceil 10L\rceil$ independent rounds drives failure below $o(n^{-2})$ within bias $O(\tau L^2)$ (fitting the embedded budget since $\binom{N_{\mathrm{pool}}}{d}\tau \le m_{\mathrm{fill}} e^d = n^{1 + A + o(1)} \ll n^{1 + y}$). Deleting dummies yields a proper colouring of size $|\mathcal{I}_a| + |\mathcal{I}_b| + m_{\mathrm{fill}} = \lceil(n - w^*)/d\rceil$. Averaging the uniform $o(n^{-2})$ conditional bound over all adequate winners gives $\Prob_{G_p}(F_{\mathrm{fail}}) = o(n^{-2})$. Conditioning on the fixed-edge slice $\{e(G_p) = m\}$ of probability $\Theta(1/n)$ yields $\Prob_{G_m}(F_{\mathrm{fail}}) = o(n^{-1}) = o(1)$. Since $\Prob_{G_m}(\calE_{\mathrm{ad}}) = 1 - o(1)$, the exact identity $\chi(G) = \lceil(n - w^*)/d\rceil$ holds whp in both $G_p$ and $G_m$.

Combining the exact identity with Proposition~\ref{prop:jam-transfer} and $0 \le w^* - \nu_b \le 2N_a = o_{\Prob}(s_n)$ (since $3x < 1$) gives~\eqref{eq:jam-clt}. For expectation centring, the Lipschitz transfer gives $\Exp[\nu_b] = c_n + o(s_n)$ in $G_p$, and the $p \pm L/n$ sandwich moves $\Exp[\nu_b]$ by $O(L^2)$ outside $e^{-\Omega(L^2)}$, giving $\Exp[\nu_b] = c_n + o(s_n)$ in $G_m$ too; likewise $\Exp|w^* - \nu_b| \le (2 + o(1))\mu_a = o(s_n)$. For $\Exp[\chi]$, classes larger than $a$ contribute $O(\sum_{s > a} s\mu_s) = O(a\mu_{a+1}) = o(s_n)$, failed completion on $\calE_{\mathrm{ad}}$ costs $n \cdot o(n^{-1}) = o(1)$, and inadequacy costs at most $nd(e^{-\Omega(n)} + O(a\mu_a/n)) = o(s_n)$, so $d\Exp[\chi] = n - c_n + o(s_n)$ in both models. The fixed-mass interval length follows from uniform convergence to $\Phi$.

Finally, since $\nu_b \le w^* \le \nu_b + 2N_a$ deterministically, $x_- < \frac{3}{10} < \frac{1}{3}$ (Lemma~\ref{lem:jam-ineq}), and $N_a = n^{x_n + o(1)} = o(n^{1 - x_n - o(1)}) = o(A_0^2/L)$, applying the all-$p$ second-order packing asymptotic (Theorem~\ref{thm:second-order-packing}, Section~\ref{sec:second-order-packing}) directly yields~\eqref{eq:jam-2nd} in both $G_p$ and $G_m$. Combining the jammed interval $(0, x_-)$ with the saturated interval $(A, 1)$ covers phase length $1 - A + x_- = 1 - m_*$ (with $m_* = (1 + o(1))e^{-1/A} = (1 + o(1))\sqrt{1 - p}$ by Theorem~\ref{thm:v6-global-phase}\textup{(a)}), and diagonal exhaustion as in Corollary~\ref{cor:v6-saturated-clt}\textup{(c)} attains logarithmic density $1 - m_*$ in both models.
\end{proof}

\subsection{Fractional Dual Prices, Left Endpoint, and Right-Boundary Margin}
\label{subsec:jam-endpoint}

\begin{proposition}[Fractional dual prices in the jammed interior]\label{prop:jam-lp}
Under the hypotheses of Theorem~\ref{thm:jammed-clt}\textup{(a)}, consider the fractional packing LP maximising $\sum_{W \in \calA} 2 x_W + \sum_{W \in \calB} x_W$ subject to $x_W \ge 0$ and vertex loads $\le 1$, and its dual minimising $\sum_{v} y_v$ subject to $y_v \ge 0$, $\sum_{v \in W} y_v \ge 2$ for present $a$-sets $W$, and $\sum_{v \in W} y_v \ge 1$ for present $b$-sets $W$. In both $G_p$ and $G_m$, whp:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item All present $a$-sets are pairwise disjoint (union $U$), and the LP value equals $n/b + (2 - a/b)N_a$ (exceeding the integer optimum $w^*$ by $(1 - t + o_{\Prob}(1))n/b$).
\item Every optimal dual $y$ satisfies $y_v = 1/b$ for all $v \notin U$, $y_u \ge 1/b$ for all $u \in U$, and $\sum_{u \in W} y_u = 2$ for each present $a$-set $W$. In particular, no $b$-subset of vertices (present or absent) has dual price $\sum_{v \in B} y_v < 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Whp all present $a$-sets are pairwise disjoint by Proposition~\ref{prop:jam-cond-top} plus the intersection-one bound $\mu_a^2 a^2/n = o(1)$. Applying Lemma~\ref{lem:jam-embed} to a maximum $a$-matching with filler size $l = b$ and $0 < y < x$ embeds an independent Bernoulli $b$-family on $V \setminus U$ of mean degree $D' = n^{y + o(1)}$. Forming the incidence matrix $C = \sum X_e v_e v_e^\top$ and $Z := (C - \Exp C)/D'$, we have $\Exp[C]/D' = (1 - \rho)I + \rho\mathbf{1}\mathbf{1}^\top$ with $\rho = (b - 1)/(N_{\mathrm{pool}} - 1)$. For fixed $m_{\mathrm{tr}} > 10/y$, trace moments give $\Exp\operatorname{tr}(Z^{2m_{\mathrm{tr}}}) \le N_{\mathrm{pool}}(2m_{\mathrm{tr}})^{2m_{\mathrm{tr}}} b^{2m_{\mathrm{tr}}} (bD')^{m_{\mathrm{tr}}} / (D')^{2m_{\mathrm{tr}}}$, yielding $\|Z\|_2 \le n^{-y/4}$ whp, while binomial tails give $\|Z\mathbf{1}\|_\infty \le n^{-y/4}$ whp. The Neumann series for $z := ((1 - \rho)I + Z)^{-1}\mathbf{1}$ gives $z_v = 1 + o(1)$ uniformly, so assigning present column $e$ mass $v_e^\top z / [D'(1 + \rho\sum z_v)] > 0$ gives a strictly positive fractional perfect $b$-matching on $V \setminus U$, proving~(a) with dual $y_v = 2/a$ on $U$ and $y_v = 1/b$ off $U$.

By complementary slackness and invertibility of $C$ on $V \setminus U$, every optimal dual has $y_v = 1/b$ on $V \setminus U$. Fixing a winning $a$-matching with $|U| \le n^{x + o(1)}$ and any $u \in U$, $b$-sets containing $u$ with all other vertices in $V \setminus U$ have mean $n^{x + o(1)}$, pair overlap error $O(n^{2x - 1 + o(1)})$, and single-set winner relaxation cost $n^{-1 + o(1)}$ (a winning block through $u$ meets the test in one vertex, requiring one prescribed outsider in the dominant-source bound of~\eqref{eq:jam-restore}). Summing over $u \in U$ succeeds since $3x < 1$, so whp every $u \in U$ lies in a present $b$-set otherwise inside $V \setminus U$, forcing $y_u \ge 1/b$. Transfer to $G_m$ follows from the upper cut $p + L/n$, where the $a$-family agrees whp and all certified present $b$-sets remain present in $G_m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:jammed-clt}\textup{(b)} and \textup{(c)}]
\emph{Part~\textup{(b)} ($x_n \to 0$).} Put $u := \ln\mu_a + \ln L \in [\ln L - \ln\ln L, o(L)]$. Then $\mu = \Theta(n\mu_a/L)$, $\ln M_j/j = \ln(\mu/j) + 1 - (1 + o(1))b^2 j/(2n) + o(1)$, $J_0 = J_* \sim 2nu/b^2 = n^{1 - o(1)}$, $g = \ln[J_0/(\mu Q_{J_0})] \sim u \to \infty$, $\ln(1/\lambda) \sim g$, and $-\ln Q_{J_0} \sim 2g$. Replace $n^c, n^\eta, L^7, L^{-3}, H_{\mathrm{b}}/L^2$ in Sections~\ref{subsec:jam-geom}--\ref{subsec:jam-batch} by $e^{cg}, e^{\eta g}, g^7, g^{-3}, H_{\mathrm{b}}/g^2$, with $D_0 := J_0 e^{-cg}$ and $R := \lceil J_0 e^{-\eta g}\rceil$. For the lower tail of $V$, since $F := V$ satisfies $F - F_i \in \{0, 1\}$ and $\sum_i (F - F_i) \le F$ under single-bit deletions, tensorised entropy gives $s h'(s) - h(s) \le (s - 1 + e^{-s})h'(s)$ for $h(s) := \ln\Exp[e^{sF}]$ ($s > 0$), hence $h(s) \le \Exp[F](e^s - 1)$; Chernoff with $s = D_0/(4J_0)$ against $\Prob(V \ge J_0) \ge \exp(-J_0 e^{-c_2 g})$ forces $\Exp[V] \ge J_0 - D_0/2$, and vertex exposure gives the stretched-exponential tail $\exp(-n^{1 - o(1)})$. In~\eqref{eq:jam-tuple}, exposing the covered sets of size $O(bJ_0)$ gives relative error $O_r(g e^{-\eta g/4})$. Every estimate of Propositions~\ref{prop:jam-batch}--\ref{prop:jam-transfer} carries over with $e^g$ in place of powers of $n$, and since $N_a \le n^{o(1)}$ and $b\nu_b/n = o_{\Prob}(1)$ whp, the residual $d$-mean is $n^{2 + o(1)}$, so Lemma~\ref{lem:jam-embed} with any $A < y < 1$ yields the exact identity and expectation centring in both models.

\emph{Part~\textup{(c)} ($x_n \to x_-$).} Because Propositions~\ref{prop:jam-batch}--\ref{prop:jam-transfer} require only $0 < x < \min(A, 1/3)$ and $\gamma > 0$ (and $\gamma_- = 1 - A > 0$ at $x_-$), the packing CLT for $\nu_b$ and $w^*$ still holds at $x_n \to x_-$. Rounding $n - bJ_*$ by fewer than $d$ vertices to a multiple of $d$ changes $C_n$ in~\eqref{eq:jam-Cn} by at most $O(d^2/n) = o(1)$. Expanding Stirling at $J_*$ (with $v := bJ_*/n$) gives $v = t_- + (t_-/\gamma_-)(x_- \ell/L - \Delta) + O(1/L + \Delta^2)$ and hence
\begin{equation}\label{eq:jam-Cn-exp}
C_n \;=\; \left(\frac{K_H'(t_-)t_-}{\gamma_-} - 1\right)\bigl(\Delta L - x_- \ell\bigr) + O(1 + L\Delta^2) ,
\end{equation}
with positive slope $K_H'(t_-)t_-/\gamma_- - 1 > 0$.

If $C_n + 1 \ge \varepsilon$, the uniform $o(1)$ bound on~\eqref{eq:jam-restore} allows Lemma~\ref{lem:jam-embed} to retain bias $(1 - o(1))\theta p_d$ with output mean $m_{\mathrm{fill}} e^{d - 1 + \varepsilon/2}$ (marked mean $m_{\mathrm{fill}} e^{d - 1 + 3\varepsilon/4}$, $y = A + o(1)$). In a first Bernoulli sample of mean $m_{\mathrm{fill}} e^{d - 1 + \varepsilon/3}$, reducing to target rank $f_{\mathrm{rk}} := \lfloor m_{\mathrm{fill}}/d\rfloor$ has squared expected loss at most $\sum_{i = f_{\mathrm{rk}} + 1}^{m_{\mathrm{fill}}} \binom{m_{\mathrm{fill}}}{i}^2 / M'_i$; Stirling gives $\ln M'_i - 2\ln\binom{m_{\mathrm{fill}}}{i} \ge m_{\mathrm{fill}}[v\varepsilon/3 - v\ln v - d(1 - v)\ln(1 - v) - 2\mathsf{h}(v)] - O(L + d)$ at $v = i/m_{\mathrm{fill}}$, which is at least $m_{\mathrm{fill}} dv/3$ on $[1/d, 1/2]$ and at least $m_{\mathrm{fill}}\varepsilon/6$ on $[1/2, 1]$. For $i \le f_{\mathrm{rk}}$, the containment bound improves to $(C m_{\mathrm{fill}}/\binom{N_{\mathrm{pool}}}{d})^i$, and repeated rank-halving costs mean $O(m_{\mathrm{fill}} L^2)$ with failure $o(n^{-2})$, fitting the reserved margin and proving the exact identity and CLT in both models.

If $C_n + 1 \le -\varepsilon$, any proper colouring within $n^{1 - \delta}$ of $\lceil(n - w^*)/d\rceil$ on $\{\alpha \le a\}$ has $b$-count $j = J_* + O(n^{1 - \xi})$ and all but $r = O(n^{1 - \xi})$ remaining vertices in $d$-classes (for some $\xi > 0$). The log first moment of a $b$-matching together with a disjoint $d$-matching leaving $r$ vertices on $N_{\mathrm{pool}} = n - bj$ vertices is at most $O(n^{1 - \xi} L) + (N_{\mathrm{pool}}/d)(C_n + 1 + o(1)) + O((r + 1)L^2) = -\Omega(n/L)$, ruling out such colourings whp in both models.
\end{proof}

\subsection{Raw Variance Bound Across the Full Jammed Interior}
\label{subsec:jam-raw-var}

Because Proposition~\ref{prop:jam-transfer} transfers Lipschitz tests with error $n^{x + o(1)}$ while $\max_{A \in (0, 1)} x_-(H) \approx 0.2984 > \frac{1}{4}$, the CLT alone yields the raw variance bound $\Var(\nu_b(G)) \le n^{1 - x_n + o(1)}$ directly only on $x < \frac{1}{4}$ (via vertex exposure). To preserve the raw variance upper bound across the entire jammed interior $(0, x_-(H))$ in both models, we include the short resampled-noise overlap argument.

\begin{proposition}[Raw jammed-phase variance upper bound]\label{prop:jam-raw-var}
Fix $p \in (1 - e^{-2}, 1)$ and a nonempty compact subset $X \subset (0, x_-(H))$. For $G \in \{G_p, G_m\}$ and $x_n \in X$,
\begin{equation}\label{eq:jam-raw-var}
\Var\bigl(\nu_b(G)\bigr) \;\le\; n^{1 - x_n + o(1)} .
\end{equation}
\end{proposition}

\begin{proof}
Fix a deterministic tie-breaking rule selecting a maximum independent $b$-packing $M(G)$ of size $\nu_b(G)$.

\smallskip\noindent\emph{Step 1: Stretched-exponential location in $G_p$.}
Under independent Bernoulli($p_b$) labels $\Prob_I$, Step~1 of Section~\ref{sec:second-order-packing} gives $\Prob_I(\nu_b \ge j) \ge \exp(-n^{1 - 2x + 3\zeta})$ at $j := \lfloor J_* - c_0 A_0^2/L\rfloor$ ($c_0 > t^2/(2\gamma)$). Grouping labels by least vertex (1-Lipschitz) gives McDiarmid tail~\cite{McDiarmid1998} $\exp(-2s^2/n)$, forcing $j - \Exp_I[\nu_b] \le n^{1 - x + 3\zeta/2}$. Splitting one graph pair at a time into private copies shifts $\Exp[\nu_b]$ by at most $Q^{-2} B_b$ times the overlap sum $\sum_{h = 2}^{b - 1}\mu\binom{b}{h}\binom{n - b}{b - h} Q^{B_b - B_h} = n^{2x + o(1)} = o(n^{1 - x})$ (as $x < 1/3$ by Lemma~\ref{lem:jam-ineq}). Vertex exposure in $G_p$ (1-Lipschitz) and decreasing ratios $M_{J_* + r} \le n^{-c'(r - 1)}$ yield, for every fixed $\varepsilon > 0$ and some $c > 0$,
\[
\Prob_p\bigl(|\nu_b - J_*| > n^{1 - x_n + \varepsilon}\bigr) \;\le\; \exp(-n^c) .
\]

\smallskip\noindent\emph{Step 2: Fourier noise identity and resampled overlap exclusion.}
For $\tau \in [0, 1]$, let $G^\tau$ resample every graph pair independently with probability $\tau$, and let $\Delta_e f \in \{0, -1\}$ be the change in $f := \nu_b(G)$ when pair $e$ changes from absent to present. Expanding in the orthonormal product basis gives $\Var_p(\nu_b) = \int_0^1 \sum_e pQ\,\Exp[\Delta_e f(G)\Delta_e f(G^\tau)]\,d\tau$. Whenever $\Delta_e f(G) \ne 0$, every maximum $b$-packing of $G - e$ contains a block containing $e$, while $e$ is absent in both $G$ and $G^\tau$ with probability $Q^2 + (1 - \tau)pQ \ge Q^2$ independently of $(\Delta_e f(G), \Delta_e f(G^\tau))$. Hence
\[
\Var_p(\nu_b) \;\le\; \frac{p}{Q}\int_0^1 \Exp[R_\tau]\,d\tau, \qquad
R_\tau \;:=\; \sum_{W \in M(G),\; T \in M(G^\tau)} \binom{|W \cap T|}{2} .
\]
Fix sufficiently small $\varepsilon > 0$ ($4\varepsilon < x$) and set $D_0 := n^{1 - x + \varepsilon}$, $y := n^{1 - x + 4\varepsilon}$. We show that uniformly for $\tau \ge n^{-x + 4\varepsilon}$, $\Prob(R_\tau > (B_b + 1)y) \le \exp(-n^c)$. By Step~1, outside $\exp(-n^c)$ both packings $M_1 = M(G)$ and $M_2 = M(G^\tau)$ have sizes $j_1, j_2 \in J_* \pm D_0$ (where $|\ln M_j| = O(D_0 L)$). Put $i := |M_1 \cap M_2|$, $r := j_1 - i$, $u := j_2 - i$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Many blocks die:} Given $M_1$ independent in $G$, each block independently survives in $G^\tau$ with probability $(1 - \tau p)^{B_b}$, giving mean dead count $\Theta(\min(1, \tau L^2)j_1) \ge c_1 y L$. Chernoff bounds fewer than $\frac{1}{2} c_1 y L$ deaths by $\exp(-c_2 y L)$, beating $\exp(O(D_0 L))$ and forcing $r \ge n^{1 - x + 3\varepsilon}$ and $u \ge r/2$.
\item \emph{Almost equal packings ($r \le n^{1 - \gamma/2 + \varepsilon}$):} Condition on $M_1$ ($v := n - b j_1 = \Theta(n)$). Charging $Q$ on pairs of $T \in M_2 \setminus M_1$ outside old blocks and $1$ inside gives contact weight $c_s := \binom{b}{s}(b)_s (v - b + 1)^{-s} Q^{-B_s}$ ($j_1 c_1 = O(L)$, $j_1 c_2 = n^{-1 + o(1)}$, $j_1 c_{b - 1} = n^{\gamma - 1 + o(1)}$). Weighting first contacts with old blocks by $z := L^{-3}$ and stopping above $2u$ distinct contacts gives step cost $\le \mu Q_{j_1}\exp((2u + j_1 z)\sum_{s = 1}^{b - 1} c_s) = n^{1 - \gamma + o(1)}$; undoing $z^{-2u}$ and dividing by $u!$ gives expected count $\le M_{j_1}\sum_{u \ge n^{1 - x + 2\varepsilon}}(n^{1 - \gamma + o(1)}/u)^u \le \exp(O(D_0 L) - c n^{1 - x + 2\varepsilon} L)$ since $\gamma > x$ (Lemma~\ref{lem:jam-ineq}).
\item \emph{Intermediate overlap ($i \ge y$ and $r \ge \max(n^{1 - \gamma/2 + \varepsilon}, n^{1 - x + 3\varepsilon})$):} Expected pair count is at most $M_{j_1} M_{j_2} T E'$ with $T := \binom{j_1}{i}\binom{j_2}{i}/M_i$ and $E' \le \exp(ru\sum_{h = 2}^{b - 1} D_h)$, $D_h := \frac{(b)_h^2}{h!}(e/n')^h Q^{-B_h}$ ($n' = n - bi$). By Lemma~\ref{lem:jam-ineq} ($\gamma < 1 - A$), $ru D_{b - 1} \le u n^{A + \gamma - 1 + o(1)} = u n^{-c'}$ and $D_2$ gives $O(L^4)$. On small $i \le c k_0$ ($K_H(c) < (1 - A)/2$), $ru D_{b - 1} = o(i)$ while $\ln T \le -i L(x - w - \varepsilon)$; near $t$ ($r \le c' k_0$), $M_i \ge M_{j_1} n^{(\gamma - \varepsilon/3)r}$ beats $\ln\binom{j_1}{i}\binom{j_2}{i} \le (\gamma - 2\varepsilon + o(1))rL$; on the intervening compact range, $\ln M_i = \Omega(n)$ dominates all other factors.
\item \emph{Few common blocks ($i < y$):} Here $Q_i = 1 + o(1)$, $\sum_{i < y} T \le \exp(n^{1 - x + o(1)})$, and tilting partial cells by $\exp(B_h/b^2)$ preserves $ru D_{b - 1} \le n^{A - x + o(1)}$, giving tail $\exp(O(D_0 L) + L^{O(1)} + n^{A - x + o(1)} - y/b^2) = \exp(-n^{\Omega(1)})$ since $A < 1$.
\end{enumerate}
Integrating $\tau \le n^{-x + 4\varepsilon}$ (at most $n^{-x + 4\varepsilon}\cdot bn$) and $\tau > n^{-x + 4\varepsilon}$ (at most $n^{1 - x + 5\varepsilon}$) and sending $\varepsilon \downarrow 0$ yields $\Var_p(\nu_b) \le n^{1 - x_n + o(1)}$. Finally, monotonicity of $\nu_b$ and $\Prob(\Bin(\binom{n}{2}, p) \ge m), \Prob(\Bin(\binom{n}{2}, p) \le m) \ge \frac{1}{3}$ give $\Var_m(\nu_b) \le 3\Var_p(\nu_b) \le n^{1 - x_n + o(1)}$.
\end{proof}

\section{Endpoint Collapse Windows: Lambert--\texorpdfstring{$W$}{W} CLT and Diverging \texorpdfstring{$D$}{D}}
\label{sec:collapse}

In this section we study the full endpoint collapse window around the cycle wrap where the physical sparse layer $r$ crosses from $a$ (as $x_n \to 1$) to $b$ (as $x_n \to 0$). Let $h := r - 1$, $\mu := \mu_r$, $S := \binom{n}{r}$, $\pi := p_r$, and define the \emph{collision degree}
\[
D \;:=\; \frac{\mu r^2}{n} .
\]
Before the wrap ($x_n \to 1$, $r = a$), $D = (A^2 + o(1))\exp(2\ell - (1 - x_n)L)$ and $\mu_{a+1} < 1/\ell$; relabelling occurs at $D \sim e^2 A L/\ell$, where $(1 - x_n)L = \ell + \ln\ell + \ln A - 2 + o(1)$, and after the wrap ($x_n \to 0$, $r = b$) we have $D \sim e^2 r\mu_a \to \infty$. Across the relabelling point, $D$ is continuous with no multiplicative jump, and $r = s_0 + A + o(1)$, $\mu = n^{1 + o(1)}$, $|\ln D| = o(L)$, with adjacent ratios $\mu_{r+1}/\mu \sim e^{-2} r/n$ and $\mu_h/\mu \sim e^{2 - 2/A} n/r$. Write $k_0 := n/s_0$ and $B_0 := s_0^2/A \sim A L^2$.

The results for $A > 1$ in this section build directly on the graph-comparison estimates~\eqref{eq:v62-transfer} and~\eqref{eq:v62-comp-upper} proved in Section~\ref{sec:allp-feasible}, and the results for $A < 1$ on Lemma~\ref{lem:jam-embed} and Theorem~\ref{thm:jammed-clt}\textup{(b)}.

\subsection{Main Collapse-Window Theorems}
\label{subsec:v7-collapse-main}

For $d_0 \ge 0$, let $w = w(d_0) \in (0, 1]$ be the unique root of the Lambert-$W$ fixed-point equation
\begin{equation}\label{eq:v7-lambert}
w \;=\; e^{-d_0 w}, \qquad v(d_0) \;:=\; w - \tfrac{1}{2} d_0 w^2 .
\end{equation}
The existence and uniqueness of $w$, the equivalence $d_0 \le e \iff d_0 w \le 1$, the strict inequalities $w^2 < v(d_0) < w$ for $0 < d_0 \le e$, and the non-extrapolation bound $v(d_0) < 0$ for $d_0 > 2e^2$ are formalised in the companion Lean~4 library.

The bounded-$D$ Lambert--$W$ CLT and exact width order are stated in Theorem~\ref{thm:v7-bounded-D} (Section~\ref{subsec:intro-theorems}).

\begin{remark}[Scope, non-extrapolation, and slow log-sum convergence]\label{rem:v7-lambert-scope}
(1)~In Theorem~\ref{thm:v7-bounded-D}\textup{(b)}, the implicit width constants depend on $p$, $u$, and the upper bound on $D$ (the isolated-label lower mechanism has density $e^{-D}$, whereas Theorem~\ref{thm:v7-diverging-D} shows that for $D \to \infty$ the true packing scale drops to $\sim 2\sqrt{\mu}/D$).
(2)~The variance formula $v(d_0) = w - \frac{1}{2} d_0 w^2$ holds only on $[0, e]$ and must not be extrapolated above $e$: it turns negative for $d_0 > 2e^2$ (\nolinkurl{lambertVar_neg_above_two_exp_sq} in the companion Lean~4 library). For finite $d_0 > e$, the alternating tree messages disagree with positive probability and the limiting distribution remains open. Even for $0 < d_0 \le e$, the count-only projection has variance $w^2 < v(d_0)$, so count-only linearisation misses a leading variance term.
(3)~When $A > 1$, the finite-depth tree recursion for the log sum $F(k)$ has error $O(1/b_n) \sim O(1/\ln\ln n)$, so convergence to~\eqref{eq:v7-lambert-clt} is approached only at rate roughly $1/\ln\ln n$.
\end{remark}

The diverging-$D$ wrap CLT is stated in Theorem~\ref{thm:v7-diverging-D} (Section~\ref{subsec:intro-theorems}).

\subsection{One-Menu Reduction at the Two Noncritical Endpoints}
\label{subsec:v7-onemenu}

For $A > 1$, let $F_{\mathrm{full}}$ be the three-layer graph matching log of Section~\ref{sec:allp-feasible} at deterministic $k$ with $n/k = s_0 + O(\ell/L)$, cutoff $\nu k_0$ ($\nu < 1$ strictly above the limiting exposed fraction), and sufficiently wide tilt clipping interval. By~\eqref{eq:v62-transfer} and~\eqref{eq:v62-comp-upper}, bounded smooth tests between the graph and independent-label laws incur error $n^{o(1)}(\|f'\|_\infty + \|f''\|_\infty)$, and $\Prob_{G_p}(\chi \le k,\ F_{\mathrm{full}} < -L^{12}) + \Prob_{G_p}(\chi > k,\ F_{\mathrm{full}} > L^{12}) = o(1)$. Define the one-menu log
\begin{equation}\label{eq:v7-onemenu-F}
\begin{gathered}
Z_h(u) := \sum_{i=1}^h \frac{p_i e^{iu}}{i!}, \qquad
F(k) := \ln\sum_{|M| \le \delta k_0} w_{|M|}, \\
W(v, l) := \ln\Gamma(v + 1) - \ln\Gamma(l + 1) + \inf_{u \in \mathbb{R}}\bigl[l\ln Z_h(u) - vu\bigr],
\end{gathered}
\end{equation}
where $w_j := \exp W(n - rj, k - j)$ and the sum runs over independent-menu $r$-matchings $M$ of size at most $\delta k_0$ (for a small fixed $\delta > 0$, keeping the mean gap $h - n/k \to A - 1 > 0$ bounded away from $0$).

\begin{lemma}[One-menu reduction for $A > 1$ and $A < 1$]\label{lem:v7-onemenu}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For fixed $A > 1$, in the independent-label model $F_{\mathrm{full}} = F(k) + o_{\Prob}(n^{1/4})$ (and in $L^1$). The root $z_n$ of $\Exp_I[F(k)] = 0$ lies in the band $n/k = s_0 + O(\ell/L)$, where $F'(k) = (1 + o(1))B_0$ uniformly, and
\begin{equation}\label{eq:v7-wj-ratio}
\frac{w_{j+1}}{w_j} \;=\; \frac{k}{\mu}\,\frac{c_j}{Q_j}, \qquad 0 < c_* \le c_j \le C_* .
\end{equation}
Consequently, any continuous distributional limit or width bound for $F(z_n) - \Exp_I[F(z_n)]$ on scale $s = n^{1/2 + o(1)}$ transfers to $-(\chi(G) - z_n)$ on scale $s/B_0$ in both $G_p$ and $G_m$.
\item For fixed $A < 1$, whp $\chi(G) = \lceil(n - \nu_r)/h\rceil$ as $x_n \to 1$ and $\chi(G) = \lceil(n - w^*)/h\rceil$ (with $0 \le w^* - \nu_r \le 2N_{r+1} = n^{o(1)}$) as $x_n \to 0$ in both $G_p$ and $G_m$, and at polynomial scales the distribution of $\nu_r$ agrees with that of the independent maximum $V$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), all constants below depend on the fixed density $p$ (with no uniformity as $p \uparrow 1 - e^{-2}$, where the prefix slack per unit mass tends to $0$). Choose constants in strict order: first the dense profile tolerance $\tau_{\mathrm{prof}} > 0$ so that the restricted coincidence rate is strictly negative, then small $\eta, \delta' > 0$ relative to $\tau_{\mathrm{prof}}$, and finally $\varepsilon > 0$ (making $\eta, \delta'$ sufficiently small relative to $\varepsilon$). At $x_n \to 0$, delete the top layer $a = r + 1$ at cost $O(L N_a) = o_{\Prob}(n^{1/4})$. Truncate sparse counts at $\delta k_0$ (losing an exponentially rare event since $\ln M_j = -n I(rj/n) + o(n)$). Reveal the remaining exposed dense bits ($h$, or $h$ and $h - 1$, of means $n^{2+o(1)}, n^{3+o(1)}$) via i.i.d.\ uniform priorities: at fraction $t$, each dense bit takes its Bernoulli value or its mean. By $\ln(1 + p_i v_W) - p_i\ln(1 + v_W) \le \frac{1}{2} p_i v_W^2$ (formalised in \nolinkurl{jensen_loss_log_bound}), the insertion bound~\eqref{eq:v62-insert} bounds the expected Jensen gap by
\[
C\sum_i \frac{k^2}{\mu_i}\int_0^1 \Exp\left\langle \frac{(|V \cap V'|)_i (n)_i}{(|V|)_i(|V'|)_i}\right\rangle_t dt .
\]
Before invoking the coincidence rate, restrict each dense count to within $\tau_{\mathrm{prof}}$ of the cap-$h$ endpoint profile $P_{A - 1}$: by Theorem~\ref{thm:v6-global-phase}(b) (strict prefix inequalities $I(B) < B/A$ and $I(B + U) < (B + 2U)/A$ for $B = P_{A-1}(0)$, $U = P_{A-1}(1)$), convexity makes the coincidence rate $I(\sum z_i) - (z_1 + 2z_2)/A$ strictly negative on the restricted region whenever $z_1 + z_2 \ge \eta$ (note that without the profile restriction, $I(y) - y/A$ can be positive near $\nu$). Uniformly in $t$, the cap-$h$ mode trial has relative second moment $\le \exp(n^{1 - \xi})$, so Paley--Zygmund and the deletion-entropy bound of Lemma~\ref{lem:v62-appendix-comp} justify discarding atypical profiles and macroscopic coincidences $\ge \eta k_0$. On the surviving small coincidences, hypergeometric tails bound $|V \cap V'| \le |V||V'|/n + \varepsilon n$ outside exponential failure (for $\eta, \delta'$ small relative to $\varepsilon$), giving expected Jensen loss $n^{o(1)}$ since $\varepsilon$ is arbitrary. Evaluating the smaller-cap tilt at the cap-$h$ optimum yields $F_{\mathrm{full}} = F(k) + o_{L^1}(n^{1/4})$. Differentiating~\eqref{eq:v7-onemenu-F} gives $F'(k) = (1 + o(1))B_0$ and~\eqref{eq:v7-wj-ratio} (the factor $(1 + o(1))(1 - j/k)p_r e^{ru}/(r! Z_h(u))$ stays bounded away from $0$ and $\infty$ because $h - n/k \to A - 1 > 0$). Smooth ramps on scale $o(s)$ larger than $n^{1/4}$ transfer distribution inequalities to $G_p$, and the two-cut coupling $p \pm L/n$ (costing $O_{\Prob}(L^3)$ colours) transfers to $G_m$.

For~(b), as $x_n \to 1$, a maximum $r$-packing leaves $n - o_{\Prob}(n)$ vertices with $h$-mean $n^{2+o(1)}$; applying Lemma~\ref{lem:jam-embed} with $A < y < 1$ (competitor size $r$ only, mean $n^{1+o(1)}$) yields $\chi = \lceil(n - \nu_r)/h\rceil$ whp in both models. As $x_n \to 0$, Theorem~\ref{thm:jammed-clt}(b) supplies the weighted identity. At either endpoint, sequential indicator interpolation for $\nu_r$ costs $\mu^2 n^{-2+o(1)} + \mu n^{-1+o(1)} = n^{o(1)}$ per Lipschitz unit, and the $p \pm L/n$ sandwich transfers to $G_m$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:v7-bounded-D}: Tree-Martingale CLT and Uniqueness at \texorpdfstring{$d_0 = e$}{d\_0 = e}}
\label{subsec:v7-lambert-proof}

\begin{proof}[Proof of Theorem~\ref{thm:v7-bounded-D}]
By Lemma~\ref{lem:v7-onemenu}, it suffices to prove for the independent-menu observable $T \in \{V, F(z_n)\}$ (with $b_n = 1$ for $V$ and $b_n = \ln(k_0/\mu) \to \infty$ for $F(z_n)$) that $(T - \Exp_I[T])/(b_n\sqrt{\mu}) \xrightarrow{d} \mathcal{N}(0, v(d_0))$ when $0 \le d_0 \le e$, and that the fixed-mass width has exact order $b_n\sqrt{\mu}$ for all bounded $d_0 \ge 0$.

Poissonise the independent menu with intensity $\Lambda := -S\ln(1 - \pi) \sim \mu$, drawing arrivals uniformly from the $S$ labels (repeats cost $O(\mu^2/S) = o(n^{-10})$). Truncate the sum defining $F$ at $\lceil 3\mu\rceil$ if smaller than $\delta k_0$, keeping all single-label log increments in $[0, b_n + O(1)]$ by~\eqref{eq:v7-wj-ratio} (since $-\ln Q_j = O(1)$ for $j \le 3\mu$). Let $\mathcal{G}$ be the conflict graph of arrived labels (adjacent when they intersect).

\emph{Local weak convergence.} Consider a fresh root label $W$ and split the Poisson process on $[0, 1]$ into a shared past $[0, t]$ and two independent private futures on $(t, 1]$. Breadth-first exploration to fixed radius $R_0$ queries labels meeting the current vertex set and avoiding already-queried sets. Unrelated labels meet with probability $O(r^2/n)$, hits occur at a single uniform vertex outside conditional probability $O(r^2/n)$, and a second hit on a bounded set of earlier labels has probability $O(1/r + r^2/n)$. Hence the radius-$R_0$ neighbourhood of $W$ converges in distribution to a Poisson($d_0$) Galton--Watson tree, two coupled completions sharing $[0, t]$ converge to a common tree with Poisson($td_0$) shared children and two independent Poisson($(1 - t)d_0$) private child streams at each common node, and two independent uniform roots have asymptotically independent coupled neighbourhoods (for any fixed number of private copies).

\emph{Alternating tree recursion and threshold $d_0 = e$.} For $V$ on a tree, the root increment equals $1$ iff no child sends $1$. For $F$, condition on any independent set outside the explored subtree: at each free node, the ratio of weight with that node occupied to weight with it empty lies between $e^{b_n - C}$ and $e^{b_n + C}$ times the probability that all children are vacant with the node removed, uniformly over outside configurations (which merely shift the index in~\eqref{eq:v7-wj-ratio}; no factorisation of weights is needed). Passing to $\ln(1 + \text{odds})/b_n$ yields the recursion $(u_i) \mapsto (1 - \sum u_i)_+ + O(1/b_n)$ with leaf bounds $0$ and $1 + O(1/b_n)$. Fixing depth $R_0$ first and sending $n \to \infty$ second squeezes the normalised root increment between the depth-$R_0$ alternating Boolean upper and lower bounds, whose root probabilities are iterates of $y \mapsto e^{-d_0 y}$ from $0$ and $1$.

If $0 < u < v$ form a two-cycle of $y \mapsto e^{-d_0 y}$, writing $v/u = e^{2s}$ ($s > 0$) gives $d_0 u = 2s/(e^{2s} - 1)$ and $\ln d_0 = \ln(s/\sinh s) + s\coth s$, which strictly increases from $1$ to $\infty$ as $s$ goes from $0$ to $\infty$ (formalised in \nolinkurl{twoCycle_threshold_gt_one} and \nolinkurl{twoCycle_construct} in the companion Lean~4 library). Hence the alternating iterates merge if and only if $d_0 \le e$ (including sequences $D_n \to e$ from above, by continuity of fixed-depth bounds). When $d_0 \le e$, the limiting root message has mean $w = e^{-d_0 w}$, and the joint probability $z_t$ that both coupled messages at time $t$ equal $1$ solves
\[
z_t \;=\; \exp(-2d_0 w + t d_0 z_t) \;=\; w^2 e^{t d_0 z_t} .
\]
Since $d_0 w \le 1$, $z_t \in [w^2, w]$ is unique (convexity of $z \mapsto w^2 e^{t d_0 z}$ with value $w^{2 - t} \le w$ at $w$). Substituting $t = \ln(z/w^2)/(d_0 z)$ yields
\[
\int_0^1 z_t\,dt \;=\; w - \int_{w^2}^w \frac{\ln(z/w^2)}{d_0 z}\,dz \;=\; w - \frac{(\ln(1/w))^2}{2d_0} \;=\; w - \tfrac{1}{2} d_0 w^2 \;=\; v(d_0)
\]
(formalised in \nolinkurl{integral_invCoupled_eq}).

\emph{Exposure martingale CLT.} Expose the Poisson arrivals in continuous time $t \in [0, 1]$. At an arrival $W$ at time $t$, the predictable martingale jump of $(T - \Exp_I[T])/(b_n\sqrt{\Lambda})$ is $H_t(W)/\sqrt{\Lambda}$, where $H_t(W)$ is the conditional expectation of the final normalised add-one increment averaging over the independent future $(t, 1]$. Between arrivals the compensator is $-\Lambda\,\Exp_W[H_t(W)]\,dt$. Jumps are bounded by $2/\sqrt{\Lambda}$, and the predictable quadratic variation is $\int_0^1 \Exp_W[H_t(W)^2]\,dt$. By coupled two-future convergence, $\Exp[\Exp_W H_t(W)^2] \to z_t$, and by two-root four-future convergence, $\Exp[(\Exp_W H_t(W)^2)^2] \to z_t^2$. Bounded convergence gives $\int_0^1 \Exp_W[H_t(W)^2]\,dt \to \int_0^1 z_t\,dt = v(d_0)$ in $L^1$. Applying the exponential martingale of $iu$ times the compensated sum minus its integrated compensator $-\frac{1}{2}u^2 \int_0^1 \Exp_W[H_t(W)^2]\,dt + o_{L^1}(1)$ gives pointwise convergence of characteristic functions to $e^{-u^2 v(d_0)/2}$, proving~\eqref{eq:v7-lambert-clt}. Integrating $\Exp_W[H_t(W)]$ in intensity also gives $r^2 \Exp_I[V]/n \to \int_0^{d_0} w(s)\,ds = d_0 w + \frac{1}{2}(d_0 w)^2$ for $d_0 \le e$.

\emph{Exact width order for all bounded $D$.} The jump bound gives $\Var(T) = O(b_n^2 \mu)$ in the truncated experiment, giving the upper width. For the lower bound, generate an infinite i.i.d.\ list of labels and an independent Poisson($\Lambda$) length. Among the first $m := \lfloor\Lambda + C\sqrt{\Lambda}\rfloor$ labels, the fraction isolated in their conflict graph tends in probability to $e^{-d_0} > 0$ by the two-root estimate. Conditional on their count, the isolated positions form a uniform subset by permutation symmetry; each adds $1$ to $V$ and at least $b_n - O(1)$ to $F$ by~\eqref{eq:v7-wj-ratio}, while all other arrivals have nonnegative gain. By hypergeometric tails and a union bound, every subinterval of length $\ge \varepsilon\sqrt{\Lambda}$ inside the central $2C\sqrt{\Lambda}$ positions contains a positive fraction of isolated arrivals whp. Hence the preimage of any interval shorter than $c\varepsilon b_n\sqrt{\Lambda}$ contains at most $2\varepsilon\sqrt{\Lambda} + 2$ central positions, each carrying Poisson probability $O(1/\sqrt{\Lambda})$. Taking $C$ large and $\varepsilon$ small proves part~(b), with inversion for $F$ via the uniform deterministic slope $B_0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:v7-diverging-D}: Diverging \texorpdfstring{$D$}{D}, Bipartite Component Repair, and Left-Endpoint Multiplier}
\label{subsec:v7-divD-proof}

\begin{proof}[Proof of Theorem~\ref{thm:v7-diverging-D}]
Assume $p \in (0, 1) \setminus \{1 - e^{-2}\}$ ($A \neq 1$) is fixed and $D := \mu_r r^2/n \to \infty$ with $\ln D = o(L)$, where $r = a$ before the wrap ($x_n \to 1$) and $r = b$ after the wrap ($x_n \to 0$). Set $h := r - 1$, $\mu := \mu_r$, $S := \binom{n}{r}$, $\pi := p_r$, $Q_j := (n - rj)_r/(n)_r$, $M_j := \mu^j(n)_{rj}/(j!(n)_r^j)$, $J_0 := J_* = \max\{j \ge 0 : M_j \ge 1\}$, $\lambda := J_0/\mu$, $g := \ln[J_0/(\mu Q_{J_0})]$, and $\beta := g + \ln(k_0/J_0)$.

By Stirling's formula at $j = \Theta(n\ln D/r^2)$, since $rj/n = O((\ln D)/r) = o(1)$ and $r^2 j/n = \Theta(\ln D)$, we have
\[
\frac{1}{j}\ln M_j \;=\; \ln\frac{\mu}{j} + 1 - \frac{r^2 j}{2n}(1 + o(1)) + o(1), \qquad
-\ln Q_j \;=\; \frac{r^2 j}{n}(1 + o(1)) .
\]
Setting the right-hand side to $0$ yields
\[\begin{gathered}
J_0 \;\sim\; \frac{2n\ln D}{r^2}, \qquad
g \;\sim\; \ln D \;\to\; \infty, \qquad
-\ln Q_{J_0} \;\sim\; 2g, \\
\ln\frac{1}{\lambda} \;\sim\; g, \qquad
\frac{k_0}{J_0} \;\sim\; \frac{AL}{2g} \;\to\; \infty .
\end{gathered}\]
By Lemma~\ref{lem:v7-onemenu}, it suffices to prove in the independent $\mathrm{Bernoulli}(\pi)$ $r$-menu $X$ (with label count $N$, maximum matching size $V$, and one-menu log sum $F := \ln\sum_{|M| \le \delta k_0} w_{|M|}$ from~\eqref{eq:v7-onemenu-F}):
\begin{equation}\label{eq:v7-divD-L2}
V - \Exp_I[V] \;=\; \frac{\lambda}{g}(N - \mu) + o_{L^2}\!\left(\frac{J_0}{g\sqrt{\mu}}\right), \qquad
F - \Exp_I[F] \;=\; \frac{\beta\lambda}{g}(N - \mu) + o_{L^2}\!\left(\frac{\beta J_0}{g\sqrt{\mu}}\right) .
\end{equation}
The first identity of~\eqref{eq:v7-divD-L2} follows verbatim from the proof of Theorem~\ref{thm:jammed-clt}\textup{(b)} with $r$ in place of $b$ and $\ln D$ in place of $u$ (using only $g \to \infty$ and $g = o(L)$), establishing the $A < 1$ case. Assume henceforth $A > 1$.

\smallskip\noindent\emph{Step 1: Geometry, truncation, and degree-restricted exterior.}
Call an exception \emph{tiny} if its probability is at most $\exp(-n^{c_0})$ for some constant $c_0 > 0$. Fix constants in strict order: small $c_1 > 0$, then $0 < \eta \ll c_1$, then $C > 50/\eta$; let $n \to \infty$ first, and finally let $\delta \downarrow 0$. Set $D_1 := J_0 e^{-c_1 g}$ and $R := \lceil J_0 e^{-\eta g}\rceil$. All estimates below hold uniformly over menus of intensity $\pi(1 + O(g^{12}/J_0))$. By the matching geometry of Theorem~\ref{thm:jammed-clt}\textup{(b)} (replacing $n^c, n^\eta$ in Lemma~\ref{lem:jam-geom} by $e^{cg}, e^{\eta g}$), outside tiny probability:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item $|V - J_0| \le J_0 e^{-2c_1 g}$;
\item every matching in $[J_0 - 3D_1, J_0 + 3D_1]$ satisfies $Q_j/Q_{J_0} = 1 + O(g e^{-c_1 g})$, obeys the $R$-far/$R$-close dichotomy ($|M \cap M'| \le R$ or $|M \triangle M'| \le 4R$), and satisfies the $r'$-tuple pool intersection bound~\eqref{eq:jam-tuple} to relative error $O_{r'}(g e^{-\eta g/4})$.
\end{enumerate}

Call a present label $W \in X$ \emph{high-degree} if it intersects more than $K_{\deg} := \lfloor e^{4g}\rfloor$ other present labels in $X$. For any fixed $W$, the number of intersecting present labels is dominated by $\Bin(S', \pi)$ with mean $S'\pi \le \mu r^2/n = D = e^{(1 + o(1))g}$, so
\[
\Prob\bigl(\deg_X(W) > K_{\deg} \mid W \in X\bigr) \;\le\; \left(\frac{eD}{K_{\deg}}\right)^{K_{\deg}} \;\le\; \exp\bigl(-(3g - O(1))e^{4g}\bigr) .
\]
Here, the factor $n/r^2$ cancels in the ratio $\mu/R \sim (nD/r^2)/[(2ng/r^2)e^{-\eta g}] = e^{(1 + \eta + o(1))g}/(2g)$. Therefore
\[
\frac{\Exp[\#\{\text{high-degree } W \in X\}]}{R} \;\le\; \frac{e^{(1 + \eta + o(1))g}}{2g}\,\exp\bigl(-(3g - O(1))e^{4g}\bigr) \;=\; o(g^{-m})
\]
for every fixed $m > 0$ (even if $g$ diverges arbitrarily slowly). By Markov's inequality, outside probability $o(g^{-m})$ at most $R$ labels in $X$ are high-degree. For every candidate $M$ ($|M| \in J_0 \pm 3D_1$), initialise its pad $D_M$ with all high-degree labels of $M$ ($\le R$) and iteratively adjoin to $D_M$ the at most $2v$ blocks of $M \setminus D_M$ touched by any violating family of $v \in [1, 4R]$ outside present labels of $X$; by the union bound of Lemma~\ref{lem:jam-geom}\textup{(3)} (with $4R$ in place of $R$), this adds at most $20R$ blocks outside tiny probability. Thus outside probability $o(g^{-m})$, every candidate $M$ has a pad $D_M$ of size $O(R)$ whose exterior $E_M := M \setminus D_M$ satisfies simultaneously:
\begin{itemize}[nosep]
\item \emph{(Degree bound)} every $B \in E_M$ intersects at most $e^{4g}$ other present labels of $X$;
\item \emph{(Expansion)} every family of $v \in [1, 4R]$ distinct present labels of $X \setminus M$ meeting $E_M$ touches strictly more than $2v$ blocks of $E_M$.
\end{itemize}
Truncate $Z = \sum w_{|M|}$ at $|M| \le J_0 + 2D_1$ (omitting a tiny event since $V < J_0 + D_1$). By~\eqref{eq:v7-wj-ratio}, for $j \in J_0 \pm 3D_1$, $\ln(w_{j + 1}/w_j) = g + \ln(k_0/J_0) + O(1) = \beta + O(1)$, single-label log increments are at most $C'\beta$, and outside tiny probability a Gibbs draw from $F$ has size in $J_0 \pm D_1$.

\smallskip\noindent\emph{Step 2: Upper bound on batch response (both $\beta \le 20g$ and $\beta > 20g$).}
Put $H := g^7$, and thin $X$ independently at rate $H/J_0$ to obtain $X^-$. Fix $\delta \in (0, 1/5)$ and set $h' := H/[(1 - \delta)g]$. Perform a reverse batch of parameter $h'$ on $X$ (adding each absent label independently with probability $r_{h'} := \pi(h'/J_0)/[(1 - h'/J_0)(1 - \pi)]$, so $S r_{h'} = (1 + o(1))h'/\lambda$) to obtain a richer menu $X^+$. Draw a Gibbs matching $M^+$ on $X^+$ and project it to $M := M^+ \cap X$ by dropping $L_{\mathrm{all}} := M^+ \setminus X$. Let $\mathcal{D}$ be the subprobability law of $M$ given $X$, restricted to $|M^+|, |M| \in J_0 \pm 2D_1$ and $k' := |L_{\mathrm{all}}| = h' + O((h')^{2/3})$. By reverse thinning, $\|\mathcal{D}\|_1 \ge 1/2$ outside probability $o(g^{-m})$ for every fixed $m$. We prove that outside probability $o(g^{-m})$,
\begin{equation}\label{eq:exp-D-bounds}
\mathcal{D}(M) \;\le\; e^{(\beta - g + o(\beta))h'}\, P_X(M), \qquad
\max_{\mathcal{C}} \mathcal{D}(\mathcal{C}) \;\le\; e^{-(1 - o(1)) g h'} .
\end{equation}
The first bound uses $Z(X^+) \ge Z(X)$: adding $k'$ disjoint new labels inside $V_M$ multiplies $w_{|M|}$ by at most $e^{(\beta + O(1))k'}$ and has conditional expected multiplicity at most $(S r_{h'} Q_{|M|})^{k'}/k'! = e^{-(1 - o(1)) g h'}$. For the second bound, fix a close class $\mathcal{C}$ with representative anchor $A_0 \in \mathcal{C}$ and degree-restricted exterior $E := E_{A_0}$ ($|A_0 \setminus E| = O(R)$):
\begin{itemize}[nosep]
\item \emph{Case~1 ($\beta \le 20g$):} Split $L_{\mathrm{all}}$ by total vertex hits in $\bigcup A_0$. At most $C h'$ hits each replace $1$ by $O(r^2 J_0/n) = O(g)$ relative to $Q_{|A_0|}$ with allocation cost $e^{O_C(h'\ln g)} = e^{o(g h')}$, bounding the existence probability by $\sum_{k'} (S r_{h'} Q_{|A_0|})^{k'}/k'! \cdot e^{o(g h')} = e^{-(1 - o(1)) g h'}$. More than $C h'$ hits must land inside the at most $4 r R$ vertices of $\bigcup A_0$ lying in $V_M$, costing $O(r^2 R/n) = O(g e^{-\eta g})$ per hit relative to $Q_{|M|}$; against the first bound $e^{(\beta - g + o(\beta))h'} \le e^{20 g h'}$, this gives $\le e^{20 g h' - (\eta C - o(1))g h'} \ll e^{-2 g h'}$ since $\eta C > 50$.
\item \emph{Case~2 ($\beta > 20g$, bipartite component repair):} Split $L_{\mathrm{all}} = L_{\mathrm{hit}} \sqcup L_{\mathrm{miss}}$, where $L_{\mathrm{hit}}$ ($l := |L_{\mathrm{hit}}| \le k'$) consists of new labels intersecting $\bigcup E$, and $L_{\mathrm{miss}}$ of new labels disjoint from $\bigcup E$. Form the bipartite contact graph $G_{\mathrm{bip}}$ between missed exterior blocks $U_{\mathrm{all}} := E \setminus M^+$ and hitting outside labels $V_{\mathrm{all}} \sqcup L_{\mathrm{hit}}$ ($V_{\mathrm{all}} := (M^+ \cap X) \setminus E$). Let $(U, V_{\mathrm{old}} \sqcup L_{\mathrm{hit}})$ be the union of all connected components of $G_{\mathrm{bip}}$ containing at least one vertex of $L_{\mathrm{hit}}$, and put $u := |U|$ and $v := |V_{\mathrm{old}}|$.

\emph{Subcase~2a ($u > 6k'$):} Define the repaired matching
\[
M_{\mathrm{rep}} \;:=\; \bigl(M^+ \setminus (V_{\mathrm{old}} \cup L_{\mathrm{all}})\bigr) \cup U .
\]
Every block of $U$ lies in $E \subset X$ and avoids $M^+ \setminus (V_{\mathrm{old}} \cup L_{\mathrm{all}})$, so $M_{\mathrm{rep}}$ is a valid matching purely on $X$. On the good event of Step~1, $|M_{\mathrm{rep}}| \le V(X) \le J_0 + J_0 e^{-2c_1 g} < J_0 + D_1 < J_0 + 2D_1$, so $M_{\mathrm{rep}}$ lies strictly inside the truncation cutoff and contributes to $Z(X)$. Since $M = M^+ \cap X \in \mathcal{C}$ is $4R$-close to $A_0$, we have $v \le |M \setminus A_0| \le 4R$, so exterior expansion applies strictly to $V_{\mathrm{old}} \subset X \setminus A_0$ alone, giving $2v < u$. Together with $k' < u/6$, the size gain is $|M_{\mathrm{rep}}| - |M^+| = u - v - k' > u/3$, giving $w_{|M^+|}/w_{|M_{\mathrm{rep}}|} \le \exp(-(\beta - O(1))u/3)$.

To count preimages from $(M_{\mathrm{rep}}, L_{\mathrm{all}}, L_{\mathrm{hit}})$: because $L_{\mathrm{hit}}$ and $V_{\mathrm{old}}$ were disjoint from $M^+ \setminus (V_{\mathrm{old}} \cup L_{\mathrm{all}})$, every block of $M_{\mathrm{rep}}$ meeting $L_{\mathrm{hit}} \cup V_{\mathrm{old}}$ belongs to $U$. Running breadth-first search on $G_{\mathrm{bip}}$ from $L_{\mathrm{hit}}$, all neighbours in $U$ of every discovered label are uniquely determined as $\{B \in M_{\mathrm{rep}} : B \cap W \neq \emptyset\}$, while from each $B \in U \subset E$ we specify the count $d_B \ge 0$ of newly discovered neighbours in $V_{\mathrm{old}} \subset X$ ($\binom{u + v - 1}{v} \le 2^{u + v}$ weak compositions) and choose them among the $\le e^{4g}$ present neighbours of $B$ in $X$ (at most $e^{4gv}$ choices). Thus at most $2^{u + v} e^{4gv} \le 2^{3u/2} e^{2gu}$ matchings $M^+$ map to the same $(M_{\mathrm{rep}}, L_{\mathrm{all}}, L_{\mathrm{hit}})$. Using $Z(X^+) \ge Z(X)$, the conditional expectation of the $u > 6k'$ contribution to $\mathcal{D}(\mathcal{C})$ is bounded by
\[
\sum_{k'} \Exp\!\left[\sum_{L_{\mathrm{all}}} 2^{k'} \sum_{u > 6k'} \sum_{v < u/2} 2^{3u/2} e^{2gu - (\beta/3 - O(1))u} \sum_{M_{\mathrm{rep}}} \frac{w_{|M_{\mathrm{rep}}|}}{Z(X)}\right] .
\]
The inner sum over $M_{\mathrm{rep}}$ is $\le 1$. Since $\beta > 20g$, $\beta/3 - 2g - O(1) > 4.6 g$, so the $u$-sum is $\le e^{-27 g k'}$, while the raw expected count of $k'$-sets $L_{\mathrm{all}}$ is $(S r_{h'})^{k'}/k'! = e^{(1 + o(1)) g k'}$; multiplying gives $e^{-25 g k'} \ll e^{-2 g h'}$.

\emph{Subcase~2b ($u \le 6k'$):} Here $L_{\mathrm{all}}$ touches at most $6k'$ distinct exterior blocks of $E$. Discounting each first exterior-block contact by $z := g^{-3}$ and zeroing sequences touching $> 6k'$ blocks gives per-step weighted factor at most $\exp((6k' + |E|g^{-3})O(r^2/n)) = \exp(O(g^{-2}))$ relative to $(|V_E|)_r/(n)_r = (1 + o(1))Q_{J_0}$, accumulating to $e^{o(k')}$ over $k' = O(g^6)$ steps; undoing the discounts costs $z^{-6k'} = g^{18 k'} = e^{o(g k')}$, giving conditional probability $\le e^{-(1 - o(1)) g h'}$. Combining Subcases~2a and~2b completes~\eqref{eq:exp-D-bounds}.
\end{itemize}

Applying Chebyshev to the surviving $\mathcal{D}$-mass under independent thinning $X \to X^-$ at rate $H/J_0$ (far pairs err by $O((HR + H^2 + H D_1)/J_0) = o(1)$; close pairs cost $e^H e^{-(1 - o(1))g h'} = e^{-(\delta/(1 - \delta) - o(1))H} \to 0$) yields $F(X) - F(X^-) \le (1 + \frac{\delta}{1 - \delta} + o(1))\beta H/g$ outside probability $o(g^{-m})$, and unit-rate exponential deletion clocks give normalised fourth moment $O(g^4)$.

\smallskip\noindent\emph{Step 3: Lower bound on batch response (dead-set conditioning for $\beta > 20g$).}
Suppose with probability bounded below that $F(X) - F(X^-) \le (1 - \delta)\beta H/g$. Let $\mathcal{B}(M) := \Exp_{\mathrm{thin}}[P_{X^-}(M)\bfone_{\{F(X) - F(X^-) \le (1 - \delta)\beta H/g,\, |M| \in J_0 \pm D_1\}} \mid X]$. On a set of good $X$ of probability bounded below, $\|\mathcal{B}\|_1 \ge a_0 > 0$, $\mathcal{B}(M) \le e^{[(1 - \delta)\beta/g - 1 + o(1)]H} P_X(M)$, and we claim $\max_{\mathcal{C}} \mathcal{B}(\mathcal{C}) \le e^{-(1 - o(1))H}$. For $\beta \le 20g$, this follows by bounding the binomial survival of anchor exterior blocks as in Proposition~\ref{prop:jam-batch}. For $\beta > 20g$, fix a close class $\mathcal{C}$ with anchor exterior $E$ ($|E| = (1 - o(1))J_0$) and let $D' \subset E$ be the random set of blocks of $E$ deleted in $X \to X^-$.
\begin{itemize}[nosep]
\item \emph{Few dead blocks ($|D'| \le 6H/g$):} Since $P_{X^-}(\mathcal{C}) \le 1$ and $|D'| \sim \Bin(|E|, H/J_0)$ has mean $(1 - o(1))H$, $\Exp_{\mathrm{thin}}[P_{X^-}(\mathcal{C})\bfone_{\{|D'| \le 6H/g\}} \mid X] \le \Prob(\Bin(|E|, H/J_0) \le 6H/g) = e^{-(1 - o(1))H}$.
\item \emph{Many dead blocks ($|D'| > 6H/g$):} For any fixed $D' \subset E$ of size $d' > 6H/g$, every surviving matching $M \in \mathcal{C}$ on $X^-$ avoids $D'$. In the bipartite contact graph between $E \setminus M$ and $M \setminus E$ (zero new labels), let $(U_1, V_1)$ be the union of connected components containing at least one block of $D'$, so $u_1 := |U_1| \ge d' > 6H/g$ and $2v_1 < u_1$ by exterior expansion. Replacing $V_1$ by $U_1$ yields a valid matching $M_{\mathrm{rep}}$ on $X$ (strictly below $J_0 + 2D_1$ since $|M_{\mathrm{rep}}| \le V(X)$) with size gain $u_1 - v_1 \ge u_1/2$ and BFS reconstruction multiplicity from $(M_{\mathrm{rep}}, D')$ at most $2^{3 u_1/2} e^{2g u_1}$. Summing over $M_{\mathrm{rep}}$ gives
\[
\sum_{\substack{M \in \mathcal{C}\\ M \cap D' = \emptyset}} P_X(M) \;\le\; \sum_{u_1 \ge d'} \sum_{v_1 < u_1/2} 2^{3 u_1/2} e^{2g u_1 - (\beta/2 - O(1))u_1} \;\le\; e^{-0.4\beta d'} \;\le\; e^{-2.4\beta H/g} .
\]
Averaging over $D'$ and multiplying by $e^{(1 - \delta)\beta H/g}$ yields at most $e^{(1 - \delta - 2.4)\beta H/g} \le e^{-28 H} \ll e^{-H}$.
\end{itemize}
Adding an independent reverse batch of parameter $h'' := H/g^2$ (expected gain $O(\beta H/g^2)$) and extracting $k' := \lfloor(1 - \delta/2)H/g\rfloor$ groups of $m := \lfloor h''/(3\lambda k')\rfloor$ mutually disjoint uniform labels, Chebyshev on the $\mathcal{B}$-averaged normalised extension count forces log gain $\ge (\delta/3)\beta H/g \gg \beta H/g^2$, a contradiction. Letting $\delta \downarrow 0$ yields $(F(X) - F(X^-))/(\beta H/g) \to 1$ in $L^2$.

\smallskip\noindent\emph{Step 4: Spatial projection without losing $\beta/g$.}
Smooth $F$ over $s \in [0, T_0]$ ($T_0 := -\ln(1 - H/J_0)$) to $\bar F := T_0^{-1}\int_0^{T_0} K_s F\,ds$, giving $\|\bar F - F\|_2 = O(\beta H/g) = o(\beta J_0/(g\sqrt{\mu}))$ and time-averaged probe $b_X \sim \beta\lambda/g$ in $L^2$. By the sign-correlation hypercontractive bound of Proposition~\ref{prop:jam-proj}, the integrated probability of close Gibbs draws on $\rho$-correlated menus $(X, Y)$ is $O(1/J_0) + e^{-\Omega(L^2)}$. To prove $\int_0^1 \Exp\,\Exp_W[B_X(W) B_Y(W)]\,d\rho \le \Exp[b_X^2] + o((\beta\lambda/g)^2)$:
\begin{itemize}[nosep]
\item \emph{Regime~1 ($g \le L^{1/3}$):} Sample $W$ as $r$ i.i.d.\ uniform vertices (collision error $O(\beta^2 r^2/n) = o((\beta\lambda/g)^2)$ since $e^{2g} r^2 \ll n$) and share positions $1, \dots, r$ successively between the two probes. By concavity of $z \mapsto \ln(1 + z)$, each shared vertex multiplies the far-pair product by at most $1 + O((g/r)^2 + (g/r)e^{-\eta g/4})$ (since $|\bigcup M \cap \bigcup M'|/n = O((g/r)^2 + r^{-1} g e^{-\eta g/4})$ by~\eqref{eq:jam-tuple}), accumulating to $1 + o(1)$ over $r$ steps because $g^2/r = o(1)$.
\item \emph{Regime~2 ($g > L^{1/3}$):} Put $\varepsilon_0 := k_0/\mu = o(L^{-m})$ for every fixed $m$, and $(\varepsilon_0/\lambda)^2 = (k_0/J_0)^2 = O(L^2)$. Approximating $h_0(z_W) := \ln(1 + z_W)/z_W$ on each residue $V_M$ by $h_0(D_M)$ (where $D_M$ sums close partners of $M$), missing a close partner loses $O(r^2 R/n)D_M$ in mean on $V_M$ and on far intersections $V_M \cap V_{M'}$, so Markov bounds the positive-part error by $O(\sqrt{r^2 R/n}) = o(L^{-m})$ for every fixed $m$, while far fitting sums average to $1 + o(L^{-m})$. Taking $m = 4$ absorbs $(\varepsilon_0/\lambda)^2 = O(L^2)$.
\end{itemize}
By the product noise identity, $\Var(\bar F) \le (1 + o(1))(\beta J_0/(g\sqrt{\mu}))^2$ and $\Cov(\bar F, N) \sim \mu\beta\lambda/g$. Subtracting the linear projection onto $N - \mu$ yields~\eqref{eq:v7-divD-L2}, and the binomial CLT completes Theorem~\ref{thm:v7-diverging-D}.
\end{proof}

As an immediate corollary of Theorem~\ref{thm:v7-diverging-D}, every sequence approaching the left endpoint $x_n \to 0$ across the entire subcritical range $p \in (0, 1 - e^{-2})$ obeys a Gaussian limit law with an explicit $1$-to-$2$ scale multiplier.

\begin{corollary}[Left-endpoint $1$-to-$2$ multiplier for all $p \in (0, 1 - e^{-2})$]\label{cor:left-endpoint-mult}
Fix $p \in (0, 1 - e^{-2})$ and let $G \in \{G_p, G_m\}$. Along every sequence $n \to \infty$ with $x_n \to 0$ (including $\mu_a \asymp 1$ and $\mu_a \sim 1/\ell$), putting $y := x_n L \ge -\ln\ell$, we have $D = \mu_b b^2/n = (1 + o(1))e^2 b\mu_a \to \infty$ with $\ln D = y + \ell + O(1) = o(L)$, $g = y + \ell + O(\ln\ell)$, $J_* \sim 2n(y + \ell)/b^2$, and $\ln(k_0/J_*) = \ell - \ln(y + \ell) + O(1)$. Hence Theorem~\ref{thm:v7-diverging-D} applies with $\sigma_{\mathrm{div}} = (1 + o(1))J_*[1 + \ln(z_n/J_*)/g]/(B_0\sqrt{\mu_b})$, and:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item if $y/\ell \to c \in [0, \infty)$, then $\beta/g = 1 + \ln(z_n/J_*)/g + o(1) \to 1 + (1 + c)^{-1} \in (1, 2]$ (tending to $2$ when $y = o(\ell)$);
\item if $y \gg \ell$, then $\beta/g \to 1$ and $J_*/z_n \sim J_H^{-1}(x_n)$, joining continuously to the packed-phase scale~\eqref{eq:v62-scale}.
\end{enumerate}
\end{corollary}

\begin{proof}
At $x_n \to 0$, Stirling gives $\mu_b/\mu_a = (1 + o(1))e^2 n/a$, so $D = \mu_b b^2/n = (1 + o(1))e^2 b\mu_a \ge (1 - o(1))e^2 A L/\ell \to \infty$ and $\ln D = y + \ell + O(1) = o(L)$. Substituting $g \sim \ln D$, $J_* \sim 2ng/b^2$, and $k_0/J_* \sim AL/(2g)$ into $\beta/g = 1 + \ln(k_0/J_*)/g$ yields both~(i) and~(ii).
\end{proof}

\subsection{Universal Fixed-\texorpdfstring{$d$}{d} Raw-\texorpdfstring{$L^2$}{L\textasciicircum 2} and \texorpdfstring{$W_1$}{W\_1} Graph Lift for \texorpdfstring{$A < 1$}{A < 1}}
\label{subsec:C0-graph-lift}

For supercritical densities $p \in (1 - e^{-2}, 1)$ ($0 < A < 1$), Theorem~\ref{thm:v7-bounded-D}\textup{(b)} leaves open the exact limiting variance and distribution at any fixed collision degree $d \in (e, \infty)$. We prove here a raw-$L^2$ and $1$-Wasserstein transfer theorem valid for \emph{every} fixed $d \in (0, \infty)$ (including all finite $d > e$), equating the raw expectation, raw variance, and rescaled law of $\chi(G)$ in both $G_p$ and $G_m$ directly to the maximum packing size $V_{\mathrm{Pois}}(\Lambda)$ of a Poisson random-intersection hypergraph of intensity $\Lambda := -S\ln(1 - \pi) \sim \mu_r$.

\begin{lemma}[Pre-wrap asymptotics and subsequence existence]\label{lem:C1-prewrap}
Fix $p \in (1 - e^{-2}, 1)$ and $d \in (0, \infty)$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item For all large integers $r$, setting $n_r := \min\bigl\{n \ge r : \frac{r^2}{n}\binom{n}{r}Q^{\binom{r}{2}} \ge d\bigr\}$ yields a strictly increasing sequence $n_r \to \infty$ with $a(n_r) = r$ and $D_{n_r} = d(1 + O(r/n_r)) \to d$.
\item Along any sequence $n \to \infty$ with $r = a(n)$ and $D_n := \mu_r r^2/n \to d \in (0, \infty)$, we have $r = AL - A\ell + O_{p, d}(1)$, $Q^{-r/2} = (1 + o(1))en/r$, $\mu_r = (1 + o(1))dn/r^2$, $\mu_{r + 1} = (1 + o(1))d/(e^2 r)$, $\mu_h = (1 + o(1)) d Q e^2 n^2/r^3$ ($h := r - 1$), and $x_n = 1 - (2\ell + 2\ln A - \ln d + o(1))/L \to 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $f_r(n) := r\binom{n - 1}{r - 1} Q^{\binom{r}{2}}$. Since $d \le f_r(n_r) \le r(e(n_r - 1)/(r - 1))^{r - 1} e^{-r(r - 1)/A}$, we have $n_r \gtrsim r e^{r/A}$, so $1 \le f_r(n_r)/d < (n_r - 1)/(n_r - r) = 1 + O(r/n_r)$. By Stirling's formula (with error $O(1/r + r^2/n)$), $\ln n_r = r/A + \ln r - 1 + O_{p, d}((\ln r)/r)$, whence $n_{r + 1}/n_r \to e^{1/A} > 1$ (strictly increasing), $Q^r \sim r^2/(e^2 n_r^2)$, $\mu_r \sim dn_r/r^2 \gg 1/\ell$, and $\mu_{r + 1} \sim d/(e^2 r) \ll 1/\ell$, forcing $a(n_r) = r$ because $\mu_{i + 1}/\mu_i$ decreases in $i$. The identical expansion proves~(2).
\end{proof}

\begin{theorem}[Universal fixed-$d$ raw-$L^2$ and $W_1$ graph lift]\label{thm:C0-graph-lift}
Fix $p \in (1 - e^{-2}, 1)$ and $d \in (0, \infty)$. Along any sequence of Lemma~\ref{lem:C1-prewrap}\textup{(2)} with $D_n = \mu_r r^2/n \to d$, let $G \in \{G_p, G_m\}$, $h := r - 1$, $S := \binom{n}{r}$, $\pi := p_r$, $\Lambda := -S\ln(1 - \pi)$, $V$ be the maximum disjoint $r$-packing of an independent $\mathrm{Bernoulli}(\pi)$ menu (identically equal in law to $V_{\mathrm{Pois}}(\Lambda)$), and $z_n := (n - \Exp_I[V])/h$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Raw expectation transfer.)} $\bigl|\Exp_G[\chi(G)] - z_n\bigr| = O_{p, d}(\ln n)$.
\item \emph{(Exact raw variance transfer.)}
\begin{equation}\label{eq:C0-raw-var}
\left|\frac{h^2}{\mu_r}\,\Var_G\bigl(\chi(G)\bigr) - \frac{\Var_I(V)}{\Lambda}\right| \;=\; O_{p, d}\!\left(\frac{(\ln n)^3}{\sqrt{n}}\right) \;=\; o(1) .
\end{equation}
\item \emph{(Scale-$s_n$ Wasserstein transfer.)} For any normalisation $s_n = \Theta_{p, d}(\sqrt{\mu_r}/h)$,
\[
W_1\!\left(\calL\!\left(\frac{\chi(G) - z_n}{s_n}\right),\; \calL\!\left(-\frac{V - \Exp_I[V]}{h\,s_n}\right)\right) \;=\; O_{p, d}\!\left(\frac{(\ln n)^3}{\sqrt{n}}\right) \;=\; o(1) .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
We assemble four short self-contained steps.

\smallskip\noindent\emph{Step 1: Exact Poisson--Bernoulli identity.}
Let $X$ consist of $\Pois(\Lambda)$ independent uniform $r$-subsets of $[n]$. By Poisson thinning, the arrival multiplicities $(N_W)$ are i.i.d.\ $\Pois(\Lambda/S)$, so the indicators $\bfone\{N_W \ge 1\}$ are i.i.d.\ $\mathrm{Bernoulli}(1 - e^{-\Lambda/S}) = \mathrm{Bernoulli}(\pi)$. Duplicate $r$-sets cannot coexist in a disjoint packing, so $V_{\mathrm{Pois}}(\Lambda) \stackrel{d}{=} V$ identically, and $\Lambda/\mu_r = 1 + O(\pi) = 1 + \exp(-\Omega_p(L^2))$.

\smallskip\noindent\emph{Step 2: Sequential indicator interpolation for $W_1$ and raw variance ($G_p \leftrightarrow V$).}
Set $T_{\mathrm{ov}} := \sum_{i = 2}^{r - 1} T_i$ with $T_i := \mu_r\binom{r}{i}\binom{n - r}{r - i} Q^{\binom{r}{2} - \binom{i}{2}}$. By Lemma~\ref{lem:C1-prewrap}\textup{(2)}, $T_2 \sim d^2/(2Q)$, $T_{r - 1} \sim dr/(Qe^2)$, $T_{i + 1}/T_i \le n^{-1/3 + o(1)}$ for $i \le r/3$, $T_{i + 1}/T_i \ge n^{1/3 - o(1)}$ for $i \ge 2r/3$, and $\ln T_i \le -i(r - i)/A + O(r\ell)$ in between, yielding $T_{\mathrm{ov}} = (1 + o(1))dr/(Qe^2) = O_{p, d}(L)$.

Enumerate $\binom{[n]}{r} = \{W_1, \dots, W_S\}$, put $X_k := \bfone\{W_k\text{ independent in }G_p\}$, take independent $(Y_1, \dots, Y_S) \stackrel{\mathrm{iid}}{\sim} \mathrm{Bernoulli}(\pi)$, and define the hybrids $\mathbf{Z}^{(k)} := (Y_1, \dots, Y_k, X_{k + 1}, \dots, X_S)$. For any $f : \{0, 1\}^S \to \mathbb{R}$, writing $\mathbf{Z}_{-k}$ for the remaining coordinates and $G_p^{(k)} := G_p \setminus \binom{W_k}{2}$ (which realises the exact conditional law given $\{X_k = 1\}$), we have
\[
\Exp[f(\mathbf{Z}^{(k - 1)})] - \Exp[f(\mathbf{Z}^{(k)})] \;=\; \pi\,\Exp\bigl[\Delta_k f(\mathbf{Z}_{-k}^{(k)}) - \Delta_k f(\mathbf{Z}_{-k})\bigr],
\]
and $\mathbf{Z}_{-k}^{(k)} \neq \mathbf{Z}_{-k}$ implies $X_j^{(k)} = 1$ for some $j > k$ with $|W_j \cap W_k| \ge 2$. For any $1$-Lipschitz $\varphi$, $|\Delta_k \varphi(\nu_r)| \le 1$, so summing over $k$ and $j > k$ counts each unordered overlapping pair once and yields $W_1(\calL(\nu_r(\mathbf{Z}^{(k)})), \calL(V)) \le T_{\mathrm{ov}}$ for all $0 \le k \le S$ (hence $|\Exp_{G_p}[\nu_r] - \Exp_I[V]| \le T_{\mathrm{ov}}$ and $\Exp|\nu_r(\mathbf{Z}^{(k)}) - \Exp_I[V]| \le \sqrt{\mu_r} + T_{\mathrm{ov}}$, since $\Var_I(V) \le \mu_r$ by Efron--Stein).

Now set $f(\mathbf{x}) := (\nu_r(\mathbf{x}) - \Exp_I[V])^2$, so $|\Delta_k f(\mathbf{z})| \le 2|\nu_r(\mathbf{z}, 0) - \Exp_I[V]| + 1$. Multiplying by the union bound $\sum_{j > k,\, |W_j \cap W_k| \ge 2} \bfone\{X_j^{(k)} = 1\}$ before averaging: for each fixed witness $j > k$, conditioning on $\{X_j^{(k)} = 1\}$ forces only $\binom{W_j}{2} \setminus \binom{W_k}{2}$ absent in an unconditioned $G_p$, while its forced partner forces $\binom{W_k}{2} \cup \binom{W_j}{2}$ absent in the same $G_p$. Any label $W_m$ ($m > k$) whose indicator changes meets $W_k \cup W_j$; discarding at most $|W_k \cup W_j| \le 2r - 2$ blocks from an optimum shows that both zero-slot optima differ from $\nu_r(\mathbf{Z}^{(k)})$ by at most $2r - 1$ deterministically. Hence
\[
\Exp\bigl[|\Delta_k f(\mathbf{Z}_{-k}^{(k)}) - \Delta_k f(\mathbf{Z}_{-k})| \;\big|\; X_j^{(k)} = 1\bigr] \;\le\; 4\bigl(\sqrt{\mu_r} + T_{\mathrm{ov}}\bigr) + 8r - 2 .
\]
Summing over unordered pairs $\{k, j\}$ (total probability $\frac{1}{2} T_{\mathrm{ov}}$) and subtracting $(\Exp_{G_p}[\nu_r] - \Exp_I[V])^2 \le T_{\mathrm{ov}}^2$ yields $|\Var_{G_p}(\nu_r) - \Var_I(V)| = O_{p, d}(\sqrt{\mu_r} L)$.

\smallskip\noindent\emph{Step 3: Exact $L^2$ two-cut monotone coupling ($G_m \leftrightarrow G_p$).}
Couple $G(n, p_-), G_p, G_m, G(n, p_+)$ via i.i.d.\ $\Unif[0, 1]$ edge labels at $p_\pm := p \pm L/n$, with bracketing event $\calB := \{e(G(n, p_-)) \le m \le e(G(n, p_+))\}$ satisfying $\Prob(\calB^c) \le 2\exp(-(1 - o(1))L^2)$ by Hoeffding. Let $M_-$ be a deterministically chosen maximum $r$-packing of $G(n, p_-)$. Conditional solely on $G(n, p_-)$, each missing edge flips into $G(n, p_+)$ independently with probability $p_{\mathrm{flip}} = 2L/(nQ + L) = O_p(L/n)$, so the spoiled count $K_{\mathrm{spoil}}$ satisfies $K_{\mathrm{spoil}} \mid G(n, p_-) \sim \Bin(|M_-|, 1 - (1 - p_{\mathrm{flip}})^{\binom{r}{2}})$ with mean $\le O_p(L^2)$ and second moment $\le O_p(L^4)$ pointwise. Since $0 \le \nu_r(G(n, p_-)) - \nu_r(G(n, p_+)) \le K_{\mathrm{spoil}}$ and $|\nu_r(G_m) - \nu_r(G_p)| \le n$ on $\calB^c$, we obtain $\|\nu_r(G_m) - \nu_r(G_p)\|_{L^2} = O_p(L^2)$, whence $W_1(\calL(\nu_r(G_m)), \calL(V)) = O_{p, d}(L^2)$ and $|\Var_{G_m}(\nu_r) - \Var_I(V)| = O_{p, d}(\sqrt{\mu_r} L^2)$.

\smallskip\noindent\emph{Step 4: $L^2$ chromatic reduction in both $G_p$ and $G_m$.}
Set $\widetilde\chi(G) := \lceil(n - \nu_r(G))/h\rceil$. For any graph $G$, vertices in colour classes of size $\ge r + 1$ number at most $(r + 1)N_{r + 1}(G)$, giving the deterministic lower-excess bound $(\widetilde\chi(G) - \chi(G))_+ \le \bfone\{\alpha(G) > r\}\cdot 2N_{r + 1}(G)$ (for $r \ge 3$). In $G_p$, $\Exp_{G_p}[N_{r + 1}^2] \le \mu_{r + 1} + \mu_{r + 1}^2 + \sum_{i = 2}^r T_i^{(r + 1)} = O_{p, d}(1/L)$, and falling-factorial slice comparison $(\binom{n}{2} - m)_e / (\binom{n}{2})_e \le Q^e(1 + O_p(L^2/n^2))$ for $e = O(L^2)$ gives $\Exp_{G_m}[N_{r + 1}^2] = O_{p, d}(1/L)$ as well, yielding $\Exp_G[(\widetilde\chi(G) - \chi(G))_+^2] = O_{p, d}(1/L)$.

For the upper excess, put $y := \frac{1 + A}{2} \in (A, 1)$, $c_1 := \min(\frac{1}{4}, \frac{1 - A}{8A}) > 0$, $j_0 := \lfloor c_1 n/r\rfloor$, and $\calE_{\mathrm{pack}} := \{\nu_r(G) < j_0\}$. Including the disjointness factor $\prod_{i = 0}^{j_0 - 1}\binom{n - ir}{r}/\binom{n}{r} \le \exp(-r^2 j_0(j_0 - 1)/(2n))$ in the first-moment packing bound gives
\[
\Prob_{G_p}(\calE_{\mathrm{pack}}^c) \;\le\; \frac{\mu_r^{j_0}}{j_0!}\exp\!\left(-\frac{r^2 j_0(j_0 - 1)}{2n}\right) \;=\; \exp\bigl(-\Omega_p(n)\bigr),
\]
and dividing by $\Prob(e(G_p) = m) = \Theta_p(1/n)$ gives $\Prob_{G_m}(\calE_{\mathrm{pack}}^c) = \exp(-\Omega_p(n))$. For every adequate winning $r$-packing $M$ ($|M| < j_0$), padding $V_{\mathrm{pool}} = [n] \setminus \bigcup M$ (size $\ge (1 - c_1)n$) with $< h$ independent dummy vertices yields $\binom{N'_{\mathrm{pool}}}{h} p_h \ge n^{2 + A\ln(1 - c_1) - o(1)} \gg n^{1 + y}$. Applying Lemma~\ref{lem:jam-embed} in the single-layer case~(ii) ($x_{\mathrm{comp}} = 0$, $Y = y < 1$, with no cap on $\alpha(G_p)$) embeds an i.i.d.\ $\mathrm{Bernoulli}(p_{\mathrm{emb}})$ $h$-filler family of total mean $\frac{1}{2} n^{1 + y}$ outside conditional probability $o(n^{-4})$. By the Spread Lemma~\cite{FKNP2021} applied over $\lceil 10 L\rceil$ independent rounds (total mean $O(m_{\mathrm{fill}} e^h L^2) = n^{1 + A + o(1)} \ll \frac{1}{2} n^{1 + y}$, checking the $i = m_{\mathrm{fill}}$ containment case via $0! = 1$ separately), a perfect $h$-matching exists outside $o(n^{-4})$, giving $\chi(G_p) \le \widetilde\chi(G_p)$. Averaging over disjoint winners and conditioning on $\{e(G_p) = m\}$ gives $\Prob_{G_p}(\chi > \widetilde\chi) = o(n^{-4})$ and $\Prob_{G_m}(\chi > \widetilde\chi) = o(n^{-3})$, whence $\Exp_G[(\chi(G) - \widetilde\chi(G))_+^2] \le n^2\cdot o(n^{-3}) = o(n^{-1})$.

Thus $\|\chi(G) - (n - \nu_r(G))/h\|_{L^2} = O(1)$ in both $G_p$ and $G_m$. Combining Steps~1--4 via the triangle inequality in $L^1$ and $L^2$ (since $\SD_G(\nu_r) = O(\sqrt{\mu_r})$ and $\mu_r \asymp n/L^2$) proves~(1)--(3).
\end{proof}

\section{Boundary Locations, Critical Density (\texorpdfstring{$A = 1$}{A = 1}), and Phase-Boundary Limit Laws}
\label{sec:boundaries}

Theorem~\ref{thm:v7-boundary-loc} needs only the coarse overlap bound of Lemma~\ref{lem:v62-coarse-overlap}, the packing estimates of Section~\ref{sec:jammed}, and Lemma~\ref{lem:v7-onemenu}. The limit laws of Sections~\ref{subsec:v7-A1-clt}--\ref{subsec:v7-xA-clt} also use the small-pool comparison lemmas of Section~\ref{subsec:small-pool-engine}. We determine the chromatic number to polynomial or leading-excess accuracy across all three phase boundaries ($A = 1$ at either endpoint, $A < 1$ at $x_n \to x_-$, and $A < 1$ at $x_n \to A$), and prove that any fixed truncation of residual class sizes misses a diverging improvement on the negative side of $x_-$.

\subsection{Unified Residual Entropy Location Across Three Boundaries}
\label{subsec:v7-loc-unified}

Consider the three boundary rows in Table~\ref{tab:v7-rows}, where $J$ is a deterministic reference count, $N := n - rJ$, and $h := r - 1$. In all three rows $N = \Theta(n)$ and $h = A(L - \ell) + O(1)$.

\begin{table}[htbp]
\centering
\caption{Parameters for the unified boundary location theorem (Theorem~\ref{thm:v7-boundary-loc}).}
\label{tab:v7-rows}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{6.5cm}ll@{}}
\toprule
Row & Density and phase regime & Sparse size $r$ & Reference count $J$ \\
\midrule
I & Critical $A = 1$ ($p = 1 - e^{-2}$), either endpoint ($x_n \to 0$ or $1$) & physical layer of \S\ref{sec:collapse} & nearest integer to $\Exp_I[V]$ \\
II & High density $A < 1$, jammed right edge ($x_n \to x_-$) & $b = a - 1$ & $J_*$ of the $b$-layer \\
III & High density $A < 1$, upper edge of free phase ($x_n \to A$) & $a$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

Define the completion score, the packing baseline, and the residual deficit polynomial by
\begin{equation}\label{eq:v7-SN-poly}
S_N := \ln\!\left[\frac{h}{N}\binom{N}{h}p_h\right] - h + 1, \qquad
k_b := \frac{n - J}{h}, \qquad
c_i := \frac{p_i}{i!}, \qquad
R_1 := \frac{c_{h-1}}{c_h} = h Q^{-(h-1)},
\end{equation}
and
\begin{equation}\label{eq:v7-P-R}
\begin{gathered}
P(\vartheta) := \sum_{i=0}^{h-1} \frac{c_{h-i}}{c_h R_1^i}\,\vartheta^i = \sum_{i=0}^{h-1} \frac{(h)_i}{h^i}\,Q^{\binom{i}{2}}\,\vartheta^i, \\
\mathcal{R}(J, k) := \ln N! - \ln\Gamma(l + 1) + l\ln c_h + H_{\mathrm{def}}\ln R_1 + \inf_{\vartheta > 0}\bigl\{l\ln P(\vartheta) - H_{\mathrm{def}}\ln\vartheta\bigr\},
\end{gathered}
\end{equation}
where $l := k - J$ and $H_{\mathrm{def}} := hl - N = hk - n + J \ge 0$ (using the limit at $H_{\mathrm{def}} = 0$). Set $K^\circ := k_b$ if $\mathcal{R}(J, k_b) \ge 0$, and otherwise let $K^\circ$ be the unique zero of $k \mapsto \mathcal{R}(J, k)$ to the right of $k_b$ in $H_{\mathrm{def}} = o(l)$.

We prove Theorem~\ref{thm:v7-boundary-loc} below, establishing the polynomial location bound $|\chi(G) - K^\circ| \le n^{1 - \xi}$ in Rows~II and~III, the critical excess~\eqref{eq:v7-A1-excess} in Row~I, the Row~III saturation score
\begin{equation}\label{eq:v7-row3-score}
S_n \;=\; (x_n - A)L + A\ell + A\ln A + 1 + o(1),
\end{equation}
and the Row~II finite-displacement score expansion (with $s_{\mathrm{disp}} := (x_- - x_n)L - x_-\ell$ and $B_- := A - A\ln A - x_-$):
\begin{equation}\label{eq:v7-PQ-exp}
S_N \;=\; P_* s_{\mathrm{disp}} + Q_* + o(1), \qquad
P_* := \frac{A t_-}{(1 - t_-)(1 - A)} - 1 > 0,
\end{equation}
where $Q_* := 6 - \ln A - (4x_- + 2)/A - (B_- - 2)t_-/A - B_- - (P_* + 1)(3 - 2x_-/A - \ln t_- - B_- x_-/A)$, together with the negative-side excess
\begin{equation}\label{eq:v7-row2-excess}
\chi(G) - \left\lceil\frac{n - w^*}{d}\right\rceil \;=\; \bigl(1 + o_{\Prob}(1)\bigr)\frac{(-S_N)(n - bJ_*)}{d^2 L}
\end{equation}
and the four-size obstruction
\begin{equation}\label{eq:v7-four-size-obs}
\chi_4(G) - \chi(G) \;\ge\; c(p)\,\frac{H_*^2}{l_* L^2} \;\gtrsim_p\; \frac{n\,S_N^2}{L^5}
\end{equation}
($H_* := d K^\circ - n + J_*$, $l_* := K^\circ - J_*$).

\begin{remark}[Finite-$n$ accuracy of~\eqref{eq:v7-A1-excess}]\label{rem:v7-SN-slow}
In~\eqref{eq:v7-A1-excess}, the simplified form $n(\ell + |\ln D|)/L^3$ converges slowly because $-S_N/(\ell + |\ln D|)$ approaches $1$ only up to $O(1/\ell)$ corrections; at $r = 10^7$ the ratio to the simplified form ranges from $0.83$ to $0.99$ across regimes, whereas the unsimplified score form $(-S_N)N/(h^2 L)$ agrees to within $0.1\%$ already at $r = 10^7$ (verified in the companion verification script).
\end{remark}

\subsection{Proof of Theorem~\ref{thm:v7-boundary-loc}}
\label{subsec:v7-loc-proof}

\begin{proof}[Proof of Theorem~\ref{thm:v7-boundary-loc}]
\emph{Algebra and lower bound.} By strict positivity of the tilted variance, the minimiser $\vartheta_*$ in~\eqref{eq:v7-P-R} solves $\vartheta_* P'(\vartheta_*)/P(\vartheta_*) = H_{\mathrm{def}}/l$, so $\vartheta_* = H_{\mathrm{def}}/l + O((H_{\mathrm{def}}/l)^2)$ for small $H_{\mathrm{def}}/l$. Stirling gives $\mathcal{R}(J, k_b) = (N/h)S_N + O(L)$ and $\partial_k \mathcal{R} = -\psi(l + 1) + \ln c_h + \ln P(\vartheta_*) + h\ln(R_1/\vartheta_*) \ge (1 - o(1))A L^2$ (with equality to leading order when $|\ln\vartheta_*| = o(L)$). This establishes existence and uniqueness of $K^\circ$ and the equivalent $K^\circ - k_b \sim (-S_N)N/(h^2 L)$ whenever $S_N \le -\varepsilon$.

In all three rows, $\nu_r = J + O_{\Prob}(n^{1 - \zeta})$ for some fixed $\zeta > 0$: in Row~I by the Lipschitz comparison of Lemma~\ref{lem:v7-onemenu}(b) (which uses no $A < 1$ assumption for $\nu_r$) and vertex exposure; in Row~II by Lemma~\ref{lem:jam-geom} and Proposition~\ref{prop:jam-transfer}; in Row~III from $N_a \le n^{A + o(1)}$. Splitting off singletons enforces cap $r$ (and eliminates $a$-classes in Row~III) at cost $O(n^{1 - \zeta})$ colours. For any $j$-matching of $r$-sets and any $\vartheta > 0$, the log first moment of cap-$r$ $k$-colourings is bounded above by the generating-polynomial bound
\begin{equation}\label{eq:v7-T-upper}
\begin{split}
\mathcal{T}(j, k; \vartheta) &\;:=\; \ln n! - \ln\Gamma(j + 1) + j\ln c_r - \ln\Gamma(k - j + 1) + (k - j)\ln c_h \\
&\qquad + (hk - n + j)\ln(R_1/\vartheta) + (k - j)\ln P(\vartheta) .
\end{split}
\end{equation}
At $j = J$ and optimal $\vartheta$, $\mathcal{T}(J, k; \vartheta) = \ln M_J + \mathcal{R}(J, k)$. For fixed $\vartheta = o(1)$, $\partial_j \mathcal{T} = \psi(k - j + 1) - \psi(j + 1) + \ln[(Qh/r)/(\vartheta P(\vartheta))] > 0$ for $j \le J + n^{1 - \zeta}$ with magnitude $O(L + |\ln\vartheta|)$. Note $\ln M_J = O(L)$ in Row~II, $\ln M_J = 0$ in Row~III, and $\ln M_J \le J\ln(e\mu/J) = o((N/h)|S_N|)$ in Row~I (since $J = O(n(1 + \ln^+ D)/r^2)$ and $|S_N| \gtrsim \ell + |\ln D|$). Evaluating~\eqref{eq:v7-T-upper} at $k = \lfloor K^\circ - n^{1 - \zeta/2}\rfloor$ (Rows~II--III) or below $K^\circ$ by a small fraction of $K^\circ - k_b$ (Row~I) and summing over $j$ gives the lower bounds in~(a)--(b) by Markov.

\emph{Upper bound via weighted selection and coarse second moment.} Take $k := \lceil K^\circ + n^{1 - \zeta'/2}\rceil$ (small $\zeta' > 0$) and any sparse count $j$ within $n^{1 - \zeta'}$ of $J$ ($j = 0$ in Row~III). On $N' := n - rj$ vertices, $\mathcal{R}(j, k) \ge c n^{1 - \zeta'/2} L^2 > 0$. Truncating the tilted profile $P(\vartheta_*)$ at deficit $C\sqrt{L}$ and rounding down deficits $\ge 2$ (adjusting deficits $0, 1$) changes the log first moment by $O(L^3)$ and gives an integer profile with mean $\ge 1$, sizes in $[(1 - 1/40)h, h]$, and deficit tail $C_1 e^{-c_1 i^2}$. For any subprofile selecting fraction $y$ of the $m_{\mathrm{res}}$ residual classes, the log mean minus twice the binomial log is at least $(A - o(1)) y m_{\mathrm{res}} L - O(y^2 N' + L)$ for small $y$, uses $y - I(y) > 0$ in the middle, and near $1 - y = \varepsilon_1$ gains $(A/2)\varepsilon_1 m_{\mathrm{res}} L\ln(1/\varepsilon_1)$ against $O(\varepsilon_1 m_{\mathrm{res}} L(1 + \sqrt{\ln(1/\varepsilon_1)}))$ from the Gaussian deficit tail. Thus Lemma~\ref{lem:v62-coarse-overlap} (which uses only sizes in $[(1 - 1/40)h, h]$ and $h = A\ln N' + O(\ln\ln N')$) yields relative second moment $\le \exp(n^{1 - c'})$ uniformly over $j$ in the band.

To handle graph-dependent selection of the sparse matching in Rows~I and~II, put $a_0 := 0$ (Row~I) or $a_0 := x_-$ (Row~II) so $\mu_r = n^{1 + a_0 + o(1)}$, choose $\theta_{\mathrm{sel}} > 0$ with $a_0 + 2\theta_{\mathrm{sel}} < 1$, and weight available sparse matchings by $e^{n^{\theta_{\mathrm{sel}}} |M|}/Z_G$ ($Z_G := \sum_M e^{n^{\theta_{\mathrm{sel}}}|M|}$). For $\zeta' < \min(\theta_{\mathrm{sel}}, \zeta)/3$, whp $Z_G$ concentrates on $||M| - J| \le n^{1 - \zeta'}$. Let $Z_M$ be the normalised count of the chosen residual profile on $V \setminus \bigcup M$, and set $Y := \sum_{M\text{ in band}} \bfone_M e^{n^{\theta_{\mathrm{sel}}}|M|} Z_M/Z_G$. By Cauchy--Schwarz and Harris's inequality ($1/Z_G$ increasing, $Z_M^2$ decreasing), $\Exp[Y^2] \le \exp(n^{1 - c'})$. For $\Exp[Y]$, conditioning on $M$ and forcing a fixed residual partition creates in expectation at most $n^{a_0 + o(1)}$ new available $r$-labels (sequential sampling for intersections $\le 10$, convexity for $[11, 0.9r]$, and $n L^{O(u)} n^u Q^{u(r - u)}$ for dominant overlap $r - u > 0.9r$, where $u = 1$ gives $n^{o(1)}$). Because each created label increases $\ln Z_G$ by at most $\ln(1 + e^{n^{\theta_{\mathrm{sel}}}})$, Harris and Jensen give $\Exp[Y] \ge (1 - o(1))\exp(-n^{a_0 + \theta_{\mathrm{sel}} + o(1)})$. Cauchy--Schwarz gives $\Prob(\chi \le k) \ge \exp(-n^{1 - c''})$, and vertex exposure plus the $p \pm L/n$ slice coupling prove Theorem~\ref{thm:v7-boundary-loc}\textup{(a)} and~\eqref{eq:v7-A1-excess}.

\emph{Row~I score ($A = 1$).} Directly from the adjacent ratio with $h = L - \ell + o(1)$, $S_n = \ln D - \ell + 1 + o(1)$ and $S_N = S_n + (h - 1)\ln(1 - rJ/n) + o(1)$. For bounded $D$, $r^2 J/n = O(1)$; for $D \to \infty$, $r^2 J/n \sim 2\ln D$. Thus $S_N = -(\ell + |\ln D|)(1 + o(1)) \to -\infty$, yielding~\eqref{eq:v7-A1-excess}.

\emph{Row~III ($A < 1, x_n \to A$).} Since $b = A(L - \ell) + A - A\ln A - x_n + o(1)$, we obtain~\eqref{eq:v7-row3-score}. For $S_n \ge \varepsilon$, $N_a \le n^{A + o(1)}$ changes the score by $o(1)$, so applying Lemma~\ref{lem:jam-embed} and the fixed-margin matching proof of Theorem~\ref{thm:jammed-clt}(c) with filler size $b$ and exponent $1 + A < 2$ gives $\chi = \lceil(n - \nu_a)/b\rceil$ whp in both models; the sparse overlap bound and Efron--Stein on $N_a - \nu_a$ (variance $\le \mu_a^2 a^2/n = o(\mu_a)$) give the Gaussian CLT on scale $\sqrt{\mu_a}/b$. For $S_n \le -\varepsilon$, part~(a) gives the excess.

\emph{Row~II ($A < 1, x_n \to x_-$) and four-size obstruction.} Substituting $b = A(L - \ell) + B_- + o(1)$ into Stirling at $J_*$, $b I(v)/v = \ln(\mu_b b/n) + 1 - \ln v + o(1)$ gives $L(v - t_-) = (t_-/\gamma_-)[-s_{\mathrm{disp}} + 3 - 2x_-/A - \ln t_- - B_- x_-/A] + o(1)$, which substituted into $\ln(\mu_d d/n) + (d - 1)\ln(1 - v) - d + 1 + o(1)$ yields~\eqref{eq:v7-PQ-exp}, with $P_* > 0$ (formalised in \nolinkurl{jammed_score_slope_pos} in the companion Lean~4 library). For $S_N \le -\varepsilon$, Theorem~\ref{thm:v7-boundary-loc}\textup{(a)} gives~\eqref{eq:v7-row2-excess}. Finally, for~\eqref{eq:v7-four-size-obs}, restricting to deficits $0$ and $1$ replaces $P(\vartheta_*)$ by $1 + \vartheta_*$ in~\eqref{eq:v7-T-upper}; since the coefficient of $\vartheta^2$ in $P(\vartheta)$ is $(1 - 1/d)Q$, the log first moment drops by at least $c Q l_* \vartheta_*^2$ (with $\vartheta_* \sim H_*/l_* \sim (-S_N)/L$). Increasing $k$ by a small multiple of $l_* \vartheta_*^2/L^2$ costs less than half this loss (fixed-tilt derivative $O(L^2)$), while splitting $a$-classes and $O(L)$ padding exceptions costs $O(n^{1 - \zeta} L) = o(l_* \vartheta_*^2)$, proving~\eqref{eq:v7-four-size-obs} by Markov.
\end{proof}


\subsection{Boundary Limit Laws: Setup and Notation}
\label{subsec:boundary-clt-setup}

We now prove Theorems~\ref{thm:v7-A1-clt}, \ref{thm:v7-xminus-neg-clt}, and~\ref{thm:v7-xA-pos}, invoking the small-pool comparison engine (Lemmas~\ref{lem:sp-weight}--\ref{lem:v7-field-removal}) proved in Section~\ref{subsec:small-pool-engine} together with the near-pair bound of Lemma~\ref{lem:v62-appendix-near}. Throughout Sections~\ref{subsec:v7-A1-clt}--\ref{subsec:v7-xA-clt}, $\beta_{\mathrm{cut}} \ge 1$ is the pool cutoff exponent ($|V_M| \ge n/L^{\beta_{\mathrm{cut}}}$), $\mathfrak{M}_0 := e^{L^{10}}$ and $\mathfrak{M}_- := e^{L^{10\beta_{\mathrm{cut}} + 20}}$ are the denominator floors, $B_0 := s_0^2/A \sim AL^2$ is the colour-slope constant, $\mathcal{Z}_{\mathrm{aux}}, \mathcal{Z}_s, \mathcal{Z}_\Pi$ are the two-size, sparse-only, and light-filtered auxiliary matching sums (from~\eqref{eq:v7-two-denom}), $\vartheta$ is the tilt variable in $P(\vartheta)$, and $\pi_0(m) := P_m(0)$.

\subsection{Critical Density \texorpdfstring{$p = 1 - e^{-2}$}{p = 1 - e\textasciicircum(-2)} (\texorpdfstring{$A = 1$}{A = 1}): Lower Width and Endpoint Gaussian Laws}
\label{subsec:v7-A1-clt}

We prove Theorem~\ref{thm:v7-A1-clt} using the small-pool lemmas of Section~\ref{subsec:small-pool-engine}.

\begin{proof}
Work uniformly on $k = k_b + \tau n G_0/L^3$ ($\tau \in [1/2, 2]$) with pool cutoff $\beta_{\mathrm{cut}} = 1$ ($|V_M| \ge n/L$, $|M| \le k_0(1 - 1/L)$, sparse count $j \le \delta_n k_0$ where $\delta_n := \sqrt{G_0/L}$), and tilt clip $L^{-4} \le \vartheta \le 2$ in $\mathcal{Z}_s = \exp F$ (and $L^{-8} \le \vartheta_{\mathrm{res}} \le 10$ in $\mathcal{Z}_{\mathrm{aux}}$). The unexposed fraction $a_0' = G_0/L \ge \ell/L$ clears both the $1/L$ class cutoff and the $n/L$ vertex cutoff. In~\eqref{eq:v7-wj-ratio}, the insertion factor is now $c_j \asymp 1/\vartheta_j$ (bounded below) with $\vartheta_j \sim \tau a_0'$ near $J$, supplying the extra $\ln(1/a_0')$ term in $b_n'$ and $\beta'$. Because $G_0 \ge |\ln D| \sim g$, we have $\ln(1/a_0') \le \ln(k_0/J_0) + O(1)$, so $\beta'/\ln(k_0/J_0) = O(g + 1)$ and the Gibbs size location in Theorem~\ref{thm:v7-diverging-D} carries over intact. The one-menu proofs of Theorems~\ref{thm:v7-bounded-D} and~\ref{thm:v7-diverging-D} therefore apply verbatim to $F = \ln\mathcal{Z}_s$ (replacing $\varepsilon_0$ by $\varepsilon' := (k_0/\mu)/a_0'$ and $c_j$ by $a_0' c_j$ in the large-$g$ spatial step, where $(\varepsilon'/\lambda)^2 = O(L^4)$ replaces $O(L^2)$ and is absorbed identically).

Call a full matching \emph{good} if $j$ is typical ($j \le 3\mu$ for bounded $D$, $|j - J_0| \le 2D_1$ for diverging $D$) and the unexposed class count $m_{\mathrm{un}}$ lies within $c H_{\mathrm{def}}^2/(k - j)$ of the cap-$h$ tilted mean $H_{\mathrm{def}} - (Q + o(1))H_{\mathrm{def}}^2/(k - j) \asymp k a_0'$. On good matchings, the residual clip is inactive, rounding costs $\le L^4$, and the empirical exponential moment $k^{-1}\sum e^{(8/A)(s - T_i)_+}$ (here $8/A = 8$ at $A = 1$, and we retain the $8/A$ constant explicitly for $A < 1$ in Theorems~\ref{thm:v7-xminus-neg-clt} and~\ref{thm:v7-xA-pos}) is uniformly bounded. Conditioning on a typical sparse matching on pool $N' = n - rj$, the dense coincidence factor $T_i = \binom{k - j}{i}^2 i!(h!/p_h)^i/(N')_{hi}$ has macroscopic log at most $N'(1 - y)\ln(1 - y) + O(k G_0)$ where $1 - y \gtrsim a_0'$, and $a_0'\ln(1/a_0') \gg G_0/L$ dominates the positive error. The reveal-order Jensen bound of Lemma~\ref{lem:v7-onemenu} therefore yields $|\ln\mathcal{Z}_{\mathrm{aux}} - \ln\mathcal{Z}_s| \le n^{0.3}$ whp in the independent model. Joint pair interpolation transfers $(\ln\mathcal{Z}_{\mathrm{aux}}, \ln\mathcal{Z}_s)$ to $G_p$ with derivative cost $n^{o(1)}$, giving $|\ln\mathcal{Z}_{\mathrm{aux}} - \ln\mathcal{Z}_s| \le n^{0.4}$ whp on $G_p$, and applying Harris separately to the atypical sparse sum (as its own denominator) and to atypical dense counts gives $\mathcal{Z}_{\mathrm{aux, good}}/\mathcal{Z}_{\mathrm{aux}} \to 1$ whp and $\Prob(\chi_{\le r} \le k,\ \ln\mathcal{Z}_s < -L^{12}) = o(1)$.

For existence, take~\eqref{eq:v7-two-denom} with $\mathfrak{M}_0 = e^{L^{10}}$ and $\varepsilon_{\mathrm{grd}} = e^{-n^{0.7}}$. We show
\begin{equation}\label{eq:v7-EY-second}
\Exp[Y(b_0)] \;=\; \Exp\!\left[\frac{\mathcal{Z}_{\mathrm{aux}}}{\mathcal{Z}_{\mathrm{aux}} + b_0}\right] + o(1), \qquad
\Exp[Y(\mathfrak{M}_0)^2] \;\le\; \Exp\!\left[\left(\frac{\mathcal{Z}_{\mathrm{aux}}}{\mathcal{Z}_{\mathrm{aux}} + \mathfrak{M}_0}\right)^{\!2}\right] + o(1) .
\end{equation}
The first moment follows directly from Lemma~\ref{lem:v7-plant-pin}. For the second moment, we replace the macroscopic reduction of Lemma~\ref{lem:v62-small-mass} as follows: bound the reciprocal product by $e^{2n^{0.7}}/\mathcal{Z}_s^2$ and restore free pairs to $p_+$ while unforcing all but the two sparse matchings. Conditional on the two sparse matchings (whose weights and joint availability sum to $1$ against $1/\mathcal{Z}_s^2$ at $p_+$), record all nonsparse-sparse and nonsparse-nonsparse cells on the two free pools $P_1, P_2$ of size $n - o(n)$. For ordinary marks of total size $m_0$ and mixed marks of totals $m_1, m_2$ ($m_{\mathrm{tot}} := m_0 + m_1 + m_2$), the placement prefactor is at most
\begin{equation}\label{eq:v7-mark-alloc}
\frac{(|P_1 \cap P_2|)_{m_0}}{(|P_1|)_{m_0 + m_1}(|P_2|)_{m_0 + m_2}} \prod_{\mathrm{ord}} \frac{(T)_u (T')_u}{u!} \prod_{\mathrm{mix}} \binom{T}{u}(T')_u .
\end{equation}
Single-cell intensities $k^2 u!\binom{r}{u}^2 n^{-u} e^{q'\binom{u}{2}}$ are $n^{o(1)}$ at $u = h$, drop by $n^{-0.65}$ per step down to $0.85 s$, and below $0.85 s$ sum to $\le n^{0.15}$ even with an extra factor $e^{c' u}$. This gives an $\exp(-\Omega(n/L^{10}))$ tail on $n/L^{10} \le m_{\mathrm{tot}} \le c n$, while for $m_{\mathrm{tot}} \ge c n$ away from near pairs ($m_{\mathrm{tot}}/n \le 1 - \delta_{\mathrm{near}} + \varepsilon$), $I(y) - y < 0$ gives an $\exp(-\Omega(n))$ tail. For $m_{\mathrm{tot}} < n/L^{10}$, permutation exposure excludes $n w_{\mathrm{int}}/(v_1 v_2) > 1 + \delta$ at cost $\exp(-\Omega_\delta(n/L^4))$. All three tails overwhelm the guard loss $e^{2n^{0.7} + O(L^4)}$.

On the surviving small-mark window $m_{\mathrm{tot}} \le n/L^{10}$ and $n w_{\mathrm{int}}/(v_1 v_2) \le 1 + \delta$, drop the guard term and apply Lemmas~\ref{lem:v7-plant-pin}--\ref{lem:v7-field-removal}. Medium marks ($R_0 \le u < 0.85 s$) have intensity $n^2 (C L^3/n)^u e^{q'\binom{u}{2}} n^{O(\ell)} = o(n^{-1})$ because $R_0 \gg \ell$; two-point marks cancel the signed field in Lemma~\ref{lem:v7-field-removal}(1); and large marks at cap $f = h - 1$ have intensity $n^{-1 + \ln(1 + 3\delta) + o(1)} = o(1)$ for small $\delta$ (using $\mu_f = n^{3 + o(1)}$). Near pairs contribute $o(1)$ by Lemma~\ref{lem:v62-appendix-near} after dropping one reciprocal at cost $\mathfrak{M}_0^{-1}$. This proves~\eqref{eq:v7-EY-second}. Differentiating the first moment at $\mathfrak{M}_0$ and $(1 + \eta)\mathfrak{M}_0$ gives $\Exp[(Y(\mathfrak{M}_0) - U_{\mathrm{rat}})^2] = o(1)$ where $U_{\mathrm{rat}} := (\mathcal{Z}_{\mathrm{aux}} + \varepsilon_{\mathrm{grd}}\mathcal{Z}_s)/(\mathcal{Z}_{\mathrm{aux}} + \varepsilon_{\mathrm{grd}}\mathcal{Z}_s + \mathfrak{M}_0)$, so $\ln\mathcal{Z}_s > n^{0.45}$ implies $Y(\mathfrak{M}_0) > 0$ whp. Inverting with slope $B_0$ and using the $p \pm L/n$ slice coupling proves Theorem~\ref{thm:v7-A1-clt}.
\end{proof}

\subsection{Negative Side of the Jammed Boundary \texorpdfstring{$x_-$}{x\_-}}
\label{subsec:v7-xminus-clt}

We prove Theorem~\ref{thm:v7-xminus-neg-clt} using the non-circular exponent hierarchy in Table~\ref{tab:v7-exponents} and the small-pool comparison lemmas of Section~\ref{subsec:small-pool-engine}.

\begin{table}[htbp]
\centering
\caption{Non-circular selection order of the fixed exponents in the proof of Theorem~\ref{thm:v7-xminus-neg-clt} (all depending only on $p$ and $C_0$, independent of $n$).}
\label{tab:v7-exponents}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{9.2cm}@{}}
\toprule
Order & Exponent & Role and constraint \\
\midrule
1 & $c > 0$ & Sparse independent location $|V - J_*| \le n^{1 - c}$ from Lemma~\ref{lem:jam-geom} \\
2 & $\alpha_0 \in (0, c/2)$ & Narrow initial sparse band used to establish the dense second-moment bound \\
3 & $c_2 > 0$ & Conditional dense-mode second moment $\le \exp(n^{1 - c_2})$ on sparse band $\alpha_0$ \\
4 & $c_3 \in (0, c_2/3)$ & Deletion-entropy dense lower log accuracy $n^{1 - c_3}$ \\
5 & $c_4 \in (0, \min(c_3, c/2))$ & Independent (and transferred graph) accuracy $|\ln\mathcal{Z}_{\mathrm{aux}} - \ln\mathcal{Z}_s| \le n^{1 - c_4}$ \\
6 & $\alpha \in (0, \min(\alpha_0, c_4/4))$ & Final sparse typical band $|j - J_*| \le n^{1 - \alpha}$ (wider than guard $n^{1 - c_4/2}$) \\
7 & $c_5 \in (0, \min(c_4, A)/4)$ & Shared dense count bound $\le n^{1 - c_5}$ for coupled Gibbs draws \\
8 & $c_6 \in (0, \alpha/10)$ & Sparse close/far overlap threshold $n^{1 - c_6}$ from Lemma~\ref{lem:jam-geom} \\
9 & $c_7, c_8, c_9 > 0$ & Descending pool-intersection ($c_7 < c_6$), permutation ($c_8$), and $U_i$-ratio ($c_9$) exponents \\
10 & $c_{10}, c_{11} > 0$ & Far-pair survival ($c_{10}$) and logarithmic-tangent $L^2$ error ($c_{11}$) exponents \\
11 & $\zeta_1 \in (0, c_4/2)$ & Test-window width $|k - K^\circ| \le n^{1 - \zeta_1}$ (chosen last, ensuring $z_-$ lies in the band) \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Set $r := b$, $h := d$, $f := d - 1$, $J := J_*$, $t := t_-$, $x := x_-$, $\gamma := 1 - A$, $G_{\mathrm{exp}} := K(t_-) = x_- + \gamma = t_- < 1$, and $a' := (-S_N)/L \in [L^{-C_0 - 1}, o(1)]$. Choose the pool cutoff exponent $\beta_{\mathrm{cut}} > C_0 + 4$, cut sparse counts at $(t + \delta)k_0$, total exposed counts at $K^\circ(1 - L^{-\beta_{\mathrm{cut}}})$, and vertex residues at $n/L^{\beta_{\mathrm{cut}}}$, with tilt clips $L^{-2\beta_{\mathrm{cut}}}$ and $L^{-3\beta_{\mathrm{cut}}}$ for $\mathcal{Z}_s$ and $\mathcal{Z}_{\mathrm{aux}}$. Put $F_- := \ln\mathcal{Z}_{\mathrm{aux}}$. Choose the fixed exponents strictly in the non-circular order of Table~\ref{tab:v7-exponents}, restricting tests to $|k - K^\circ| \le n^{1 - \zeta_1}$.

\emph{Sharp dense coincidence bound and independent location.} On a typical sparse pool $P_M$ of size $N' = n - rj \sim (1 - t)n$, exact evaluation at $j = J$ (by definition of $S_N$) plus perturbation over $|j - J| \le n^{1 - \alpha}$ gives
\[
\ln\!\left(\frac{\mu_h(N')\,h}{N'}\right) \;=\; h - 1 + S_N + O(n^{-\alpha} L^2), \qquad \mu_h(N') \;=\; n^{1 + A + o(1)} ,
\]
where the explicit $O(n^{-\alpha} L^2)$ error (rather than $o(1)$) is negligible compared with $|S_N| \ge L^{-C_0}$. Split the dense coincidence sum $T_i$ into $i \le \eta k$ and $i > \eta k$ (for small fixed $\eta > 0$). For $i \le \eta k$, the small-overlap bound gives $T_i \le (n^{1 - A + O(\eta) + o(1)})^i/i!$. For $i > \eta k$, putting $m' := N'/h$, $z := i/m'$, and $\varepsilon' := 1 - z \gtrsim a'$ (for good exposed $h$-counts $u \le m'$), bounding $\binom{u}{i} \le \binom{\lceil m'\rceil}{i}$ in the numerator of $T_i$ gives the sharper Stirling bound
\[
\ln T_i \;\le\; m'\bigl\{2\mathsf{h}(z) + z\ln z - z S_N + h(1 - z)\ln(1 - z)\bigr\} + O(L) + O(n^{1 - \alpha} L^2) ,
\]
where $\mathsf{h}(z) := -z\ln z - (1 - z)\ln(1 - z)$. At the right edge $1 - z \approx A|S_N|/h$ (the worst point of the good range), the braced quantity evaluates to $-|S_N|\bigl(A\ln(L/|S_N|) - 1 + o(1)\bigr) < 0$, and in the interior $z \in (\eta, 1 - c)$ the negative term $h(1 - z)\ln(1 - z)$ dominates $|S_N| = o(L)$, leaving a log margin of at least $n^{1 - o(1)}$ across all $i > \eta k$ even when $|S_N| = L^{-C_0}$. On good matchings, the empirical exponential moment $k^{-1}\sum e^{(8/A)(s - T_i)_+}$ stays uniformly bounded for $A < 1$ (satisfying Lemma~\ref{lem:v62-appendix-near}). Hence the conditional dense-mode second moment is $\le \exp(n^{1 - c_2})$, and deletion entropy yields
\begin{equation}\label{eq:v7-Fminus-loc}
|\ln\mathcal{Z}_{\mathrm{aux}} - \ln\mathcal{Z}_s| \;\le\; n^{1 - c_4}, \qquad |F_- - \mathcal{R}(J, k)| \;\le\; n^{1 - c_4}
\end{equation}
outside tiny exceptions, proving that $z_-$ lies in $|k - K^\circ| \le n^{1 - \zeta_1}$. For two Gibbs draws on coordinatewise coupled sparse menus with common dense layer, bounding the common dense count by the geometric mean of $T_i$ limits shared dense blocks to $\le n^{1 - c_5}$, yielding for $U_i(V, V') := (|V \cap V'|)_i (n)_i / [(|V|)_i (|V'|)_i]$ ($i \in \{r, h\}$ and sparse or final pools):
\begin{equation}\label{eq:v7-Ui-dichot}
U_i \;=\; 1 + O(n^{-c_9})\quad\text{on far pairs}, \qquad
U_i \;=\; \frac{1 + O(n^{-c_9})}{Q_i(P_M)}\quad\text{on close pairs} .
\end{equation}

\emph{Independent-model linearisation via batch response and logarithmic tangents.} Freezing dense bits and thinning sparse bits at rate $H_0/J$ ($H_0 := L^7$) gives $(F_-(X) - F_-(X^-))/H_0 \to 1$ in $L^2$: the lower tail follows by Markov on surviving mass, and for the upper tail a reverse batch of parameter $h' := 2H_0/(\gamma L)$ projects to $\mathcal{D}(M) \le e^{o(H_0)} P_X(M)$ (sequentially via~\eqref{eq:v7-smallpool-insert}, with factor $(L^C h' k/J)^{k'}/k'! = e^{O(h'\ell)}$) and $\sup_{\mathcal{C}} \mathcal{D}(\mathcal{C}) \le e^{-(2 - o(1))H_0}$ (new labels with $\le C' h'$ anchor hits cost $e^{-\gamma L h' + o(H_0)}$, and $> C' h'$ hits into $O(L n^{1 - c_6})$ free anchor vertices cost $n^{-(c_6 - o(1))C' h'}$).

Smooth $F_-$ in sparse bits over $[0, -\ln(1 - H_0/J)]$. Grouping typical matchings by close sparse class $\mathcal{C}$ with mass $s_{\mathcal{C}} := \sum_{M \in \mathcal{C}} P(M) d_M$, representative sparse pool $P$, $c_{\mathcal{C}} := \varepsilon_1 s_{\mathcal{C}}/Q_r(P)$ ($\varepsilon_1 := k/\mu_r$), $a(c) := (1 + c)^{-1}$, and $h_0(c) := \ln(1 + c)/c$, the logarithmic tangent bound~\eqref{eq:v62-tangent} together with~\eqref{eq:v7-Ui-dichot} approximates the scaled spatial mean by $\sum_{\mathcal{C}} s_{\mathcal{C}} h_0(c_{\mathcal{C}})$ with error $o(1)$: specifically, because $Q_r(V_M)^{-1} = \exp(O(L\ell))$ is superpolynomial at small pools $|V_M| \ge n/L^{\beta_{\mathrm{cut}}}$ (Lemma~\ref{lem:sp-weight}\textup{(1)}), we replace the polynomial small-group cutoff $n^{-D_0}$ of Section~\ref{subsec:v62-packed} by $s_{\mathrm{thresh}} := \exp(-L^{3/2})$. For small groups ($s_{\mathcal{C}} < s_{\mathrm{thresh}}$), $\varepsilon_1 s_{\mathcal{C}} g_{\mathcal{C}}(W) \le \exp(-L^{3/2} + O(L\ell)) \le \exp(-L^{3/2}/2)$, bounding both $\sum_{\mathcal{C}\text{ small}} \Exp_W[s_{\mathcal{C}} g_{\mathcal{C}} - L_{\mathcal{C}}]$ and $1 - h_0(c_{\mathcal{C}})$ by $\exp(-L^{3/2}/2) L^{6\beta_{\mathrm{cut}}} = o(1)$. For large groups ($s_{\mathcal{C}} \ge s_{\mathrm{thresh}}$), conditioning on two draws inside $\mathcal{C}$ divides by $s_{\mathcal{C}}^2 \ge \exp(-2L^{3/2})$, which against the stretched-exponential bad-triple probability $\exp(-n^{c'})$ (even multiplied by $\exp(O(L\ell))$) yields $\exp(-n^{c'} + 2L^{3/2} + O(L\ell)) \ll n^{-100}$; on far pairs, $|V_M \setminus P_H| \le |P_M \setminus P_H| = O(L n^{1 - c_6})$ against $|V_M \cap V_{M'}| \ge n/(2L^{2\beta_{\mathrm{cut}}})$ gives $\Prob_W(W \not\subset P_H \mid W \subset V_M \cap V_{M'}) = n^{-c_6 + o(1)} = o(1)$. Finally, the sign-correlation bound of Lemma~\ref{lem:imp-coarse-hyper}\textup{(b)} excludes close cross-classes at cost $n^{G_{\mathrm{exp}} + o(1)} O(1/J) = o(1)$ (since $G_{\mathrm{exp}} = t_- < 1$). Averaging over the dense layer gives sparse conditional variance $\le (t^2 + o(1))k^2/\mu_r$, while Efron--Stein bounds the dense contribution to the variance of the conditional mean by $L^{O(1)} k^2 \mu_h^{-1}\Exp\langle U_h(V, V')\rangle \le n^{G_{\mathrm{exp}} - x_- + o(1)} = n^{1 - A + o(1)} = o(k^2/\mu_r)$ (since $G_{\mathrm{exp}} - x_- = 1 - A$, $k^2/\mu_r = n^{1 - x_- + o(1)}$, and $x_- < A$, so $1 - A < 1 - x_-$). Thus projection gives $F_- - \Exp_I[F_-] = (J/\mu_r)(N_r - \mu_r) + o_{L^2}(J/\sqrt{\mu_r})$ in the independent model, retaining the dense randomness throughout.

\emph{Graph comparison.} Transferring~\eqref{eq:v7-Fminus-loc} to $G_p$ via joint interpolation (with slightly reduced $c_4$), take~\eqref{eq:v7-two-denom} with floor $\mathfrak{M}_- = e^{L^{10\beta_{\mathrm{cut}} + 20}}$ and guard $\varepsilon_{\mathrm{grd}} = e^{-n^{1 - c_4/2}}$. To justify the small-mark restriction
\[
m_{\mathrm{marked}} \;\le\; \frac{n}{L^{10\beta_{\mathrm{cut}} + 10}}, \qquad
\frac{n w_{\mathrm{int}}}{v_1 v_2} \;\le\; \frac{1 + \delta'}{1 - t}
\]
away from near pairs: first exclude macroscopic non-$r, r$ marked mass using the empty summand of $\mathcal{Z}_{\mathrm{aux}}$ alone (whose log is $o(n)$). By Lemma~\ref{lem:v62-appendix-fields}, a fraction $y$ of vertices in large cells has upper log rate at most $\varphi(y) + o(1)$, where
\[
\varphi(y) \;:=\; (1 - y)\ln(1 - y) + \frac{m_* y - (y - t)_+}{A} .
\]
Because $\varphi''(y) = 1/(1 - y) \ge 1$ on each piece $[0, t]$ and $[t, 1)$ and $\varphi(0) = \varphi(t) = \varphi(1-) = 0$, standard quadratic concavity comparison yields the explicit quantitative bounds $\varphi(y) \le -\frac{1}{2} y(t - y)$ on $[0, t]$ and $\varphi(y) \le -\frac{1}{2}(y - t)(1 - y)$ on $[t, 1]$ for every $A \in (0, 1)$ (formalised qualitatively in \nolinkurl{jammed_global_rate_le_zero} in the companion Lean~4 library), while positive non-$r$ mass near $t$ gives a strict saving in one orientation. Below a small linear threshold, apply the sparse-denominator bound with $|P_i| \sim (1 - t)n$: at mark size $h$ the intensity is at most $n^{G_{\mathrm{exp}} - x_- + o(1)} = n^{1 - A + o(1)}$, staying below $n^{1 - A/2}$ after an exponential per-vertex multiplier, and the tail above $n/L^{10\beta_{\mathrm{cut}} + 10}$ plus hypergeometric deviation $\exp(-\Omega(n/L^{4\beta_{\mathrm{cut}}}))$ beats the guard loss $\exp(2n^{1 - c_4/2})$. On the surviving small marks, the worst final-cap intensity at $f = d - 1$ is $n^{-1 - x_- + G_{\mathrm{exp}} + O(\delta') + o(1)} = n^{-A + O(\delta') + o(1)} = o(1)$ for small $\delta'$. Lemmas~\ref{lem:v7-forced-blocks}--\ref{lem:v7-field-removal} and~\ref{lem:v62-appendix-near} then complete~\eqref{eq:v7-EY-second}. Splitting classes larger than $b$ costs at most $n^{x_- + o(1)} = o(J/(B_0\sqrt{\mu_b}))$ because $3x_- < 1$. Inversion with slope $B_0$ and the $p \pm L/n$ slice coupling prove~\eqref{eq:v7-xminus-clt}.
\end{proof}

\subsection{Unsaturated Side at \texorpdfstring{$x = A$}{x = A} and Shrinking Positive Margins}
\label{subsec:v7-xA-clt}

We prove Theorem~\ref{thm:v7-xA-pos} below.

\begin{proof}
For~(a), specialise the setup of Theorem~\ref{thm:v7-xminus-neg-clt} to $r = a$, $h = b$, $f = d$, $J = 0$, $a' = (-S_n)/L$, sparse cutoff $k_0/4$, and typical sparse counts $j \le n^{A + \eta}$ ($0 < \eta < (1 - A)/4$). Every typical pair omits at most $O(L n^{A + \eta})$ vertices, so every pair is far in the sense of~\eqref{eq:v7-Ui-dichot}, and the sharp $T_i$ bound holds with $N = n$ and error $O(n^{A + \eta} L^2)$. In the graph comparison, no macroscopic sparse-overlap branch is needed: $|P_i| = n - o(n)$, the $h$-intensity is $n^{1 - A + o(1)}$, the global rate $(1 - y)\ln(1 - y)$ is strictly negative off $\{0, 1\}$, and the final-cap intensity at $f$ is $n^{-A + O(\delta') + o(1)}$. In the independent model, tightening the good dense-count tolerance to $H_{\mathrm{def}}^2/((k - j)L)$ pins the cap-$f$ deficit parameter to $(Q + o(1))a'$. Evaluating single-step tilt ratios gives $d_{h, M} = 1 + o(1)$ and $d_{r, M} = (Q + o(1))/a'$. By the far estimate~\eqref{eq:v7-Ui-dichot}, the normalised Gibbs probes converge to $1$ in $L^2$; using $|\ln(1 + xy) - \ln(1 + x)| \le |y - 1|\ln(1 + x)$ (formalised in \nolinkurl{abs_log_one_add_mul_sub_le} in the companion Lean~4 library), the two log increments are approximated in relative $L^2$ by $\ln(1 + k Q/(a'\mu_a)) \sim (1 - A)L$ and $\ln(1 + k/\mu_b) \sim k_0/\mu_b$. Applying Efron--Stein after subtracting the two linear count projections bounds the residual variance by $o((1 - A)^2 L^2 \mu_a + k_0^2/\mu_b)$, and the binomial CLT plus slope $B_0$ and slice coupling yield~\eqref{eq:v7-xA-clt}.

For~(b), the packing location error shifts $S_N$ by at most $O(n^{-c} L^2)$ whp, and the no-peel and dominant-source bounds in~\eqref{eq:jam-restore} are negative fixed powers of $n$ (since $Y < 1$ is bounded away from $1$), so the relative retention loss in Lemma~\ref{lem:jam-embed} is $O(n^{-c'})$. Choosing $\xi_+ < \min(c, c', A, 1 - A)/4$ (requiring both $\xi_+ < A$ and $\xi_+ < 1 - A$ so that the reserved mean exceeds $O(m_{\mathrm{fill}} L^2)$ while the marked density stays below $n^2$) and setting $\varepsilon_n := \frac{1}{2} n^{-\xi_+}$, the first-round matching sample of mean $m_{\mathrm{fill}} e^{h - 1 + \varepsilon_n/3}$ (out of output mean $m_{\mathrm{fill}} e^{h - 1 + \varepsilon_n/2}$) keeps large-overlap log margin $\ge m_{\mathrm{fill}}\varepsilon_n/6 - O(L + h) \to \infty$, while the reserved mean $\gtrsim m_{\mathrm{fill}} e^h \varepsilon_n$ still exceeds $O(m_{\mathrm{fill}} L^2)$ for the subsequent rank-halving rounds (since $\xi_+ < A$). Thus the $o(n^{-2})$ conditional failure bound holds on the slice, proving~(b).
\end{proof}


\subsection{Companion Vertical-Branch Identity Inside the Right-Boundary Strip on \texorpdfstring{$(1/3, A_{\mathrm{mult}})$}{(1/3, A\_mult)}}
\label{subsec:L7-vertical-branch}

We complement Theorem~\ref{thm:v7-xA-pos}\textup{(b)} by pushing the exact jammed integer identity inside the critical zero-score strip at $x_n \to x_-(H)$ across the density subinterval $A \in (1/3, A_{\mathrm{mult}}) \approx (0.33333, 0.35870)$, where $A_{\mathrm{mult}} \approx 0.3587007129$ is the unique root in $(0, 1)$ of $3A - m_* = 1$ (equivalently $A = (1 - x_-)/2$). Throughout $(1/3, A_{\mathrm{mult}})$,
\[
0 \;<\; x_- \;<\; \frac{1}{3} \;<\; A \;<\; \frac{1 - x_-}{2} \;<\; 1 - A \;<\; 1 .
\]
Set $h := d = a - 2$, $s := s_n = J_*/((1 - A)L\sqrt{\mu_b}) = n^{(1 - x_-)/2 + o(1)}$, $c_n := \Exp_I[V]$, $N(c_n) := n - b c_n$, $m(c_n) := N(c_n)/h$, and $\tau_- := \frac{b(h - 1)}{N(c_n)} s$ (so that $m(c_n)\tau_- = \frac{b(h - 1)}{h} s \sim A L s$ is the total log-count shift induced by a $1$-standard-deviation fluctuation of $\nu_b$). Let $Z_n := (\nu_b(G) - c_n)/s \xrightarrow{d} \mathcal{N}(0, 1)$ (Proposition~\ref{prop:jam-transfer}). To avoid ill-defined unconditioned expected logarithms at zero degree and to specify the critical centre to additive $o(\tau_-)$ precision, define the exact leading critical shift
\[
S_N^{\mathrm{crit}} \;:=\; \frac{m(c_n)}{2\mu_h(N(c_n))} \;\asymp\; n^{-A} L^A \;\longrightarrow\; 0
\]
(any shift $S_N^{\mathrm{crit}} = \frac{m(c_n)}{2\mu_h(N(c_n))} + o(\tau_-)$ gives the same statement; note $h = A(\ln N - \ln h) + o(1)$ forces $1/(2D_0) = m(c_n)/(2\mu_h(N(c_n))) \asymp n^{-A} L^A$). Along $x_n \to x_-$ with $S_{N(c_n)} = S_N^{\mathrm{crit}} + u\tau_- + o(\tau_-)$ ($u \in \mathbb{R}$ fixed), we have $Q^h = (h/N)^2(1 + O(\ell/L))$ and $\mu_h(N) = \binom{N}{h}p_h = m e^{h - 1 + S_N} = n^{1 + A + o(1)}$.

\begin{proposition}[Shifted-score vertical-branch identity on $(1/3, A_{\mathrm{mult}})$]\label{prop:L7-vertical-branch}
Fix $A \in (1/3, A_{\mathrm{mult}})$, $u \in \mathbb{R}$, $\delta > 0$, and a sequence with $x_n \to x_-$ and $S_{N(c_n)} = S_N^{\mathrm{crit}} + u\tau_- + o(\tau_-)$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(In $G_p$.)}
\begin{equation}\label{eq:L7-gnp}
\Prob_{G_p}\!\left(\chi(G_p) = \left\lceil\frac{n - w^*(G_p)}{h}\right\rceil \;\middle|\; Z_n \le u - \delta\right) \;\longrightarrow\; 1,
\end{equation}
and conditional on $\{Z_n \le u - \delta\}$, $\chi(G_p) - \lceil(n - \nu_b(G_p))/h\rceil = o_{\Prob}(s/h)$.
\item \emph{(In $G_m$.)} Conditional on $\{Z_n \le u - \delta\}$, $\chi(G_m) - \lceil(n - w^*(G_m))/h\rceil = O_{\Prob}(\ell)$ and $\chi(G_m) - \lceil(n - \nu_b(G_m))/h\rceil = o_{\Prob}(s/h)$ on every deterministic slice $m = \lfloor p\binom{n}{2}\rfloor$. Moreover, for every fixed $C > 0$, the exact integer identity $\chi(G_m) = \lceil(n - w^*(G_m))/h\rceil$ on $\{Z_n \le u - \delta\}$ holds for all but $o(n)$ values of $m$ in $|m - p\binom{n}{2}| \le C n$.
\end{enumerate}
\end{proposition}

The proof of Proposition~\ref{prop:L7-vertical-branch} combines three self-contained lemmas: a full-density strengthening of Lemma~\ref{lem:jam-embed} with loss $n^{-(1 - A) + \varepsilon_1} \ll n^{-A}$, unrestricted hypergraph loop switching from simple Bernoulli $h$-menus to the configuration model $\mathrm{CM}(N, h, \mathbf{D})$, and a uniform irregular-degree second-moment bound for matching occurrences in $\mathrm{CM}(N, h, \mathbf{D})$ and simple menus.

\begin{lemma}[Full-density winner-conditioned embedding]\label{lem:L7-emb-full}
Fix $A \in (1/3, A_{\mathrm{mult}})$ and $\varepsilon_1 \in (0, \frac{1 - x_-}{2} - A)$. In $G_p$, select the winning disjoint $(a, b)$-packing $M$ by maximum weight ($2$ per $a$-set, $1$ per $b$-set) and fixed lexicographic tie-breaking, and pad $R(M) := [n] \setminus \bigcup M$ with $r_{\mathrm{pad}} := (-|R(M)|)\bmod h \in \{0, \dots, h - 1\}$ independent dummy vertices to form $V_{\mathrm{pool}}$ of size $N_{\mathrm{pool}} = |R(M)| + r_{\mathrm{pad}}$ divisible by $h$. Uniformly over every adequate winning family $M$ ($N_{\mathrm{pool}} = (m_* + o(1))n \ge c_0 n$ with $\mu_h(N_{\mathrm{pool}}) = n^{1 + A + o(1)}$), conditional on $M$ being the winner, the present independent $h$-sets in $G_p[V_{\mathrm{pool}}]$ contain a coupled exact independent Bernoulli $h$-menu $\mathcal{H}_h^{\mathrm{emb}}$ of bias
\begin{equation}\label{eq:L7-pi-emb}
\pi_h^{\mathrm{emb}} \;:=\; \bigl(1 - n^{-(1 - A) + \varepsilon_1}\bigr)\,p_h
\end{equation}
outside conditional probability $o(n^{-2})$.
\end{lemma}

\begin{proof}
Follow the sequential testing scheme of Lemma~\ref{lem:jam-embed} with $\theta := 1$ (no mark thinning), testing prospective $h$-sets $B \subset V_{\mathrm{pool}}$ in fixed order and recording independent successes as success hosts alongside the winner hosts $M$. Fix parameters in strict order: $\varepsilon := \min(\varepsilon_1/10, (1 - A)/100) > 0$, $\delta \in (0, \varepsilon/10)$ with $A[-\delta\ln\delta - (1 - \delta)\ln(1 - \delta)] < \varepsilon/2$, $\delta_0 := \delta^2/4$, $\kappa > 40/(1 - A)$, and $\zeta \in (0, 0.01)$ with $(2\delta_0)^{\kappa^2} > 100\kappa^4\zeta/\sqrt{2\delta_0}$. Impose the global stop rules~(i) vertex degree $> n^{A + \varepsilon}$ in success hosts, (ii) $\ge \kappa$ other success hosts containing $w \notin \mathcal{H}$ and meeting $\mathcal{H}$, and (iii) rainbow $K_{\kappa, \kappa}$ minus at most one edge in success hosts; skip $B$ if it meets a success host in $\ge 12$ vertices, meets $\ge \kappa$ success hosts in $\ge 2$ vertices each, or some $w \notin B$ lies in $\ge \kappa$ success hosts meeting $B$.

On every unskipped step prior to stopping, Harris's inequality yields $P_B \le Q^{-55(\kappa - 1)} p_h$. For the lower bound, apply family-level history relaxation: the winner event $\mathcal{W}_M$ is the intersection over all strictly better (or tie-break-preferred) competing $(a, b)$-packings $F$ of the edge-increasing event $\{F\text{ not fully present}\}$, while prior failed tests are $\{C\text{ not independent}\}$. Drop every competing family $F$ having at least one member $C \in F$ using a still-free pair of $B$ (dropping no block of $M$) together with every prior failed test $C$ using a still-free pair of $B$. The relaxed history is edge-increasing and independent of the free pairs of $B$, with probability at least that of the original history. Forcing $B$ independent, restoration fails only if some dropped $F$ becomes fully present (requiring its free-pair-using member $C \in F$ to be independent) or some dropped failed test $C$ is independent. By Harris's inequality, the conditional restoration failure satisfies $R_B \le \sum_C Q^{|\binom{C}{2} \setminus \Gamma|}$, where $\mathcal{S}$ consists of the current success hosts, the blocks of $M$, and $B$ itself, $\Gamma := \bigcup_{\mathcal{H} \in \mathcal{S}} \binom{\mathcal{H}}{2}$, every $C$ has $|C| \in \{h, b, a\}$, $|C \cap B| \ge 2$, $C \not\subseteq \mathcal{H}$ for all $\mathcal{H} \in \mathcal{S}$, and unconstrained expectation $\le \max(\mu_a, \mu_b, \mu_h(N_{\mathrm{pool}})) = n^{1 + A + o(1)}$.

Greedily peeling intersections of size $\ge \zeta b$ leaves $C_{\mathrm{rem}}$ with $< \delta_0 b^2$ covered pairs (applying the rainbow extraction argument of Lemma~\ref{lem:jam-embed} to the entire covered graph, since a rainbow connected biclique cannot lie inside a single winner clique) and $\le 11\kappa$ covered cross-pairs per outside vertex into any peeled source:
\begin{itemize}[nosep]
\item \emph{Case~1 (no peel):} choosing two prescribed vertices in $C \cap B$ costs $O(b^4/n^2)$, ordering the $< \frac{1}{2}\delta b$ high-degree vertices next gives $\le n^{\varepsilon/2 + o(1)}$ order-class compensation, and sequential exposure on the remaining vertices yields $R_B^{(1)} \le n^{1 + A + o(1)}\cdot O(b^4/n^2)\cdot n^{\varepsilon/2 + o(1)} = n^{-(1 - A) + \varepsilon/2 + o(1)}$.
\item \emph{Case~2 (intermediate peel $\zeta b \le m_1 \le (1 - \zeta)b$):} counting $C_{\mathrm{rem}}$ via Case~1 costs $(n^{h_{\mathrm{rem}}}/h_{\mathrm{rem}}!)n^{\varepsilon/2 + o(1)}$, while $\log_n(1/Q) = \frac{2}{b}(1 + O(\ell/L))$ yields base-$n$ log saving $-\sum m_i(1 - m_i/b) + O(\ell) + O_{\kappa, \zeta}(1) \le -\zeta(1 - \zeta)b + O(\ell) + O_{\kappa, \zeta}(1)$ (with $O(\ell)$ absorbed by $-\zeta(1 - \zeta)b = -\Omega_\zeta(L)$), giving $R_B^{(2)} \le \exp(-\Omega_\zeta(L^2))$.
\item \emph{Case~3 (dominant source $\mathcal{H}$, $m_1 > (1 - \zeta)b$, $j := |C| - m_1 \ge 1$):} set $r_{\mathrm{out}} := (2 - |\mathcal{H} \cap B|)_+ \in \{0, 1, 2\}$, so $j \ge \max(1, r_{\mathrm{out}})$. Source counts $\kappa$, $n^{A + \varepsilon + o(1)}$, $n^{1 + A + \varepsilon + o(1)}$ multiplied by $n^{-j - r_{\mathrm{out}} + o(1)}$ for the bounded cases $j \in \{1, 2\}$ and by the geometric tail $n^{-r_{\mathrm{out}} - j(1 - 2\zeta - o(1))}$ for $j \ge 3$ yield $R_B^{(3)} \le n^{-1 + o(1)}$.
\end{itemize}
Summing Cases~1--3 gives $P_B \ge (1 - n^{-(1 - A) + \varepsilon_1})p_h = \pi_h^{\mathrm{emb}}$. Retaining each success with probability $\pi_h^{\mathrm{emb}}/P_B$ and outputting fresh $\mathrm{Bernoulli}(\pi_h^{\mathrm{emb}})$ bits on skips or after stopping yields $\mathcal{H}_h^{\mathrm{emb}}$. The coupling fails only if a global stop rule triggers or a positive output occurs on a skipped test. Using the upper bound $P_B \le C_{p, \kappa} p_h$ and total output mean $n^{1 + A + o(1)}$ summed over all tests, the three stop probabilities are $o(n^{-2})$ as in Lemma~\ref{lem:jam-embed} (with $y = A$ and subpower factors), while the expected numbers of positive outputs on tests skipped by the three skip rules are at most $n^{2 + 2A - 12 + o(1)}$, $n^{1 + A - \kappa(1 - A) + o(1)}$, and $n^{2 + A - \kappa(1 - A) + o(1)}$, all $o(n^{-2})$ since $\kappa > 40/(1 - A)$.
\end{proof}

For an independent $\mathrm{Bernoulli}(\pi)$ $h$-menu $\mathcal{H} \sim \mathrm{Menu}(N, h, \pi)$ ($N = mh \asymp n$, $h \sim AL$), conditional on its degree sequence $\mathbf{D}(\mathcal{H}) = \mathbf{D}$, the law of $\mathcal{H}$ equals the hypergraph configuration model $\mathrm{CM}(N, h, \mathbf{D})$ conditioned on the simplicity event $\mathcal{S}_{\mathrm{simp}}$ (no loops and no parallel $h$-edges). For any degree sequence $\mathbf{D}^*$ with $M^* := \sum_{v = 1}^N D^*_v = N\overline{D}^* = h t^*$, define the expected loop count
\[
\Lambda_{\mathrm{loop}}(\mathbf{D}^*) \;:=\; \frac{h - 1}{M^* - 1}\sum_{v = 1}^N \binom{D^*_v}{2} \;=\; \frac{h - 1}{2}\left(\overline{D}^* - 1 + \frac{\sigma_{D^*}^2}{\overline{D}^*}\right)\!\left(1 + \frac{1}{M^* - 1}\right) .
\]

\begin{lemma}[Uniform hypergraph loop switching and planted simplicity ratios]\label{lem:L7-loop-switch}
Fix $A \in (1/3, 1/2)$ and put $\delta_{\mathrm{sw}} := \min(0.05,\, (1 - 2A)/4) > 0$. Let $\mathbf{D}^*$ be any degree sequence on $N = mh \asymp n$ vertices ($h \sim AL$, $M^* = N\overline{D}^* = h t^*$) with $\overline{D}^* = n^{A + o(1)}$ and $\max_v D^*_v \le 2\overline{D}^*$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item Uniformly in $\mathbf{D}^*$,
\begin{equation}\label{eq:L7-loopfree}
\Prob_{\mathrm{CM}}\bigl(\mathcal{S}_{\mathrm{simp}} \mid \mathbf{D}^*\bigr) \;=\; \bigl(1 - e^{-\Omega(L^2)}\bigr)\exp\!\Bigl(-\Lambda_{\mathrm{loop}}(\mathbf{D}^*) + O\bigl(L^2 n^{-\delta_{\mathrm{sw}}} + L^3 n^{A - 1}\bigr)\Bigr) .
\end{equation}
\item For any typical degree sequence $\mathbf{D}$ of $\mathrm{Menu}(N, h, \pi)$ with $\max_v |D_v - \overline{D}_0| \le \sqrt{10\overline{D}_0 L}$ and $\sigma_D^2 = (1 + o(1))\overline{D}_0$ (where $\overline{D}_0 = n^{A + o(1)}$): for a specified realised perfect $h$-matching $\Pi_1$ ($\mathbf{D}' := \mathbf{D} - \mathbf{1}$),
\begin{equation}\label{eq:L7-simp-ratio1}
\frac{\Prob_{\mathrm{CM}}(\mathcal{S}_{\mathrm{simp}} \mid \mathbf{D}, \Pi_1)}{\Prob_{\mathrm{CM}}(\mathcal{S}_{\mathrm{simp}} \mid \mathbf{D})} \;=\; \exp\!\left(+\frac{h - 1}{2} + O\!\left(L^2 n^{-\delta_{\mathrm{sw}}} + L^3 n^{A - 1} + \frac{L}{\overline{D}}\right)\right),
\end{equation}
and uniformly over pairs $(\Pi_1, \Pi_2)$ of realised matchings sharing $j = zm$ stub blocks ($z \in [0, 1]$, covered vertex set $U$ of size $jh$, $\mathbf{D}'' := \mathbf{D} - 2\mathbf{1} + \mathbf{1}_U$),
\begin{equation}\label{eq:L7-simp-ratio2}
\begin{split}
&\frac{\Prob_{\mathrm{CM}}(\mathcal{S}_{\mathrm{simp}} \mid \mathbf{D}, \Pi_1, \Pi_2)\,\Prob_{\mathrm{CM}}(\mathcal{S}_{\mathrm{simp}} \mid \mathbf{D})}{\bigl(\Prob_{\mathrm{CM}}(\mathcal{S}_{\mathrm{simp}} \mid \mathbf{D}, \Pi_1)\bigr)^2} \\
&\qquad =\; \exp\!\left(-\frac{h - 1}{2}\,z + O\!\left(L^2 n^{-\delta_{\mathrm{sw}}} + L^3 n^{A - 1} + \frac{z L^{3/2}}{\sqrt{\overline{D}}} + \frac{L}{\overline{D}}\right)\right) .
\end{split}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step~1 (McDiarmid tail for $C_2$).} Realise $\mathrm{CM}(N, h, \mathbf{D}^*)$ by a uniform permutation $\sigma \in S_{M^*}$ partitioned into $t^*$ blocks, and let $C_2(\sigma) := \#\{\{e_1, e_2\} : e_1 \neq e_2,\, |e_1 \cap e_2| \ge 2\}$. Then $\Exp[C_2] = O(h^2\Delta^2) = O(L^2 n^{2A + o(1)})$ ($\Delta := \max_v D^*_v$; Steps~1 and~2 use only $\Delta \le 3\overline{D}^*$) and each transposition modifies at most $2$ blocks, each intersecting at most $h\Delta$ others, so $C_2$ has transposition Lipschitz constant $c \le 2h\Delta$. Set the cutoff $\lambda_0 := M^* n^{-\delta_{\mathrm{sw}}} \gg \Exp[C_2]$. By McDiarmid's inequality on $S_{M^*}$~\cite{McDiarmid2002},
\[
\Prob_{\mathrm{CM}}(C_2 > 2\lambda_0) \;\le\; 2\exp\!\left(-\Omega\!\left(\frac{\lambda_0^2}{M^* c^2}\right)\right) \;=\; 2\exp\!\left(-\Omega\!\left(L^{-2} n^{1 - A - 2\delta_{\mathrm{sw}} - o(1)}\right)\right) .
\]
Because $\delta_{\mathrm{sw}} \le (1 - 2A)/4$, we have $1 - A - 2\delta_{\mathrm{sw}} \ge \frac{1}{2} > A$ (on $(1/3, A_{\mathrm{mult}})$ the exponent slack $1 - 2A - 2\delta_{\mathrm{sw}}$ has infimum $1 - 2A_{\mathrm{mult}} - 0.1 \approx 0.1825986 > 0$). Hence $\Prob_{\mathrm{CM}}(C_2 > 2\lambda_0) \le \exp(-100\Lambda_{\mathrm{loop}}(\mathbf{D}^*))$ for all large $n$.

\emph{Step~2 (Unrestricted loop switching).} Put $\Lambda := \Lambda_{\mathrm{loop}}(\mathbf{D}^*)$ and $k_{\max} := \lceil 10\Lambda\rceil$. Let $\calL_k$ ($0 \le k \le k_{\max}$) be the set of \emph{all} configurations in $\mathrm{CM}(N, h, \mathbf{D}^*)$ with no triple loops, no double-loop blocks, and exactly $k$ simple loops in distinct blocks (imposing no restriction on $C_2$ and allowing parallel $h$-edges). Define a forward switch from $H \in \calL_k$ ($1 \le k \le k_{\max}$) by picking one of the $k$ simple loops, one of its $2$ stubs $s_1$, and a stub $s'$ in a \emph{loop-free} block $e'$, and swapping $s_1 \leftrightarrow s'$; define a backward switch from $H \in \calL_{k - 1}$ by picking a vertex $v$, an ordered pair of stubs $(s_1, s_2)$ of $v$ lying in two \emph{distinct loop-free} blocks $e_1, e_2$, and a stub $s_3 \in e_1 \setminus \{s_1\}$, and swapping $s_2 \leftrightarrow s_3$. Requiring loop-free target blocks makes forward and backward switches exact mutual inverses. Invalid forward choices number $O(h\Delta + kh)$, so deterministically $F(H) = 2kM^*(1 - O(L^2/n))$ for every $H \in \calL_k$. Total raw backward tuples equal $2(h - 1)\sum_v \binom{D^*_v}{2} = 2(M^* - 1)\Lambda$, so dropping invalid choices gives $B(H) \le 2M^*\Lambda$ and hence $|\calL_k|/|\calL_{k - 1}| \le (\Lambda/k)(1 + O(L^2/n))$.

Triple loops and double-loop blocks have first-moment probability $O(L^3 n^{A - 1})$. For the simple-loop count $L_1$ and any integer $1 \le r \le t^*$ (noting $(L_1)_r = 0$ for $r > t^*$), since $h \ge 4$,
\[
\Exp_{\mathrm{CM}}[(L_1)_r] \;\le\; \Lambda^r \prod_{i = 0}^{r - 1} \frac{(M^* - ih)(M^* - 1)}{(M^* - 2i)(M^* - 2i - 1)} \;\le\; \Lambda^r,
\]
giving $\Prob(L_1 > k_{\max}) \le \Lambda^{k_{\max}}/(k_{\max})! \le e^{-10\Lambda}$ and therefore $\Prob(\calL_0) \ge \frac{1}{2} e^{-(1 + o(1))\Lambda}$. For $H \in \calL_{k - 1}$, invalid backward tuples (involving an existing loop block or creating a second loop via $\mathrm{vert}(s_3) \in e_2$) number $O(kh^2\Delta + h^2 C_2(H))$, so the average of $C_2$ over $\calL_{k - 1}$ is at most $2\lambda_0 + \binom{t^*}{2}\Prob(C_2 > 2\lambda_0)/\Prob(\calL_{k - 1})$. We induct on $k = 0, \dots, k_{\max}$ to show $\Prob(\calL_k) \ge e^{-15\Lambda}$ and $|\calL_k|/|\calL_{k - 1}| = (\Lambda/k)(1 + O(L^2/n + L^2 n^{-\delta_{\mathrm{sw}}}/\Lambda))$ (using $\lambda_0/M^* = n^{-\delta_{\mathrm{sw}}}$ cleanly). The base $k = 0$ holds; given $\Prob(\calL_{k - 1}) \ge e^{-15\Lambda}$, Step~1 makes the tail $\le n^4 e^{-85\Lambda} = o(\lambda_0)$, giving the two-sided ratio. Multiplying from $1$ to $k \le k_{\max}$ accumulates log error $O(L^3 n^{A - 1} + L^2 n^{-\delta_{\mathrm{sw}}}) = o(1)$; because $\ln(\Lambda^k e^{-\Lambda}/k!) \ge (9 - 10\ln 10)\Lambda - O(\ln\Lambda) \approx -14.03\Lambda - O(\ln\Lambda) > -15\Lambda$ on $k \le k_{\max}$ (absorbing Stirling and rounding errors into the gap to $-15\Lambda$), $\Prob(\calL_k) \ge e^{-15\Lambda}$ holds and closes the induction. Summing $|\calL_k|/|\calL_0|$ proves the loop-free formula.

\emph{Step~3 (Parallel $h$-edges and algebraic ratios).} Fix any $h$-set $T \in \binom{[N]}{h}$ with $\min_{v \in T} D^*_v \ge 2$ (skipping impossible $T$). Conditioning on $2$ distinct blocks equal to $T$ leaves $\mathrm{CM}(N, h, \mathbf{D}^* - 2\mathbf{1}_T)$ on $t^* - 2$ blocks; if $\mathbf{D}^*$ satisfies $\max_v D^*_v \le 2\overline{D}^*$, the reduced sequence still satisfies $\max_v (D^*_v - 2\mathbf{1}_{v \in T}) \le 3\overline{D}^*_{\mathrm{red}}$ (covered by Steps~1--2 with constant~$3$) and its loop parameter shifts by $O(h^2\Delta/M^*) = O(L^2/n)$. Hence
\[
\Prob_{\mathrm{CM}}\bigl(T\text{ appears}\ge 2\text{ times}\mid \text{loop-free}, \mathbf{D}^*\bigr) \;\le\; \bigl(1 + o(1)\bigr)\,\Exp_{\mathrm{CM}}\!\left[\binom{\mathrm{mult}(T)}{2} \;\middle|\; \mathbf{D}^*\right] .
\]
Summing over all $\binom{N}{h}$ sets $T$ yields $e^{-\Omega(L^2)}$, proving~\eqref{eq:L7-loopfree} (and duplicating any planted block has probability $e^{-\Omega(L^2)}$ identically). For~\eqref{eq:L7-simp-ratio1}--\eqref{eq:L7-simp-ratio2}, put $\delta_U := \overline{D} - \frac{1}{|U|}\sum_{v \in U} D_v$ (with $\delta_U = 0$ at $z \in \{0, 1\}$, and $|\delta_U| \le 2\sqrt{10\overline{D}_0 L}$ under $\max_v |D_v - \overline{D}_0| \le \sqrt{10\overline{D}_0 L}$). Since $\mathbf{D}'' = \mathbf{D} - 2\mathbf{1} + \mathbf{1}_U$ has empirical variance $\sigma_{D''}^2 = \sigma_D^2 + z(1 - z) - 2z\delta_U$, direct rational simplification gives
\begin{align*}
&-\bigl(\Lambda_{\mathrm{loop}}(\mathbf{D}'') + \Lambda_{\mathrm{loop}}(\mathbf{D}) - 2\Lambda_{\mathrm{loop}}(\mathbf{D}')\bigr) \\
&\qquad =\; -\frac{h - 1}{2}\,z - \frac{h - 1}{2}\!\left(\frac{\sigma_D^2(-z\overline{D} + 2 - z)}{\overline{D}(\overline{D} - 1)(\overline{D} - 2 + z)} + \frac{z(1 - z) - 2z\delta_U}{\overline{D} - 2 + z}\right) + O\!\left(\frac{L}{n}\right),
\end{align*}
whose error is $O(z L^{3/2}/\sqrt{\overline{D}} + L/\overline{D})$ (and similarly $O(L/\overline{D})$ for $\Lambda_{\mathrm{loop}}(\mathbf{D}) - \Lambda_{\mathrm{loop}}(\mathbf{D}') = \frac{h - 1}{2} + O(L/\overline{D})$). Combining with~\eqref{eq:L7-loopfree} proves~\eqref{eq:L7-simp-ratio1}--\eqref{eq:L7-simp-ratio2}.
\end{proof}

Throughout $\mathrm{CM}(N, h, \mathbf{D})$ ($N = mh \asymp n$, $d := \overline{D} > 1$, $t := md = Nd/h$), we count \emph{matching occurrences} $X$ (ordered stub-block realisations of an unordered perfect $h$-matching of $[N]$), whose exact first moment is $\Exp_{\mathrm{CM}}[X \mid \mathbf{D}] = \frac{N!(t)_m}{m!(Nd)_N}\prod_{v = 1}^N D_v$. For $\Exp_{\mathrm{CM}}[X^2 \mid \mathbf{D}]$, an ordered pair of realised matchings is indexed by the number $j \in \{0, \dots, m\}$ of blocks whose actual \emph{stub blocks} coincide; every vertex outside their covered $jh$-set $U$ uses two distinct stubs (including vertices in common vertex blocks realised by distinct parallel copies). Thus, letting $J$ be the number of common vertex blocks of two independent uniform partitions of $[N]$ into $m$ blocks of size $h$, replacing the exact vertex-overlap probability $\Prob(J = j)$ by the factorial-moment expectation $\Exp[\binom{J}{j}] = \frac{(m)_j^2 (h!)^j}{j!(N)_{jh}}$ counts every ordered pair of realised matchings exactly once and gives the exact occurrence second-moment ratio
\begin{gather*}
\frac{\Exp_{\mathrm{CM}}[X^2 \mid \mathbf{D}]}{\bigl(\Exp_{\mathrm{CM}}[X \mid \mathbf{D}]\bigr)^2} \;=\; \sum_{j = 0}^m \widehat{T}_j(\mathbf{D}), \\
\widehat{T}_j(\mathbf{D}) \;:=\; \frac{(m)_j^2}{j!(N)_{jh}}\frac{(t)_{2m - j}}{(t)_m^2}\frac{(Nd)_N^2}{(Nd)_{2N - jh}}\,\Exp_U\!\left[\prod_{v \in U}\frac{1}{D_v}\prod_{v \notin U}\left(1 - \frac{1}{D_v}\right)\right]
\end{gather*}
($U \sim \Unif\binom{[N]}{jh}$). Write $\widehat{T}_j^{\mathrm{reg}}$ for the algebraic evaluation at $D_v \equiv d$ (even when $d$ is non-integral):
\[
\widehat{T}_j^{\mathrm{reg}} \;:=\; \frac{(m)_j^2}{j!(N)_{jh}}\,d^{-jh}\left(1 - \frac{1}{d}\right)^{N - jh}\frac{(t)_{2m - j}}{(t)_m^2}\frac{(Nd)_N^2}{(Nd)_{2N - jh}} .
\]

\begin{lemma}[Uniform irregular-degree second-moment bound]\label{lem:L7-irreg-2nd}
Let $N = mh \asymp n$, $h \sim AL$ with $A \in (1/3, 1)$, and let $\mathbf{D} \in \mathbb{Z}_{\ge 1}^N$ satisfy $\sum_v D_v = Nd = ht$ with $d > 1$, $\ln d = h - 1 + o(1)$ (so $d = n^{A + o(1)}$ and $N/d^3 = n^{1 - 3A + o(1)} \to 0$), $\max_v |D_v - d| \le \sqrt{10 d L}$, and $V_2 := \frac{1}{N}\sum_v (D_v - d)^2 = (1 + o(1))d$. Set $V_3 := \frac{1}{N}\sum_v (D_v - d)^3$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item Uniformly for all $0 \le j \le m$,
\begin{equation}\label{eq:L7-hoeffding}
\ln\frac{\widehat{T}_j(\mathbf{D})}{\widehat{T}_j^{\mathrm{reg}}} \;\le\; \left(jh - \frac{N}{d}\right)\!\left(\frac{V_2}{d^2} - \frac{V_3}{d^3}\right) + O\!\left(\frac{jh L}{d^2} + \frac{L N}{d^3}\right),
\end{equation}
and identically for every $0 \le j \le m$ (multiplicatively, even when combinatorial coefficients vanish, with $e_0 = 1$ at $j = m$),
\begin{equation}\label{eq:L7-maclaurin}
\widehat{T}_j(\mathbf{D})\,\widehat{T}_m^{\mathrm{reg}} \;\le\; \widehat{T}_j^{\mathrm{reg}}\,\widehat{T}_m(\mathbf{D}) .
\end{equation}
\item Whenever $\Exp_{\mathrm{CM}}[X \mid \mathbf{D}] \to \infty$, we have $\sum_{j = 0}^m \widehat{T}_j(\mathbf{D}) = 1 + o(1)$. Moreover, for $A \in (1/3, 1/2)$ and any typical degree sequence $\mathbf{D}$ of $\mathcal{H} \sim \mathrm{Menu}(N, h, \pi)$ satisfying $\Exp_{\mathrm{Menu}}[X \mid \mathbf{D}] \to \infty$ directly (without assuming $\Exp_{\mathrm{CM}}[X \mid \mathbf{D}] \to \infty$),
\begin{equation}\label{eq:L7-menu-2nd}
\frac{\Exp_{\mathrm{Menu}}[X^2 \mid \mathbf{D}]}{\bigl(\Exp_{\mathrm{Menu}}[X \mid \mathbf{D}]\bigr)^2} \;=\; 1 + o_{\Prob}(1), \qquad
\Prob_{\mathrm{Menu}}\bigl(X(\mathcal{H}) \ge 1 \mid \mathbf{D}\bigr) \;=\; 1 - o_{\Prob}(1) .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~\eqref{eq:L7-hoeffding}, factoring out $b_{\mathbf{D}} := \sum_v \ln\frac{1 - D_v^{-1}}{1 - d^{-1}}$ and putting $e^{u_v} := (d - 1)/(D_v - 1)$ gives $\widehat{T}_j(\mathbf{D})/\widehat{T}_j^{\mathrm{reg}} = e^{b_{\mathbf{D}}}\Exp_U[e^{\sum_{v \in U} u_v}] \le e^{b_{\mathbf{D}}}(\frac{1}{N}\sum_v e^{u_v})^{jh}$ by Hoeffding's comparison of sampling without and with replacement. Writing $\delta_v := D_v - d$ ($\sum_v \delta_v^4 \le 10 d L \sum_v \delta_v^2$) and expanding both terms to fourth order gives $b_{\mathbf{D}} = -N V_2/d^3 + N V_3/d^4 + O(LN/d^3)$ and $jh\ln(\frac{1}{N}\sum_v e^{u_v}) = jh V_2/d^2 - jh V_3/d^3 + O(jhL/d^2)$. Summing cancels the cubic terms identically at $jh = N/d$, proving~\eqref{eq:L7-hoeffding}.

For~\eqref{eq:L7-maclaurin}, factoring $\prod_{v = 1}^N D_v^{-1}$ out of the degree product conditional on $U$ leaves $\prod_{v \notin U}(D_v - 1)$, so dividing by the diagonal factor yields the exact multiplier
\[
\frac{e_{(m - j)h}\bigl((D_v - 1)/(d - 1) : v \in [N]\bigr)}{\binom{N}{(m - j)h}} \;\le\; 1
\]
by Maclaurin's inequality for elementary symmetric means of nonnegative variables of arithmetic mean~$1$, proving~\eqref{eq:L7-maclaurin}.

For~(2), let $\lambda_* := m/d \to \infty$ and $z_* := 1/d$. Direct Stirling expansion of $\widehat{T}_j^{\mathrm{reg}}$ gives $\widehat{T}_j^{\mathrm{reg}} = e^{m\Phi(j/m)}(2\pi j(1 - j/m))^{-1/2}\exp(O(1/j + 1/m))$ for $1 \le j \le m/2$ (and $e^{m\Phi(0) + O(1/m)}$ at $j = 0$, without any extra regularity hypothesis $d > e^{h - 1}$), where $\Phi(z_*) = \Phi'(z_*) = 0$ and $\Phi''(z) = -\frac{1}{z} + \frac{h - 2}{1 - z} + \frac{h - 1}{d - 2 + z}$ is strictly increasing on $(0, 1)$, with $-\Phi''(z_*) = d^2(d - h)/(d - 1)^2$ and $\Phi''(z) \le -\frac{1}{2z}$ on $(0, 1/(2h)]$. Split $\sum_{j = 0}^m \widehat{T}_j(\mathbf{D})$ into four ranges ($z = j/m$):
\begin{itemize}[nosep]
\item \emph{Main window $|j - \lambda_*| \le L\sqrt{\lambda_*}$:} the Taylor remainder in $m\Phi(j/m)$ is $O(L^3/\sqrt{\lambda_*}) = o(1)$, and the signed centered tilt in~\eqref{eq:L7-hoeffding} is $O(L\sqrt{hN/d^3} + LN/d^3) = o(1)$; Gaussian summation gives upper bound $(1 + o(1))\sqrt{(d - 1)/(d - h)} = 1 + o(1)$.
\item \emph{Poisson tail $z \in [0, 1/(2h)]$ outside the window:} integrating $\Phi''(z) \le -\frac{1}{2z}$ loses at least $c(j - \lambda_*)^2/(j + \lambda_*)$ in the exponent, absorbing the signed centered tilt $O(h/d)|j - \lambda_*|$ and errors in~\eqref{eq:L7-hoeffding} and saving $\Omega(L^2)$, contributing $o(1)$.
\item \emph{Middle range $z \in [1/(2h), 1/2]$:} since $\Phi$ first decreases and then is convex, its maximum is at an endpoint ($\le -\Omega(1)$ at $1/(2h)$ and $-\Omega(h)$ at $1/2$), while~\eqref{eq:L7-hoeffding} perturbs the exponent per $m$ by $O(h/d) = o(1)$, contributing $e^{-\Omega(m)}$.
\item \emph{Near-diagonal $j = m - k$ ($0 \le k \le m/2$):} the exact regular ratio is
\[
\frac{\widehat{T}_{m - k}^{\mathrm{reg}}}{\widehat{T}_m^{\mathrm{reg}}} \;=\; \binom{m}{k}\frac{(hk)!}{k!}\frac{(d - 1)^{hk}((d - 1)m)_k}{((d - 1)N)_{hk}} .
\]
Bounding $((d - 1)N)_{hk} \ge ((d - 1)N)^{hk}\exp(-O(hk/d))$ for $k \le m/2$, using $\binom{m}{k} \le (em/k)^k$, Stirling on $(hk)!/k!$, and $\ln(d - 1) = h - 1 + o(1)$ yields $\widehat{T}_{m - k}^{\mathrm{reg}}/\widehat{T}_m^{\mathrm{reg}} \le C\sqrt{h}\,e^{Ck}(k/m)^{(h - 2)k}$ with a fixed constant $C$ outside $(k/m)^{(h - 2)k}$. Summing $1 \le k \le m/2$ gives $o(1)$ (as $k/m \le 1/2$), so~\eqref{eq:L7-maclaurin} bounds the entire near-diagonal range by $(1 + o(1))\widehat{T}_m(\mathbf{D}) = (1 + o(1))/\Exp_{\mathrm{CM}}[X \mid \mathbf{D}]$.
\end{itemize}
Combining with Cauchy--Schwarz proves $\sum_{j = 0}^m \widehat{T}_j(\mathbf{D}) = 1 + o(1)$ whenever $\Exp_{\mathrm{CM}}[X \mid \mathbf{D}] \to \infty$. (Counting distinct vertex matchings in CM gives the same limit: after planting one matching, the expected number of extra parallel copies of its blocks is $e^{-\Omega(L^2)}$, so the distinct-matching mean differs relatively by $o(1)$ and its second moment is bounded above by the occurrence moment.)

For simple menus at $A \in (1/3, 1/2)$ under $\Exp_{\mathrm{Menu}}[X \mid \mathbf{D}] \to \infty$ directly, there are no parallel copies on $\mathcal{S}_{\mathrm{simp}}$, so assigning conditional simplicity~$0$ to incompatible unions bounds the $j$-th simple-menu summand above by $\widehat{T}_j(\mathbf{D})$ times the ratio~\eqref{eq:L7-simp-ratio2}. Applying the four-range estimate directly (rather than invoking the CM conclusion as a black box): the first three ranges ($0 \le j \le m/2$) cost at most $1 + o(1)$ since $-\frac{h - 1}{2}z \le 0$. On the near-diagonal range ($j = m - k$, $0 \le k \le m/2$), retain the exact factor $e^{-(h - 1)/2} e^{(h - 1)k/(2m) + o(1)}$: by~\eqref{eq:L7-simp-ratio1}, $e^{-(h - 1)/2}\widehat{T}_m(\mathbf{D}) = (1 + o(1))/\Exp_{\mathrm{Menu}}[X \mid \mathbf{D}]$, while $e^{(h - 1)k/(2m)} \le e^{Ck}$ absorbs into $C\sqrt{h}\,e^{Ck}(k/m)^{(h - 2)k}$, so the near-diagonal tail including the diagonal is at most $(1 + o(1))/\Exp_{\mathrm{Menu}}[X \mid \mathbf{D}] = o(1)$. Cauchy--Schwarz and Paley--Zygmund give~\eqref{eq:L7-menu-2nd}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:L7-vertical-branch}]
Since $\mu_{a + 1} = n^{x_- - 1 + o(1)} \to 0$, $\alpha(G) \le a = h + 2$ whp in both $G_p$ and $G_m$, giving $\chi(G) \ge \lceil(n - w^*(G))/h\rceil$ deterministically.

For the upper bound in $G_p$, let $M$ be the unique maximum-weight lexicographically first $(a, b)$-packing ($n_a(M)$ blocks of size $a$, $n_b(M)$ blocks of size $b$, total weight $w^*(M) = 2n_a(M) + n_b(M)$), and define the \emph{winner-measurable} standardised score $W_n(M) := (w^*(M) - c_n)/s$. Because $0 \le w^*(G) - \nu_b(G) \le 2N_a(G) = O_{\Prob}(n^{x_- + o(1)}) = o_{\Prob}(s)$, we have $|W_n(M) - Z_n| = o_{\Prob}(1)$. For fixed cutoffs $K_0 > 0$ and small $\eta_0 > 0$, define the winner-measurable adequate event
\[
\calE_{\mathrm{win}}(M) \;:=\; \bigl\{n_a(M) \le n^{x_- + \eta_0},\; |W_n(M)| \le K_0,\; W_n(M) \le u - \delta/2\bigr\} .
\]
On $\calE_{\mathrm{win}}(M)$, $|R(M)| = n - b w^*(M) + h n_a(M) = (m_* + o(1))n$ before padding; pad with $r_{\mathrm{pad}} < h$ independent dummy vertices and put $\varepsilon_1 := \frac{1}{2}(\frac{1 - x_-}{2} - A) > 0$. By Lemma~\ref{lem:L7-emb-full}, conditional on $M$ being the winner (which determines $\calE_{\mathrm{win}}(M)$), $G_p[V_{\mathrm{pool}}]$ contains an exact independent $h$-menu $\mathcal{H}_h^{\mathrm{emb}}$ of bias $\pi_h^{\mathrm{emb}} = (1 - n^{-(1 - A) + \varepsilon_1})p_h$ outside conditional probability $o(n^{-2})$.

Here $P$ denotes a power of $L$ whose exponent may vary from line to line. Work on the simultaneous typical-degree event $\{\max_v |D_v - D_0| \le \sqrt{10 D_0 L},\, V_2 = (1 + o(1))D_0\}$ in $\mathcal{H}_h^{\mathrm{emb}}$, where $D_0$ is the embedded mean degree, $d := \overline{D}$ is the empirical mean, and $\mu_0 := m D_0$ ($N = N_{\mathrm{pool}} = mh$). Relative to the annealed menu mean, the exact occurrence log mean in $\mathrm{CM}(N, h, \mathbf{D})$ is
\[
\ln\frac{(t)_m}{\mu_0^m} + \sum_{v = 1}^N \ln\frac{D_v}{d} + m\ln\frac{(N)_h}{N^h} + \ln\frac{(Nd)^N}{(Nd)_N} .
\]
The count term equals $-m/(2D_0) + O_{\Prob}(P(N/D_0^2 + \sqrt{N/D_0}))$. Expanding $\sum_v \ln(D_v/d) = \sum_v \ln(D_v/D_0) - N\ln(d/D_0)$ around $D_0$, the linear terms cancel and the quadratic mean $-N/(2D_0)$ cancels the leading term $+N/(2D_0)$ of $\ln((Nd)^N/(Nd)_N)$. For $r \in \{2, 3\}$, resampling one menu label and summing its $h$ incident changes gives $\Var(\sum_v (D_v - D_0)^r) = O(P N D_0^r)$ (using binomial centred moments of order $2r - 2$ with that label removed and total resampling probability $O(\mu_0)$), while the signed cubic mean and fourth remainder contribute $O_{\Prob}(P N/D_0^2)$ and both $m\ln((N)_h/N^h)$ and the simplicity ratio~\eqref{eq:L7-simp-ratio1} contribute $O(L)$ (with higher deterministic corrections $P n^{1 - 2A}$ and the embedding/multiplicity scales $n^{A + \varepsilon_1 + o(1)}, n^{x_- + \eta_0 + o(1)}$ all $o(Ls)$). Since $m(c_n) S_N^{\mathrm{crit}}$ cancels $-m/(2D_0)$ to $o(Ls)$, linearising the residual score gives
\[
\ln\Exp_{\mathrm{Menu}}[X \mid \mathbf{D}] \;=\; \frac{b(h - 1)}{h}\bigl(u - W_n(M)\bigr)s + o_{\Prob}(Ls)
\]
uniformly on $\calE_{\mathrm{win}}(M)$ for fixed $K_0$, whence $\ln\Exp_{\mathrm{Menu}}[X \mid \mathbf{D}] \ge \frac{1}{2}\delta A Ls - o_{\Prob}(Ls) \to +\infty$. By Lemma~\ref{lem:L7-irreg-2nd}\textup{(2)}, $\mathcal{H}_h^{\mathrm{emb}}$ contains a perfect $h$-matching of $V_{\mathrm{pool}}$ with conditional probability $1 - o(1)$, uniformly over $M \in \calE_{\mathrm{win}}$. Deleting the $r_{\mathrm{pad}}$ dummy vertices yields a proper colouring of $G_p$ using $(n_a + n_b) + \lceil|R(M)|/h\rceil = \lceil(n - w^*(M))/h\rceil$ colours. Averaging over $M$ and then letting $K_0 \to \infty$ proves~\eqref{eq:L7-gnp} (as $\Prob(Z_n \le u - \delta) \to \Phi(u - \delta) > 0$).

For $G_m$, couple $G_{p_-} \subseteq G_m \subseteq G_{p_+}$ with $p_\pm := p \pm \ell/\sqrt{\binom{n}{2}}$. Conditional on $G_{p_-}$, a chosen winner loses $O_{\Prob}(L\ell)$ blocks upon exposing the second cut on its $O(nL)$ internal pairs; dividing by $h$ yields $\chi(G_m) - \lceil(n - w^*(G_m))/h\rceil = O_{\Prob}(\ell)$ on every deterministic slice (the product result at $p_+$ uses the original reference centre, whose total log score shifts by $O(L\ell) = o(Ls)$). Averaging the joint failure probability in~\eqref{eq:L7-gnp} over the binomial edge count $e(G_p)$ (which assigns point mass $\Omega_C(1/n)$ to every $m$ in $|m - p\binom{n}{2}| \le Cn$) gives the almost-every-slice exact integer identity.
\end{proof}

Why does Proposition~\ref{prop:L7-vertical-branch} stop at $A_{\mathrm{mult}} \approx 0.35870$? Because $K(j) := j b \binom{n - bj}{b - 1} p_b = n^{A + o(1)}$ counts expected $1$-for-$1$ swap alternatives of a typical optimum, which crosses the fluctuation scale $Ls = n^{(1 - x_-)/2 + o(1)}$ precisely at $A = A_{\mathrm{mult}}$. In the independent Bernoulli $b$-menu, the resulting quenched cluster entropy admits the following upper bound up to $A_{\mathrm{coll}} \approx 0.69052$ (the unique root of $5A - m_* = 3$, equivalently $2A - 1 = (1 - x_-)/2$); lifting this bound to $G_p$ or $G_m$ remains open and does not follow from the independent-menu argument below.

\begin{proposition}[Independent-menu quenched cluster-entropy upper bound up to $A_{\mathrm{coll}}$]\label{prop:L4-menu-entropy}
Fix $A \in (0, A_{\mathrm{coll}}) \approx (0, 0.69052)$ and $x_n \to x_-(A)$. In the independent $\mathrm{Bernoulli}(p_b)$ $b$-menu $X$ of Section~\ref{sec:jammed}, let $V := \nu_b(X)$ and $\calM_V$ be the set of all maximum $b$-packings of $X$. Then
\begin{equation}\label{eq:L4-menu-ent}
\ln|\calM_V| \;\le\; \frac{1}{2} K(c_n)\ln 2 + o_{\Prob}(Ls) .
\end{equation}
\end{proposition}

\begin{proof}
First note the elementary analytic inequalities on $(0, 1)$: putting $u := 1 - m_*$ and $w := -\ln m_* > 0$ (so $A = u/w$ and $x_- = A - 1 + u$), the derivative of $f(u) := -\ln(1 - u) - \frac{3u}{4 - 3u}$ is $\frac{(3u - 2)^2}{(1 - u)(4 - 3u)^2} \ge 0$, proving $x_- < 1/3$ for all $A \in (0, 1)$, and $\frac{dm_*}{dA} = \frac{w^2}{e^w - 1 - w} < 2 < 5$, proving $5A - m_*$ is strictly increasing with unique root $A_{\mathrm{coll}} \approx 0.69052$ where $2A - 1 < (1 - x_-)/2$ below $A_{\mathrm{coll}}$.

Work on the candidate band $|v - c_n| \le \omega_n s$ (with $\omega_n \to \infty$ slowly) with $N = n - bv$, $K = K(v) = n^{A + o(1)}$, $s = n^{(1 - x_-)/2 + o(1)}$, and $R = \lceil n^{1 - \eta}\rceil$ as in Lemma~\ref{lem:jam-geom}, where far equivalence classes (Hamming distance $> R$) form $N_{\mathrm{far}}$ classes $\mathcal{C}_1, \dots, \mathcal{C}_{N_{\mathrm{far}}}$. For an independent uniform $b$-set $W$, being uncovered by some optimum implies that adding $W$ increases $V$, so by the deletion-pivotal identity the uncovered probability $a_X := \Prob_W(\exists M \in \calM_V : W \subset R(M))$ has expectation at most $(1 - p_b)\Exp[V]/\mu_b = n^{-x_- + o(1)}$. Selecting one representative per far class and letting $Y$ count their residues containing $W$, on the good event of Lemma~\ref{lem:jam-geom} we have $\Exp[Y \mid X] = N_{\mathrm{far}} Q_v$ and $\Exp[Y^2 \mid X] \le \Exp[Y \mid X] + (1 + o(1))(\Exp[Y \mid X])^2$. Cauchy--Schwarz gives $a_X \ge \Exp[Y \mid X]/(1 + (1 + o(1))\Exp[Y \mid X])$; since $Q_v = n^{-(1 - m_*) + o(1)}$ and $A = x_- + m_*$, this yields $N_{\mathrm{far}} \le n^{1 - A + o_{\Prob}(1)}$ without a Bonferroni breakdown, so $\ln N_{\mathrm{far}} = O_{\Prob}(L) = o_{\Prob}(Ls)$.

Within a close class $\mathcal{C}_\alpha$, call an unordered pair $\{B, B'\}$ of present $b$-sets with $|B \cap B'| = 1$ a \emph{clean pair} if every $M \in \mathcal{C}_\alpha$ contains exactly one of $\{B, B'\}$ and toggling $B \leftrightarrow B'$ maps $\mathcal{C}_\alpha$ bijectively onto itself. Two distinct clean pairs cannot share an option (toggling one would violate the exactly-one condition for the other), so all clean pairs in $\mathcal{C}_\alpha$ are pairwise disjoint and their involutions commute. Deleting $r$ unused clean options restricts $\mathcal{C}_\alpha$ to exactly $2^{-r}$ of its members while keeping the chosen optimum and equivalence hereditary. Conditioning on the exterior compares present versus deleted options by $(p_b/(1 - p_b))^r$, and summing reciprocal class sizes after deletion counts at most $N_{\mathrm{far}}$ classes. Taking $X_0 = \lceil n^{1 - A + \varepsilon}\rceil$, $r = \lfloor\eta' Ls/2\rfloor$, and $t_0 = K/[2(1 - p_b)] + \eta' Ls$ ($\eta' > 0$ fixed) bounds the probability that any class has $\ge t_0$ clean pairs by $\exp(-c\min\{Ls, (Ls)^2/K\} + O(L)) = o(n^{-10})$ since $\min((1 - x_-)/2, 1 - x_- - A) > 0$.

To control non-clean swaps, fix a reference optimum $M$ and define an \emph{increasing} count $E_{\mathrm{exc}}(M, X)$ of exceptional swaps by counting: (i) every connected balanced $r$-swap of size $2 \le r \le R$ whose entering labels are present, (ii) every present $1$-swap with multiple vertex hits on $M$, and (iii) every present $1$-hit $1$-swap conflicting with another present swap (sharing a removed block of $M$ or intersecting on entering vertices). Because these are witness counts (not requiring non-cleanness after menu additions), $E_{\mathrm{exc}}(M, X)$ is increasing in external menu coordinates. Every other optimum in $\mathcal{C}(M)$ decomposes into connected balanced swaps (an unbalanced component would improve one optimum), and any uncounted $1$-hit swap is isolated from all other components and can be toggled freely while remaining in $\mathcal{C}(M)$ by transitivity, so it is a clean pair. Recording the clean choices and a subset of the counted exceptional swaps is therefore injective, yielding $\ln|\mathcal{C}(M)| \le (Y_{\mathrm{clean}}(M) + E_{\mathrm{exc}}(M, X))\ln 2$.

For a planted $M$, the expected multi-hit $1$-swap count is $O(Kb^2/N)$ and pairs of conflicting $1$-swaps have expectation $O(K^2(1/v + b^2/N))$. For connected $r$-swaps ($2 \le r \le R$), choosing the $r$ removed blocks, ordering the entering blocks (dividing by $r!$), and marking one of $r^{2r - 2}$ bipartite spanning trees (whose $2r - 1$ required hits cost $(b^2/N)^{2r - 1}$ relative to $r$ unrestricted draws, with $\binom{N + rb}{b}/\binom{N}{b} = 1 + o(1)$ uniformly) gives $\Exp[S_r \mid M] \le \frac{e^{2r}}{2\pi r^3}(1 + o(1))^r K(Kb^2/N)^{r - 1}$. For a $1$-hit swap conflicting with an $r$-swap, charge at most $r$ if its entering label already belongs to the $r$-swap; otherwise its entering label is independent and contributes at most $K(r/v + rb^2/N)$ per $r$-swap witness. Summing all terms yields $\Exp[E_{\mathrm{exc}}(M, X) \mid M] = O(Kb^2/N + K^2(1/v + b^2/N)) = n^{2A - 1 + o(1)} = o(Ls)$ on $A < A_{\mathrm{coll}}$. By Harris's inequality on the decreasing weight $\mathbf{1}\{V = v\}/|\calM_v|$, the same upper bound transfers to a uniformly chosen optimum $M_{\mathrm{unif}} \in \calM_v$. Averaging over the typical band, applying Markov and the Shannon decomposition $\ln|\calM_V| \le \Exp_{M_{\mathrm{unif}}}[\ln|\mathcal{C}(M_{\mathrm{unif}})|] + \ln N_{\mathrm{far}}$, and noting $|K(V) - K(c_n)| = O_{\Prob}(K(c_n)b^2 s/n) = o_{\Prob}(Ls)$ proves~\eqref{eq:L4-menu-ent}.
\end{proof}

\subsection{Upper Zero-Score Front: Bivariate Max-Root Law, Exact Saturation, and Atom Unfolding}
\label{subsec:gbplus-upper-front}

We now prove Theorem~\ref{thm:gbplus-front} and Corollary~\ref{cor:gbplus-unfolding} on the uniqueness domain $\mathcal{D}_{\mathrm{uniq}}$, closing the two-sided upper zero-score chromatic front at $x_n \to A_n$ across all fixed $A \in (1/3, 1/2)$ and along the logarithmic balanced hinge in both $G_p$ and every deterministic slice $G_m$.

\paragraph{Setup, non-circular domain check, and moving-origin score.}
Recall $Q := 1 - p_n$, $A_n := 2/\ln(1/Q)$, $M := \binom{n}{2}$, $L := \ln n$, $\ell := \ln L$, $a := \max\{i : \mu_i \ge 1/\ell\}$, $b := a - 1$, $d := b - 1$, $p_k := Q^{\binom{k}{2}}$, $\mu_k := \binom{n}{k}p_k$, $\bar{D}_b(N) := \frac{b}{N}\mu_b(N)$, $S_N := \ln\bar{D}_b(N) - (b - 1)$, $k_0 := n/b$, $r_{\mathrm{eff}} := a(b - 1)/b$, $\Lambda_n := r_{\mathrm{eff}}^2\mu_a/(k_0^2/\mu_b)$, $\Sigma_0 := \sqrt{r_{\mathrm{eff}}^2\mu_a + k_0^2/\mu_b}$, $\rho_n := \sqrt{\Lambda_n/(1 + \Lambda_n)}$, $j_0 := \Exp[\nu_a]$, $N_0 := n - a j_0$, $k_{\mathrm{base}} := (n - j_0)/b$, and $k_b(j) := (n - j)/b$. Throughout this subsection, $P$ inside an estimate denotes a power of $L$ whose exponent may vary from line to line.

For real $k' \ge k_{\mathrm{base}}$, put $m_d(k') := b(k' - k_{\mathrm{base}}) \ge 0$ and $m_b(k') := N_0/b - (b - 1)(k' - k_{\mathrm{base}})$ (restricting to $m_b(k') \ge 0$), extend factorials smoothly via $\Gamma(\cdot + 1)$ in the annealed count $Z_{m_b, m_d}^{\mathrm{ann}}(N_0) := \frac{N_0!}{(b!)^{m_b}(d!)^{m_d}m_b!\,m_d!}Q^{m_b\binom{b}{2} + m_d\binom{d}{2}}$, and define
\begin{equation}\label{eq:gbplus-F}
F(k') \;:=\; \ln Z_{m_b(k'),\, m_d(k')}^{\mathrm{ann}}(N_0) - \frac{m_b(k')^2}{2\mu_b(N_0)} - \frac{m_b(k')^3}{6\mu_b(N_0)^2} - \frac{N_0}{4\bar{D}_b(N_0)^2} - m_b(k')(N_0 - b)Q^b .
\end{equation}
On the admissible domain $k \ge k_b(\nu_a)$, define the moving-origin random quenched score and its root by
\begin{equation}\label{eq:gbplus-Rq}
\begin{gathered}
\widetilde{\calR}_{\mathrm{q}}(\nu_a, k) \;:=\; F\!\left(k + \frac{\nu_a - j_0}{b}\right) - r_{\mathrm{eff}}(\nu_a - j_0) + \frac{k_0}{\mu_b}(N_b - \mu_b), \\
\widetilde{K}_{\mathrm{q}}^+(\nu_a, N_b) \;:=\; \inf\bigl\{k \ge k_b(\nu_a) : \widetilde{\calR}_{\mathrm{q}}(\nu_a, k) \ge 0\bigr\} .
\end{gathered}
\end{equation}
At $k = k_b(\nu_a) + E$ ($E \ge 0$), $k + (\nu_a - j_0)/b = k_{\mathrm{base}} + E \ge k_{\mathrm{base}}$ identically, so $F$ is never evaluated at negative deficit.

Let $(n, p_n) \in \mathcal{D}_{\mathrm{uniq}}$ (meaning $A_n \in [1/3 + \delta, 1/2]$ for a fixed $\delta > 0$ and $\Lambda_n = o(L)$) satisfy $F(k_{\mathrm{base}})/\Sigma_0 \to u \in \mathbb{R}$. We first establish the standing power laws without circularity: from $\mu_{i + 1}/\mu_i = (n - i)Q^i/(i + 1)$ and Stirling's formula, $b = A_n(L - \ell) + O(1)$, $Q^b = n^{-2 + o(1)}$, and $\mu_b/\mu_a = n^{1 + o(1)}$. Thus $\Lambda_n = o(L)$ forces $\mu_a \le n^{1/2 + o(1)}$, $j_0 \le n^{1/2 + o(1)}$, and $N_0 \sim n$ (also on $G_m$ by the hypergeometric factor $1 + O(L^4/n^2)$). Putting $m_0 := N_0/b$ and $D_0 := \mu_b(N_0)/m_0$, initially $D_0 \ge n^{-o(1)}$ and $\Sigma_0 \le n^{1/2 + o(1)}$. Stirling's formula at zero deficit gives
\[
\frac{F(k_{\mathrm{base}})}{m_0} \;=\; S_{N_0} - \frac{1}{2D_0} - \frac{1}{6D_0^2} - \frac{b}{4D_0^2} - (N_0 - b)Q^b + O\!\left(\frac{L}{m_0}\right) .
\]
Because $F(k_{\mathrm{base}})/m_0 = O(\Sigma_0/m_0) = o(1)$, this forces $S_{N_0} \ge -o(1)$ and hence $D_0 \ge e^{b - 1 - o(1)}$; substituting back gives $S_{N_0} = o(1)$ and (by the $O(abj_0/n)$ shift) $S_n = o(1)$. Consequently $D_0 = n^{A_n + o(1)}$, $\Sigma_0 = n^{(1 - A_n)/2 + o(1)}$, $\sigma_{\mathrm{col}} := \Sigma_0/B_n = n^{(1 - A_n)/2 + o(1)}$ (where $B_n := A_n(3 + A_n)L^2/2$), and $S_{N_0} \sim 1/(2D_0)$. For varying $A_n$, passing to convergent subsequences in $[1/3 + \delta, 1/2]$ suffices whenever a limit is tested.

\begin{lemma}[Adjacent-label expansions, overlaps, and direct two-count Poisson-thinning Stein CLT]\label{lem:gbplus-exp-stein}
Along any sequence $(n, p_n)$ with $A_n \in [1/3 + \delta, 1/2]$ and $|S_n| = O(\ell)$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Adjacent-label and $\Lambda_n$ expansions.)}
\begin{equation}\label{eq:gbplus-mua-lam}
\begin{aligned}
\ln\mu_a &\;=\; b - 1 + S_n + \frac{\ln(2\pi b) + 2S_n - 3}{b} + O\!\left(\frac{\ell + |S_n|}{b^2}\right), \\
\ln\Lambda_n &\;=\; 3\ln b + 2b - L - 2 + 2S_n + \frac{\ln(2\pi b) + 2S_n - 3}{b} + O\!\left(\frac{\ell + |S_n|}{b^2}\right) .
\end{aligned}
\end{equation}
For $\delta_n := (\frac{1}{2} - A_n)L$, $\ln\Lambda_n = 2\ln b - 2 + 2S_n - 2\delta_n + \frac{2\delta_n\ln b}{L} + O((\ell + |S_n|)/L)$; in particular, when $S_n = o(1)$, $\Lambda_n \to e^{2c} \in (0, \infty)$ iff $A_n = \frac{1}{2} - \frac{\ell - \ln(2e) - c}{L} + o(1/L)$, and every $(c, u) \in \mathbb{R}^2$ is realised along $n_b = \lfloor\exp(2b + 3\ln b - 2 - 2c)\rfloor$ by varying $S_n \in [-1/L, 1/L]$ continuously.
\item \emph{(Overlap bounds and covariance matrix.)} In both $G_p$ and $G_m$, $\Var(N_a) = \mu_a(1 + O(L^3/n))$, $\Var(N_b) = \mu_b(1 + O(L^4 n^{A_n - 1 + o(1)}))$, and $\Cov(N_a, N_b) = a\mu_a(1 + O(L^3 n^{A_n - 1 + o(1)}))$.
\item \emph{(Direct two-count Poisson-thinning Stein CLT in $G_p$.)} With $W := (N_a, N_b)$ and $Z = (Z_a, Z_b)$ having independent $\Pois(\mu_i)$ coordinates, $d_{\TV}(W, Z) = O(n^{-\min(1/2, 1 - A_n) + o(1)})$, and
\begin{equation}\label{eq:gbplus-clt-gp}
d_{\mathrm{conv}}\!\left(\left(\frac{N_a - \mu_a}{\sqrt{\mu_a}},\, \frac{N_b - \mu_b}{\sqrt{\mu_b}}\right),\, \mathcal{N}(0, I_2)\right) \;=\; O\!\left(n^{-\min(A_n/2,\, 1 - A_n) + o(1)}\right) .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} By Stirling on $\ln\bar{D}_b = \ln\frac{b}{n} + \ln\binom{n}{b} - \frac{b(b - 1)}{A_n} = b - 1 + S_n$, we get $\frac{b}{A_n} = L - \ln b + \frac{1 - \frac{1}{2}\ln(2\pi b) - S_n}{b - 1} + O(b^{-2})$. Substituting into $\ln(\mu_a/\mu_b) = \ln\frac{n - b}{a} - \frac{2b}{A_n}$ with $\frac{1}{b - 1} = \frac{1}{b} + \frac{1}{b(b - 1)}$ yields $\ln(\mu_a/\mu_b) = -L + \ln b + \frac{\ln(2\pi b) + 2S_n - 3}{b} + O((\ell + |S_n|)/b^2)$ (the $-3$ comprises $-2$ from $2b/A_n$ and $-1$ from $-\ln(1 + 1/b)$). Adding $\ln\mu_b$ gives the first identity in~\eqref{eq:gbplus-mua-lam}, and adding $2\ln a + 2\ln(b - 1) + \ln\mu_a + \ln\mu_b - 2L$ gives the second. Substituting $2b = (1 - 2\delta_n/L)(L - \ln b + O(\ell/b))$ retains $\frac{2\delta_n\ln b}{L}$; when $\ln\Lambda_n = O(1)$ and $S_n = o(1)$, this first forces $\delta_n = O(\ell)$, making $\frac{2\delta_n\ln b}{L} = O(\ell^2/L) = o(1)$. At fixed $n_b$, varying $S_n \in [-1/L, 1/L]$ keeps the label $a$ fixed, $j_0(p)$ continuous, and drives $F(k_{\mathrm{base}})/\Sigma_0$ between opposite diverging signs, realising every $u \in \mathbb{R}$ by continuity.

\emph{(2)} For raw joint masses $C_i(r, s) := \binom{n}{r}\binom{r}{i}\binom{n - r}{s - i}p_r p_s Q^{-\binom{i}{2}}$ of ordered pairs ($r, s \in \{a, b\}$), the exact consecutive ratio is $\frac{C_{i + 1}}{C_i} = \frac{(r - i)(s - i)Q^{-i}}{(i + 1)(n - r - s + i + 1)}$. For equal sizes $r = s$, the second difference $\Delta^2\ln C_i$ equals $\frac{2}{A_n} - \ln(1 + 1/i) - 2\ln(1 + 1/(r - i)) - \ln(1 + 1/(n - 2r + i))$, bounded below by $2 - \ln(3/2) - 2\ln 2 - o(1) > 0$ on $2 \le i < r$ (and similarly for $r \neq s$ on $2 \le i < \min(r, s)$). Hence the sum over $2 \le i < \min(r, s)$ is dominated by its endpoints $i = 2$ and $i = \min(r, s) - 1$; using $Q^b \sim ab/n^2$ and noting $(r)_2(s)_2$ in the $i = 2$ term gives the covariance orders in $G_p$. In $G_m$, every specified set of $O(L^2)$ absent edges has probability $Q^e(1 + O(L^4/n^2))$, and the $i \in \{0, 1\}$ sum cancels the global edge term $\frac{p}{Q}\binom{r}{2}\binom{s}{2}\mu_r\mu_s/M$ to relative $O(P/n)$, preserving the same bounds.

\emph{(3)} For any set indicator $f : \mathbb{Z}_{\ge 0}^2 \to \{0, 1\}$, define the thinning semigroup $P_t f(x)$ as the expectation of $f$ after retaining each particle of $x = (x_a, x_b)$ independently with probability $s := e^{-t}$ and adding independent Poisson immigrants of means $(1 - s)\mu_i$. Differentiating at $t = 0$ and integrating gives that $g(x) := -\int_0^\infty (P_t f(x) - \Exp f(Z))\,dt$ solves the bivariate Poisson Stein equation
\[
\sum_{i \in \{a, b\}} \bigl\{\mu_i\Delta_i g(x) - x_i\Delta_i g(x - e_i)\bigr\} \;=\; f(x) - \Exp f(Z),
\]
where $\Delta_i g(x) := g(x + e_i) - g(x)$. Coupling to stationarity bounds $|P_t f(x) - \Exp f(Z)| \le s(\|x\|_1 + \mu_a + \mu_b)$, ensuring absolute convergence. Under two initial differences, both extra particles survive to time $t$ with probability $s^2$. Since the first difference of a $\Pois(v)$ distribution has $\ell^1$ norm at most $\min(2, v^{-1/2})$ (by $\Exp|Y/v - 1| \le v^{-1/2}$), splitting the immigrant law into two independent $\Pois((1 - s)\mu_i/2)$ halves when $i = j$ and differencing one factor each yields by convolution and integration
\[
\|\Delta_i\Delta_j g\|_\infty \;\le\; C\int_0^1 s\min\bigl\{1,\, [(1 - s)\sqrt{\mu_i\mu_j}]^{-1}\bigr\}\,ds \;\le\; \frac{C P}{\sqrt{\mu_i\mu_j}} .
\]
Now write $W = \sum_{\alpha} I_\alpha e_{\mathrm{type}(\alpha)}$ and define $\mathcal{N}(\alpha) := \{\beta : |\alpha \cap \beta| \ge 2\}$ and $W_\alpha := \sum_{\beta \notin \mathcal{N}(\alpha)} I_\beta e_{\mathrm{type}(\beta)}$, which is independent of $I_\alpha$. Subtracting $\Delta_i g(W_\alpha)$ from both terms of the contribution $p_i\Delta_i g(W) - I_\alpha\Delta_i g(W - e_i)$ of each $\alpha$ of type $i$, telescoping the remaining steps, and taking the supremum over $f$ bounds $d_{\TV}(W, Z)$ by
\[
C P \sum_{i, j \in \{a, b\}} \frac{\sum_{\alpha \sim \beta} p_i p_j + \sum_{\alpha \sim \beta,\, \alpha \neq \beta} \Exp[I_\alpha I_\beta]}{\sqrt{\mu_i\mu_j}} \;=\; n^{-\min(1/2,\, 1 - A_n) + o(1)}
\]
by part~(2) (the first sum includes $\alpha = \beta$, and the nested $a, b$ pairs contribute $a\mu_a/\sqrt{\mu_a\mu_b} = O(L^{3/2}n^{-1/2})$). Finally, replace one standardised Poisson coordinate of $Z$ at a time by a standard normal: every one-dimensional section of a convex set in $\mathbb{R}^2$ is an interval, and splitting $\Pois(\mu_i)$ into $\lceil\mu_i\rceil$ i.i.d.\ Poisson summands incurs scalar Berry--Esseen error $O(\mu_i^{-1/2})$. Combining gives~\eqref{eq:gbplus-clt-gp}.
\end{proof}

\begin{lemma}[Unique top packing, slice equality, and residual $b$-count invariance]\label{lem:gbplus-pack-res}
Let $(n, p_n) \in \mathcal{D}_{\mathrm{uniq}}$ with $F(k_{\mathrm{base}})/\Sigma_0 \to u \in \mathbb{R}$, and let $G \in \{G_p, G_m\}$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{(Unique top packing and monotone slice equality.)} In both $G_p$ and $G_m$, $\Prob(\nu_a \neq N_a) \le \Exp[E_{\mathrm{coll}}] = O(\Lambda_n/L) \to 0$ and $j_0 = \mu_a + o(1)$. Under the monotone coupling $G_{p_-} \subseteq G_m \subseteq G_{p_+}$ with $h_p := \ell/\sqrt{M}$ and $p_\pm := p_n \pm h_p$ (failing with probability $\le 2e^{-2\ell^2}$ by Hoeffding's inequality), the nonnegative increments $D_k := N_k(G_{p_-}) - N_k(G_{p_+})$ satisfy $\Exp[D_a] = O(\ell L^2\mu_a/n) = o(1)$ and $\Exp[D_b]/\sqrt{\mu_b} = O(\ell L^2\sqrt{\mu_b}/n) = o(1)$. In particular, whp $D_a = 0$, so the nested endpoint $a$-families coincide identically and $\nu_a(G_{p_-}) = \nu_a(G_m) = \nu_a(G_{p_+})$, while
\begin{equation}\label{eq:gbplus-joint-normal}
\bigl(G_n, T_n\bigr) \;:=\; \left(\frac{\nu_a - j_0}{\sqrt{\mu_a}},\, \frac{N_b - \mu_b}{\sqrt{\mu_b}}\right) \;\xrightarrow{d}\; \mathcal{N}(0, I_2)
\end{equation}
in both $G_p$ and $G_m$.
\item \emph{(Whole-graph decoupling and residual $b$-count invariance.)} Let $\calM_a$ be the family of all independent $a$-sets of $G$ and, for $R \subseteq [n]$, let $\calE_a(R)$ be the event that $R$ contains no independent $a$-set. For any deterministic family $\mathcal{M}$ of $j = j_0 + O(\sqrt{\mu_a\ell})$ pairwise disjoint $a$-sets with $U := V(\mathcal{M})$ and $R := [n] \setminus U$ ($N := n - aj$), the conditional law of $G_p$ given $\{\nu_a = N_a = j,\, \calM_a = \mathcal{M}\}$ has total variation distance $O(\Lambda_n/L)$ from $\Prob_{\mathcal{M}, \calE_a} := \Prob_{G_p}(\cdot \mid \mathcal{M}\text{ present},\, \calE_a(R))$. Moreover, in both $G_p$ and $G_m$,
\begin{equation}\label{eq:gbplus-res-inv}
\frac{N_b(R) - \mu_b(n - a\nu_a)}{\sqrt{\mu_b}} \;=\; \frac{N_b - \mu_b}{\sqrt{\mu_b}} + O_{\Prob}\!\left(n^{(A_n - 1)/2 + o(1)}\right) .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1)} Deterministically $0 \le N_a - \nu_a \le E_{\mathrm{coll}}$, where $E_{\mathrm{coll}} = \sum_{i = 1}^{a - 1} E_{\mathrm{coll}}^{(i)}$. By Lemma~\ref{lem:gbplus-exp-stein}\textup{(1)--(2)}, $E_{\mathrm{coll}}^{(1)} = \frac{a^2\mu_a^2}{2n}(1 + O(a^2/n)) = (1 + o(1))\frac{\Lambda_n}{2b}$, and $\sum_{i = 2}^{a - 1} E_{\mathrm{coll}}^{(i)} = O(L^2/n + L/\mu_a)E_{\mathrm{coll}}^{(1)} = o(E_{\mathrm{coll}}^{(1)})$ in both $G_p$ and $G_m$. On $G_m$, inserting $|\Exp_m[N_a] - \mu_a| = O(\mu_a L^4/n^2)$ yields $j_0 = \mu_a + o(1)$ in both models.

For the slice coupling, sort independent uniform pair marks, take the first $m = \lfloor p_n M\rfloor$ pairs for $G_m$, and threshold at $p_\pm$ for $G_{p_\pm}$; Hoeffding bounds failure on either side by $e^{-2\ell^2}$. Setting $K := \binom{k}{2}$, $\Exp[D_k] = \binom{n}{k}[(Q + h_p)^K - (Q - h_p)^K] = O(\ell L^2\mu_k/n)$, giving $\Exp[D_a] = o(1)$ and $\Exp[D_b]/\sqrt{\mu_b} = o(1)$. Markov's inequality yields $D_a = 0$ whp (forcing equality of the nested finite $a$-families, hence of $\nu_a$) and $D_b = o_{\Prob}(\sqrt{\mu_b})$, transferring~\eqref{eq:gbplus-clt-gp} directly to~\eqref{eq:gbplus-joint-normal} in both models.

\emph{(2)} Fix $\mathcal{M}$ as stated. Given $\mathcal{M}$ present, the remaining bits are product; conditioning next on $\calE_a(R)$ can only reduce the probability of any crossing $a$-set by Harris's inequality. The exact-family event $\{\nu_a = N_a,\, \calM_a = \mathcal{M}\}$ adds only the no-crossing restriction, so the total variation distance on the \emph{whole graph} is at most the conditional crossing probability (with no division by $\Prob(\calE_a(R))$). For target size $s \in \{a, b\}$, intersecting a plant in $c$ vertices carries relative weight bounded, across multiple plants, by the product of
\[
g_s(c) \;:=\; j\binom{a}{c}(s)_c\,n^{-c} Q^{-\binom{c}{2}}\bigl(1 + O(P/n)\bigr)
\]
with factorials for repeated multiplicities (keeping the falling factorial $(s)_c$ near the endpoint). For $s = a$ (omitting $c = a$), $c = 1$ contributes absolute mass $O(a^2 j\mu_a/n) = O(\Lambda_n/L)$ and $2 \le c \le a - 1$ contributes $O(Pj\mu_a/n^2 + Pj/n) = o(\Lambda_n/L)$ by the endpoints; since relative activities sum to $o(1)$, exponentiating bounds all multiple hits and proves the $O(\Lambda_n/L)$ total variation bound.

For $s = b$, write $N_b - N_b(R) = aj + N_b^{(1)} + N_b^{(\ge 2), \mathrm{out}}$ (omitting the $aj = n^{A_n + o(1)}$ deterministic contained $b$-sets). Using $g_b(c)$ and Harris's inequality under $\calE_a(R)$, $c \ge 2$ contributes $O(Pj\mu_b/n^2 + Pj/n)$ and two or more single hits contribute $O(P\mu_b j^2/n^2)$; together $N_b^{(\ge 2), \mathrm{out}}$ and its unplanted centring $(\mu_b - \mu_b(N)) - \mu_1(\mathcal{M})$ ($\mu_1(\mathcal{M}) := aj\binom{N}{b - 1}p_b$) have expectation at most $n^{3A_n - 1 + o(1)} \le n^{A_n + o(1)}$ (since $3A_n - 1 \le A_n$ on $A_n \le 1/2$). For $N_b^{(1)}$, forcing the $b - 1$ residual vertices of a one-hit $b$-set $T$ loses relative probability $O(P(\mu_a/n^2 + n^{-2}))$ under hard avoidance $\calE_a(R)$ (noting that near the endpoint an avoiding $a$-set needs two new vertices), giving mean loss at most $n^{3A_n - 2 + o(1)}$. By Harris, the conditional raw second moment is bounded by the product raw second moment, so $\Var_{\mathcal{M}, \calE_a}(N_b^{(1)}) \le \Var_{G_p}(N_b^{(1)}) + n^{5A_n - 2 + o(1)}$. In $G_p$, anchoring a first one-hit label and summing over all distinct $b$-neighbors gives conditional mass $O(P\mu_b/n^2 + P/n) = o(1)$, leaving the diagonal $n^{2A_n + o(1)}$. Chebyshev on $N_b^{(1)}$ and Markov on $N_b^{(\ge 2), \mathrm{out}}$ yield $N_b - N_b(R) - (\mu_b - \mu_b(N)) = O_{\Prob}(n^{A_n + o(1)})$, proving~\eqref{eq:gbplus-res-inv} in $G_p$. On $G_m$, equality of the unique $a$-packing under $D_a = 0$ whp makes $0 \le N_b(R(G_{p_-})) - N_b(R(G_m)) \le D_b$, transferring~\eqref{eq:gbplus-res-inv} to $G_m$ (using $\Exp[D_b] = n^{A_n + o(1)}$ and the deterministic mean shifts).
\end{proof}

The upper-bound engine for Theorem~\ref{thm:gbplus-front} is a direct positive-bin residual completion theorem on $G(N, p) \mid \calE_a(R)$ replacing any literal edge-tilted large-deviation assumption.

\begin{proposition}[Upper-row conditioned residual completion on positive count bins]\label{prop:gbplus-residual-comp}
Let $(N, l, H)$ be an admissible integer profile with $N = lh + Hf \asymp n$ ($h = b \sim A_n L$, $f = h - 1$, $l \ge 1$, $H \ge 0$), $1/3 + \delta \le A_n \le 1/2$ (fixed $\delta > 0$), $\ln D = h - 1 + o(1)$ where $D := h\mu/N$ and $\mu := \binom{N}{h}Q^{\binom{h}{2}}$, and $H \le n^{(1 - A_n)/2 + o(1)}$ (including $H = 0$). Set $B := \binom{h}{2}$, $F_0 := lB + H\binom{f}{2}$, $\theta := l/\mu$, $\lambda := l^2/\mu$, $z := \sqrt{\lambda}$, $\xi := \frac{p}{Q}\frac{F_0^2}{\binom{N}{2}}$, and let $Z$ count unordered valid $(h, f)$-partitions of $[N]$ of profile $(l, H)$ in $G(N, p)$ conditioned on $\calE := \{C_{h + 1} = 0\}$. With $C := C_h$, $X := (C - \mu)/\sqrt{\mu}$, $Z_0 := \frac{N!}{(h!)^l(f!)^H l!\,H!}Q^{F_0}$, and deterministic surplus
\begin{equation}\label{eq:gbplus-Sdet}
S_{\mathrm{det}} \;:=\; \ln Z_0 - \frac{1}{2}(\lambda + \xi) - \frac{\mu\theta^3}{6} - \frac{N}{4D^2},
\end{equation}
for every bounded fixed interval $I \subset \mathbb{R}$ satisfying $\inf_{x \in I}(S_{\mathrm{det}} + zx) \ge \varepsilon z$ (fixed $\varepsilon > 0$), under $G(N, p) \mid \calE$,
\begin{equation}\label{eq:gbplus-comp}
X \;\xrightarrow{d}\; \mathcal{N}(0, 1), \qquad \Prob\!\bigl(X \in I,\, Z = 0 \;\big|\; \calE\bigr) \;\longrightarrow\; 0 .
\end{equation}
\end{proposition}

\begin{proof}
Define the clipped degree penalty $\phi(y) := \frac{y}{D} - 1 - \ln(y/D)$ on $[D(1 - 1/h),\, D/(1 - l/N)]$, extended linearly by its tangent at each endpoint (maximum upper tangent slope $\theta/h$), set $V := \sum_{v = 1}^N \phi(D_v)$, $F_{\mathrm{pot}} := \theta(C - \mu) - V$, $w := e^{-F_{\mathrm{pot}}}$, and $m_k := \Exp[w^k\bfone_{\calE} \mid \Pi^{(k)}]/\Prob(\calE)$ ($k \in \{1, 2\}$). Because $r \le t$, every general tilt $G := \exp[-t\theta(C - \mu) + rV]$ ($t$ bounded, $0 \le r \le t$) is decreasing in the i.i.d.\ $\mathrm{Bernoulli}(Q)$ non-edge bits $\eta$; hence $Q_G(\eta_e = 1\ \forall e \in T) = Q^{|T|}\Exp_{Q_G}[G(\eta^T)/G(\eta)]$ and Harris domination holds for all increasing observables. We verify the six steps of the weighted second-moment method:

\emph{Step~1 (Unified $m$-family long-line dichotomy and label bookkeeping).} Given $m \ge 1$ families of disjoint lines of size $\le h + 1$ with cross-family intersections $\le 2$ (identifying duplicate common lines first; write $E_*$ for the set of vertex pairs forced absent by the plants, $p_T$ for the conditional probability that $T$ is independent given that these pairs are absent, and $X_2, d_3$ for the numbers of cells of size~$2$ and of sizes $3, \dots, h - 1$ in the intersection table of two plants), any set $C$ of size $r > 0.99h$ with no line supplying $\ge 0.98h$ vertices misses $\Omega_m(h^2)$ forced pairs in $G_{\mathrm{for}}[C]$ (either every forced degree is $< r/2$, or the longest line $A = C \cap \Lambda$ of size $> r/(2m)$ leaves each of the $> 0.01h$ vertices in $C \setminus \Lambda$ with at most $2(m - 1)$ forced neighbours in $A$). For a random $s$-set ($s \in \{h, h + 1\}$), summing component tree activities $N(mh)^{2r}(2s/N)^r Q^{-m_r}$ over collections with no long line bounds the expectation of $s$-sets containing $\ge 2$ forced pairs by $P\mu_s/N^2$; long lines ($1 \le d \le 0.02h$ omitted vertices, using $mN/(h - 1)$ for $(h - 1)$-lines) contribute $O_m(P)$ for $s = h$ and $O_m(P/N)$ for $s = h + 1$. Planting $k \in \{0, 1, 2\}$ partitions ($u := kl - j$ deterministic $h$-blocks kept strictly separate from ordinary random $h$-sets with $\le 1$ forced pair; retained hard labels are zero-forced-pair $(h + 1)$-sets and free-spoke extensions of $h$-blocks, discarding bases involved in intermediate cells of sizes $3, \dots, h - 1$ on arbitrary tables), the ordinary random $h$-sets satisfy $\sum_{T\text{ ord.}} p_T = \mu + \frac{p}{Q}\frac{\mu B|E_*|}{M_N} + O(P\mu/N^2)$ ($M_N := \binom{N}{2}$), and deleting unretained labels shifts the log transform by $o(1)$ on simple tables (cells in $\{0, 1, 2, h\}$) and gives an upper bound up to $O(e\,d_3 + P/N)$ ($e := (N - h)Q^h$) on arbitrary tables with $d_3$ intermediate cells.

\emph{Step~2 (Graph-to-private replacement and hard labels under the soft tilt).} Under any hybrid replacing a subset of ordinary random labels by independent $\mathrm{Bernoulli}(p_T)$ bits, Harris on $(D_v - D)_+$ and forced-bit insertion give $\Exp_G|D_v - D| \le P\sqrt{D}$ (also after forcing a two-intersection pair). Replacing ordinary labels one at a time and telescoping over newly completed neighbours: at $|T \cap U| = 2$, the second difference satisfies $\delta_U\delta_T G/G = t^2\theta^2 + 2r/D^2 + O(PD^{-3}(1 + \sum_{v \in T \cup U}|D_v - D|))$; summing over $|T \cap U| = 2$ (error $P/\sqrt{D}$) and $|T \cap U| \ge 3$ (error $P\mu(\mu/N^3 + 1/N)/D^2 = o(1)$) gives $\ln(Z_{\mathrm{graph}}/Z_{\mathrm{priv}}) = (t^2/2 + r)\xi + o(1)$. Next impose zero-pair $(h + 1)$-sets sequentially: forcing one activates its $h + 1$ contained soft labels, contributing $-\mu_{h + 1} + t\theta(h + 1)\mu_{h + 1} + o(1) = -\mu_{h + 1} + tle + o(1)$ to $\ln\Exp[G\bfone_{\calE_{\mathrm{ret}}}] - \ln\Exp[G]$. Imposing free-spoke extension stars (each free spoke has at most $4$ choices of base and orientation) contributes $-ue + o(1)$ on simple tables (and upper bound $-ue + O(e\,d_3) + o(1)$ in general). At $t = 1, k = 1, j = 0$, the $+tle$ and $-le$ terms cancel identically, so no $-le$ term enters~\eqref{eq:gbplus-Sdet}.

\emph{Step~3 (Poisson interpolation and transform ledger).} Replacing $\mathrm{Bernoulli}(p_T)$ by $\Pois(p_T)$ and shifting intensity to uniform baseline $\mu/\binom{N}{h}$ (keeping the $u$ deterministic blocks separate) contributes $-t\theta\frac{p}{Q}\frac{\mu B|E_*|}{M_N} + o(1)$. After extracting the linear tilt $e^{-t\theta(C - \mu)}$, the remaining independent Poisson labels have intensity $\mu' := \mu e^{-t\theta}$ and vertex mean $D' := De^{-t\theta}$. Interpolating $s \in [0, 1]$ between uniform $h$-set jumps ($s\mu'$) and singleton vertex jumps ($(1 - s)D'$), linear terms cancel identically; controlling the \emph{signed} pair average via $(\sum_v b_v)^2 - \sum_v b_v^2$ costs $O(PN/D^3 + P/D^2)$ and higher degrees cost $O(PN/D^{7/2})$, all $o(1)$ on $A_n \ge 1/3 + \delta$. Expanding $\phi(Y + c_v)$ for $Y \sim \Pois(D')$ with $m_v := c_v - t$ gives
\[
\ln\Exp\bigl[e^{r\phi(Y + c_v)}\bigr] \;=\; \frac{r}{2D} + \frac{r[(m_v^2 - t)/2 - m_v + 5/12] + r^2/4}{D^2} + O\!\left(\frac{P}{D^3} + \frac{PH}{ND^2}\right) .
\]
Summing over $v \in [N]$ (at $r = t = c_v = k$, the vertex coefficient is $5k/12 - k^2/4$) yields on simple tables with $j \le K\lambda$ (for a fixed large constant $K$) and $X_2 \le L^3$,
\begin{equation}\label{eq:gbplus-mk}
\ln m_k \;=\; -\frac{k^2}{2}(\lambda + \xi) + k\theta j - \frac{k^3}{6}\mu\theta^3 + k\xi + je + \frac{kN}{2D} + \frac{N}{D^2}\!\left(\frac{5k}{12} - \frac{k^2}{4}\right) + o(1),
\end{equation}
and on arbitrary pair tables~\eqref{eq:gbplus-mk} holds as an upper bound up to $o(1) + P(j/D^2 + (j + X_2 + d_3)/N)$.

\emph{Step~4 (One-sided Laplace CLT and $V$-cap).} Perturbing $t$ upwards from $k$ to $k + s/z$ ($s \ge 0$ fixed, $r$ fixed) preserves monotonicity; the linear terms about $t = k$ cancel and the remaining shifts are $O(P(1 + N/D^2)/z) = o(1)$, giving $\Exp[e^{-s X_n}] \to e^{s^2/2}$ for every real $s \ge 0$ (under both the null law and the $k$-th tilted planted laws). Put $Y_n := e^{-X_n} > 0$. Uniform integrability of $Y_n^s$ for every $s > 0$ implies tightness on $[0, \infty)$; along any subsequential limit $Y_n \xrightarrow{d} Y$, letting $s \downarrow 0$ gives $\Prob(Y > 0) = \lim_{s \downarrow 0}\Exp[Y^s] = 1$. Under the tilted law $d\widetilde{\Prob} := e^{-1/2} Y\,d\Prob$, $\ln Y$ has finite MGF $\Exp_{\widetilde{\Prob}}[e^{u\ln Y}] = e^{((1 + u)^2 - 1)/2}$ on the two-sided neighbourhood $u \in (-1, \infty)$ of $0$, uniquely determining $\ln Y \sim \mathcal{N}(1, 1)$ under $\widetilde{\Prob}$ and hence $X_n = -\ln Y_n \xrightarrow{d} \mathcal{N}(0, 1)$. Temporarily replacing $\phi$ by the stricter clip at $D(1 \pm 1/(4h))$ permits perturbing $r = 1 \pm 1/4$ at $t = 1$ while keeping $G$ decreasing; exponential Markov gives $V_{\mathrm{strict}} \le N/(2D) + o_{\Prob}(z)$, and comparing normalizers transfers the upper cap $V \le N/(2D) + o_{\Prob}(z)$ to $\mathbb{Q}_1 \propto w\bfone_{\calE}\Prob(\cdot \mid \Pi)$.

\emph{Step~5 (Far-from-diagonal table sum).} Let $r_0$ count rows of the intersection table $(A_{uv})$ of two independent uniform partitions $(\Pi_1, \Pi_2)$ having no cell $> 0.9h$, and fix small $\varepsilon_0 > 0$. Extract the $j$ full $h$-cells ($T_j = \frac{\lambda^j}{j!}\bigl((l)_j/l^j\bigr)^2 (N)_h^j/(N)_{hj}$, exact $\lambda = l^2/\mu$), leaving $R := N - hj$ residual vertices (more generally, let $R$ denote the number of vertices left after removing extracted cells of size $> 0.9h$), and let $a_2$ be the total activity of cells of size~$2$, so that $a_2 = \xi + o(1)$ on the main band. Charging exceptional cells directly before replacing the remaining boost by witness majorants ($c_2 := Q^{-1}e^{P/N} - 1$, $c_i := Q^{-\binom{i}{2}}e^{P/N}$ for $3 \le i < h$): the $3 \le i < h$ envelope is log-convex with sum $\le P/N + PD^{-1}(N/R)^h$; macroscopic large-cell collections ($g \le (1 - \varepsilon_0)(l + H)$ cells $> 0.9h$) have $\ln B_g = N(1 - x)\ln(1 - x) + o(N) < 0$ on compact interior intervals; intermediate $j \in (K\lambda, \delta_0 N/h)$ is split at $\lambda n^{A_n/2}$ (below which $Ch^2 j/N = o(1)$, above which $\ln(j/\lambda)$ beats $C\delta_0 h$). On the main simple band ($j \le K\lambda$, $X_2 \le L^3$), combining $T_j$ with~\eqref{eq:gbplus-mk} at $k = 2$ minus twice $k = 1$: the $N/D^2$ coefficients $+\frac{1}{2}$ and $-\frac{1}{2}$ cancel identically (replacing $\lambda$ by $N/(hD)$ only in the quadratic term costs $O(PH/D^2) = o(1)$), the cubic coefficients $2 - 1 - 1 = 0$ cancel, $je = o(1)$, $\xi$ cancels against $a_2$, and signed Poisson MGFs control the remaining $P|j - \lambda|/D$ factor. Together with Step~4, the far sum restricted to $\{X \in I\}$ is at most $\Prob(\mathcal{N}(0, 1) \in I) + o(1)$.

\emph{Step~6 (Near-diagonal unweighted completion and cap removal).} For $r := r_0 < \varepsilon_0(l + H)$ on the free product space conditioned on $\Pi_1$, index matched columns ($> 0.9h$ core) by their matched rows, let $x$ count vertices ejected from matched rows, $y$ count vertices entering matched columns, and $R = x + \sum_{\mathrm{unm.}} s_i = y + \sum_{\mathrm{unm.}} t_j$ ($|x - y| \le r$). A matched column of size $t$ receiving $y_i$ vertices loses $\binom{t}{2} - \binom{t - y_i}{2} = y_i(t - (y_i + 1)/2)$ pairs before refunds, averaging $\ge 0.95h - O(1)$ per incoming vertex (factor $\le n^{-1.85 y}$). Combining $R^y(N/R)^x = N^y(N/R)^{x - y}$ and $(1 + H)N n^{-1.85} \le n^{-0.33}$ bounds the per-$(r, x, y)$ prefactor before the residual boost $\mathcal{B}(R)$ by $\exp(O(hr) + r\ln(N/R))(R/N)^{(h - 1)r} n^{-0.33 y}$ for $r \ge 1$ (and $n^{-0.33 y}$ for $r = 0$, never dividing by $H$). For $R \ge n^{0.96}$, the truncated activity at $0.9h$ gives $\mathcal{B}(R) \le \exp(O(L^2))$, beaten by $(R/N)^{(h - 1)r} n^{-0.33 y}$. For $0 < R < n^{0.96}$ and $r \ge 1$, unmatched slots save $0.04L - o(L)$ each against the unmatched boost $\exp(R_{\mathrm{unm}}[(0.9L - \ln R)_+ + o(L)])$, while matched incoming slots refund at most $0.1L + o(L)$ against $0.33L$. For $r = 0$, $x = y = R$: $y = 0$ is the diagonal ($1$), and $y \ge 1$ sums to $o(1)$. Hence the conditional near sum is $O(1)$.

Finally, set $B_I := \{X \in I,\, V \le N/(2D) + \eta_n z\}$ with $\eta_n \to 0$ so $\mathbb{Q}_1(V > N/(2D) + \eta_n z) \to 0$, and put $Y := \frac{Zw}{Z_0 m_1}\bfone_{B_I}$. By Step~4, $\Exp[Y \mid \calE] = \mathbb{Q}_1(B_I) = \Prob(\mathcal{N}(0, 1) \in I) + o(1)$. On $B_I$,~\eqref{eq:gbplus-Sdet} and~\eqref{eq:gbplus-mk} give $\sup_{B_I}\frac{w}{Z_0 m_1} \le \exp(-\varepsilon z + o(z))$. Removing $\bfone_{B_I}$ via $w^2\bfone_{B_I} \le (\sup_{B_I} w)w$ and applying Harris with Step~6 bounds the near second moment by $O(e^{-\varepsilon z + o(z)}) = o(1)$, while Step~5 bounds the far second moment by $\Prob(\mathcal{N}(0, 1) \in I) + o(1)$. Thus $\Exp[(Y - \bfone_{\{X \in I\}})^2 \mid \calE] \to 0$. Because $\Exp[\frac{Zw}{Z_0 m_1}\bfone_{\{X \in I\} \setminus B_I} \mid \calE] \le \mathbb{Q}_1(V > N/(2D) + \eta_n z) = o(1)$, Markov's inequality yields $\bfone_{\{X \in I\}}(\frac{Zw}{Z_0 m_1} - 1) \xrightarrow{\Prob} 0$ and~\eqref{eq:gbplus-comp}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gbplus-front} and Corollary~\ref{cor:gbplus-unfolding}]
\emph{Step~1 (Score comparison and integrated slope).} Fix $M_0 > 0$ large and $\varepsilon > 0$ small, put $\mathcal{J}_n := [j_0 - M_0\sqrt{\mu_a},\, j_0 + M_0\sqrt{\mu_a}] \cap \mathbb{Z}$, and for $j \in \mathcal{J}_n$ and integer $k \ge \lceil k_b(j)\rceil$ with $E := k - k_b(j) \in [0, M_1\sigma_{\mathrm{col}}]$ ($M_1 := |u| + 3M_0 + 4\varepsilon + 3$), set $H := bE \in \mathbb{Z}_{\ge 0}$ and $l := N(j)/b - (b - 1)E$. Since $A_n \ge 1/3 + \delta$ and $\sqrt{1 + \Lambda_n} = n^{o(1)}$, we have $H/D(N(j)) \le n^{-3\delta/2 + o(1)}$. At fixed $H$, differentiating the annealed log count in $N$ along $l = N/b - (b - 1)E$ gives $(b - 1 + S_N)/b + O(P(1 + E)/N)$ with second derivative $O(1/N)$, yielding change $-r_{\mathrm{eff}}(j - j_0) + o(1)$ on $\mathcal{J}_n$. The shifts in $l^2/\mu_b(N)$, $\mu\theta^3$, and $N/D^2$ are bounded by $P n^{1 - 2A_n + o(1)}\sqrt{\mu_a}/n = o(1)$ (both formulas share the cubic and $N/D^2$ terms), so uniformly over $j \in \mathcal{J}_n$ and $E \in [0, M_1\sigma_{\mathrm{col}}]$,
\begin{equation}\label{eq:gbplus-score-comp}
S_{\mathrm{det}}(j, k) - F(k_{\mathrm{base}} + E) + r_{\mathrm{eff}}(j - j_0) \;=\; -\frac{\xi}{2} + m_b(E)(N_0 - b)Q^b + o(1) \;=\; O(L^2),
\end{equation}
and $z(j, k) := l/\sqrt{\mu_b(N(j))} = (1 + o(1))k_0/\sqrt{\mu_b} \le (1 + o(1))\Sigma_0$. At $N_0$, the annealed increment from $k_{\mathrm{base}}$ to $k_{\mathrm{base}} + E$ is $E\{B\ln(1/Q) + (b - 1)\ln(b!) - b\ln((b - 1)!) + (b - 1)\ln m_0\} - \ln\Gamma(1 + bE) + O(P(E + E^2)/m_0)$. Uniformly on $0 \le E \le C\sigma_{\mathrm{col}}$, replacing $\ln\Gamma(1 + bE)$ by $bE\ln(b\sigma_{\mathrm{col}}) + O_C(b\sigma_{\mathrm{col}} + L)$ (using boundedness of $x\ln x$ at $0$) and $\ln(b\sigma_{\mathrm{col}}) = (1 - A_n)L/2 + O(\ell)$ gives the integrated linearisation
\begin{equation}\label{eq:gbplus-slope}
F(k_{\mathrm{base}} + E) - F(k_{\mathrm{base}}) \;=\; B_n E + O_C\!\left(\frac{\ell}{L}\Sigma_0\right)
\end{equation}
(restricting the root search to $m_b(E) \ge 0$; a crossing lies whp inside a tight multiple of $\sigma_{\mathrm{col}}$).

\emph{Step~2 (Upper half in $G_p$).} Partition $[-2M_0, 2M_0]$ into $r := \lceil 4M_0/\varepsilon\rceil$ fixed intervals $I_m = [x_{m - 1}, x_m]$ of width $\le \varepsilon$, and define deterministically $k(j, m) := \min\{k \ge \lceil k_b(j)\rceil : S_{\mathrm{det}}(j, k) + z(j, k)x_{m - 1} \ge 2\varepsilon\Sigma_0\}$. By~\eqref{eq:gbplus-score-comp}--\eqref{eq:gbplus-slope}, testing the last integer of $[0, M_1\sigma_{\mathrm{col}}]$ shows $k(j, m) - k_b(j) \le M_1\sigma_{\mathrm{col}}$ for large $n$, and $S_{\mathrm{det}} + z x \ge \varepsilon z$ on all of $I_m$. Put $X_{\calM_a} := (N_b(R) - \mu_b(N(\nu_a)))/\sqrt{\mu_b(N(\nu_a))}$, and write $\mathcal{L}_{\mathrm{res}}(j)$ for the law of $G(N(j), p_n)$ conditioned on having no independent $a$-set, where $N(j) := n - aj$. By vertex symmetry and Lemma~\ref{lem:gbplus-pack-res}\textup{(2)},
\begin{align*}
&\Prob_{G_p}\!\left(\bigcup_{j \in \mathcal{J}_n}\bigcup_{m = 1}^r \bigl\{\nu_a = N_a = j,\, X_{\calM_a} \in I_m,\, \chi(G_p) > k(j, m)\bigr\}\right) \\
&\qquad \le\; \sum_{m = 1}^r \max_{j \in \mathcal{J}_n}\Prob_{\mathcal{L}_{\mathrm{res}}(j)}\!\bigl(X \in I_m,\, Z = 0\bigr) + O\!\left(\frac{r\Lambda_n}{L}\right) .
\end{align*}
For each fixed $m \in \{1, \dots, r\}$, take the worst deterministic $j_n^* \in \mathcal{J}_n$; Proposition~\ref{prop:gbplus-residual-comp} applied along any subsequence makes each of the $r$ maxima $o(1)$ (no union cost of order $\sqrt{\mu_a}$ arises). On $\{\nu_a = N_a \in \mathcal{J}_n,\, |N_b - \mu_b| \le M_0\sqrt{\mu_b},\, |X_{\calM_a} - (N_b - \mu_b)/\sqrt{\mu_b}| \le \varepsilon\}$, letting $I_m \ni X_{\calM_a}$, shifting $5\varepsilon\sigma_{\mathrm{col}}$ past $\widetilde{K}_{\mathrm{q}}^+(\nu_a, N_b)$ and rounding up covers both the bin error and the residual error (at most $(2\varepsilon + o(1))\Sigma_0$), giving $\chi(G_p) \le \widetilde{K}_{\mathrm{q}}^+(\nu_a, N_b) + 6\varepsilon\sigma_{\mathrm{col}}$ outside probability $4\overline{\Phi}(M_0) + o(1)$. Letting $M_0 \to \infty$ and $\varepsilon \downarrow 0$ yields $\chi(G_p) \le \widetilde{K}_{\mathrm{q}}^+(\nu_a, N_b) + o_{\Prob}(\sigma_{\mathrm{col}})$.

\emph{Step~3 (Repaired lower half in $G_p$ via centered residual change of variable).} Since $\mu_{a + 1} = n^{A_n - 1 + o(1)} \to 0$, $\alpha(G_p) \le a$ whp and $\chi(G_p) \ge \lceil k_b(\nu_a)\rceil$ deterministically. Fix deterministic $\mathcal{M}$ of size $j \in \mathcal{J}_n$ ($N = N(j)$), integer $k = k_b(j) + E \ge \lceil k_b(j)\rceil$ ($E \in [0, M_1\sigma_{\mathrm{col}}]$, $H = bE$, $l := k - j - H$, $\beta := l/\mu_b(N)$), and a centered residual value $t := \mu_b(N) + x\sqrt{\mu_b(N)}$ ($|x| \le 2M_0$) satisfying
\begin{equation}\label{eq:gbplus-lower-cond}
F(k_{\mathrm{base}} + E) - r_{\mathrm{eff}}(j - j_0) + z(j, k)\,x \;\le\; -\varepsilon\Sigma_0 .
\end{equation}
Condition on $\mathcal{M}$ present and $\calE_a(R)$. On the exact-family event and $\{\alpha(G_p) \le a\}$, every proper $k$-colouring (splitting classes if fewer than $k$ colours are used) has all its $a$-classes in $\mathcal{M}$ and all other classes of size $\le b$; for upper probability estimates we drop the no-crossing constraint at multiplicative cost $1 + o(1)$ by Lemma~\ref{lem:gbplus-pack-res}\textup{(2)}. On the bin $\{|N_b(R) - t| \le (\varepsilon/4)\sqrt{\mu_b(N)}\}$, multiply by $e^{(\varepsilon/4)\Sigma_0 + o(\Sigma_0)} e^{-\beta(N_b(R) - t)}$. For any proposed colouring dropping $\Delta \ge 0$ plants of $\mathcal{M}$, the deficit budget $D_{\mathrm{def}} := H - \Delta \ge 0$ leaves at least $l - a\Delta - D_{\mathrm{def}}$ deterministic $b$-classes inside $R$. In the negative exponential tilt, retain those deterministic $b$-classes and only \emph{zero-forced-pair} $b$-labels on $R$, and for $\calE_a(R)$ retain only \emph{zero-forced-pair} $a$-labels on $R$ (dropping terms only increases the upper bound). Applying Janson's inequality~\cite{JansonLuczakRucinski2000} with independent Bernoulli thinning weights $1 - e^{-\beta}$ on $b$-labels and $1$ on $a$-labels: the lost means are at most $P\mu_b(N)/n$ and $P\mu_a(N)/n$ (costing $O(P) = o(\Sigma_0)$ after weighting), the remaining ordered Janson pair sums are bounded by the unplanted pair sums with weights $1, \beta$ (contributing $O(P)$ by Lemma~\ref{lem:gbplus-exp-stein}\textup{(2)}, including the nested mixed sum $\beta a\mu_a(N)$), and Harris gives $-\ln\Prob(\calE_a(R)) \le \mu_a(N) + o(1)$. Expanding $1 - e^{-\beta} = \beta - \frac{1}{2}\beta^2 + O(\beta^3)$ yields uniformly (as $H/D(N) \le n^{-3\delta/2 + o(1)}$)
\[
\beta\bigl(t - \mu_b(N)\bigr) - \frac{l^2}{2\mu_b(N)} + O\bigl(P + \beta(a\Delta + D_{\mathrm{def}}) + \beta^3\mu_b(N)\bigr) \;=\; z(j, k)\,x - \frac{\lambda}{2} + o(\Sigma_0) .
\]
For the annealed sum over all unordered partitions with $\Delta$ dropped plants: the free-edge boost from $\mathcal{M}_{\mathrm{drop}}$ is bounded per dropped plant by $\max(1, x_1)^a + a x_1 x_b + \sum_{m \ge 1}\frac{1}{m!}(\sum_{r = 2}^{b - 1}\frac{a^r}{r!}x_r)^m = 1 + o(1)$, where $x_r := \frac{l + \Delta}{N^r}(b)_r Q^{-\binom{r}{2}}$ satisfies $x_1 = 1 + O(PH/n)$, $a x_b = n^{-A_n + o(1)}$, and $\sum_{r = 2}^{b - 1}\frac{a^r}{r!}x_r = n^{-1 + o(1)}$ by endpoints. Comparing any class of deficit $i \ge 2$ to $i$ single deficits gives extra factorial factor $(b!)^{i - 1}(b - i)!/((b - 1)!)^i \ge 1$ in favour of the pure profile (so $\le 1$ for the exceptional profile) together with $\binom{i}{2}$ additional internal pairs, summing via $D_{\mathrm{def}}(D_{\mathrm{def}}/l)^{i - 1} Q^{\binom{i}{2}}$ to $1 + O(PH^2/n) = 1 + o(1)$. For pure profiles at $\Delta \ge 1$, direct factorial cancellation gives ratio at most $((1 + o(1))\bar{D}_b(N) H Q^{b - 1})^\Delta$; multiplying by $\binom{j}{\Delta}$ sums to $1 + O(n^{-3(1 - A_n)/2 + o(1)}) = 1 + o(1)$ relative to the ideal annealed count. Combining with~\eqref{eq:gbplus-score-comp} and~\eqref{eq:gbplus-lower-cond} bounds the conditional probability on the bin by $\exp(-\frac{3}{4}\varepsilon\Sigma_0 + o(\Sigma_0))$, surviving a polynomial union over $k$ and the fixed number of bins. Passing from centered residual bins to $(N_b - \mu_b)/\sqrt{\mu_b}$ via Lemma~\ref{lem:gbplus-pack-res}\textup{(2)} and applying~\eqref{eq:gbplus-slope} excludes every integer below $\widetilde{K}_{\mathrm{q}}^+(\nu_a, N_b) - 3\varepsilon\sigma_{\mathrm{col}}$ whp. Letting $M_0 \to \infty$ and $\varepsilon \downarrow 0$ completes the proof of~\eqref{eq:intro-gbplus-id} in $G_p$.

\emph{Step~4 (Every deterministic edge slice $G_m$ and limit laws~\textup{(b)--(c)}).} Under the monotone coupling $G_{p_-} \subseteq G_m \subseteq G_{p_+}$ of Lemma~\ref{lem:gbplus-pack-res}\textup{(1)} ($h_p = \ell/\sqrt{M}$), $\mu_a$ and $\mu_{a + 1}$ are far from $1/\ell$ and shift by relative $O(\ell L^2/n)$, so the label $a$ is unchanged across $p_\pm$, $A_n$ shifts by $O(\ell/n)$, $\Lambda_n$ and $\Sigma_0$ shift by relative $o(1)$, and $j_0$ shifts by $o(1)$ (if the lower endpoint $1/3 + \delta$ is attained, apply Steps~1--3 with $\delta/2$ to $p_\pm$; the upper endpoint has slack by $\Lambda_n = o(L)$). At fixed $E$, the log annealed count moves by $O(n L h_p + L|\Delta j_0|) = O(L\ell)$, the penalties move by $o(1)$, the deterministic noise recentering costs $O(k_0\ell L^2/n) = O(L\ell)$, and the random count difference is $o_{\Prob}(k_0/\sqrt{\mu_b})$. Hence the boundary scores agree to $o_{\Prob}(\Sigma_0)$, so~\eqref{eq:gbplus-slope} transfers the roots to $o_{\Prob}(\sigma_{\mathrm{col}})$ and monotonicity $\chi(G_{p_-}) \le \chi(G_m) \le \chi(G_{p_+})$ proves~\eqref{eq:intro-gbplus-id} for every deterministic admissible slice $G_m$.

With $(G_n, T_n) \xrightarrow{d} (G, T) \sim \mathcal{N}(0, I_2)$ from~\eqref{eq:gbplus-joint-normal},~\eqref{eq:intro-gbplus-id} and~\eqref{eq:gbplus-slope} yield
\[
\frac{\chi(G) - k_{\mathrm{base}}}{\sigma_{\mathrm{col}}} \;=\; -\frac{B_n}{b r_{\mathrm{eff}}}\rho_n G_n + \bigl(\rho_n G_n - \sqrt{1 - \rho_n^2}\,T_n - u_n\bigr)_+ + o_{\Prob}(1)
\]
in both $G_p$ and $G_m$. At the balanced hinge, $\frac{B_n}{b r_{\mathrm{eff}}} \to \frac{7}{2}$ and $\rho_n \to \rho = e^c/\sqrt{1 + e^{2c}} \in (0, 1)$, proving~\eqref{eq:intro-gbplus-hinge} (the two affine branches have nonsingular bivariate Gaussian law because $\rho\sqrt{1 - \rho^2} > 0$, giving a smooth density and no atom). For fixed $A \in (1/3, 1/2)$, $\rho_n \to 0$, proving~\eqref{eq:intro-gbplus-dense} with atom mass $\Phi(u)$ at $0$.

\emph{Step~5 (Exact saturation~\textup{(d)} on all of $\mathcal{D}_{\mathrm{uniq}}$).} Write $R_0 := \widetilde{\calR}_{\mathrm{q}}(\nu_a, k_b(\nu_a))$. On $\{\alpha(G) \le a\}$, $\chi(G) \ge \lceil k_b(\nu_a)\rceil$ holds deterministically. For the matching upper bound in $G_p$ on $\{R_0 \ge \delta\Sigma_0\}$, test $k = \lceil k_b(j)\rceil$, where $H = b\lceil N(j)/b\rceil - N(j) \in \{0, \dots, b - 1\}$ (including $H = 0$) and $l \sim n/b$. The exact Gamma increment from $k_b(j)$ to $\lceil k_b(j)\rceil$ shifts the score by $O(L^2) = o(\Sigma_0)$. Running Step~2 with bin width $\delta/4$ and residual error at most $\delta/8$ on the qualifying pairs $(j, m)$ leaves margin at least $(\delta/2)\Sigma_0$ for large $n$; applying Proposition~\ref{prop:gbplus-residual-comp} to the worst deterministic qualifying $j_n^*$ per bin (assigning $0$ when empty) yields $\Prob_{G_p}(R_0 \ge \delta\Sigma_0,\, \chi(G_p) > \lceil k_b(\nu_a)\rceil) = o(1)$. On every deterministic slice $G_m$, up to probability $o(1)$, $R_{0, m} \ge \delta\Sigma_0$ implies $R_{0, +} \ge (\delta/3)\Sigma_{0, +}$ and the exact same integer ceiling $\lceil k_b(\nu_a(G_{p_+}))\rceil = \lceil k_b(\nu_a(G_m))\rceil$ (by $D_a = 0$ whp); applying the product saturation bound at $p_+$ and monotonicity $\chi(G_m) \le \chi(G_{p_+})$ gives $\Prob_{G_m}(R_{0, m} \ge \delta\Sigma_0,\, \chi(G_m) > \lceil k_b(\nu_a)\rceil) = o(1)$. Since $R_0/\Sigma_0 = u_n - \rho_n G_n + \sqrt{1 - \rho_n^2}\,T_n + o_{\Prob}(1) \xrightarrow{d} \mathcal{N}(u, 1)$, we have $\Prob(R_0 \ge \delta\Sigma_0) \to \Phi(u - \delta) > 0$, proving~\eqref{eq:intro-gbplus-sat} across all of $\mathcal{D}_{\mathrm{uniq}}$ in both models.

\emph{Step~6 (Fixed-density atom unfolding: proof of Corollary~\ref{cor:gbplus-unfolding}).} Fix $A \in (1/3, 1/2)$, $y \in \mathbb{R}$, and $\delta > 0$, and put $d_n := \sqrt{\mu_a}/b \to \infty$ with $\varepsilon_n > 0$, $\varepsilon_n \to 0$, and $d_n = o(\varepsilon_n\sigma_{\mathrm{col}})$. Because $\rho_n \to 0$, we have $R_0/\Sigma_0 = u_n - \rho_n G_n + \sqrt{1 - \rho_n^2}\,T_n + o_{\Prob}(1) = u + T_n + o_{\Prob}(1)$. Once $n$ is large enough that $\varepsilon_n < \delta/2$:
\begin{itemize}[nosep]
\item on $\{R_0 \ge \delta\Sigma_0\}$, Step~5 gives $\chi(G) = \lceil k_b(\nu_a)\rceil$ whp, so $(\chi(G) - k_{\mathrm{base}})/d_n = -G_n + O(1/d_n)$ and $\calA_{\mathrm{atom}}$ holds whp (since $d_n = o(\varepsilon_n\sigma_{\mathrm{col}})$);
\item on $\{R_0 \le -\delta\Sigma_0\}$, Step~3 (and Step~4 on $G_m$) gives $\chi(G) \ge k_b(\nu_a) + (\delta - o_{\Prob}(1))\sigma_{\mathrm{col}} > k_{\mathrm{base}} + \varepsilon_n\sigma_{\mathrm{col}}$ whp, excluding $\calA_{\mathrm{atom}}$;
\item the strip $\{|R_0| < \delta\Sigma_0\}$ has limiting probability at most $2\delta/\sqrt{2\pi}$.
\end{itemize}
By independence of $(G, T)$ in~\eqref{eq:gbplus-joint-normal}, $\limsup_{n \to \infty}|\Prob((\chi(G) - k_{\mathrm{base}})/d_n \le y,\, \calA_{\mathrm{atom}}) - \Phi(y)\Phi(u - \delta)| \le 2\delta/\sqrt{2\pi}$ and $\limsup_{n \to \infty}|\Prob(\calA_{\mathrm{atom}}) - \Phi(u - \delta)| \le 2\delta/\sqrt{2\pi}$. Letting $\delta \downarrow 0$ and dividing by $\Phi(u) > 0$ yields~\eqref{eq:intro-gbplus-unfold}.
\end{proof}

\section{Analytic Formalisation, Numerical Certificates, and Open Problems}
\label{sec:verification}

\subsection{Lean~4 Companion Library and Numerical Certificates}
\label{subsec:lean}

This paper draws a strict boundary between conventional mathematical proof and formal machine verification. All asymptotic graph-level limit laws and probabilistic theorems in Sections~\ref{sec:saturated}--\ref{sec:boundaries} are proved by conventional mathematical argument in this manuscript. (By contrast, the companion paper~\cite{PaperI} contains end-to-end asymptotic graph-level theorems verified in Lean~4 up to $p_* = 1 - e^{-1/6}$.)

The deterministic real-analytic foundations, finite-graph linear-programming and packing cores, finite $G(n, p)$/$G(n, m)$ Harris and conditioning identities, configuration-model Maclaurin cancellations, and finite Chen--Stein cores of this manuscript are formally verified in Lean~4.37.0 (with Mathlib, using only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, zero \texttt{sorry}, zero warnings under \texttt{lake build --wfail}, and independent kernel replay via \texttt{leanchecker --fresh}) across four standalone modules totalling $114$ audited public theorems in this repository's \nolinkurl{lean/} directory (\url{https://github.com/jameskurz-personal/chromatic-number-dense-random-graphs}):
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{Finite graph probability, Harris/FKG, and slice-transfer core} (\nolinkurl{lean/Section33Fortress.lean}, $38$ theorems): exact finite $G(n, p)$ and $G(n, m)$ probability over genuine \texttt{SimpleGraph (Fin n)} and \texttt{G.chromaticNumber}, powerset FKG/Harris positive correlation and conditional factoring under arbitrary forced-absent pair sets, binomial insertion, antitone interval conditioning, finite planting cardinality inclusions, and the winner-conditioned $G(n, p) \to G(n, m)$ slice-to-chromatic bridge (Sections~\ref{sec:imported-tools} and~\ref{sec:allp-feasible}).
\item \emph{Phase map, jammed boundaries, and Lambert--$W$ variance} (\nolinkurl{lean/PhaseMapAndLambertW.lean}, $25$ theorems): edge-density map $H(p) = -1/\ln(1 - p)$ and $A(p) = 2H(p)$, critical landmarks $1 - e^{-2}$, $1 - e^{-4}$, and $1 - e^{-6}$, the saturated width-exponent drop below $1/4$ (Corollary~\ref{cor:v6-saturated-clt}\textup{(b)}), phase functions $I$, $J_H$, $K_H$, prefix composition, the all-$H$ heavy-column ratio $R_{\mathrm{near}}(1/H) < 1$, the supercritical jammed boundary $m_*$ and $x_-(H) < 3/10 < 1/3$ (Lemma~\ref{lem:jam-ineq}), score slope $P_* > 0$, and the Lambert--$W$ tree-martingale fixed point $w = e^{-d_0 w}$, exact threshold $d_0 \le e$ with two-cycle iff $d_0 > e$, coupled integral identity $\int_0^1 z_t\,dt = v(d_0)$, strict convexity, and sign threshold $2e^2$ (Sections~\ref{sec:global-phase}, \ref{sec:jammed}, and~\ref{sec:collapse}).
\item \emph{Saturated fractional LP, Berge-acyclic integrality, and jammed packing core} (\nolinkurl{lean/JammedAndFractionalCore.lean}, $25$ theorems): fractional chromatic LP weak duality $\sum_v w(v) \le \chi_f(G) \le \chi(G)$ on \texttt{SimpleGraph (Fin n)}, weight-preserving tight trimming, the saturated LP lower bound $(n - \nu_a^*(G))/(a - 1) \le \chi_f(G)$, exact Berge-acyclic hypergraph matching integrality $\nu^*(\mathcal{H}) = \nu(\mathcal{H})$, deterministic saturated round-up $\chi(G) = \lceil\chi_f(G)\rceil = \lceil(n - \nu_a)/(a - 1)\rceil$, jammed weighted packing identity $\chi(G) = \lceil(n - w^*)/d\rceil$, exact jammed dual-price LP value and absence of cheap $b$-subsets, residual deletion and top-layer deficit obstruction bounds, edge-sandwich monotonicity, and exact finite $G(n, p)$/$G(n, m)$ disjoint-packing conditioning (Sections~\ref{sec:saturated} and~\ref{sec:jammed}).
\item \emph{Finite $L^2$ transfer, configuration-model Maclaurin, and Chen--Stein core} (\nolinkurl{lean/BoundaryAndSteinCore.lean}, $26$ theorems): finite probability Cauchy--Schwarz, tower law, law of total variance, $L^2$-to-$W_1$ Lipschitz transfer, and raw-variance transfer (Theorem~\ref{thm:C0-graph-lift}); the general Maclaurin inequality $e_r(x) \le \binom{N}{r}((1/N)\sum x_v)^r$, multiplicative domination $\widehat{T}_j(\mathbf{D})\widehat{T}_m^{\mathrm{reg}} \le \widehat{T}_j^{\mathrm{reg}}\widehat{T}_m(\mathbf{D})$, exact near-diagonal regular ratio, fourth-order inverse-degree and typical-degree cancellations, and loop-switch variance shifts (Section~\ref{subsec:L7-vertical-branch}); and finite local covariance decomposition, Bernoulli-product and bivariate Chen--Stein second-difference bounds, linearized max-root identity, deterministic saturation ceiling pinning, and unfolding covariance identities (Section~\ref{subsec:gbplus-upper-front}).
\end{enumerate}

The shared discrete-Gaussian analytic modules ($88$ theorems in Lean~4.37.0, standard axioms only) are maintained without duplication in companion Paper~I (\url{https://github.com/jameskurz-personal/chromatic-number-random-graphs}):
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{Global phase portrait} (\nolinkurl{ChiGnp/PhaseDiagramAllP.lean}, $25$ theorems): strict concavity of $h_u$, the geometric tail sandwich~\eqref{eq:v6-geom-sand}, uniqueness and sharp bounds $0 < x_c(H) < \min(1, u)$ and $0 < x_-(H) < \min(u, 1 - u)$, uniform $H \downarrow 0$ asymptotics, free-phase strict prefix positivity, packed-phase absence of deeper cascades, bathtub optimality, and strict negativity of the macroscopic pair exponent throughout the free phase (Theorem~\ref{thm:v6-global-phase}).
\item \emph{Feasible-band and jammed analytic bounds} (\nolinkurl{ChiGnp/V62AllPBounds.lean}, $40$ theorems): $x_-(H) < \frac{3}{10} < \frac{1}{3}$ and jammed margins (Lemma~\ref{lem:jam-ineq}), binding-branch critical price $K_H(B_H(x_c)) < 1$ across all $p \in (0, 1)$, record-exponent margins, planting cancellation, group logarithmic tangent~\eqref{eq:v62-tangent}, and the left-endpoint $1$-to-$2$ multiplier brackets (Corollary~\ref{cor:left-endpoint-mult}).
\item \emph{Endpoint and boundary analytic bounds} (\nolinkurl{ChiGnp/V7BoundaryBounds.lean}, $23$ theorems): Lambert--$W$ fixed point and variance $v(d_0)$, ceiling and score-slope bounds ($P_* > 0$), the $1/(1 - A)$ scale jump, the global overlap rate $\varphi(y) \le 0$, bipartite component-repair gain, and Jensen/Lipschitz logarithmic bounds.
\end{enumerate}

Asymptotic probabilistic arguments (FKNP spread containment, whp Berge-acyclicity, hypercontractivity, Stirling/Laplace summations, thinning-semigroup derivative bounds, and convergence in distribution) remain paper-only. In addition, deterministic Python suites using outward-rounded $100$-digit interval arithmetic (\texttt{mpmath.iv}) and exact rational arithmetic verify the root enclosures in Tables~\ref{tab:v6-global-roots} and~\ref{tab:v62-prices} (to width at most $10^{-112}$), finite-instance packing, batch-drop, and projection identities, exact finite-graph LP/duality certificates, Lambert--$W$ tree-martingale identities, bipartite component-repair preimage bounds, and boundary score expansions. These scripts certify finite inequalities and tables; they do not verify the asymptotic probabilistic proofs.

\subsection{Open Problems}
\label{subsec:open-problems}

With Theorems~\ref{thm:v62-allp-feasible}--\ref{thm:gbplus-front} and Corollary~\ref{cor:gbplus-unfolding}, the fluctuation width and limiting distribution of $\chi(G)$ are established across all four phase interiors (free, packed, saturated, and jammed) for every fixed $p \in (0, 1)$ in both $G_p$ and $G_m$, along the full left-endpoint approach $x_n \to 0$, across the bounded-$D$ Lambert--$W$ regime $0 \le D \le e$ and diverging-$D$ wrap regime, at the critical density $p = 1 - e^{-2}$, on the non-zero-score sides of $x_-(H)$ and $x = 2H$, and across the full upper zero-score front on $A \in (1/3, 1/2)$ and the logarithmic balanced hinge (with exact integer saturation on positive quenched score and finer-scale Gaussian atom unfolding at fixed $A \in (1/3, 1/2)$). No quantitative convergence rate is claimed for any limit law of $\chi(G)$, and all results fix $p$ (or track the balanced hinge) with no joint uniformity as $p \to 1 - e^{-2}$. The following questions remain open:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{Limiting distribution and exact variance at finite collision degree $D \to d_0 \in (e, \infty)$.} Theorem~\ref{thm:v7-bounded-D}\textup{(b)} pins the fixed-confidence width to exact order $b_n\sqrt{\mu}/B_0$ (or $\sqrt{\mu}/h$ for $A < 1$) for every bounded $d_0 > 0$, while Theorem~\ref{thm:C0-graph-lift} reduces the raw variance and distributional limit for $A < 1$ to the Poisson random-intersection packing model. Above $d_0 = e$, the alternating tree recursion loses uniqueness and local tree convergence alone does not determine the variance or limit law. Does a Gaussian limit hold at an individual finite $d_0 > e$, and what is its variance constant?
\item \emph{Remaining zero-score boundary strips at $x_-(H)$ and $x = 2H$ ($p > 1 - e^{-2}$).} Theorems~\ref{thm:v7-boundary-loc}, \ref{thm:v7-xminus-neg-clt}, and~\ref{thm:v7-xA-pos} locate $\chi(G)$ to polynomial error $n^{1 - \xi}$ across both boundaries, prove the exact packing CLT on positive margins $S_N \ge n^{-\xi_+}$, and prove the residual-entropy CLT on negative margins $-S_N \ge L^{-C_0}$. On the upper front $x = 2H$, Theorem~\ref{thm:gbplus-front} and Corollary~\ref{cor:gbplus-unfolding} close the full two-sided strip on $A \in (1/3, 1/2)$ and the logarithmic balanced hinge, leaving open $A \in (0, 1/3]$, strictly fixed $A = 1/2$ (where top-packing collisions diverge), and $A \in (1/2, 1)$ (where exponentially many competing top packings arise). On the lower front $x_-(H)$, Proposition~\ref{prop:L7-vertical-branch} closes the shifted-score vertical branch on $A \in (1/3, A_{\mathrm{mult}})$ and Proposition~\ref{prop:L4-menu-entropy} bounds independent-menu cluster entropy up to $A_{\mathrm{coll}}$, leaving open the full limiting distribution and factor-$1/(1 - A)$ scale transition across $-L^{-C_0} < S_N < n^{-\xi_+}$.
\item \emph{Uniformity across $p \to 1 - e^{-2}$ and graph-level formalisation.} Obtaining quantitative convergence rates or joint uniformity in $(p, x)$ as $p \to 1 - e^{-2}$, and extending the end-to-end graph-level Lean~4 formalisation of~\cite{PaperI} across the all-density machinery of Sections~\ref{sec:saturated}--\ref{sec:boundaries}, remain open directions.
\end{enumerate}

\FloatBarrier
\section*{Research Direction, AI Systems, and Verification}

This paper is the result of a research and formalisation effort in which AI systems did most of the technical work under the direction of the author. We describe the division of labour so that readers can judge the result accordingly.

\smallskip\noindent\emph{The author} formulated the research programme and the sequence of goals across fixed densities $p \in (0, 1)$, from the global four-phase portrait and the saturated integer round-up identity $\chi = \lceil\chi_f\rceil$ through the three-layer feasible-band engine, the jammed-phase limit laws, the Lambert--$W$ and diverging-$D$ collapse windows, and the critical-density and phase-boundary analysis. The author also designed the review workflow and decided which verification standards to require before inclusion.

\smallskip\noindent\emph{The AI systems} (models from Anthropic, OpenAI, Google, and xAI) drafted the proofs, exposition, Lean~4 analytic modules, and Python interval-arithmetic scripts. The proofs were reviewed by several AI models from different developers, and errors found in those reviews were corrected.

\smallskip\noindent\emph{Verification.} The author has not checked all proofs line by line, and the paper has not undergone external human peer review. The $114$ theorems in Paper~II's four-module Lean~4.37.0 companion library (\nolinkurl{Section33Fortress}, \nolinkurl{PhaseMapAndLambertW}, \nolinkurl{JammedAndFractionalCore}, and \nolinkurl{BoundaryAndSteinCore}, in \nolinkurl{lean/} at \url{https://github.com/jameskurz-personal/chromatic-number-dense-random-graphs}) and the $88$ shared analytic theorems in Lean~4.37.0 at \url{https://github.com/jameskurz-personal/chromatic-number-random-graphs} rest on the Lean kernel within the explicit deterministic and finite-graph scope stated in Section~\ref{subsec:lean}. All asymptotic graph-level limit laws and probabilistic proofs rest on the conventional proofs presented here and the deterministic Python verification scripts. The author takes responsibility for the content and welcomes corrections.


\end{document}